\documentclass[10pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage[sort,nocompress]{cite}
\usepackage{lmodern,amsmath,amssymb,amsthm,geometry}
\usepackage{enumitem,mathtools,xurl}
\usepackage[hidelinks,hypertexnames=false]{hyperref}
\hypersetup{pdftitle={A Proof of the Generalized Feit Conjecture},
  pdfsubject={Character fields, source conditions and finite simple groups},
  pdfauthor={Shengmin Zhang},pdfkeywords={Conjecture E, character fields, finite simple groups, ESS, OSSS},
  pdfdisplaydoctitle=true,bookmarksnumbered=true}
\let\gmNumericCite\cite
\newcommand\gmCiteName[2]{\expandafter\def\csname gmCiteName@#1\endcsname{#2}}
\newcommand\gmCiteNumber[2]{%
  \if\relax\detokenize{#1}\relax\gmNumericCite{#2}\else\gmNumericCite[#1]{#2}\fi}
\DeclareRobustCommand{\citeby}[2][]{%
  \csname gmCiteName@#2\endcsname\ \gmCiteNumber{#1}{#2}}

\gmCiteName{rev:Zhang}{B.~Zhang}
\gmCiteName{GeckMalle}{Geck--Malle}
\gmCiteName{BKNT}{Boltje et al.}
\gmCiteName{CTblLib}{Breuer}
\setlist[itemize]{leftmargin=0pt,labelwidth=0pt,itemindent=.35em,labelsep=.35em,align=left,font=\normalfont,topsep=2pt,itemsep=1pt,parsep=0pt,partopsep=0pt,listparindent=\parindent,beginpenalty=10000}
\newcommand*\setmathdisplayspacing{%
  \setlength{\abovedisplayskip}{4pt plus 1pt minus 1pt}%
  \setlength{\belowdisplayskip}{4pt plus 1pt minus 1pt}%
  \setlength{\abovedisplayshortskip}{0pt plus 1pt}%
  \setlength{\belowdisplayshortskip}{3pt plus 1pt minus 1pt}%
}
\ifnum\pdfstrcmp{\fmtversion}{2021-06-01}<0
  \let\manuscriptnormalsize\normalsize
  \renewcommand*\normalsize{\manuscriptnormalsize\setmathdisplayspacing}
\else
  \AddToHook{cmd/normalsize/after}{\setmathdisplayspacing}
\fi
\newtheoremstyle{compactplain}{3pt}{3pt}{\itshape\samepage}{}{\bfseries}{.}{.5em}
  {\thmname{#1}\thmnumber{ #2}}
\newtheoremstyle{compactdefinition}{3pt}{3pt}{\normalfont\samepage}{}{\bfseries}{.}{.5em}
  {\thmname{#1}\thmnumber{ #2}}
\newtheoremstyle{compactconjecture}{3pt}{3pt}{\itshape\samepage}{}{\bfseries}{.}{.5em}
  {\thmname{#1}\thmnumber{ #2}\thmnote{\textnormal{ (#3)}}}
\newcommand{\Q}{\mathbb Q}
\newcommand{\F}{\mathbb F}
\newcommand{\Irr}{\operatorname{Irr}}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\Out}{\operatorname{Out}}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\GL}{\operatorname{GL}}
\newcommand{\SL}{\operatorname{SL}}
\newcommand{\GU}{\operatorname{GU}}
\newcommand{\SU}{\operatorname{SU}}
\newcommand{\Sp}{\operatorname{Sp}}
\newcommand{\Spin}{\operatorname{Spin}}
\newcommand{\ESS}{\mathrm{ESS}}
\newcommand{\OSSS}{\mathrm{OSSS}}
\theoremstyle{compactplain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{compactconjecture}\newtheorem{target}[theorem]{Conjecture}
\newtheorem{gmreduction}[theorem]{Theorem}
\theoremstyle{compactdefinition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{compactplain}\newtheorem{sectionresult}[theorem]{Theorem}
\makeatletter
\renewenvironment{proof}[1][\proofname]{\par
  \let\cite\gmNumericCite\let\citeby\gmNumericCite%
  \pushQED{\qed}%
  \normalfont\topsep6\p@\@plus6\p@\relax
  \trivlist
  \item[\hskip\labelsep\bfseries\upshape #1\@addpunct{.}]\ignorespaces
}{%
  \popQED\endtrivlist\@endpefalse
}
\newcommand*{\sectionanchor}[1]{\phantomsection\begingroup\protected@edef\@currentlabel{\p@section\thesection}\label{#1}\endgroup}
\newcommand*{\subsectionanchor}[1]{%
  \phantomsection
  \begingroup
    \protected@edef\@currentlabel{\p@subsection\thesubsection}%
    \label{#1}%
  \endgroup
}
\makeatother
\hypersetup{bookmarksdepth=2}
\title{\bfseries\boldmath A Proof of the Generalized Feit Conjecture}
\author{Shengmin Zhang\\[3pt]
\small School of Mathematical Sciences, Peking University, Beijing 100871, China\\
\small\href{mailto:zhangshengmin26@stu.pku.edu.cn}{{\it zhangshengmin26@stu.pku.edu.cn}}}
\date{}

\numberwithin{equation}{section}
\newcommand{\Qab}{\Q^{\mathrm{ab}}}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\Ind}{\operatorname{Ind}}

\newcommand{\End}{\operatorname{End}}
\newcommand{\PSL}{\operatorname{PSL}}
\newcommand{\PSU}{\operatorname{PSU}}

\newcommand{\PSp}{\operatorname{PSp}}
\newcommand{\SO}{\operatorname{SO}}
\newcommand{\GSp}{\operatorname{GSp}}
\newcommand{\Inn}{\operatorname{Inn}}
\newcommand{\Reg}{\operatorname{Reg}}
\newcommand{\Lin}{\operatorname{Lin}}
\allowdisplaybreaks

\newcommand{\GSpin}{\operatorname{GSpin}}
\newcommand{\St}{\operatorname{St}}
\newcommand{\PSO}{\operatorname{PSO}}
\newcommand{\Spn}{\mathrm{Spin}}
\newcommand{\GSO}{\mathrm{GSO}}
\newcommand{\OO}{\mathrm O}
\newcommand{\Inf}{\operatorname{Inf}}
\newcommand{\Spec}{\operatorname{Spec}}
\newcommand{\Int}{\operatorname{Int}}
\begin{document}
\maketitle
\begingroup
\renewcommand{\thefootnote}{}
\begin{NoHyper}
\end{NoHyper}
\endgroup
\begin{abstract}
We prove the generalized Feit conjecture \cite[Conjecture~E]{BKNT}. More precisely, let $G$ be a finite group and $\chi$ an irreducible complex character of $G$, and let $c(\chi)$ be the conductor of the field $\Q(\chi)$ generated by the values of $\chi$. Then there exist a cyclic subgroup $C\le G$ and a linear constituent $\lambda$ of $\chi|_C$ whose order is $c(\chi)$.
\end{abstract}

\section{Introduction}\label{sec:introduction}
For a finite group $G$ and $\chi\in\Irr(G)$, let
$\Q(\chi)=\Q(\chi(g):g\in G)$ and $\zeta_m=e^{2\pi i/m}$.
For a subfield $K$ of a cyclotomic field, its conductor $c(K)$ is the least
positive integer $m$ such that $K\subseteq\Q(\zeta_m)$; put
$c(\chi)=c(\Q(\chi))$. If $e=\exp(G)$, every eigenvalue of a
representation $\mathcal X$ affording $\chi$ is an $e$th root of unity,
so $\Q(\chi)\subseteq\Q(\zeta_e)$ and $c(\chi)\mid e$.
For $a$ coprime to $e$, the automorphism
$\sigma_a(\zeta_e)=\zeta_e^a$ satisfies
$\chi^{\sigma_a}(g)=\chi(g^a)$. The Galois stabilizer of $\chi$ is
exactly the subgroup fixing $\Q(\chi)$ pointwise. The conductor records
all character values, even when none generates that field.
See \cite{Feit1967} for the
connection with element orders.

Neither divisibility by $\exp(G)$ nor containment of the character
values in a cyclotomic field identifies an element realizing the
conductor, since the exponent is only the least common multiple of
element orders and traces need not contain their individual eigenvalues.
For example, in
$G=\langle r,s\mid r^5=s^2=1,\ srs=r^{-1}\rangle$, the degree-two
character with $\chi(r)=\zeta_5+\zeta_5^{-1}$ has
$\Q(\chi)=\Q(\sqrt5)$ and conductor $5$, while its eigenvalues
at $r$ are $\zeta_5^{\pm1}$, outside that field.
Even a matrix of order $m$ need not have an eigenvalue of order $m$:
eigenvalues of orders $2$ and $3$ give a diagonal matrix of order $6$.

The classical results of Blichfeldt and Burnside, extended by Brauer,
relate conductors of individual character values to element orders
\cite[Introduction]{BKNT}. In the formulation recalled there, if
$c(\chi(g_i))=p_i^{a_i}$ for distinct primes $p_1,\ldots,p_t$,
then $G$ has an element of order $\prod_i p_i^{a_i}$.
Feit asked whether $G$ always has an element of order $c(\chi)$
\cite[Section~3.2(b)]{Feit1980}, using the field generated by all
values without the individual prime-power hypotheses. A positive
answer would settle Brauer's Problem~41 \cite{BKNT}.
Amit and Chillag, and independently Ferguson and Turull, proved
Feit's assertion for solvable groups
\cite{AmitChillag1986,FergusonTurull1986}.

An eigenvalue of $\mathcal X(g)$ is the value at $g$ of a linear
constituent $\lambda$ of $\chi|_{\langle g\rangle}$, and its order
is $o(\lambda)$. This yields a stronger question, requiring an
occurring constituent of order $c(\chi)$. Occurrence and field
information are separate: if
$\chi|_H=\sum_{\psi\in\Irr(H)}m_\psi\psi$, a Galois automorphism
fixing $\chi$ can permute the $\psi$ with $m_\psi>0$, so their
fields need not lie in $\Q(\chi)$. Conversely, a prescribed field
does not ensure occurrence. For a linear $\lambda$ on $H$,
$o(\lambda)=|H:\ker\lambda|$. Choose $g\in H$ whose image generates
the cyclic quotient $H/\ker\lambda$. Then $\lambda|_{\langle g\rangle}$
has the same order and still occurs whenever $\lambda$ occurs in
$\chi|_H$. Thus cyclic subgroups suffice in the following conjecture
of Boltje et~al.; the converse is immediate. For rational-valued
$\chi$, the trivial subgroup already supplies the required
constituent of order $c(\chi)=1$.

\begin{target}[{Generalized Feit conjecture, {\rm Boltje et al.~\cite[Conjecture~E]{BKNT}}}]\label{conj:bknt-e}
Let $G$ be a finite group and let $\chi\in\Irr(G)$. Then there are a subgroup $H\leq G$ and a linear constituent $\lambda\in\Irr(H)$ of $\chi|_H$ such that $o(\lambda)=c(\chi)$.
\end{target}

Boltje et~al.~\cite{BKNT} proved Conjecture~\ref{conj:bknt-e}
for solvable groups, reduced Feit's original conjecture to the
inductive Feit condition for the nonabelian simple groups involved
in $G$, verified several families, and proved Feit's conjecture for
groups with abelian Sylow $2$-subgroups \cite[Theorem~D]{BKNT}.
That reduction concerns element orders and does not establish
constituent occurrence for arbitrary groups. Tapp verified the
inductive condition for $\PSL_2(q)$ and the Suzuki groups \cite{Tapp},
and Hung et~al.\ proved Feit's conjecture for characters of prime
degree \cite{HungTiepZalesski2025}.

Boltje and Navarro connected the stronger conjecture to canonical
Brauer induction and Adams operations \cite{BoltjeNavarro2025}.
Although Brauer induction expresses characters using linear
characters of subgroups with possibly negative coefficients, their
invariant $S(G,\chi,n)$ is a nonnegative integer for each positive
divisor $n$ of $\exp(G)$, and is positive exactly when $\mathcal X$
has an eigenvalue of order $n$. Hence positivity at $n=c(\chi)$
is equivalent to Conjecture~\ref{conj:bknt-e}; the criterion itself
does not prove this positivity in general.

Herbig and Hung proved that some $g\in G$ satisfies
$c(\chi(g))=c(\chi)$ for $\GL_2(q)$, $\SL_2(q)$ and the Suzuki
groups, and even $\Q(\chi(g))=\Q(\chi)$ for the latter two families
\cite[Theorem~A]{HerbigHung2026}. Their arguments use character
tables and the arithmetic of character values. Since $\chi(g)$
is a sum of $o(g)$th roots of unity, $c(\chi(g))\mid o(g)$; equality
with $c(\chi)$ therefore gives an element of order $c(\chi)$ by
taking a power of $g$. This single-value condition can fail for
general finite groups \cite[Section~9]{BKNT}, and does not assert
the eigenvalue occurrence required here.

Our proof tracks occurrence through the reduction and covering-group
constructions. Theorem~\ref{thm:linear-local} states the local
condition for characters on covers of $\PSL_n(q)$, and
Lemma~\ref{lem:sporadic-finite-source-data} gives the finite-group
data. The accompanying verification archive checks character tables
and numerical estimates. We obtain the cyclic form of the conjecture.

\begin{sectionresult}\label{thm:main}
For every finite group $G$ and every $\chi\in\Irr(G)$, there are a cyclic subgroup $C\leq G$ and a linear constituent $\lambda$ of $\chi|_C$ such that $o(\lambda)=c(\chi)$. In other words, Conjecture~\ref{conj:bknt-e} holds.
\end{sectionresult}

\section{Preliminaries}\label{sec:reduction}
Except for algebraic groups, all groups are finite. We use complex characters and take representations over \(\Qab=\bigcup_m E_m,\ E_m=\Q(\mu_m),\
\mu_m=\langle\zeta_m\rangle,\ \Gamma_K=\Gal(\Qab/K)\).
Write \(P^x(v)=P(x^{-1}vx)\) for transport,
\(\Lin(G)\) for linear characters and \([\ ,\ ]_G\) for inner products.
For \(N\lhd G,\ \theta\in\Irr(N)\) write \(\Irr(G\mid\theta)\)
for characters in \(\Irr(G)\) above \(\theta\).

\begin{definition}
\label{ext:def:matched}\label{red:character-triple-relation}
Write \((\Omega,N,\theta)\succeq(H,M,\alpha)\)
over \(\Inn(N)\le\mathcal A\le\Aut(N)_\theta\)
for a matched pair \(R,S\) \cite[Def.~2.3]{rev:Zhang}.
\begin{itemize}
\item[(i)] Conjugation \(\pi:\Omega\twoheadrightarrow\mathcal A\)
on \(N\lhd\Omega=NH\) has kernel \(D\le H,\ N\cap H=M<N\).
\item[(ii)] \(R,S\) on \(\Omega,H\) extend
\(\theta\in\Irr(N),\ \alpha\in\Irr(M)\), respectively,
with equal \(D\)-scalars and \(\Q(\theta)\subseteq K=\Q(\alpha)\).
\item[(iii)] For \(\sigma\in\Gamma_K\) require common returns
\(R^\sigma\simeq Ra_\sigma,\ S^\sigma\simeq S(a_\sigma|_H)\)
for some \(a_\sigma\in\Lin(\Omega/N)\).
\end{itemize}
\end{definition}
\begin{definition}
\label{ext:def:ess}\label{ext:def:osss}
In \ref{ext:def:matched} let \(H/MD\simeq\mathcal A/\Inn(N)\)
act on \(W=\Hom_M(S,R)\) by \(h\cdot u=R(h)uS(h)^{-1}\).
\begin{itemize}
\item[(i)] For \(\ESS\) require a pair with \(W^H\ne0\)
(an enhanced pair). For \(\OSSS\) require \(0\ne V\le W\)
an \(H\)-module of rational character with \(V^{\langle t\rangle}\ne0\)
for each \(2\)-element \(t\in H\).
\item[(ii)] For nonabelian simple \(S_0\) use its universal perfect
cover \(T=N\), all \(\theta\) and all preimages \(\mathcal A\)
of nilpotent \(B\le\Out(T)_\theta\).
For specified \((T,\theta)\) allow any perfect cover and require
all such \(B\) unless the action is given.
\end{itemize}
An action includes subgroups over \(\Inn(N)\) by taking preimages.
\end{definition}

By Definition~\ref{ext:def:osss}, \(\ESS\) implies \(\OSSS\).
Indeed a line \(V\le W^H\) affords the trivial character.
For each \(2\)-element \(t\in H\) we have
\([\chi_V|_{\langle t\rangle},1]=\dim V^{\langle t\rangle}>0\).
This gives (14.1) in \citeby[Condition~14.2]{rev:Zhang}.

\begin{gmreduction}[{Reduction theorem, {\rm B.~Zhang~\cite[Theorem~14.4]{rev:Zhang}}}]\label{thm:reduction}
Let \(G\) be a finite group. If every nonabelian simple section of \(G\)
satisfies \(\OSSS\), then for each \(\chi\in\Irr(G)\) there exist a cyclic
subgroup \(C\le G\) and a linear constituent \(\lambda\) of \(\chi|_C\)
with \(o(\lambda)=c(\chi)\).
\end{gmreduction}

We first construct matched pairs for cyclic quotients.
Let \(N\lhd\Omega,\ \Omega/N=\langle xN\rangle\)
of order \(k,\ C_\Omega(N)=Z(N)\), with action \(\pi_\Omega\)
on \(N\). Take \(X\in\Irr(\Omega)\) extending \(\theta\),
\(n=c(\theta),\ d=o(\theta|_{Z(N)}/\theta(1))\).
Use subscripts for parts at primes or sets thereof, \(\pi=\{p:p\mid k\}\).
On \(Nx\) write \(X^\sigma=b_\sigma X\) for
\(\sigma\in\Gamma_{\Q(\theta)}\), \(b_\sigma\in\mu_k\) by Gallagher.
\begin{proposition}
\label{rev:cyclic-coset}\label{rev:cyclic-coset-two}\label{rev:inertia}
\label{rev:six-primes}\label{lem:inner-eigenline-source}\label{fin:inner-construction}
For nonabelian \(N\), \(X\) gives \(\ESS\) over \(\pi_\Omega(\Omega)\)
if \(k=1\) and either \(\Q(\theta)/\Q\) is cyclic or \(n\) has at most six distinct prime factors.
For \(k=p^j,\ j>0\) the same holds with at most five distinct primes in \(n_{p'}\) and one of
\begin{itemize}
\item[(i)] We have \(p\mid n\) and either \(n_p\mid d\) or \(c(X)_p=kn_p\).
\item[(ii)] \(k=2\) with odd \(n\), or \(k\) a power of two with odd \(c(X)\).
\item[(iii)] \(k=2\) and an ordinary pair with upper \(X\)
has linear lower character on \(Z(N)\langle x\rangle\).
\end{itemize}
\end{proposition}
\begin{proof}
Set \(e=\exp(\Omega),\ L=\Gal(E_e/E_{e_\pi}),\ L_0=L_\theta\).
For \(p\mid n_{\pi'}\) choose \(\sigma_p\in L\) supported at \(p\)
fixing \(E_{n/p}\) with prime order \(s_p\) modulo \(L_0\),
by minimality and unit lifting. Take its \(s_p\)-part.
Thus \(p^2\mid n\) gives \(s_p=p\).

Since \(L\) fixes \(\mu_k\), extend \(b|_{L_0}\) to
\(\nu\in\Irr(L)\), faithful modulo \(L_0\) in the cyclic case at \(k=1\).
Otherwise on each Sylow \(s\), duality bounds the fraction
with \(\nu(\sigma_p)=1,\ s_p=s\) by \(1/s\).
Avoid \(s-1\) such constraints, even \(s\) for \(s\nmid k\)
by common trivial choice. Two failures need \(3+4-[k>1]\) primes.
At failure \(\ell\) avoid only \(\nu(\sigma_\ell)=1\) if applicable.
Thus \(p\in S=\{p:\nu(\sigma_p)=1\}\) implies \(s_p=\ell,\ p^2\nmid n\).

On \(Nx\) set \(F=\sum_{\tau\in L/L_0}\nu(\tau)^{-1}X^\tau\),
well defined by the twist. With denominator \(|N|\), Fourier inversion gives
\([Y,X]_{Nx}=\sum_{\lambda\in\Lin(\Omega/N)}\lambda(x)[Y,X\lambda]_\Omega\),
integral over \(\Z\) for virtual \(Y\). Thus \([F,X]_{Nx}=1\) by Gallagher.
For \(p\in S\), \(P_pf(g)=f(g_{p'})\) preserves \(Nx\)
and virtuality by Newton's identities. In any nonempty product applied to \(F\),
terms coincide along \(\langle\sigma_pL_0\rangle\) for each included \(p\).
Thus \([\prod_{p\in S}(1-P_p)F,X]_{Nx}\equiv1\bmod\ell\) for \(S\ne\varnothing\).
For remaining primes the powering \(T_p\) for \(\sigma_p\)
has \(T_pF=\nu(\sigma_p)F\), so adjoining commuting \(1-T_p\) preserves nonvanishing.

At a nonzero value \(g=yz\in Nx,\ y=g_{\pi'},\ z=g_\pi\),
write \(X(g)=\sum_\xi\xi F_\xi\) with \(F_\xi\) the trace of \(z\)
on the \(\xi\)-space of \(y\). Powers fix \(z\).
If \(o(\xi)_p<n_p\), the corresponding difference kills every conjugate term
since \(p\nmid o(\xi)\) on \(S\), \(\sigma_p(\xi)=\xi\) otherwise.
Thus \(n_{\pi'}\mid o(\xi)\) for some \(F_\xi\ne0\).

Choose a \(\pi\)-number \(h\) and a root \(a\) of \(\pi\)-number order with
\(n_\pi\mid h\mid\operatorname{lcm}(d,o(a^k))\),
\(b_\sigma=\sigma(a)/a\) on fixing \(E_h\) and all
\(\pi'\)-roots. Use \(h=a=1\) for \(k=1\) or odd \(c(X)\)
in {\rm (ii)}. In {\rm (i)} set \(h=n_p\). On \(p\)-roots the power
\(u=1+h\) topologically generates by lifting exponents
(\(4\mid h\) at two). Thus \(a^h=b_u\) suffices by the
cocycle law. If \(c(X)_p=kh\), then \(o(a)=kh\) since
otherwise fixing \(E_{kh/p}\) and \(p'\)-roots fixes \(X\).
For \(k=2,\ n\) odd use powers \(c=-1,u=5\) on dyadic roots.
At \(b_u=1\) take \(h=1,\ a=1,i\) for \(b_c=1,-1\)
respectively, else \(h=4,\ a=\zeta_8\) since \(u(a)=-a\).
In {\rm (iii)} for lower \(Y_0\) take \(a=Y_0(x)_2\) and
\(h=\operatorname{lcm}(d,o(a^2))_2\) by common returns
and field inclusion on \(Z(N)\langle x^2\rangle\).

Since \(y\in N\), \(F_\xi=o(y)^{-1}\sum_{j\bmod o(y)}
\xi^{-j}X(y^jz)\in E_{o(z)}\) gives \(F_\xi/a\in E_h\).
Some eigenvalue \(\beta\) there has \(\omega=\beta/a\)
of nonzero trace to \(E_h\), hence \(\omega\in E_h\).
Indeed \(v=\operatorname{lcm}(h,o(\omega))\nmid2h\)
would give \(p\mid k,\ v_p>h_p,\ p^2\mid v\) since \(p\mid h\)
for odd \(p\mid k\). Conjugates over \(E_{v/p}\) then sum
to zero by multiplication by \(\mu_p\).
Take the common eigenline \(Y\) on \(H=Z(N)\langle g\rangle\).
Then \(Y(g)=\xi\beta,\ \Omega=NH,\ M=H\cap N=Z(N)\langle g^k\rangle<N\)
by noncommutativity. Thus \(\Q(Y|_M)=K=E_{\operatorname{lcm}(d,o(\xi),o(\beta^k))}\)
contains \(E_h,E_n\), since \(d_p<h_p\) forces
\(o(\beta^k)_p\ge h_p>o(\omega^k)_p\).
For \(\sigma\in\Gamma_K\) the Fourier formula gives
\(b_\sigma=\sigma(F_\xi)/F_\xi=\sigma(a)/a=\sigma(Y(g))/Y(g)\).
Central agreement is automatic.
\end{proof}
\begin{lemma}
\label{ext:lem:overgroup}\label{red:compositum}\label{u4183:clifford}
In \ref{ext:def:matched} the following hold.
\begin{itemize}
\item[(i)] For \(N\lhd V\) acting by \(c:V\to\mathcal A\), put \(U=c^{-1}(\pi H)\).
Any extension \(X\) of \(\theta\) to \(V\) matches an extension \(Y\)
of \(\alpha\) to \(U\), retaining any embedding.
For \(N\le J\le V\), \(\Q(Y|_{J\cap U})=K\Q(X|_J)\).
\item[(ii)] Let \(L\lhd H,\ L\le M,\ \phi\in\Irr(L)\) occur once in \(\alpha|_L\),
as when \(I=M_\phi\) has cyclic \(I/(LZ(M))\).
An ordinary pair for \(\phi\) under \(H_\phi\) with linear source on \(P<L\)
matches \(R\) to a linear character on \(D\le H_1\le H_\phi\)
with \(N\cap H_1=I\cap H_1,\ L\cap H_1=P,\ [I:I\cap H_1]=[L:P]\).
\end{itemize}
\end{lemma}
\begin{proof}
For {\rm (i)} \(V=NU,\ N\cap U=M\).
On \(V\times_{\mathcal A}\Omega\), \(X=R\lambda\) after identification
on diagonal \(N\), with \(\lambda\) linear by Schur.
On \(U\times_{\mathcal A}H\), \(S\lambda\) descends by common scalars to
\(Y\), retaining embeddings and agreement on \(C_V(N)\).
Over \(K\) both twists pull back to \(a_\sigma\lambda^\sigma/\lambda\).
Since \(J=N(J\cap U)\), Gallagher gives the field equality.

In {\rm (ii)} cyclicity suffices by extending \(\phi\) over \(LZ(M)\) by scalars,
then over \(I\) \cite[Cor.~11.22]{Isaacs1976}.
By Clifford \(H=MH_\phi\) and the \(\phi\)-space affords an extension
\(T\) to \(H_\phi\) with \(\alpha=\Ind_I^M(T|_I)\).
Thus returns over \(\Q(T|_I)\supseteq K\) preserve it.
Apply {\rm (i)} to \(T\) at \(J=I\) since \(D\le C_{H_\phi}(L)\).
\end{proof}

\begin{lemma}
\label{u4140:average}\label{u4137:select}\label{u4179:twist}
\label{u455:column}
For \(M\lhd H\le\Omega\) and representations \(X,Y\) of \(\Omega,H\),
put \(B=H/M,\ W=\Hom_M(Y,X),\ s=|\mu(K)|\) for a number field \(K\).
\begin{itemize}
\item[(i)] For \(J=H_J/M\le B\),
\(|H_J|\dim W^J=\sum_{h\in H_J}X(h)\overline{Y(h)}\).
Thus \(\dim W^{B'B^s}=\sum_{\nu\in\Hom(B,\mu(K))}[X|_H,Y\nu]\).
\item[(ii)] For matched pairs use \(B=H/(MC_\Omega(N)),\ K=\Q(Y|_M)\).
If \(J\lhd B,\ m=[B:J]\) odd and \(K\cap E_m=\Q\),
occurrence of \(\nu|_J\) gives \(\OSSS\) via \(Y\nu\).
For abelian direct factors \(J\), \(W^{J^s}\ne0\) suffices.
\item[(iii)] If finite-order \(A\) implements \(a\in\Aut(L)\) on a simple \(L\)-module,
\(|\tr A|^2\le|C_L(a)|\).
\end{itemize}
\end{lemma}
\begin{proof}
\phantomsection\label{rev:bc-average}%
Average \(X\otimes Y^\vee\) and decompose over \(B/B'B^s\).
For linear \(Y\), a \(Y|_U\)-vector \(v\) gives
\(\sum_{tU\in H/U}Y(t)^{-1}X(t)v\) transforming by \(Y\).
Common returns give \(K\)-valued traces on \(W\) and persist under \(\nu\).
Thus \((W\nu^{-1})^J\ne0\) has rational traces and trivial \(2\)-element action.
Extend direct-factor weights trivially.
Finally \(a\) on \(\C[L]\) has trace \(|C_L(a)|\),
each stable block contributing a squared absolute trace by conjugation.
\end{proof}

Fix \(\theta\in\Irr(N),\ \Inn(N)\le A\le\Aut(N)_\theta,\ B=A/\Inn(N)\).
Determinant-one intertwiners give a \(\mu_{\theta(1)}\)-central
lift \(\Omega\) of \(N\rtimes A\) split on \(N\)
with \(R\) extending \(\theta\). Put \(D=C_\Omega(N)\)
and use \(\Qab\)-models \cite[Thm.~10.3]{Isaacs1976}.

\begin{lemma}
\label{rev:subspace}\label{rev:mult}\label{cla:isotypic-restriction}
\label{u41:descent}
Let \(V\) afford \(\theta\). Each case gives \(\ESS\).
\begin{itemize}
\item[(i)] For \(A=\Inn(N)A_0\) with inner preimage \(M<N\),
a simple \(M\)-space \(E\subseteq V\) of field \(K\supseteq\Q(\theta)\)
is preserved by \(A_0\)-implementers and returned by \(N\)-isomorphisms
\(V^\sigma\to V\) over \(K\) (e.g. \(E=xV,\ x\in K[N]^{A_0}\)).
\item[(ii)] For \(U\le N,\ \eta\in\Irr(U)\) with \(A\)-stable pair class,
take \(A_0=A_{U,\eta},\ M=N_N(U,\eta)<N\).
Suppose \(E=e_\eta V\) is \(M\)-simple, as at multiplicity one.
Then \(K=\Q(\eta,\theta)\).
\item[(iii)] As in {\rm (ii)}, replace simplicity by \(B\simeq C_2^d\),
\([\theta|_U,\eta]\) odd and \(\Q(\theta)\subseteq\Q(\eta)\).
For rational \(\theta\) it suffices that \(U\) have stable class,
\(N_N(U)<N\) and \([\theta|_U,\theta|_U]\) odd.
\end{itemize}
\end{lemma}
\begin{proof}
Take \(H\) above \(A_0\), so \(H/MD=B\).
In {\rm (i)} restrict \(R|_H\) to \(E\), retaining scalars and twists by Schur.
In {\rm (ii)} homogeneity gives \(\Q(\eta)\subseteq K\),
and \(\theta(ye_\eta)\) for \(y\in M\) gives \(K\subseteq\Q(\eta,\theta)\).

In the rational test a Sylow \(2\)-subgroup of \(A_U\) maps onto \(B\)
and fixes some odd-multiplicity \(\eta\) by parity.
In {\rm (iii)} \(B\) fixes an odd summand \([\theta|_M,\alpha][\alpha|_U,\eta]\),
so \(K=\Q(\alpha)\supseteq\Q(\eta)\).
Above \(\alpha\), \(R|_H\)-constituents restrict with \(2\)-power multiplicity
by scalar \(D\) and successive indices two. Extensions thus have odd total.
For \(\sigma\in\Gamma_K,\ S\mapsto S^\sigma/a_\sigma|_H\)
preserves multiplicities and translates \(\Lin(B)\)-labels by rationality of signs,
hence fixes them by parity.
\end{proof}

\begin{proposition}
\label{u439:extension}\label{u439:number}\label{rev:bc-extension}
\label{u461:oddextension}
For odd \(q=p^f\) take \(N=\mathbf G^F\) simply connected of type
\(B_n,C_n,D_n^\pm\) of ranks at least \(3,2,4\) respectively.
Let \(A=O\times P\) be cyclic of pinned field and natural graph actions
fixing \(\chi\in\mathcal E(N,s)\), \(P\) Sylow two.
Take \(m\) an odd multiple of \(o(s)_{2'}\), \(b\) a power of two \(\ge4\).
\begin{itemize}
\item[(i)] Then \(\Q(\chi)\) is unramified at odd \(\ell\nmid pm\).
If \([E_{bm}(\chi):E_{bm}]\mid2^a\), then \(\Q(\chi)\subseteq E_{2^abpm}\).
\item[(ii)] If \(O\) is generated by \(\Phi_0\) with \(\Phi_0^{|O|}=F\),
then \(\chi\) extends over \(O\) with unchanged field.
For \(\Q(\chi)\subseteq E_{bpm}\) such extensions extend over \(A\)
with values in \(E_{b|P|pm}\).
\end{itemize}
\end{proposition}
\begin{proof}
At such \(\ell\), good and prime to \(o(s)|Z(N)|\), the series is an integral
basic set for a union of blocks
\cite[Thm.~14.4 and Prop.~19.3]{CabanesEnguehard}, \cite[Lem.~3.7]{u4320:mns}.
Inertia fixes torus labels and their Deligne--Lusztig characters by integral Green functions.
Thus it permutes the series but fixes \(\ell\)-regular values,
hence fixes \(\chi\) by independence.
At odd \(\ell\mid pm\), \(1+(pm)_\ell\Z_\ell\) fixes \(E_{bm}\),
hence \(E_{bm}(\chi)\) by pro-\(\ell\) order.
At two use \((1+b\Z_2)^{2^a}=1+2^ab\Z_2\).

In a pinned regular embedding \(\mathbf G\le\mathbf J\) over \(\Phi_0\),
Prasad's automorphism \(\iota\) commutes with \(\Phi_0\) and sends each parent
on \(J=\mathbf J^F\) to its conjugate by classical type and connected center
\cite[Defs.~2.6, 2.10 and Cor.~4.9]{AroteMishraDuality2024}.
Thus \(\chi^\iota,\bar\chi\) are diagonal conjugates.
On \(Z=Z(\mathbf G)\), \(\Phi_0^2=1,\ |Z|\mid4\), so
\(H^1(\Phi_0,Z)\to H^1(F,Z)\) multiplies identical coinvariants by odd \(|O|\).
By Lang choose \(g\in\mathbf J^{\Phi_0}\) with \(\chi^{\Int(g)\iota}=\bar\chi\).
Extend that action fixing \(O\) and apply \ref{u439:real}{\rm (iv)}.

For each resulting extension, cyclicity and Gallagher give a \(\Lin(P)\)-torsor
of extensions \(X\) over \(A\), with Galois action over \(E_{bpm}\)
through the affine \(2\)-group. Thus orbit sizes divide \(|P|\).
For odd \(\ell\nmid pm\) inertia gives \(X^\sigma=X\lambda,\ \lambda\in\Lin(P)\).
Expand \(\chi^\circ\) in the Brauer basis and back over \(\Z\)
\cite[Ch.~2, Def.~7.3]{Navarro1998}.
Coefficient one and \(P\)-stability of the series and blocks give
a fixed \(\beta\) of odd decomposition number by orbit parity.
Scale an intertwiner in characteristic \(\ell\) to extend \(\beta\) over \(P\).
Simples above it on \(N\rtimes P\) form a free \(\Lin(P)\)-orbit.
Their multiplicities in \(X^\circ=(X\lambda)^\circ\) sum to an odd number,
forcing \(\lambda=1\). Now use the inertia argument of {\rm (i)}.
\end{proof}

\begin{lemma}
\label{u439:real}\label{rev:uniform-root}\label{u4238:atype}
\label{rev:uniform-inversion}
Let \(N\lhd B,\ \chi\in\Irr(N)^B\).
\begin{itemize}
\item[(i)] For \(N=\mathbf G^F\) connected reductive, \(F=\delta^k\) Frobenius,
\(\delta\) Steinberg, \(B=N\rtimes C_k\) via \(\delta\),
real uniform \(\chi\) extends with unchanged field.
At even \(k\) this holds over the full stabilizer of \(\chi,\mathbf G^{\delta^{k/2}}\)
in \(\Aut(N)\), fixing a line pointwise.
\item[(ii)] Thus invariant unipotents in type \(A^\pm(q),\ q\ge3\),
extend rationally even with factor permutations.
\item[(iii)] For semisimple \(\mathbf G\) with \(-1\) in its Weyl group every uniform irreducible is real.
\item[(iv)] Generally let \(m=[B:N]\) be odd and \(\chi\) extendible
(automatic for cyclic quotient or real \(\chi\)).
If \(j\in\Aut(B)\) induces identity on \(B/N\) and
\(\chi^j=\chi^\sigma\) for \(\sigma\) inverting \(\mu_m\),
a unique extension \(\psi\) satisfies \(\psi^j=\psi^\sigma\),
with \(\Q(\psi)=\Q(\chi)\).
\end{itemize}
\end{lemma}
\begin{proof}
For {\rm (iv)} see \cite[Cor.~11.22]{Isaacs1976}, \cite[Lem.~2.1]{NT2008} for existence
in the indicated cases. Given an extension \(\xi\), Gallagher gives
\(\xi^\sigma=\xi^j\nu\). Take \(\psi=\xi\sqrt\nu\) using unique square roots
in \(\Lin(B/N)\). Thus \(\Gamma_{\Q(\chi)}\) fixes \(\psi\).

Use {\rm (iv)} with conjugation at odd \(k\).
Otherwise \(u=\delta^{k/2}\) satisfies \(u^2=F,\ \chi^u=\bar\chi\),
so \([\chi|_{\mathbf G^u},1]=1\) by \cite[Thm.~3.1.3(ii)]{u4279:kaw}.
Intertwiners fixing this line pointwise are unique, hence multiplicative
and preserved up to equivalence over \(\Q(\chi)\).
In {\rm (ii)} multiply uniform expansions of rational characters over factor cycles
and transport across central isogenies
\cite[Prop.~2.3.15(b), Cors.~2.4.19 and~4.4.24, Rem.~4.2.1]{GeckMalle}.
In {\rm (iii)} Lang lifts inversion rationally on each rational maximal torus,
so all \(R_T(\nu)\) are real and \(\chi-\bar\chi\) is orthogonal to their span.
\end{proof}

We next consider extensions arising from parabolic induction.

\begin{proposition}
\label{u4204:criterion}\label{u4180:diagram}\label{hc:multiplicity-one}
\label{exc:prescribed-cyclic-extension}
For \(N\lhd\Omega_0=NH_0,\ P=N\cap H_0\) take
\(\chi\in\Irr(N)^{\Omega_0},\lambda\in\Irr(P)^{H_0}\),
\(K=\Q(\chi,\lambda),\ m=[\chi|_P,\lambda]>0\).
Suppose \(H_0\) acts on the \(\chi\)-block of \(\End_N(\Ind_P^N\lambda)\)
by powers of \(\Int(J)\), \(J^2=1\), with \(J\) fixed via
\(\lambda^\sigma\simeq\lambda\) for \(\sigma\in\Gamma_K\).
\begin{itemize}
\item[(i)] Each \(H_0\)-extension \(Y\) of \(\lambda\) occurs under an
\(\Omega_0\)-extension \(X\) of \(\chi\) with common twists over \(K\),
\(m\) times at \(J=1\) (automatic for \(m=1\)).
Restriction bijects extensions if \(\chi|_P=\lambda\).
\item[(ii)] A finite central lift split on \(N\) supplies \(Y\).
For \(C_{\Omega_0}(N)\le H_0,\ P<N,\ K=\Q(\lambda)\)
this gives \(\ESS\).
\end{itemize}
\end{proposition}
\begin{proof}
If needed inflate to \(\Omega_0\) the factor set on \(H_0/P\)
of determinant-one intertwiners (roots of unity by determinants on \(P\)).
In \(V=\Ind_H^\Omega Y\) for the resulting groups,
\(V|_N=\Ind_P^N\lambda\) by Mackey.
On the \(\chi\)-part take a nonzero \(J\)-eigenspace \(U\).
Then \(\Omega\) fixes its projector and centralizes \(\End_N(U)\).
Thus \(U\) consists of copies of one extension \(X\), with
\([X|_H,Y]=[V,X]>0\), equal to \(m\) at \(J=1\).
For \(\sigma\in\Gamma_K\), Gallagher gives \(Y^\sigma=Ya_\sigma\),
\(a_\sigma\in\Lin(H/P)=\Lin(\Omega/N)\).
Induction preserves twist and projector, so \(X^\sigma=Xa_\sigma\).
At \(m=1\) the block is scalar, with bijection at equal degrees by Gallagher.
Occurrence gives common scalars.
\end{proof}

\begin{lemma}
\label{rev:one-centre}
Let \(N=F_4(q),E_7(q)\) (at two) or \(E_8(q)\), \(q=p^f>2\).
If \(C=C_{\mathbf G^*}(s)\) is a Levi with one-dimensional anisotropic center,
each real \(\chi\in\mathcal E(N,s)\) with \(\Q(\chi)\subseteq E_m,\ m=o(s)\)
has \(\ESS\).
\end{lemma}
\begin{proof}
Connected center gives \(m\mid q+1\), \(m>2\) by opposition outside \(C\).
Unequal root counts in \(B_3,C_3,A_2A_1\) exclude length exchange in \(F_4\).
For field stabilizer \(\langle F_r\rangle,\ q=r^k\), a Weyl conjugator
\(s^r\mapsto s\) acts by sign on \(Z(C)\).
Thus \(r\equiv\pm1,\ r^k\equiv-1\bmod m\) give \(m\mid r+1,\ k\) odd.
Extend by \ref{u439:real}{\rm (iv)}.
In the long-root \(\SL_3(q)\) the line radical has dual the natural
\(\SL_2(q)\)-plane by trace. All nonzero weights occur by simplicity and transitivity.
Take \(M\le\SL_2(r)\) of order \(m\) in a norm-one torus.
For normal basis generator \(b\) over \(\F_r\) and \(0\ne v\in\F_r^2\),
\(bv\) has free \(M\times\langle F_r\rangle\)-orbit by independence.
Thus any faithful weight of \(M\) extended trivially occurs,
with field \(E_m\) and trivial returns and centralizer.
\end{proof}

For chambers \(c\) of a finite central arrangement suppose \(P_c=U_c\rtimes L\le N\),
\(\Ind_{P_c}^N\Inf_L^{P_c}\alpha=\vartheta\) irreducible,
\(U_d\cap P_c=U_d\cap U_c\) of index \(q^{D(c,d)}\) in \(U_d\),
where \(q=p^f\) and \(D\) counts separating walls with integral weights.
Write \(\Pi_c=e_\alpha e_{U_c}\) for projection onto the identity fibre \(V_c\)
in a unitary model \(V\) of \(\vartheta\) (reciprocity).
Allow analogous data on \(T\le N\), superscript \(T\), with
\(L^T\le L,\ U_c^T\le U_c\). Fix a chamber \(b\).

\begin{proposition}
\label{u488:flat}\label{u465:relative}\label{u488:enhance}
\label{u488:part2}
\begin{itemize}
\item[(i)] \(J_{dc}=q^{D(c,d)/2}\Pi_d|_{V_c}:V_c\to V_d\)
are isometries with \(J_{ed}J_{dc}=J_{ec}\).
\item[(ii)] An \(L^T\)-injection line \(V_b^T\to V_b\) gives a \(T\)-embedding line
\(V^T\to V\), natural on any chamber subset through \(b\) under transport by \(J,J^T\),
common twists trivial on radicals and coefficient maps fixing \(s_c=q^{(D-D^T)(b,c)/2}\) there.
\item[(iii)] For \(A_0\le\Aut(N)_{L,\alpha,\{U_c\}}\) with inner preimage \(M<N\)
suppose \(q^{D(b,gb)/2}\in\Q(\alpha)\) for \(g\in A_0\).
Then \(\vartheta\) has an enhanced pair over \(\Inn(N)A_0\) extending \(\alpha\) on \(M\).
\end{itemize}
\end{proposition}
\begin{proof}
We use the projections onto the radical fixed spaces.
\begin{itemize}
\item[(i)] Averaging \(U_d\) on \(V_c\) gives \(\Pi_c\Pi_d\Pi_c=q^{-D(c,d)}\Pi_c\)
since outside \(P_c\) translates are orthogonal. Thus \(J_{dc}^{-1}=J_{dc}^*=J_{cd}\).
For additive distance via \(d\), counting gives
\(U_d=(U_d\cap U_e)(U_d\cap U_c)\) since the overlap lies in \(U_e\cap U_c\).
Thus \(\Pi_e\Pi_d\Pi_c=\Pi_e\Pi_c\).
For adjacent \(d,e\) one direction is additive, yielding both by inversion.
Compose along a shortest gallery crossing each separating wall once.

\item[(ii)] For an isometry \(j\) on the line,
\(J_{cb}jJ^T_{bc}\) extends uniquely to a \(T\)-map \(F_c\)
by reciprocity since \(U_c^T\) fixes its image.
Thus \(F_c\Pi_c^T=s_c\Pi_c F_b\) on \(V_b^T\).
Pair with \(F_b\) there to get
\(q^{-D^T(b,c)}F_b^*F_c=s_cq^{-D(b,c)}I\)
by Schur and {\rm (i)}. Hence \(\sum_c F_c\ne0\)
with natural line by rebasing via {\rm (i)}, uniqueness
from \(F_b\) and twist invariance of projections.

\item[(iii)] Apply {\rm (ii)} on \(A_0 b\) with \(T=L,\ U_c^T=1,\ \alpha^T=\alpha\),
then \ref{rev:subspace}{\rm (i)} to the image \(\beta\) since
\(\Q(\vartheta)\subseteq\Q(\alpha)\subseteq\Q(\beta)\).\qedhere
\end{itemize}
\end{proof}
Here \(\delta:g\mapsto D(b,gb)\bmod2\) is a homomorphism independent of \(b\)
by invariance of indices and wall parity. Thus {\rm (iii)} applies if \(\delta\) factors
through a subgroup of \(C_f\), being zero for odd \(f\).

For the centralizer of a split torus in a connected reductive group
take chambers on its cocharacters cut by nonzero root restrictions.
For positive radical roots \(R_c\) we have \(D(c,d)=|R_d\setminus R_c|\).
Indeed the limit at zero along \(c\) retains precisely the common root coordinates
of \(\mathbf U_d\) in the parabolic, giving
\(|U_d\cap P_c|=|U_d\cap U_c|=q^{|R_d\cap R_c|}\)
\cite[\S\S11--12 and~24]{MalleTesterman}, unchanged in odd characteristic
on the spinor kernel. An inner return \(P_c^g=P_d\) fixing \(L,\alpha\)
contributes in Mackey since inflations agree on \(L(U_c\cap U_d)\).
Thus irreducibility forces \(g\in\bigcap_c P_c=L\).

\begin{corollary}
\label{u4273:assembly}\label{rev:bc-split}
Let \(\chi\in\Irr(N)\) lie below \(\rho\in\Irr(J)\) at \(\widehat s\),
with \(N\) simple modulo center. For \(C=C_{\mathbf J^*}(\widehat s)\) take
\(S_0\) maximal split in \(Z(C)^\circ\).
If \(S\le S_0\) below is noncentral in \(\mathbf J^*\), then \(\chi\) has \(\ESS\).
\begin{itemize}
\item[(i)] \(N=J\) split simply connected of type \(E_7,E_8,F_4,G_2\),
\(S=S_0\), including exceptional graph isogenies and universal covers.
\item[(ii)] For odd \(q\) use \(\Sp_{2n}\le\GSp_{2n}\)
or \(\Spin_{2n+1}\le\operatorname{GSpin}_{2n+1}\),
at two adjoint \(N=J=B_n(q)\), with \(n\ge2,3,3\) respectively.
Take \(S\) the connected fixed torus in \(S_0\) of rational
conjugators \(\widehat s\mapsto z_\nu\widehat s\)
for \(z_\nu\) dual to \(\nu\in\Irr(J/N),\ \rho\nu=\rho\).
\item[(iii)] \(N=J=\Spin_{2n}^\epsilon(q),\ n\ge4\), natural actions.
Dual rational returns fix \(S\) with even distance on the field kernel.
\end{itemize}
\end{corollary}
\begin{proof}
Use \ref{rev:three-covers} on exceptional covers.
The proper dual Levi centralizing \(S\) contains \(C\) and self-twist conjugators.
Standardize by a generic cocharacter \cite[Thm.~20.4]{Borel1991}.
The unique corresponding label \(\eta\) on \(\widetilde L\)
induces \(\rho\) in every chamber \cite[Thm.~3.3.22]{GeckMalle},
hence has identical self-twists.
Lang gives \(J=N\widetilde L\), so \(\rho|_N=\Ind_{LU_c}^N(\eta|_L)\)
for \(L=N\cap\widetilde L\). Cyclic Clifford gives equal multiplicity-free lengths.
Thus intersection pairs constituents independently of \(c\).

Modulo inners take diagonal and pinned field or graph--field actions
\cite[Thms.~2.5.12, 6.3.1]{GorensteinLyonsSolomon1998}.
Returning \(\chi\) returns \(\rho\) up to twist with inverse dual transport
\cite[Prop.~7.2]{Taylor2018}. Aligning parameters restores \(S\) by hypothesis
or since central translation preserves \(C\) and self-twist actions.
Correct in the dual Levi by rational split torus conjugacy.
A rational Weyl lift restores chambers and \(\eta\) up to twist by uniqueness.
Correct into \(N\) by \(J=N\widetilde L\), recovering the source.

In \ref{u488:enhance}{\rm (iii)} take odd \(f\).
Then \(\delta\) kills inner--diagonals and odd-order images.
For exceptional graph--field \(a\) of order two modulo
inner--diagonals, \(a^2c=c\). Thus \(-a\) exchanges lengths
on \(R_c\setminus R_{ac}\), giving even size.
\end{proof}

\begin{lemma}
\label{u4322:descent}\label{u4296:transfer}
Let \(N\lhd J=NK,\ M=N\cap K,\ A=J/N=K/M\) abelian,
\(X=\Irr(A)\). Take simple modules \(V,E\) of \(J,K\)
with characters \(\rho,\eta\), and \(\chi\) below \(\rho\) on \(N\).
\begin{itemize}
\item[(i)] For multiplicity-free \(V|_N,E|_M\) of length \(h\),
\(\sum_{\nu\in X}[\rho|_K,\eta\nu]=h\) gives a permutation restriction matrix.
If Galois stabilizers satisfy lower \(\le\) upper, paired \(\chi,\beta\) have
\(\Q(\chi)\subseteq\Q(\beta)\), with equality for equal stabilizers.
\item[(ii)] Instead take \(E\subset V\) with identical self-twists preserving \(E\)
via intertwiners. If their group is cyclic or \(V|_N\) multiplicity-free,
both restrictions are multiplicity-free and \(E\cap V_\chi\) affords some \(\beta\in\Irr(M)\).
\item[(iii)] In {\rm (ii)} suppose \(\eta^\sigma=\eta\nu,\ \nu\in X\), always gives
\(\rho^\sigma=\rho\nu\) by a map returning \(E\). Then \(\Q(\chi)\subseteq\Q(\beta)\).
\item[(iv)] In {\rm (iii)} take a central cover \(p:T\to N\),
\(B=\Inn(T)B_0\le\Aut(T)_{\chi\circ p}\) with inner
preimage \(p^{-1}(M)<T\) for \(B_0\).
If \(B_0\) acts by returns on \(J\) of \(\rho\) up to twist preserving \(E\),
then \(\chi\circ p\) has \(\ESS\) over \(B\).
\end{itemize}
\end{lemma}
\begin{proof}
Decompose \(M\)-maps into \(A\)-weights (\(K\)-maps up to twist), likewise on \(N\).
In {\rm (i)} entries sum to \(h\), forcing unit margins by Clifford transitivity.
The pairing commutes with coefficients preserving both sets.
In {\rm (ii)} restriction identifies \(\End_N(V)\simeq\End_M(E)\)
weight by weight by Schur. Cyclic generation or multiplicity one gives commutativity.
Thus primitive idempotents pair summands by intersection.
Fixing \(\beta\) gives \(\Hom_M(E^\sigma,E)\ne0\), hence a twist in {\rm (iii)}.
Its map returns the \(\beta\)-space and its \(N\)-span \(V_\chi\).
In {\rm (iv)} returns preserve \(V_\chi\cap E\). Apply \ref{rev:subspace}{\rm (i)} after inflation.
\end{proof}
For cyclic \(A\) lengths equal self-twist orders. For parabolic \(K\) inflate as in \cite[Lem.~7.18]{rev:Zhang}.

\label{u4279:sec:selfrec}
For odd \(q=p^f\) take \(J=\operatorname{GSpin}_{2n+1}(q),\ n\ge3\),
or \(\operatorname{GSp}_{2n}(q),\ n\ge2\), multiplier \(J\to C=\F_q^\times\),
kernel \(N\). Let \(\chi\in\Irr(N)\) lie under \(\rho\in\Irr(J)\)
with respective dual labels \(s,\widehat s\).
In type \(B\) take \(\rho|_N=\chi,\ c\) the multiplier of \(\widehat s\),
in type \(C\) take \(c=1,\ -1\notin\Spec(s)\).
Let \(F=F_{q_0},\ q=q_0^r\) generate the field stabilizer of order \(r\),
\(K=E_{o(s)}\).

\begin{lemma}
\label{u4279:selfrec}\label{u4115:descent}
There is an \(F\)-stable maximal torus \(D\le J\) labelled
by \(\mu\) for \(\widehat s\). Put \(T=N\cap D,\ \theta=\mu|_T\).
\begin{itemize}
\item[(i)] Then \(D\twoheadrightarrow C,\ \Q(\chi)\subseteq K=\Q(\theta)\).
On \(X=J\times_C D\), \(R_0(g,t)=\rho(g)/\mu(t)\) is \(K\)-valued and \(F\)-fixed.
Even \(r\) forces \(c\) square.
\item[(ii)] Odd \(r\) or uniform \(\chi\) gives an ordinary pair over the full stabilizer
with source \(\theta\) and trivial returns over \(K\).
Uniformity holds absent paired coordinates \(x^2=c\).
\end{itemize}
\end{lemma}
\begin{proof}
In type \(C\), \(C_{\SO}(s)\) is connected with factors
\(\GL\) and \(\SO(V_1)\). Thus restriction is irreducible
by \cite[Lem.~4.8]{SFTV2025}. By Clifford theory \(F\) takes
\(\rho\) to a unique multiplier twist in both types.

Use roots of \(\widehat s\) in type \(B\), of \(s\) omitting one \(1\) in type \(C\). The dual twist scalar \(z\)
in \(B\) satisfies \(z^2=c^{q_0-1}\) with norm one
by iteration, equal to \(c^{(q-1)/2}\) for even \(r\).
Set \(z=1\) in \(C\). Thus
\(P(x)=x^{q_0}/z,\ Q(x)=x^q,\ I(x)=c/x\) commute and \(P^r=Q\). Preserve copy indices except that \(I\)
pairs copies of scalar roots.

Lift \(P^{-1}\) on the paired coordinates to a signed
permutation representative \(v\) over \(\F_{q_0}\)
in \(\Sp_{2n}\) or \(\SO_{2n+1}\), correcting determinant
on the axis in the latter. Conjugate the split torus by
\(g\) with \(g^{-1}F(g)=v\) by Lang. This gives
\(a_{Ix}=a_x^{-1},\ (Fa)_x=a_{Px}^{q_0},\
a_{Q^{-1}x}=a_x^q\) on the finite torus, with each
\(P,I\)-stable union nondegenerate and \(F\)-stable.
A self-reciprocal cycle of length \(2h\) with inversion
at the half-turn gives order \(q^h+1\).

Pass to \(D\) in \(J\), with connected multiplier kernel
\(\mathbf T\), so Lang gives surjectivity.
The labels give the prescribed rational class by connectedness
in the dual of \(J\), extending \(\theta\) to the prescribed
lift in type \(C\). Thus \(o(\theta)=o(s)\).
Pullback sends \(x\) to \((P^{-1}x)^{q_0}=zx\).
In type \(B\) this gives the same twist on \(\mu\) as on
\(\rho\), also for \(\sigma\in\Gamma_K\) since \(\mu^\sigma/\mu\)
factors through \(C\) and the unipotent labels are rational
\cite[Thms.~4.1(3), 5.1]{SrinivasanVinroot2020}.
In type \(C\), \(F,\Gamma_K\) fix \(\theta,\chi\) by
\cite[Thm.~C]{SchaefferFryTaylor2023}. The twists then
agree by series transport \cite{SFTV2025}, since a self-twist
of the lifted series gives a commutator in spin scalars
\(\{\pm1\}\) on the connected preimage of \(C_{\SO}(s)\),
necessarily trivial. Cancellation proves {\rm (i)}.

Without scalar roots, type \(A\) gives uniform \(\rho\),
hence uniform \(\chi\) by \cite[Prop.~4.1]{SFTV2025}.
Extend \(\chi\) across \(F\) with unchanged field by \ref{u461:oddextension}
at odd \(r\), \ref{rev:uniform-root}{\rm (iii),(i)} for uniform \(\chi\)
as \(-1\in W,\ F^r=F_q\).
The \hyperref[exc:prescribed-cyclic-extension]{restriction bijection} extends
\(R_0\) over \(K\) to \(\Gamma=X\rtimes\langle F\rangle\).
Set \(S(a,t,F^i)=\theta(at^{-1})\) on \(H=(D\times_C D)\rtimes\langle F\rangle\).
Thus \(\Gamma=NH\) induces the stabilizer, \(H\cap N=T<N\),
with trivial returns and common scalars on \(Z(J)\times_C D=C_\Gamma(N)\)
by central agreement of \(\mu,\rho\).
\end{proof}

We now consider the action of field automorphisms on extensions.

Write \(\Phi_d=\Phi_d(q)\), \(\chi^j=\chi\circ j^{-1}\) for automorphisms.
For \(A,H\) mapping onto \(J\) with kernels \(N,M\) use \(A\times_JH\).
Extensions of \(\theta,\alpha\) are compatible over \(L\supseteq\Q(\theta,\alpha)\)
for equal Gallagher twists on \(\Gamma_L\) \cite[Cor.~6.17]{Isaacs1976}.

Let \(\mathbf G\) be simple adjoint with split pinning,
\(F=\gamma F_p^f\) for a pinned diagram map of order \(\delta\),
\(G=\mathbf G^F,\ q=p^f,\ \varphi=F_p|_G\) of order \(m=\delta f\).
Take a \(\varphi\)-fixed unipotent cusp \(\chi\), or a principal
unipotent character for \(\delta=1\).
Write \(\omega q^{\delta k/2}\) for the Frobenius eigenvalue
in cohomology, with \(\omega\) a root of unity and \(k\)
of fixed parity, taking \((\omega,k)=(1,0)\) for the principal series.
Use positive \(\sqrt p\) before embedding
\cite[Ch.~III, Thm.~2.3(i)]{DigneMichel1985},
\cite[Lem.~4.11]{rev:Zhang}.

\begin{proposition}
\label{exc:local-global-extension}\label{hc:cuspidal-galois-action}\label{hc:twisted-cuspidal-extension}
Suppose \(\delta=1\) or \([R_w,\chi]=\pm1\) for some \(w\).
Let \(K\supseteq\Q(\chi)(p^{k/2})\) be cyclotomic, with
\(i\in K\) if \(p=2,\ 8\mid m\). For \(\alpha^m=\omega\),
\(\chi\) extends over \(\varphi\) with \(X^\sigma=Xa_\sigma\),
\(a_\sigma\in\Lin(\langle\varphi\rangle)\),
\(a_\sigma(\varphi)=\sigma(\alpha)/\alpha\) for \(\sigma\in\Gamma_K\).
\end{proposition}
\begin{proof}
With full Levi or split torus and trivial torus character,
\cite[Hyp.~4.12, Cors.~4.13--4.14]{rev:Zhang} gives \(\omega\in K\)
and local solutions at all \(v\nmid p\) \cite[\S8.1]{Koch2002}.
Use \cite[Prop.~3.3]{rev:Zhang} for odd \(p\) (places above two available)
or \(i\in K\). Else \(m_2\le4\).
By \cite[Prop.~3.3, Step~1]{rev:Zhang} and Chebotarev the return of any extension at \(\varphi\)
divided by \(\sigma(\alpha)/\alpha\) is a \(\mu_m\)-cocycle trivial in cohomology
on cyclic subgroups. Each \(\ell\)-part hence factors through the action
on \(\mu_{m_\ell}\), cyclic even at two. Lift a generator to get a global
coboundary and twist by the inverse cochain.
\end{proof}

\begin{lemma}
\label{exc:galois-generator}\label{exc:cyclic-norm-matching}\label{rev:bc-phase}
\label{exc:lang-abelian-subgroup}\label{u4257:source}\label{u4185:norm}
\label{rev:field-fixed-subgroup}
Let \(X\) extend \(\theta\in\Irr(S)\) to \(S\rtimes\langle F\rangle,\ o(F)=r\).
\begin{itemize}
\item[(i)] Take \(r=r_0m,\ (b,l)=1,\ 4\mid b,\ \operatorname{rad}(r_0)\mid b\).
If \(X\) has values in \(E_{br_0l}\), in \(K=E_{bl}\) on \(S\langle F^{r_0}\rangle\),
then for some \(\alpha=\zeta_{br_0}^j\) we have
\(X^\sigma=Xa_\sigma,\ a_\sigma(F)=\sigma(\alpha)/\alpha\) on \(\Gamma_K\).
\item[(ii)] Given this twist formula, let \(h\in SF\) stabilize \(M\le S\)
and \(K\)-valued \(\lambda\in\Lin(M)\), \(h^r\in M,\ \lambda(h^r)=\alpha^r\).
Then \(Y|_M=\lambda,\ Y(h)=\alpha\) gives common twists on
\(H=\langle M,h\rangle,\ H\cap S=M\).
\item[(iii)] For Steinberg \(F\) on connected \(\mathbf G,\ S=\mathbf G^{F^r}\),
take \((M,\lambda,h^r)={}^a(L_0,\lambda_0,n)\)
for abelian \(L_0\le\mathbf G^F,\ n\in L_0,\ \lambda_0\in\Lin(L_0)\),
\(\lambda_0(n)=\alpha^r\). Then {\rm (ii)} gives a match if
\(K=\Q(\lambda_0),\ L_0<S,\ C_{S\rtimes\langle F\rangle}(S)=1\).
\item[(iv)] For commuting finite-order algebraic automorphisms \(\gamma,\delta\)
centralizing \(F_0\) having a Frobenius power, take \(g\in\mathbf G,\ f,j>0\).
If \(af+bj=(f,j)=d\), then
\(\mathbf G^{\gamma F_0^f}\cap\mathbf G^{\Int(g)\delta F_0^j}\)
conjugates into \(\mathbf G^{\gamma^a\delta^b F_0^d}\).
\end{itemize}
\end{lemma}
\begin{proof}
By lifting exponents \(\tau:\zeta_{br_0}\mapsto\zeta_{br_0}^{1+b}\)
generates \(\Gal(E_{br_0l}/K)\) of order \(r_0\).
Gallagher twists factor through it and kill \(F^{r_0}\).
Take \(a_\tau(F)=\zeta_{r_0}^j\). The cocycles agree on \(\tau\),
and \(o(hS)=r\) gives {\rm (ii)}.
In {\rm (iii)} solve \(F^r(a)=an^{-1}\) and take \(h=aF(a)^{-1}F\)
centralizing \(M\) \cite[Lem.~4.1]{rev:Zhang}. Restriction gives field inclusion.
In {\rm (iv)} multiply the two maps to powers \(a,b\) on geometric points.
Lang removes the inner twist of \(\gamma^a\delta^b F_0^d\).
\end{proof}

\label{methods:multiplicities}
Write \(Y^\vee(h)=Y(h)^{-\mathsf T}\) for the contragredient.
\begin{lemma}
\label{rev:unit-det}\label{u4317:det}\label{exc:virtual-determinant}
\label{exc:virtual-centralizer}
For \(U\unlhd B,\ \psi\in\Irr(U)^B\), take virtual \(\beta\) on \(B\)
over an abelian field \(K\supseteq\Q(\psi)\), with \([\beta|_U,\psi]=\pm1\).
\begin{itemize}
\item[(i)] Then \(\psi\) has a \(K\)-valued extension retaining any common scalar
at \(z\in C_B(U)\) of constituents of \(\beta\) above \(\psi\).
\item[(ii)] For \(B=A\times_JH,\ U=N\times M,\ \psi=\theta\times\bar\alpha\),
any extension \(Y\) of \(\alpha\) to \(H\) matches twists over \(K\) with
an extension \(X\) of \(\theta\) to \(A\).
If \(H\le A=NH,\ J=A/N,\ D=C_A(N)\le H\)
and \(\beta\) factors through \(B/\Delta D\), they share \(D\)-scalars.
\end{itemize}
\end{lemma}
\begin{proof}
Choose sign for multiplicity one. On \(W\) affording \(\psi\), for implementer \(T\)
of \(b\in B\) put \(R(b)=T\det(f\mapsto bfT^{-1}\mid\Hom_U(W,\beta))\)
using the virtual quotient. Dimension one cancels rescaling of \(T\),
so products give multiplicativity. Take \(T=W(b)\) on \(U\), \(T=1\) at \(z\).
This respects base change and Galois action.

In {\rm (ii)} evaluation gives \(R=X\otimes Y^\vee\) for \(X=\Hom_M(Y^\vee,R)\)
extending \(\theta\) to \(A=B/(1\times M)\).
The twist ratio fixes \(R\), hence is trivial by Schur.
Finally \((nh,h)\) normalizes \(\Delta D\), trivial on \(R\) by {\rm (i)}.
\end{proof}

\phantomsection\label{src:af14}

In \cite[Hypothesis~4.6]{rev:Zhang} use connected center,
\(G=\mathbf G^{\gamma F_p^f}\) with pinned diagram map \(\gamma\).
Take standard \(P=LU<G\), cuspidal \(\lambda\in\Irr(L)\)
inflated across \(U\), \(m=[\chi,\Ind_P^G\lambda]>0\).

\begin{proposition}
\label{hc:fixed-pair}\label{hc:twisted-fixed-pair}\label{u4326:fixed}
\label{u4326:rank}\label{u4326:families}
\begin{itemize}
\item[(i)] For a field map \(\varphi\) fixing \(\lambda\),
any extension \(Y\) over \(\varphi\) occurs \(m\) times
under a \(\chi\)-extension with common twists over \(K=\Q(\chi,\lambda)\).
This gives \(\ESS\) if \(K=\Q(\lambda),\ Z(G)=1\)
and \(\langle\varphi\rangle\cap\Inn(G)=1\).
\item[(ii)] On universal covers in split type, for unipotent \(\lambda\)
and \(K=\Q(\lambda)\), full \(\ESS\) holds with multiplicity \(m\)
if diagonal and field representatives fixing \((P,\lambda)\)
realize the outer stabilizer.
\item[(iii)] This covers noncuspidal unipotents in \(E_7,E_8\),
odd \(F_4\) and \(G_2\) at \(p\ge5\), except possibly irrational principal labels.
\end{itemize}
\end{proposition}
\begin{proof}
Use \cite[Prop.~4.9]{rev:Zhang} and reciprocity for {\rm (i)}.
In {\rm (ii)} pass from the adjoint group by restriction and central
inflation \cite[Prop.~2.3.15(b)]{GeckMalle}. The standard torus
supplements the root groups, so Mackey preserves induction and
multiplicities, hence the Hecke algebra. Representatives fix its
normalized generators \cite[Lem.~4.7]{rev:Zhang}.
Use \ref{u4204:criterion} with \(J=1\), adjoining them by
semidirect product to cover and parabolic. Self-normalization
gives the centralizer condition.
In {\rm (iii)} use \cite[Thms.~2.5.12, 6.3.1]{GorensteinLyonsSolomon1998},
\cite[Thm.~4.5.11]{GeckMalle}. Field inclusion holds at square
\(q\) or relative rank at most six \cite[Lem.~4.8]{rev:Zhang}.
Off the principal series split rank one has no unipotent cusp,
so the bound is \(8-2\) \cite[Prop.~10.6.3]{CarterFinite}.
\end{proof}

\label{cla:proper-levi-section}
Take \(\mu_n\) in \(\overline\F_p\) for algebraic groups,
in \(\C^\times\) for characters and cocycles.
Use \(\mathbf H^\circ,\mathbf G_m\) for identity component
and multiplicative group. For \(X=\mathbf X^F\),
Levi \(M=\mathbf M^F\) and semisimple \(s\in\mathbf X^{*F^*}\),
\(C_{\mathbf X^*}(s)\le\mathbf M^*\) gives a bijection
\(\varepsilon_X\varepsilon_M R_M^X:\mathcal E(M,s)\to\mathcal E(X,s)\),
\(\varepsilon_X=(-1)^{r_F(\mathbf X)}\) by relative rank
\cite[Defs.~1.5.17, 2.2.11, 2.6.1, 3.3.2 and Thm.~3.3.22]{GeckMalle}.
\begin{lemma}
\label{rev:rotation}
Take connected reductive \(\mathbf G\) with Frobenius \(\Phi\),
\(\Phi\)-stable Levi \(\mathbf L\), parabolic radical \(\mathbf U\)
and Steinberg \(S\) stabilizing \(\mathbf L\).
Let \(S^d=w\Phi,\ d\ge1\), with finite-order \(w\) commuting with \(S,\Phi\)
and preserving \(\mathbf L,\mathbf U\).
For \(P(x_0,\dots,x_{d-1})=(x_1,\dots,x_{d-1},w(x_0))\),
\(\Psi=P^{-1}\operatorname{diag}(S)\), identify \(G=\mathbf G^\Phi,\ L=\mathbf L^\Phi\)
with product \(\Psi\)-fixed groups via \(\widehat x=(S^ix)_{0\le i<d}\).
\begin{itemize}
\item[(i)] Let finite \(B\) act algebraically on \(\mathbf G^d\),
commuting with \(\Psi\) and preserving \(\mathbf L^d,\mathbf U^d\).
Suppose \(\beta\in\mathcal E(L,s)\) extends to \(L\rtimes B\)
on \(V\) with values in an abelian number field \(K\).
If \(\mathbf L\) is toral or \(C_{\mathbf G^*}^{\circ}(s)\le\mathbf L^*\),
then \(R_L^G(\beta)\) extends virtually over \(B\) with values in \(K\).
\item[(ii)] Each \(B\)-invariant \(K\)-valued \(\chi\in\Irr(G)\)
of coefficient \(\pm1\) therein extends over \(B\) with values in \(K\)
and scalar \(V(t^{-1},b)\) at \((t^{-1},b)\)
when \(t\in L,\ b\in B\) acts by \(\Int(\widehat t)\).
\end{itemize}
\end{lemma}
\begin{proof}
Follow \cite[Lem.~4.20, Steps~1--3]{rev:Zhang}.
Since \(\Psi^d=\operatorname{diag}(\Phi)\), the identification
follows by recursion, with \(P\) inducing \(S\)
also on compatible regular embeddings.
For \(\ell\nmid p|G||B||s|\) take
\(H_c^*(Y,\overline{\Q}_\ell)\otimes_L V\)
with diagonal \(B\)-action on the tensor product,
\(Y=\{x\mathbf U^d:x^{-1}\Psi(x)\in\mathbf U^d\Psi(\mathbf U^d)\}\).
Averaging over \(L\) pairs integral alternating traces on \(Y\)
\cite[Prop.~3.3]{DeligneLusztig1976} with \(K\)-values on \(V\).
Moreover \((t^{-1},b)\) translates \(Y\) on the right
by \(\widehat t^{-1}\), giving the asserted scalar by Schur.

On restriction to \(G\) replace \(\mathbf U^d\) by \(\prod_{i=0}^{d-1}S^i\mathbf U\)
up to sign by \cite[\S1.C, Cor.~6.5 and Rems.~6.6--6.7]{BonnafeDatRouquier2017}
using torality or connected centralizer containment for dual translates of \(s\).
Each subsequent coset is the \(S\)-image of the preceding one,
leaving \(x_0^{-1}\Phi(x_0)\in\mathbf U\Phi(\mathbf U)\)
with both actions transported by projection.
Choose sign for \(R_L^G(\beta)\) and apply \ref{rev:unit-det}.
\end{proof}

\label{red:simple-section}
Perfect covers of simple \(S\) are quotients of its universal cover \(\widehat S\)
by subgroups of the multiplier \cite[Table~24.3]{MalleTesterman}.

\begin{lemma}
\label{elem:universal-pullback}\label{red:q2-lift}\label{lem:central-source-inflation}
\label{elem:central-quotient}\label{fin:lift-to-cover}\label{red:subgroup-restriction}
For \((A,N,\theta)\succeq(H,M,\alpha)\) these operations retain fields, scalars, twists and embeddings.
\begin{itemize}
\item[(i)] Pull back by \(\kappa:\widehat S\twoheadrightarrow N\)
using \(\kappa^{-1}M\) and \(\Aut(\widehat S)_{\theta\circ\kappa,\ker\kappa}\).
Drop the kernel condition for characteristic or central character kernels.
\item[(ii)] For perfect \(N\) factor by \(W\unlhd A,\ W\le Z(N)\cap\ker\theta\).

\end{itemize}
\end{lemma}
\begin{proof}
Use \cite[Lems.~2.11--2.12]{rev:Zhang} with the same intertwiner.
Pull back \(H,C_A(N)\) along \(\widehat S\rtimes A\to A,\ (t,g)\mapsto\kappa(t)g\)
as \(\Aut(\widehat S)_{\ker\kappa}\simeq\Aut(N)\)
\cite[Cors.~B.8--B.9]{Navarro2018}.
In {\rm (ii)} both kill \(W\) and \([g,N]\le W\) induces the zero map \(N\to W\).
\end{proof}

\begin{proposition}
\label{u417:gggr}\label{cla:unequal-staircases}\label{cla:uniform-staircases}
\label{cla:unipotent-staircase}
\label{rev:marked-a}\label{u417:marked}\label{u4328:main}
\label{cla:sl-automorphisms}
Let \(G=\SL_n^\varepsilon(q)\) be quasisimple, \(n\ge3,\ q=p^f,\ \varepsilon=\pm1\).
Take \(\chi\in\Irr(G)\) below a \(\widetilde G=\GL_n^\varepsilon(q)\)-parent,
with partitions on \(\varepsilon q\)-orbits \cite[Thm.~2.6.4]{GeckMalle}.
Each case gives full \(\ESS\).
\begin{itemize}
\item[(i)] Outside \((n,q)=(3,2)\), support \(\kappa\mu_k,\ p\nmid k\)
with common staircase \(\delta_a=(a,\ldots,1)\),
or \(\{\pm\kappa\}\) with unequal staircases at odd \(q\).
\item[(ii)] Some partition is not a staircase, or the parent is unipotent.
\end{itemize}
\end{proposition}
\begin{proof}
By \cite[Props.~5.9, 5.10, 5.8, pp.~71--85]{rev:Zhang}
for equal labels at \(k>1\), a singleton up to twist, and unequal labels
(larger first), the graded weight \((U_1,\eta)\) occurs once
with stable pair class and proper stabilizer. Its line has normal field
\(\Q(\chi,\zeta_p)\), contained in \(E_{kp}\) for equal labels.
Use \ref{cla:isotypic-restriction}{\rm (ii)}.

For nonstaircases outside \((3,2)\) remove a common rim domino
wherever the chosen partition occurs, including even unitary orbits.
The same test applies to the resulting parabolic label
\cite[Prop.~5.3, (5.4)--(5.6) and Step~5]{rev:Zhang}.
Unipotents with staircase use {\rm (i)}, and in \(\SL_3(2)\) both \(1,\St\)
occur once on flags by the linear Hecke modules, giving \ref{rev:mult}
on the graph-stable Borel class.
Unipotents restrict irreducibly with trivial central character
by disjoint twists and expansion in \(R_T(1)\) \cite[\S4.1]{DudasMalleUnitaryMatrices}.
Throughout \(\widetilde G\), entrywise \(p\)-powering and in linear type inverse transpose
induce \(\Aut(G)\) by \cite[Lem.~5.2]{rev:Zhang} and norm correction.
\end{proof}

\section{Linear and unitary groups}\label{sec:linear-unitary}

\begin{theorem}
\label{thm:linear-local}\label{fin:l3-four-enhanced}\label{fin:l3-four}
\label{u4333:cover}\label{u4334:cover}\label{thm:unitary-local}
\label{fin:u4-two}\label{fin:u6-two}\label{fin:u4-three}
Let \(S\) be a nonabelian simple group of type \(\PSL_n(q)\), \(n\ge2\),
or \(\PSU_n(q)\), \(n\ge3\). Then \(S\) satisfies \(\ESS\).
For \(\PSU_4(2),\PSU_4(3)\) this holds over \(\Aut(T)_\theta\).
\end{theorem}
\subsection{Rank one and regular characters}\label{sec:linear}\label{subsec:linear:universal-covers}\label{sec:rank-one}

\begin{proposition}
\label{thm:rank-one-local}
For \(q\ge4,\ \PSL_2(q)\) satisfies \(\ESS\).
\end{proposition}
\begin{proof}
Use \ref{thm:alternating-local} for \(q=4,5,9\)
via \(2.A_5,2.A_5,6.A_6\). Else \(N=\SL_2(q),\ q=p^f\).
For a Borel \(B=N_N(B)\), \(\Ind_B^N1=1+\mathrm{St}\)
gives both by \ref{rev:mult}. At odd \(q\) the same applies
to each half-degree row with its unique degree \((q-1)/2\)
constituent on \(B\), occurring once with stable pair class
and common field \(\Q(\sqrt{(-1)^{(q-1)/2}q})\)
\cite[proof of Thm.~8.4(a)]{BKNT}.

Else \(\chi(1)=q+\epsilon,\ \epsilon=\pm1\), labelled by
\(\lambda^{\pm1}\) on \(T,\ |T|=q-\epsilon,\ m=o(\lambda)>2\),
\(\Q(\chi)=\Q(\lambda+\lambda^{-1})\) \cite[Thm.~38.2 at two]{Dornhoff1971}.
Then \(A=\Aut(N)_\chi=\Inn(N)A_0,\ A_0=N_A(T,\lambda)\)
by torus determinants, fields and inversion.

At \(\epsilon=-1,\ Z=Z(N)\) use
\(\chi|_T=|Z|\Ind_Z^T(\lambda|_Z)-\lambda-\lambda^{-1}\).
Take \(\beta=\lambda\) for odd \(q\), otherwise \(\lambda^2\) for \(m>3\), \(1\) for \(m=3\).
Then \([\chi|_T,\beta]=1,\ \Q(\chi)\subseteq\Q(\beta)\)
since at two \(m\) is odd. Use \ref{rev:mult} as \(N_N(T)<N\).
At \(\epsilon=1\) opposite Borels induce \(\lambda\) to \(\chi\).
Inversion moves \(\lambda\), so \(N_N(T,\lambda)=T\) and
\(\ker(A_0\to C_f)\) fixes both. Use \ref{u488:enhance} with \(L=M=T,\ \alpha=\lambda\).
\end{proof}

Take \(J=\GL_n^\varepsilon(q),\ N=\SL_n^\varepsilon(q)\) quasisimple,
\(n\ge3,\ q=p^f,\ C=\det J\), with twist \(\nu_z\) for dual scalar \(z\in C\).
Let \(\rho\in\Irr(J)\) have \(n\) distinct roots \(X\) permuted by \(s=\varepsilon q\)
in exponents. Set \(S_X=\{z\in C:zX=X\}=\mu_b,\ Y=X^b\).
Repeat torus coordinates for \(Y\) on \(b\) copies to form \(D\),
\(\mu\in\Irr(D)\) labelled by \((-1)^{b-1}y,\ y\in Y,\ D_0=D\cap N\).
Take pinned field and graph representatives \(B\) preserving \(X\) up to \(C\)
modulo inner-diagonals.

\begin{lemma}
\label{rev:regular-det}
Let \(B\) stabilize \(D\) and a nondegenerate character \(\psi_0\)
of a maximal unipotent \(U_0\), twisting \(\mu,\rho\) alike.
Put \(G_1=\det^{-1}(C^b),\ X_1=G_1\times_{C^b}D,\ N\le G_1\).
\begin{itemize}
\item[(i)] The \(\psi_0\)-line selects one of \(b\) constituents on \(N\),
affording \(\rho_1\) on \(G_1\). Then \(R_0(g,t)=\rho_1(g)/\mu(t)\)
extends to \(R\) on \(\Gamma=X_1\rtimes B\) fixing the line pointwise under \(B\).
\item[(ii)] For \(B\)-stable solvable \(U\le C_N(D),\ U\cap D=1,\ \psi\in\Lin(U)^B\),
set \(H_0=DU\times_{C^b}D,\ H=H_0\rtimes B,\ S(dv,t,\gamma)=\mu(dt^{-1})\psi(v)\)
for \(v\in U\).
Then \(R,S\) give an ordinary pair over the full stabilizer if
\(\Gamma_K,\ K=\Q(\mu|_{D_0},\psi)\), moves \(\psi_0\) only by
\((g,t)\in X_1\) normalizing \(U_0\) and fixed by \(B\) modulo diagonal scalars.
\item[(iii)] In {\rm (ii)} take \(U\le V\le N\) normalized by \(D\rtimes B^2\).
If a linear weight of \(\rho_1|_V\) extends \(\psi\) with stabilizer
\(Z(J)\) in \(D\rtimes B^2\), some sign twist of \(S\) gives \(\ESS\).
\end{itemize}
\end{lemma}
\begin{proof}
Fibre products \((-1)^{b-1}y\) give central agreement and norms give
\(\det D=C^b,\ b\mid(n,|C|)\). For \(\sigma\in\Gamma_K\)
extend \(\mu^\sigma/\mu\) to \(\nu_z\). Taking roots after multiplication
by \(z^b\) gives \(\rho^\sigma=\rho\nu_z\) by integral Green functions
\cite[Thms.~4.2, 6.8 and Prop.~7.4]{DeligneLusztig1976}.
Clifford gives \(b\) constituents of inertia \(G_1\), one selected by Whittaker
multiplicity one \cite[Thm.~10.7(ii)]{DeligneLusztig1976}.
Twists cancel on \(X_1\), so normalized intertwiners multiply.

By \ref{cla:sl-automorphisms}, \(\Gamma=NH\) induces the full stabilizer.
Centralizers have scalar first entry and trivial \(B\)-projection, hence common scalars.
As \(dt^{-1}\in D_0\), \(S\) is linear over its field \(K\) on \(D_0U=H\cap N<N\).
Cancellation gives \(R_0^\sigma\simeq R_0\), hence \(R^\sigma\simeq R\)
since \((g,t)\) transports the line to another fixed pointwise.
In {\rm (iii)} the weight stabilizer in \(H_0\rtimes B^2\) acts by \(S\)
by scalars and \(\psi,\mu^{-1}\).
The \hyperref[rev:bc-average]{coset sum} gives occurrence there,
thus up to sign on \(H\). Transport by \(J\).
\end{proof}

Use \(g=t=1\) for \(\zeta_p\in K\). At odd \(n\) take \(t=1\),
\(g=\operatorname{diag}(a^{(n+1)/2-i})\), \(a\in\F_p^\times\),
scaling simple entries by \(a\), \(B\)-fixed in \(N\) in both antidiagonal models.
One may restrict \(D,\mu\) preserving determinants, scalars and twist comparisons.

\begin{proposition}
\label{u42:main}\label{u414:main}\label{u427:odd}
\label{u428:main}\label{u429:main}\label{u431:doublet-family}
\label{u433:doublet-family}
\label{u4280:main}
In \ref{rev:regular-det} each listed \(\chi\mid\rho|_N\) has
an ordinary pair over \(\Aut(N)_\chi\), linear below, and
\(\ESS\) there except possibly in unitary dimensions four
and six at \(q=2\).
\begin{itemize}
\item[(i)] In unitary type take \((n,q)\ne(3,2)\) and all
\(s\)-cycles odd.
\item[(ii)] In unitary type take one cycle of length \(n=2d\)
for odd \(q,d,\ d\ge3\), with \(x^{q^d+1}=-1\) throughout.
\item[(iii)] In linear type take one cycle or, at odd \(q\),
two distinct odd cycles \(O,-O\). This includes cuspidals.
A Singer label of full orbit length on the determinant kernel
gives the lower label there.
\end{itemize}
\end{proposition}
\begin{proof}
\hypertarget{gm-torus-lifts}{}Use \(D\) on \(A^b\) over \(E=\F_{q^a}\), \(a=1,2\)
in linear, unitary type respectively. In {\rm (iii)} \(Y\) is one \(c=n/b\)
cycle since \(-1\in S_X\) for two cycles. In {\rm (i),(ii)} all cycles on \(Y\)
are odd by \(x^{s^d}=-x\) in {\rm (ii)}. Allow colours constant on fibres
in unitary type, taking colour-preserving \(S_X,B\).

For field order \(r\) of \(B\) (unitary graph counts as \(q\)-power)
lift a generator to \(\Phi=\tau^e F,\ F=F_u,\ u=p^{af/r}\),
using \(e=1\) only for a necessary linear graph. Thus \(2\mid er\).
Write \(X^{(-1)^e u}=zX,\ P(y)=y^{(-1)^e u}/z^b\).
Then \(Ps=sP,\ P^r=s^a\) since stabilizing scalars in \(C^b\) lift to \(S_X\).
On \(A=\{t:t_{s^{-a}y}=t_y^{q^a}\}\) put \((Ft)_y=t_{Py}^u\),
in unitary type also \(\bar t_y=t_{sy}^q\), a commuting involution.
Then \(F^r=1\). On \(D=A^\times\) or its norm-one subgroup respectively,
\(t_{s^{-1}y}=t_y^s\), so \(\Phi:t\mapsto(Ft)^{(-1)^e}\)
pulls labels back by \((P^{-1}y)^{(-1)^eu}=z^by\), giving \(\nu_z\).

\hypertarget{gm-unitary-descent}{}Descend to \(A_0=A^F\) over \(k_0=\F_u\). In {\rm (iii)}
\(P^r=s\) gives \((r,c)=1,\ A_0=\F_{u^c}\).
Inverse transpose \(\tau\) for the alternating-sign antidiagonal reverses simple
entries, so absolute trace of their sum gives invariant \(\psi_0\).

For \(c>1\) a separate graph \(X^{-1}=z'X\) gives the half-turn on \(Y\).
Fixing \(x^b\) forces \(x^2\in C\), impossible at degree \(n\)
or odd degree divisible by \(c\). Thus \(2\mid c\) and
\(x^{q^{c/2}}=\xi/(z'x),\ \xi\in\mu_b\), forcing \(b=1\) by iteration.
With bar the half-turn use \(\operatorname{Tr}_{A_0/k_0}(dv\bar w)\)
for \(0\ne d=-\bar d\). Then \(\tau\) acts by \(-q^{c/2}\)
since \(r\) is odd, giving \(\nu_{z'}\).
At \(e=1\), \(c\) is odd. Trace alternating planes for even \(b\),
dot product otherwise, making scalars self-adjoint.
Similarity follows by trace duality and discriminant, at two in odd dimension
by splitting off the line dual to the square root of the diagonal.

In unitary type \(B=\langle F\rangle\). For odd \(r\) trace
hyperbolic pairs and a unit line at odd \(b\) to a Hermitian form
over \(k_0\). Use absolute traces on paired simple entries in a Witt basis
and on \(x\in\F_q\) at middle entry \(\xi x,\ 0\ne\xi=-\bar\xi\)
in \(k_0\), one at two.
Later replace \(U,F\) by solvable \(V\le C_N(D)\) disjoint from \(D\)
and \(\ell=(h,1)F\) normalizing \(V\), \(h\in C_N(D),\ \ell^r\in V\).
For \(P_V\) on \(\langle V,\ell\rangle\) irreducible on \(V\),
\(S(dv,t)=\mu(dt^{-1})P_V(v),\ S(\ell)=P_V(\ell)\)
works by ratio invariance and matching powers, with field
\(\Q(\mu|_{D_0},\tr P_V|_V)\) on \(D_0V\) and unchanged scalars.

At even unitary \(r\), bar on \(A_0\) induces \(I=P^{-r/2}s:y\mapsto v_0/y\)
since \(t_y^q=t_{P^{-r/2}y},\ P^{r/2}(y)=y^q/v_0^q,\ v_0\in C^b\).
Fixed indices lie in \(C\) by odd cycle lengths. At odd \(n\)
use symmetric descent as above. Else assume even colour sizes in \(X\).
At odd \(b\) these stay even in \(Y\), so fixed indices if present
form a same-colour pair \(y,-y\). Merge by restricting \(D,\mu\).
The label \(-y^2\) recovers both up to \(z^b\) under twist by \(z^{2b}\).
Other indices remain, else \(-1\in C^b\) stabilizes \(Y\), so \(\det D=C^b\).
Use skew planes on multiplicities and on remaining lines a unit
negated by bar (quadratic etale descent), one at two.
Trace gives alternating descent by skew symmetry or relative trace at two.
Take an alternating antidiagonal basis, rescaling to Hermitian,
and middle entry \(x\) for \(\psi_0\).

Return to one colour. For \(X=\kappa\mu_n\) use
\ref{cla:uniform-staircases}{\rm (i)} with label \((1)\), hence
a Whittaker line. This includes \(b=n\).
For \(1<b<n\) apply \ref{rev:regular-det}{\rm (iii)} at the
first \(A\)-line in {\rm (iii)} or the singular half of
\(j=\lfloor b/2\rfloor\) hyperbolic pairs over \(A\)
in unitary type, with opposite half \(L_-=A^j\).
Take radical \(V\) and a complete flag through the space
by \(N\)-conjugacy.

In {\rm (iii)}, or at odd \(b\) in unitary type, use
\(\Hom_E(L_-,A)\) with \(L_-=A^{b-1}\) in {\rm (iii)},
passing modulo the upper corner in unitary type with middle
space \(A\), pairing remaining lines at merged indices.
For first projection \(Z_0\) lift \(\F_p Z_0\) to \(U\)
in \(C_V(D)\) by coprime action, using \(U=1\) in {\rm (iii)}
at odd \(n\). Pair the two indicated copies when \(e=1\)
and \(n\) even, so \(\Phi\) fixes the shear.
The simple entry across the cut gives Whittaker exponent
\(\operatorname{Tr}_{E/\F_p}\ell(Zv)\) for nonzero vector
and functional \(v,\ell\). By \(\SL(L_-)\) place \(v\)
in the first copy as a unit with \(\ell(Z_0v)\) normal
over \(k_0\) of absolute trace one. Indeed each active
factor gives any nonzero value and multiple factors require
\(|E|>2\). This gives invariant \(\psi\) of order \(p\)
when needed. Testing on \(E Z_0\) excludes all field powers
in \(B^2\), and preserving \(Ev\) forces a scalar.

For even \(b\) in unitary type \(q\) is odd.
Use \(h_A(x,y)=\operatorname{Tr}_{A/E}\sum_i\bar x_i y_i\)
on \(L_-\). Removing the factor \(\xi\) for odd \(r\)
identifies \(V\) with self-adjoint \(Z\).
The middle simple entry gives exponent
\(\operatorname{Tr}_{q/p}h_A(v,Zv)\), absorbing a coefficient
by norm and varying \(v\ne0\) by \(\SL(L_-)\).
Trace duality recovers \(vh_A(v,-)\), hence \(v\) up to \(C\).
Take \(U\) on \(\F_p\operatorname{id}\) and \(v\)
a unit in the first copy. Prescribe \(w=\bar v v\in A^+\),
the bar-fixed algebra, with trace to \(\F_q\) of period
\(r/(2,r)\) and absolute trace one as above.
Then \(U\) gives the required restriction and returns
modulo \(D\) fix \(w\).

If \(4\mid r\), \(F^{r/2}\) acts on \(A^+\) by
\(I=P^{-r/2}s\). It exchanges two odd cycles, else commuting
with \(s\) forces pointwise fixation, so \(y^2=v_0\)
throughout and \(X=\kappa\mu_n\). Give those factors unequal
nonzero traces with prescribed sum after the others
(\(q\ge9\)). All prescriptions lift by trace and norm
surjectivity. Thus only scalars stabilize in \(D\rtimes B^2\).

Let \(b=1\).
Use \(U=1\) except on a merged plane, taking shears
\(v(x),\ x\in\F_q,\ \psi(v(x))=\zeta_p^{\operatorname{Tr}_{q/p}x}\)
there. Only even \(n\) without merger needs a conjugator.
Scale simple entries by \(w\in\F_p^\times\) using
\(g=s_0\operatorname{diag}(w^{n-1},\ldots,1)\),
\(s_0=1\) in {\rm (iii)}, \(s_0^{q+1}=w^{1-n}\) otherwise.
In odd-\(r\) unitary type take \(s_0\in k_0,\ t\in D^F\)
of matching determinant by Lang on the connected kernel.
Otherwise use \(t=s_0v\) with \(v\in A_0^\times,\ v\bar v=w^{n-1}\)
by quadratic etale norm surjectivity, using the half-turn in {\rm (iii)}.
Thus \(\operatorname{Norm}_{A_0/k_0}(v)=w^{n(n-1)/2}\).
Both entries scale alike under \(B\), giving the pair.

In {\rm (iii)} put \(Z=Z(J),\ \Delta=\rho(1)=\prod_{0<i<n}(q^i-1)\).
For \(n\ge5\) degree-\(d>1\) terms in \(D\) cost
\(<q^{d+n^2/(2d)}\) by column orthogonality with centralizer
\(\GL_{n/d}(q^d)\). Thus nonscalars cost \(<q^{15/2}\) at five,
\(<(n/2)q^{2+n^2/4}\) from six by convexity, both below
\(q^{\binom n2}/4<\Delta\) by summing \(q^{-i}\) from two.

At \(n=3,4\) write \(P=\sum_{0\le i<n}\mu^{q^i}\).
By \cite[Thms.~2.2.12, 2.2.16]{GeckMalle},
\(\rho=(-1)^{n+1}P\) at degree \(n\), and
\(\rho=(q^2-1)(\mu+\mu^q)\) on \(L\setminus Z,\ L=\F_{q^2}^\times\)
at four. Thus \(\rho|_D-P\) at three and
\(\rho|_D+P-\Ind_L^D((\mu+\mu^q)|_L)\) at four are supported on \(Z\)
of degrees \(\Delta-3\ge0,\ (q-1)(q^2-q-1)[D:Z]>0\).
Reciprocity cancels the distinct terms of \(-P\).

Thus \(\mu\) occurs. Average by \ref{rev:regular-fibre-shintani}
for \(\det\) on \(\mathbf D,\ \Phi^r=F_q\), leaving a sign since
\([B:\langle\Phi\rangle]\le2\). Green \cite{u4280:green} applies by common
parabolic radicals. Full orbit on \(D_0\) excludes self-twists by orthogonality,
giving lower label \(\mu|_{D_0}\).

In unitary type exclude \((4,2),(6,2)\).
For original torus and label \(T,\theta\) put \(Q=q+1\).
Take \(\delta=1\) unless \(4\mid r\).
Then \(q\) is square, so some odd prime \(\ell\mid Q\).
As \(x^2=v_0\) has at most two solutions, \(I\) moves a cycle,
its \(P\)-period divisible by four since \(P^{r/2}\) induces \(I\) on cycles.
Alternate determinant labels \(\gamma,\gamma^{-1}\) of order \(\ell\) there,
trivial elsewhere. Thus \(\delta\) on \(T,D\) survives merger, kills scalars
and generates a \(B\)-stable group inverted by \(F^{r/2}\)
by equal labels on \(I\)-partners.

Restrict the first \(D\) to \(\ker\delta\), retaining full determinant
by independence. A return \(\mu^\sigma/\mu=\nu_z\delta^j\)
at \(\delta\ne1\) gives \(v_0^\sigma/v_0=z^2\gamma^{\pm2j}\)
on multiplying over \(x,Ix\), so \(\ell\mid j\) and the field persists.

It suffices that \(\theta\delta\) occur on \(T\).
At merger fix other weights. Distinct labels force nontrivial
\(\SU_2(q)\)-action on the corresponding \(\GU_2(q)\)-constituent,
giving all nontrivial shear weights by generation and diagonal
conjugacy at fixed central value. Thus \(\mu\delta\psi\) occurs on \(DU\).
Its stabilizer modulo twists in \(B^2\) has odd order \(e\),
generated by unitary Frobenius at \(q_0=q^{1/e}\) acting by \(qq_0\)-powering.
Average by \ref{u429:integral} on \(\mathbf D\mathbf U\)
with determinant kernel connected by an unmerged coordinate and twists as in the \hyperlink{gm-torus-lifts}{torus construction}.
Sum over \(B^2\)-cosets with distinct weights, then use \ref{u4179:twist}.

Delete a singleton of \(T\), if present, leaving
\(T'\le J'=\GU_{n-1}(q),\ \alpha=(\theta\delta)|_{T'}\).
Choose regular \(\tau\in\Irr(J')\) disjoint in spectrum from \(X\)
with central character \(\alpha|_{Z(J')}\).
Use one cycle of length \(a=n-1\) if \(T'\) retains a singleton,
else \(a=n-2\) and a singleton differing from the deleted label.
Thus \(a\) is absent from \(X\).

The cycle product leaves \((q^a-(-1)^a)/Q\) choices by geometric summation.
From \(a=3\) this exceeds \(\sum_{1\le j\le a/2}(q^j+1)\)
for shorter periods except at \(q=2,\ a=3,4\).
There three cannot arise and at four periods dividing two exclude
only three among five. At \(a=2\) at most two of \(q-1\) choices fail.
For \(q=3\) force nonsquare product by retaining opposite parities at
\(n=3\) (\(\delta=1\)) or choosing the auxiliary singleton at four.

Quadratic base changes have disjoint cuspidal supports (\(q^2\)-orbits),
hence branching multiplicity one \cite[Cor.~4.5, Lem.~5.4 and Prop.~5.5]{GanGrossPrasad2012}.
For extensions descending to \(\rho,\tau\), the involution on this line has trace
\([\rho|_{J'},\tau]\) by the twisted class sum on \(\GL_{n-1}(q^2)\)
as on pp.~125--126 there, hence one.
Only scalars in \(T'\) meet conjugates of the auxiliary torus.
Indeed a singleton of \(T'\) or repetition of the auxiliary singleton
forces a scalar eigenvalue in the long cycle.
Thus \(\alpha\) occurs by the torus formula and central values recover
the deleted coordinate.

Without singletons, at \(n=3,5\) nonscalars in \(T\)
are regular and \(Q\rho(1)>n(|T|-Q)\) suffices since \(|\rho(t)|\le n\).
From six their eigenvalue multiplicities are \(\le n-3\)
since scalar eigenvalues occupy whole cycles and others have period at least three.
\phantomsection\label{u414:torus}
Pairing factors from \(1,2\) gives \(1\le\prod_{j=1}^k(1-(-x)^{-j})\le1+x^{-1}\)
for \(x\ge2\). Thus with \(h=Q/q,\ d=\binom n2\),
\(|C_N(t)|\le h^n q^{(n-3)^2+9}/Q\) since \(\det T=C\),
\(\rho(1)\ge q^{n+d}/|T|,\ |T|\le q^n(1+q^{-3})^{n/3}\).
By column orthogonality nonscalars cost at most
\((1+q^{-3})^{2n/3}h^{n/2}q^{(15-3n)/2}<1\)
times the scalar contribution, decreasing from \((n,q)=(7,2),(6,3)\).
\end{proof}

\begin{proposition}
\label{u4281:main}\label{u4281:unit}\label{u4303:main}
\label{u419:assembly}
\label{u4279:A}\label{u4279:U}
For \(N,J,n,q\) as above, take \(\chi\in\Irr(N)\)
below \(\rho\in\Irr(J)\) with partitions \(\pi_i\) on \(r\) orbits \(O_i\).
Then \(\chi\) has \(\ESS\) over \(\Aut(N)_\chi\) in
{\rm (i)} linear type or {\rm (ii)} unitary type with a nonstaircase or even orbit.
\end{proposition}
\begin{proof}
Use \ref{rev:marked-a} for nonstaircases, scalar support or opposite
singletons, \ref{thm:rank-one-local} and \ref{elem:central-quotient}{\rm (ii)}
for \(\SL_3(2)\cong\PSL_2(7)\) with cyclic outer group.
Let \(K\le J\) stabilize the indicated data with block kernel \(K_0\).
Whole primary spaces give irreducible induction in every chamber
by dual centralizer containment \cite[Thm.~3.3.22]{GeckMalle}.

Take \(r>1\). In {\rm (i)} use primary blocks, joining distinct \(O,-O\)
for even \(n\), odd nonsquare \(q,\ r>2\).
At odd nonsquare \(q\) defer two opposite odd cycles alone with identical labels.
For the resulting blocks \(V_i\) let \(\mathcal G\) stabilize \(L=\prod_i\GL(V_i)\)
and the determinant-twist orbit of its label \(\tau\) in
\(J\rtimes\langle F_p,\iota\rangle,\ \iota(g)=g^{-t}\).
Take one \(\mathcal G\)-orbit of orderings with \(\iota\) reversing order.
Prefixes give \(K\cap P_c=K_0=L,\ \eta_0=\tau\).

By \ref{u488:part2}, \(D_J-D_K\) sums \(\dim V_i\dim V_j\)
over reversed pairs. Only odd \(f\) with \(t\ge2\) odd-dimensional blocks matters.
Maps \(x\mapsto zx^{p^j},\ z\in\F_q^\times\), permute these evenly.
Indeed field indices have odd order. The scalar kernel has order dividing
\((n,q-1)\) by multiplying roots. Even order would pair equal multiplicities
under negation, leaving even blocks by grouping, even self-negative length
and the deferred case.

Raise negative actions to their odd field order, giving \(x\mapsto z/x\).
Each fixed odd block has one odd-dimensional primary space,
its odd cycle fixed pointwise by the commuting involution, so \(x^2=z\).
At most two are fixed, one at most for even \(n\) by grouping or uniqueness at two.
Thus \(t\bmod2\) are fixed and sign \((-1)^{\lfloor t/2\rfloor}\) cancels reversal.

In {\rm (ii)} each cycle of length \(2h_i\) splits into \(q^2\)-orbits
exchanged by \((-q)\)-powering, giving Hermitian partners \(X_i,Y_i\)
of dimension \(l_i=h_i|\pi_i|\). Take unordered \(W_i=X_i\oplus Y_i\)
with distinguished perpendicular \(W\) of dimension \(a\).
Then \(K_0=\prod_i\GU(W_i)\times\GU(W)\).
Order weights \(x_i,-x_i,0\) on \(X_i,Y_i,W\) in all chambers with
\(L=\prod_i\GL_{l_i}(q^2)\times\GU_a(q)\).
Two flag jumps per \(W_i\) force \(K\cap P_c=K_0\cap P_c\)
with radical \(K\cap U_c\). In \(D_J-D_K\) only cross terms remain.
Walls \(x_i=0,\ x_i=\pm x_j\) cost \(2al_i,2l_il_j\)
respectively from paired blocks.

In either case the common Levi label \(\tau\) gives \(\rho,\eta_0\)
on \(J,K_0\). Since \(K/K_0\) permutes distinct labels faithfully,
\(\eta=\Ind_{K_0}^K\eta_0\) is irreducible.
Apply \ref{u465:relative} to the identity on \(\tau\),
with rational factor \(q^{(D_J-D_K)/2}\).

\hypertarget{gm-hecke-line}{}For remaining cycles take cuspidal \(D\) of \(\GL_d(k)\)
labelled by \(\theta\in\Irr(\F_Q^\times),\ Q=|k|^d\).
Upper induction \(I(D)\) of \(D^{\boxtimes m}\) has split right
commuting algebra \(H_m(Q)\) \cite[\S2.5]{u4281:bdk}.
For a rational primitive idempotent \(e_\pi\),
\(b_D:v\mapsto(1\otimes v)e_\pi\) injects into \(K_\pi(D)=I(D)e_\pi\)
since translates span. Double-coset generators \(T_i\) determined by
eigenvalues \(Q,-1\) respect coefficients, isomorphisms, fields and twists.

For block reversal \(w\), \(g\otimes v\mapsto\iota(g)w\otimes\operatorname{rev}(v)\)
transports to \(I(D^\iota)\), reversing generators as does \(T_{w_0}\) by conjugation.
Precompose with \(\omega_D(-I_d)^\ell T_{w_0},\ \ell=\binom m2\),
cancelling twists by \(\det w=(-1)^{d\ell}\).
\phantomsection\label{u465:display-hecke-square}
On \(K_\pi(D)\) this gives \(C_{D^\iota}C_D=T_{w_0}^2=Q^\ell\)
since \(\prod_i Q^{1-i}T_{i-1}\cdots T_1^2\cdots T_{i-1}=Q^{-\ell}T_{w_0}^2\)
and staircase contents sum to zero \cite[Rem.~2.3 and Thm.~3.13]{HuMathas2016}.
For square \(Q\), \(b_D\pm Q^{-\ell/2}C_{D^\iota}b_{D^\iota}\)
(plus unless zero) gives a graph-stable line by homogeneity of degree \(m\).

For one linear \(O\) or deferred \(O,-O\) of length \(d>1\)
use \ref{u4280:main}{\rm (iii)} at multiplicity one.
At odd \(df\) no graph returns, else as above \(x\mapsto z/x\)
fixes \(O\) after absorbing a sign, forcing \(d\le2\).
For \(O\) alone take ordered summands \(K=\GL_d(q)^m,\ \eta=D^{\boxtimes m}\)
by the \hyperlink{gm-hecke-line}{Hecke argument} since graph returns require square \(Q\).

Otherwise take halves \(X,Y\) of dimension \(dm\), Hermitian partners in {\rm (ii)}
for a single even cycle split into \(q^2\)-orbits \(O,O^{-q}\).
On \(A=\GL_{dm}(q)^2,\GL_{dm}(q^2)\) respectively take
\(K_\pi(D_1)\boxtimes K_\pi(D_2),K_\pi(D)\) for \(O,-O\) or \(O\),
inducing \(\rho\) from either side.
For \(m>1\) pair subdivisions into \(d\)-spaces, dual in {\rm (ii)}.
Let \(K\) fix the ordered sums, inducing \(D_1\boxtimes D_2\) or \(D\)
likewise on each for \(\eta\). Exchange respects the fibre line by identical
\(e_\pi\) or the \hyperlink{gm-hecke-line}{same Hecke argument} for \(\dagger=\iota F_q,\ Q=q^{2d}\).
Use \ref{u465:relative} since arbitrary or skew-Hermitian radicals
give even \(D_J-D_K=(dm)^2-md^2\).

\hypertarget{gm-siegel-case}{}At \(m=1\) in {\rm (ii)} take \(K=A\rtimes\langle w\rangle\)
stabilizing \(\{X,Y\}\) by dual basis exchange.
Thus \(D^w=D^\dagger\ne D\) gives irreducible \(\eta=\Ind_A^K D\).
Use \(s_D=q^{d^2/2}\) if rational. Else \(d\ge3\) is odd and on \(E=\F_{q^d}\)
we have \(\lambda=\theta|_{E^\times}\ne1\) by \(\theta^{-q}\ne\theta^{q^{d+1}}\).
Quadratic \(\lambda\) gives quadratic \(\theta^{q^d+1}\),
so \(q\) is odd and \(x^{q^d+1}=-1\). Use \ref{u42:main}{\rm (ii)}.

Else put \(s_D=q^{\binom d2}\sum_{x\in E}\lambda(x)\lambda(1-x),\ \lambda(0)=0\).
The sum \(G(\lambda)^2/G(\lambda^2)\) has modulus \(q^{d/2}\).
Fields permute terms, \(w\) gives \(\lambda^{-q}\), so \(s_Ds_{D^w}=q^{d^2}\).
Galois acts termwise and twists cancel by \(N_{q^{2d}/q^2}(E^\times)\le\F_q^\times\).

For the \(X\)-fibre \(j:D\to V_\rho\) and projections of \ref{u488:flat},
the \(K\)-span of \((1+s_D\Pi_Y)j\) affords \(\eta\)
since \(\Pi_X\Pi_Yj=q^{-d^2}j\). Starting from \(w\Pi_Yj\)
for \(D^w\) gives \(w(\Pi_Y+s_D^{-1})j\), the same span.

Throughout \(J=NK\) by determinants (\(b^{1-q}\) on unitary halves).
A transvection or orthonormal exchange across sums, or a Siegel shear in the \hyperlink{gm-siegel-case}{last case},
moves the data. Twists scale roots, fields and coefficients power them
preserving partitions \cite[Lem.~2.3]{SchaefferFryVinroot},
\cite[proof of Prop.~5.3, Step~4]{rev:Zhang}. Inverse transpose inverts
roots and reverses dual flags, unitary graph gives \(q\)-powering.
With \(J\) these exhaust actions by \ref{cla:sl-automorphisms}.

Thus \(\eta^\sigma=\eta\nu\) matches labels up to \(K\), giving \(\rho^\sigma=\rho\nu\).
Conversely self-twists preserve markings within \(K\), fixing \(\eta\).
Returns of \(\chi\) restore \(\rho\) up to twist, thus data up to \(J\)
by Witt extension, hence up to \(N\). Their stabilizer supplements inners
with inner preimage \(K\cap N\). Align labels within \(K\) by simultaneous
exchanges as needed. This restores the twisted inducing label and hence
the image in each of these cases. Apply \ref{u4322:descent}{\rm (ii)--(iv)}.
\end{proof}

\subsection{Unitary characters}\label{sec:unitary}\label{subsec:unitary:universal-covers}\label{subsec:unitary:1}
\begin{lemma}
\label{u429:integral}\label{rev:regular-fibre-shintani}
Take connected reductive \(\mathbf J\) with connected center and torus quotient
\(\pi:\mathbf J\to\mathbf C\) mapping connected commutative \(\mathbf E\)
onto \(\mathbf C\) with connected kernel \(\mathbf T\) there.
Use compatible Frobenius \(F_0\), with \(J,J_0\) etc.\ fixed by \(F_0^e,F_0\).
\begin{itemize}
\item[(i)] Suppose \(F_0\) twists a regular irreducible Deligne--Lusztig
character \(\rho\) of \(J\) and \(\mu\in\Irr(E)\) alike through \(\pi\).
Let the intertwiner \(A\) fix an \(F_0\)-stable Whittaker line pointwise.
\item[(ii)] Then \(A^e=1\) and all powers have nonnegative integral traces
on both \(\mu,\mu|_T\) spaces.
\item[(iii)] With common \(\Gamma_K\)-twists, \(A\) extends
\(R_0(g,t)=\rho(g)/\mu(t)\) on \(J\times_C E\) over \(F_0\) with character in \(K\).
\end{itemize}
\end{lemma}
\begin{proof}
By Lang \(E_0\to C_0\) is onto. Thus the twist kills \(C_0\)
and factors through \(F_0-1\). Twist both to invariance, preserving \(A,R_0\)
and both spaces. By Lang on connected commutative groups the norm onto
lower points has kernel \(\operatorname{im}(F_0-1)\).
By orthogonality some \(gF_0,\ g\in J\), stabilizes a defining torus pair.
Its \(e\)-th power on finite points comes from the torus by general position.
Cancel by a torus norm for \(gF_0\), then conjugate to \(F_0\) by Lang.
Thus the label lifts by norm in general position since lower Weyl stabilizers lift,
likewise the Whittaker weight by additive norms.

Normalization gives \(A^e=1\). Its extension descends to \(c\rho_0\)
for the lower positive character and some root of unity \(c\)
by \cite[Prop.~5.5]{GanGrossPrasad2012}.
For either weight or the Whittaker pair \(H,\xi\), Lang matches twisted classes
and centralizers compatibly with \(\mathbf J\). Thus on the \(\xi\)-space
\(\tr A=|H|^{-1}\sum_{x\in H}\overline{\xi(x)}\tr(\rho(x)A)
=c[\rho_0|_{H_0},\xi_0]\).
Whittaker multiplicity one gives \(c=1\). Repeat at \(F_0^{(j,e)}\)
by norm transitivity and use cyclotomic conjugacy for \(A^j\).

In {\rm (iii)} \(R_0\) is invariant. The simple-root map has connected kernel
\(Z(\mathbf J)\), so a Borel torus element of \(J_0\) realizes each
\(\Gamma_K\)-conjugate of the weight. Thus \(A\) fixes both lines pointwise.
\end{proof}

Use \ref{u42:main} in unitary type, \(E=\F_{q^2},\ s=-q,\ Q=q+1\).

Colour the odd \(s\)-orbits \(X\) by staircases
\(\delta_j=(j,\ldots,1)\), some \(j>1\).
For \(x\in X_j\) put \(m_x=\binom{j+1}2\).
Use these colours for \(J,N,\rho,C,S_X,B,b,r\), with \(\lambda_i=\sum_{j\ge i}(j-i+1)|X_j|\).
\begin{proposition}
\label{u42:cusp}\label{u42:mixedodd}\label{u42:char2four}
\label{u45:main}\label{u411:main}\label{u412:main}
\label{u412:nonregular-all}
Assume \(|X|>1,\ n\ge5\), with \(q\ge3\) for \(n\le6\).
Then each \(\chi\mid\rho|_N\) has \(\ESS\) over \(\Aut(N)_\chi\).
\end{proposition}
\begin{proof}
In the \hyperlink{gm-torus-lifts}{torus construction} of \ref{u42:main} and its descent use \(B=\langle F\rangle\),
adjoining to \(D\) a scalar in \(L=n-|X|\ge2\) dimensions
with label \(h_*=\prod_x x^{m_x-1}\).
Then \(h_*^u=z^Lh_*,\ \det D=C^b\) since \(b\mid L\),
and central values agree. A return on \(D_0\) gives
\(X_j^\sigma=cX_j\) with common \(c\in C\), hence matching
twists by \ref{rev:regular-det}, \cite[\S\S2--3]{SchaefferFryVinroot}.

On orthogonal chains of lengths \(\lambda_i\) use weights \(d-1,d-3,\ldots,1-d\)
for length \(d\) and skew-adjoint downward shift \(e_-\).
Write \(U_i\) for unitary \(1+T\) with \(T\) in weights \(\ge i\).
On \(U_2\) take \(\phi(1+T)=\zeta_p^{\operatorname{Tr}_{q/p}\tr(e_-T_2)}\),
since \(T(1+aT)^{-1},\ a+\bar a=1\), retains \(T_2\).
Then \(U_1/U_2\) of order \(q^{2h}\) has nondegenerate pairing \(\tr(e_-[v,w])\).
The unique degree \(q^h\) module above \(\phi\) induces \(\Gamma_\lambda^J\),
containing \(\rho\) once by connected center and wavefront \(\lambda\),
the sum of the self-transpose labels \cite[after (5.12), Prop.~5.9, Steps~2--3]{rev:Zhang},
\cite[\S\S12.6--12.9, Thm.~14.10, Cor.~15.7]{TaylorGGGR}.
Thus the \(\phi\)-space \(W\) selects \(\chi\).
Take \(t=(g,1)F,\ g\in N\), fixing \(\phi\).
Then \(F,\Gamma_k\) preserve \(\chi,R_0\) for \(k=\Q(\mu|_{D_0},\zeta_p)\).
Extend cyclically to \(R\), reading returns on \(W\) at \(t\) by Schur.

For odd \(r\) use antidiagonals \(c,-c,\ldots,(-1)^{d-1}c\),
\(\bar c=(-1)^{d-1}c\) over \(k_0=\F_u\).
At even \(r\) with all parts even the
\(|X_j|=\lambda_j-2\lambda_{j+1}+\lambda_{j+2}\) and \(L\)
are even. Use alternating descent including the extra space,
\(c=1\) up to scaling. Otherwise use symmetric descent.
Put \(l=L\) except in symmetric descent at \(L=2\).
Then twist the unique height-two root to \(1\)
and merge with the extra scalar, giving \(l=3\).
Indeed \(b=z=1\) and \(X_1\)
is inversion-stable by \(q,-q\)-powering.
It gives full determinant, and \(x^\sigma=cx\)
on \(X_1\) forces \(c^2=1\) by inversion,
\(c^3=1\) on the triple. Thus twist comparison persists.
Use a hyperbolic plane \(P\) in the extra space throughout.
In symmetric descent take its complement there orthonormal.
Match constant chain antidiagonals over \(k_0\) by varying
one odd discriminant, taking ones at two since both forms
are nonalternating. Use opposite arrows \(1,-1\)
and middle arrows \(0\ne\xi=-\bar\xi\), one at two.

Take the isotropic line in \(P\) with radical \(Q_1\).
For middle Gram matrix \(J_m,\ m=n-2\), the upper
blocks \(-v^*J_m,a,v\) satisfy \(a+\bar a=-v^*J_mv\).
Thus \(Q_1\) is Heisenberg with center \(Z\) given by \(v=0\).
All \(\eta\ne1_Z\) occur in \(\rho_1\) by quasisimplicity
and line multipliers corrected in the middle.
Write their spaces as \(\mathcal H_\eta\otimes T_\eta\)
using the Weil extension with trace
\(\omega_m(g)=(-1)^m(-q)^{\dim_E\ker(g-I)}\)
\cite[\S2.1, Lem.~2.2]{rev:IT}. Thus \(T_\eta\) is genuine
on \(G_1\cap\GU_m(q)\). The trace and central product
give tensors on orthogonal sums, with \(\Reg-1\)
on tori of order \(q^d+1\) for odd \(d\).

Selecting \(S\) on \(D\times_{C^b}D\) leaves \(Y_\eta=\mathcal H_{\rm free}\otimes W'\)
with \(l-2\) free coordinates by cancelling the second entry and dividing the first
by the extra scalar. Then \(W'\ne0\) for \(b>1\) since two Weil factors per torus
correct every \(T_\eta\)-weight. For \(b=1\), trivial \(\SU_m(q)\)-action on \(T_\eta\)
gives \(\rho(g)-\rho(gz)=q\dim(T_\eta)\omega_m(g)\ne0\)
for \(g\in\SU_m(q),\ 1\ne z\in Z\) by commuting line multipliers.
Only odd torus cycles contribute by odd label orbits and staircase hooks
via Murnaghan--Nakayama \cite[Ch.~I, \S7]{MacdonaldSymmetric},
\cite[Thm.~4.3 and \S4.3]{ThiemVinroot2007}.
Yet an eigenvalue of order \(q^e-1,\ e=2\) for \(q>2\), four otherwise,
forces both values zero by \(s\)-period \(e\), correcting determinant on a spare line.

Thus \(T_\eta\) has a nonconstant diagonal weight on orthonormal
lines by normal generation. At \(l=3\) for even \(q,r\)
reserve a primitive entry on the free line.
Fix complementary entries and take a plane constituent of
\(\GU_2(q)=C\times\SL_2(q)\) nontrivial on \(\SL_2(q)\).
Nonsplit restrictions \(\Reg,\ \Reg-1,\ \Reg-\lambda-\lambda^{-1}\)
\cite[Thm.~38.2]{Dornhoff1971} omit at most two weights,
also after twisting and square rooting for \(\operatorname{diag}(c,1)\).
Thus \(\varphi(q+1)\ge4\) leaves two primitive choices with
distinct partners, one leaving a nonconstant list.
Permute to avoid retained line targets by Hall.
Before merger these are distinct, giving nonempty
allowed sets covering the list in pairs. Retain these
entries and avoid longer targets successively by
isometric \(q^2\)-powering since each has full odd period.
Thus \(\Reg-1\) corrects all entries, multiplying on merged lines.

Use \(V,\ell\) from the \hyperlink{gm-unitary-descent}{descent} in \ref{u42:main}, so \(H_0=DV\times_{C^b}D\).
Outside symmetric descent \(t=\ell=F\).
For even \(r\) we have \(h=0\), so normalize \(R(F)|_W=1\).
For odd \(r\) normalize on \(W\) over \(E_p\)
by \ref{u439:real}{\rm (iv)} with complex conjugation.
Indeed alternating diagonal signs on each chain,
scaled on even chains by a \(k_0\)-scalar of norm \(-1\),
invert \(\phi\) and commute with \(F\).
Thus returns are trivial. Take \(V\le Z\) of shears
\(v(x)=I+\xi xE_{21},\ x\in\F_p\) for odd \(r\)
with trace-zero \(\xi\in k_0^\times\), using \(1\)
instead of \(\xi\) for alternating descent.
Set \(S(v(x))=\zeta_p^x,\ S(F)=1\).

In symmetric descent assume first odd \(q\).
Take \(D_a=\operatorname{diag}(a,\bar a^{-1})\)
with \(a^{q+1}=\xi^{u-1}\), adjusting determinant to
\(2\)-power order by squares in \(C_{2'}\).
Then \(D_aF\) fixes \(v(x)\) and \((D_aF)^r=-I\)
by \(\prod_{j<r/2}(a^{q+1})^{u^j}=\xi^{q-1}\).
Apply \(D_a\) on each opposite pair of all even chains for \(t\),
on \(P\) for \(\ell\), correcting determinant by a scalar
on an odd chain or spare line respectively.
Corrections have norm one as \(F^{r/2}\) inverts \(C\).
Thus \(t\) fixes \(e_-\) and \(t^r\) negates \(U_1/U_2\) linking opposite parities.
Only the identity index in the Heisenberg basis of \(\End(W)\) is \(t\)-fixed.
Hence \(A=\tr(R(t)|_W)\) has modulus one at every embedding,
so \(A\in\mu_{2r}\) by Kronecker and \(t^{2r}=1\).
Adjoin \(\ell^r=z_P=-I_P\) to the shears for \(V\), disjoint from \(D\) by the spare line.
Set \(S(v(x))=\zeta_p^x,\ S(\ell)=A,\ S(z_P)=A^r\).
Returns agree over \(k\), the field on \(D_0V\).

Choose \(\eta\) on \(Z\) by a normal basis generator for \(u\)-powering
in shear coordinates, scaling to absolute trace one.
Thus \(\eta(v(x))=\zeta_p^x\). Sum its \(j=r/(2,r)\) distinct translates
from \(Y_\eta\) once \(\ell^j\) has the required eigenvalue, automatic at odd \(r\).
Else \(l>2\) since \(L=2\) forces an odd part.
On the free Heisenberg quotient \(\ell^j\) acts conjugate-semilinearly,
hence nonscalarly, giving both signs in alternating descent.
Otherwise its square acts by \(-I\). By Schur its operator is \(B'\otimes C'\),
\(B'^4=C'^4=1\). As above \(|\tr((B')^i)|=1\) for \(1\le i\le3\),
giving all fourth roots for \(q^{l-2}>3\). At equality \(j=1\)
and the square has both signs. Choose square \(S(z_P)\)
and twist \(S\) by sign if needed.

In symmetric descent at two take \(t=\ell=F,\ s'=h\bmod2\).
For \(s'=0\) take \(V=P_V=1\).
Else use the \(\SU_3(q)\) radical on \(P\) and a spare line,
extending its Heisenberg module \(P_V\) for the absolute trace sign \(\eta\) on \(Z\) over \(F\).
For \(L=2,4\) we have odd \(n\) and \((\lambda,h)=((n-L/2,L/2),L/2)\)
by inverse pairing in \(X_1\). Else \(L\ge5\).

Split \(e_-=M_e\oplus M_o\) by parity.
Weight-one blocks \(v,v^*\) are arbitrary by
\((1+aT_1)(1+\bar aT_1)^{-1},\ a+\bar a=1\).
On \((U_1/U_2)\times(V/Z(V))\) squares in
\(W\otimes P_V^\vee\) give the absolute trace sign of
\(\tr(M_e vv^*+M_o v^*v)+x\bar x\),
omitting \(x\) if \(s'=0\).
Its binary symmetric matrix is nonsingular by commutators.
In even dimension \(h+s'\), symplectic pairs or sums of orthonormal pairs
give a binary half-dimensional isotropic space. Extend to \(E\).
The preimage modulo the central character kernel is elementary abelian.
A normal basis over \(k_0\) gives full \(F\)-cycles on a binary basis.
Lift one vector per cycle to split equivariantly. Extend the central character
by \(F\)-fixed signs, normalizing \(R(F)\otimes P_V^\vee(F)\) to fix
the resulting unique line pointwise. Rational signs give equal returns over \(k\),
the lower field by rationality on \(V\).

In \(Y_\eta\) cancellation with \(P_V|_V\) costs
\(s'\) free coordinates, giving \(M=\Hom_{H_0}(S,R)\ne0\),
enough up to sign at \(r=2\).
For \(L\ge4\) two free lines remain.
There \(A=\{\operatorname{diag}(c,c^{-1}):c\in C\}\)
centralizes \(H_0\) with Weil character \((\Reg_A-1)^2\),
giving all weights. For \(L=2\) take \(A=C\)
on the reserved line normalizing \(V\), centralizing \(D\).
The trace formula and Schur give \(F\)-compatibility
on \(P_V\). Cancellation leaves the reserved weight.
Thus \(M\) has a weight of period \(r\) by \(u\)-powering
since \(\mu_{q+1}\) generates \(E\).
Sum translates for \(M^B\ne0\) and transport by \(J\).
\end{proof}

\subsection{Proof of Theorem~\ref{thm:linear-local}}
\begin{proof}
For \(\PSL_n(q)\) we use \ref{thm:rank-one-local} at \(n=2\) and \ref{u4279:A}{\rm (i)}
on \(N=\SL_n(q)\) otherwise. For \(n\ge3\), \(T=N\) by \cite[Thm.~1.1]{u4283:steinberg},
\cite[Table~24.3]{MalleTesterman}, except for
\(\PSL_3(2)\simeq\PSL_2(7),\ \PSL_4(2)\simeq A_8\)
(transport \ref{thm:rank-one-local}, \ref{thm:alternating-local}
to the covers) and \(S=\PSL_3(4)\).

In this last case \(T/C_4^2=\SL_3(4)\). For characters that do not factor through this quotient, we divide by the central
character kernel, inflating by \ref{elem:universal-pullback}{\rm (i)}.
By \cite[proof of Prop.~5.17, Tables~5.5--5.7]{rev:Zhang}
this gives \(N=2.S,6.S,4_i.S,12_i.S\) up to automorphisms.
For outer stabilizer \(1\) use \ref{rev:six-primes}
since \(\pi(T)=\{2,3,5,7\}\).
For \(C_2\) use \ref{rev:cyclic-coset-two}{\rm (iii)} with the extension
and ordinary pair on \(Z(N)\langle h\rangle\) from Cases~1--2
there, \(hN\) generating the quotient and centralizer \(Z(N)\).

The remaining rational rows \(15\)--\(18\) of \texttt{2.L3(4)}
\cite{CTblLib} have outer stabilizer \(C_2^2\).
Apply \ref{u41:descent}{\rm (iii)}. In degree \(64\) a nontrivial
weight on \(C_3\) occurs \(21\) times with stable class
(unique order-three column \(5\), value one).
In degrees \(36,70,90\) restriction norms squared on
\(P\in\operatorname{Syl}_2(N)\) are \(27,79,129\).
Indeed \(P/Z(N)\) comprises the \(2\)-elements in
\texttt{L3(4)N2}, columns \(1\)--\(7\), with frequencies
\(1,27,12,12,12\) on \texttt{L3(4)} columns \(1,2,4,5,6\)
by fusion. Lifted absolute values are
\((36,4,0,0,0),(70,2,2,0,0),(90,2,2,0,0)\).
Both normalizers are proper by simplicity.

For \(\PSU_n(q)\) we take \(N=\SU_n(q),\ n\ge3,\ (n,q)\notin\{(3,2),(4,2),(6,2)\}\).
By \ref{u419:assembly}{\rm (ii)} only parents
\(\rho\) on \(\GU_n(q)\) with staircase labels on odd
\((-q)\)-cycles remain. Use \ref{u414:main} for distinct
roots, \ref{u417:gggr}{\rm (i)} for one root after twisting,
and \ref{u45:main} otherwise except at \(n=4\) and \((5,2)\).
Thus twist the unique triple labelled \((2,1)\) to \(1\).
Then \(b=1,\ \rho|_N=\chi\).

At \((5,2)\) the remaining cube roots give rational
graph-stable \(\chi\) by \cite[\S\S2--3]{SchaefferFryVinroot}.
Since \(Z(N)=1,\ \Aut(N)_\chi/N=C_2\), extend and apply
\ref{rev:cyclic-coset-two}{\rm (ii)} with conductor one.
At \(n=4\) write \(t\ne1\) for the singleton.
Use \ref{cla:unequal-staircases}{\rm (i)} at \(t=-1\).
Else put \(x^2=t\). For \(A_3=D_3\) with form
\(z_{12}z_{34}-z_{13}z_{24}+z_{14}z_{23}\),
\(x^{-1}\bigwedge^2\operatorname{diag}(1,1,1,t)\)
represents the projective label, giving one signed orbit
\(x,x^{-1}\) with unitary label \((2,1)\),
\(x^{q+1}=\pm1\) and \(x^2\ne\pm1\).
Apply \ref{u4315:main} in dimension six.

This gives \(\ESS\) on full stabilizers and by restriction,
covering \(T\) outside \((4,2),(4,3),(6,2)\)
\cite[Table~24.3]{MalleTesterman}.
Transport \ref{rev:sp-all-odd} via
\(\PSU_4(2)\cong\PSp_4(3)\) lifted to covers
\cite[p.~26]{ConwayEtAl1985}, \cite[Cor.~5.1.4(a)]{GorensteinLyonsSolomon1998}.
Use \ref{rev:twisted-cover} for \(\PSU_6(2)\).

At \((4,3)\), \(Z(T)=C_4\times C_3^2\) and
\(T/C_3^2=\SU_4(3)\). Otherwise argue as for \(\PSL_3(4)\)
above, using
\cite[proof of Prop.~5.18, Tables~5.8--5.9]{rev:Zhang}.
Again \(\pi(T)=\{2,3,5,7\}\). Nontrivial outer stabilizers
are \(C_2\) with \(28,18,22,12\) invariant faithful rows
on \(3_1.S,3_2.S,6_1.S,6_2.S\) up to transport.
Table~5.9 supplies the pairs on \(Z(N)\langle h\rangle\)
for \ref{rev:cyclic-coset-two}{\rm (iii)}.
\end{proof}

\section{Symplectic and odd orthogonal groups}\label{sec:symplectic-orthogonal}
We first treat the symplectic groups. The argument with parabolic subgroups will apply to both families. In characteristic two the isomorphism
\(B_n(q)\cong C_n(q)\) identifies the universal covers and their automorphism actions.

\subsection{Symplectic groups}
\begin{theorem}
\label{thm:symplectic-local}\label{thm:even-symplectic-local}\label{u434:c1:whole}
\label{rev:sp-all-odd}
Each nonabelian simple \(S=\PSp_{2n}(q),\ n\ge2\), satisfies
\(\ESS\) over \(\Aut(T)_\theta\). For odd \(q\) and a field
automorphism \(F\) fixing \(\theta\), one may use
\(T\rtimes\langle F\rangle\) over \(\Inn(T)\langle F\rangle\).
\end{theorem}

We begin with the unipotent characters in rank two.
For \(q=2^f,\ f\ge2\), realize \(S=\Sp_4(q)\) as
\(\mathbf G^F\) with \(\mathbf G\) split adjoint of type
\(\mathsf B_2\), \(\mathbf G^*\) simply connected of type
\(\mathsf C_2\), \(\varphi=F_2,\ F=\varphi^f\).
The covering isogeny is bijective on geometric points in characteristic two
\cite[Prop.~9.15 and Table~9.2]{MalleTesterman}, \cite[Prop.~1.4.13]{GeckMalle}.
By \cite[pp.~132--133]{rev:Zhang}, \cite[Thms.~28 and~30]{SteinbergLectures},
\(\tau\) sends long and short simple elements \(x_\alpha(t),x_\beta(t)\)
to \(x_\beta(t),x_\alpha(t^2)\), likewise on negatives.
Thus \(\tau^2=\varphi,\ \Aut(S)=S\rtimes\langle\tau\rangle\)
with outer order \(2f\).
\begin{proposition}
\label{cla:even-c2-unipotent}
Each unipotent \(\chi\) has \(\ESS\) over \(\Aut(S)_\chi\).
\end{proposition}
\begin{proof}
By \cite[Prop.~6.25]{rev:Zhang} all six labels are rational.
Trivial and Steinberg extend rationally over \(\tau\), the two of degree
\(q(q^2+1)/2\) exchanged by \(\tau\) over \(\varphi\).
Use \ref{rev:mult} since \(1_B\) occurs once on the standard Borel \(B\).

For degrees \(q(q+\epsilon)^2/2,\ \epsilon=\pm1\), the extensions there
return by \(\sigma(a)/a\) at \(\tau\) over \(\Q(i)\), with \(a=a_v=\zeta_8^{f+1}\)
or \(a_c\) respectively, \(a_c=a_v\) for odd \(f\), \(a_v\zeta_{4f}\) otherwise.

For short and long simples \(a,b\) put \(X_c=x_c(\F_q)\).
On \(Z=X_{a+b}X_{2a+b}\) central in the radical \(U\)
take \(\lambda(u,v)=(-1)^{\operatorname{Tr}_{q/2}(u+v)}\).
These roots form a lattice basis, giving torus transitivity on pairs of nonzero
coordinates and their duals. On punctured axes and off them the values are
\(\epsilon q(q+\epsilon)/2,\ q/2\), respectively
\cite[Tables IV-1 and IV-2, rows \(A_{31},A_{32}\),
columns \(\theta_2,\theta_5\), pp.~92--93]{rev:Enomoto}.
Use \(A_{31}\) also for \(A_2\) since \(\tau\) exchanges axes,
correcting \(\theta_2\). Thus
\([\chi|_Z,\lambda]=(q(q+\epsilon)^2/2-\epsilon q(q+\epsilon)+q/2)/q^2=q/2\).

The commutator \([x_a(x),x_b(y)]\) has coordinates \((xy,x^2y)\)
\cite[p.~76, (1.1)$'$]{rev:Enomoto}.
Under \(\lambda\) the radical in \(U/Z\) is \(\F_2^2\)
since \(x+x^2=y+\sqrt y=0\).
Irreducibles above \(\lambda\) act by signs on \(\langle Z,x_a(1),x_b(1)\rangle\),
vanish elsewhere by conjugation to negatives and have degree \(q/2\)
by orthogonality. Hence one rational \(\eta\) occurs once.
The torus action and exchange of the axes make the \(S\)-class
of \((U,\eta)\) stable under \(\tau\). Since
\(N_S(U,\eta)\le N_S(U)=B<S\), use Lemma~\ref{rev:mult}.
\end{proof}

Let \(N\le J\) come from a regular embedding on fixed points,
\(\chi\in\Irr(N)\) below \(\rho\in\Irr(J)\) of rational parameter
\(\widetilde s\mapsto s\) and unipotent label \(\lambda\)
on the connected centralizer, identified up to central isogeny
with \(\mathbf C^\circ,\ \mathbf C=C(s)\).
Let \(\Inn(N)\le A\le\Aut(N)_\chi\) act through \(J\),
field and diagram maps.

\begin{lemma}
\label{u4156:packet}
Use an \(F\)-split noncentral cocharacter \(\nu\) in \(\mathbf C^\circ\),
a unipotent label \(\mu\) of \(C_{\mathbf C^\circ}(\nu)\)
and multiplicity-free restriction from \(J\) and the corresponding Levi.
\begin{itemize}
\item[(i)] Harish--Chandra induction of \(\mu\) meets the \(\mathbf C^F\)-orbit
of \(\lambda\) only at \(\lambda\), once, compatibly with Jordan decomposition.
\item[(ii)] \(C_{\mathbf C}(\nu)^F_\mu\) and \(\mathbf C^F_\lambda\)
have equal component images.
\item[(iii)] Up to twist, upper \(A\)-returns restore \(\nu,\mu\)
after connected correction and lower coefficient returns restore \(\lambda\).
\end{itemize}
Then \(\chi\) has \(\ESS\) over \(A\) by parabolic multiplicity one,
with field equality if upper coefficient returns restore \(\nu,\mu\).
\end{lemma}
\begin{proof}
Transfer \(\nu\) by an invariant positive rational form, clearing denominators
and preserving chambers and normalized actions.
Inflate \((\widetilde s,\mu)\) to \(\widehat P=\widehat L U\)
above \(P=LU,\ J/N=\widehat L/L\) by Lang.

Commutators with \(\widetilde s\) identify rational components with series-preserving twists
\cite[2.6.14--2.6.22]{GeckMalle} by connectedness of \(C(\widetilde s)\)
and the dual torus kernel. Levi components inject with identical twists
by connectedness of \(C_{\mathbf C^\circ}(\nu)\).
Thus {\rm (ii)} identifies self-twist groups of order \(h\), both restriction lengths
by Clifford. Precisely these \(h\) twists contribute once by {\rm (i)}.
Use \ref{u4296:transfer}{\rm (i)}.

\phantomsection\label{rev:common-returns}
Indeed set returns compare parents up to twists, i.e. central
multiplication. Coefficient maps power parameters and transport
labels by \cite[Thms.~4.1, 5.1]{SrinivasanVinroot2020},
fields and diagrams respect Jordan decomposition also in standard
Levis \cite[Thm.~6.2]{SFTV2025}. Thus {\rm (iii)} gives the field assertion
and restores the parabolic face under \(A\). Align the pair of
parabolic and Levi in \(N\). Dual corrections now differ inside
the Levi, returning the column set, also for diagonal actions by
\(J=N\widehat L\). The fixed row fixes its column.
Use \ref{rev:mult} since \(N_N(P)=P<N\).
\end{proof}

In the dual orthogonal spaces below let \(\phi(x)=ex^q\)
with \(e=\pm1\). A nonscalar packet consists of inverse
\(\phi\)-orbits \(O,O^{-1}\) outside \(\{\pm1\}\).
Its factor of multiplicity \(m\), with partition
\(\lambda\vdash m\), is linear \(\GL_m(q^d)\), \(d=|O|\),
for distinct orbits, and unitary \(\mathrm{GU}_m(q^d)\),
\(2d=|O|\), otherwise.

For odd \(q\) take \(\Spin_{2n+1}\le\operatorname{GSpin}_{2n+1}\),
\(n\ge3\), or \(\Sp_{2n}\le\GSp_{2n}\), \(n\ge2\).
In type \(D_n^\epsilon,\ n\ge4\), take \ref{cla:d-regular-lattice}
for odd \(q\), and \(N=J\) adjoint for even \(q\) using the
isogenies of \ref{red:even-d-centralizer}.
In \(D_4\) let \(A\) fix the vector node.
For \(C,D\) write \(t\) for the orthogonal representative of
\(s\), with \(F^*(t)=et,\ e=\pm1\) (\(e=1\) in \(C\)).
Write \(V_\pm=\ker(t\mp I)\), in \(C\) of dimensions
\(2u+1,2v\), with labels \(\alpha,\Lambda\).
In \(B\) take \(t=\widetilde s\in\GSp_{2n}(q)\) with multiplier
\(c\). Scalar roots are \(\pm1\) in \(C,D\), and \(a^2=c\)
in \(B\). Up to central isogeny their spaces give the orthogonal
or symplectic factors of \(C(\widetilde s)\). Orthogonal
dimensions have the indicated parities by determinant.
The other factors have type \(A\).

\begin{proposition}
\label{u461:main}\label{rev:domino-all}\label{u4287:cut}
\label{u4287:all}\label{u4300:component}
\label{u4290:factor}\label{u4121:pure}
In \(B,C\) outer stabilizers factor into diagonal and field stabilizers.
The following give \ref{u4156:packet}, assuming a nonscalar root in odd characteristic in \(D\).
\begin{itemize}
\item[(i)] In \(C,D\) some nonscalar partition is not a staircase.
\item[(ii)] In \(C,D\) some scalar factor is noncuspidal.
\item[(iii)] In \(B\) scalar spaces occur, all of dimension two.
\end{itemize}
\end{proposition}

\begin{proof}
In \(B,C\) use \cite[Thm.~3.10]{CabanesSpath2019},
\cite[\S12.5 and Thm.~16.2]{Taylor2018}, respectively,
since \(\Out(N)=C_2\times\langle F_p\rangle\) is abelian.
For split restriction the diagonal exchanges constituents.
Restrictions are multiplicity-free by cyclicity or
\cite[Thm.~3.6 and following paragraph]{SFTV2025}.
Give \(\nu\) weights \(1,-1\) on opposite singular spaces \(X,X'\)
below with Frobenius translates, zero elsewhere, scaling as needed.
Retain unmarked labels and take trivial unipotent labels on removed linear factors.

\begin{itemize}
\item[(i)] Mark all packets of the chosen type and partition.
\phantomsection\label{rev:domino-core}
Remove a common rim domino since \(2\)-cores are staircases.
In dual linear bases use \(\langle e_1,f_2\rangle,\langle f_1,e_2\rangle\),
swapping indices under reversal. The Pieri steps on \(1,m-2,1\)
have unique order \cite[Ch.~I, (5.17)]{MacdonaldSymmetric}.
A unitary hyperbolic pair gives coefficient one on
\(\GL_1(q^{2d})\times\mathrm{GU}_{m-2}(q^d)\)
by \cite[Lem.~4.10]{u4313:dvv}.

\item[(ii)] For noncuspidal \(\alpha\) use opposite lines
in \(V_+\) and any corner by relative \(B_r\downarrow B_{r-1}\)
branching above cuspidal support. Otherwise mark all even
orthogonal factors of the chosen rank \(a\ge2\), type and
unordered symbol, working over \(\F_{q^2}\) on \(V_+\)
and adjoining the \(F^*\)-image for \(e=-1\).
For nondegenerate symbols take opposite lines and the same
\(1\)-hook leaving a nondegenerate symbol with coefficient one
\cite[Lem.~7.21(i)]{rev:Zhang}. For degenerate signs take opposite
planes. At \(a\ge4\) a common corner with trivial \(\GL_2\)-label
gives an equivariant permutation matrix on signs
\cite[Lem.~7.23]{rev:Zhang}, by positive Hecke parameters
on \(\mathfrak S_2\times W(D_{a-2})\).
At \(a=2\) the signs take values \((1,-1),(-1,1)\)
on simple reflections. Choose the plane family retaining
the reflection of value one, equivariantly under diagram maps.

\item[(iii)] Take opposite lines at every occurrence of the first
present scalar label in \(1,\mathrm{St}\). Borel induction gives
their sum on \(\Sp_2(q^2)\) for nonsquare \(c\), otherwise
on each marked \(\Sp_2(q)\). The removed roots give respectively
a cuspidal \(\GL_2(q)\) label or a linear label or principal
series at \(a,-a\).
\end{itemize}
Use \ref{rev:d-hc} and the ensuing comparison in \(D\),
with single-label support, lines or uniform signs for exchanged
spaces. In \(C\) Frobenius fixes both scalar spaces so use
\cite[Thms.~4.7.2 and~4.7.5]{GeckMalle},
\cite[proof of Lem.~7.19(ii)]{rev:Zhang}. In {\rm (iii)} all labels are uniform.
Components send \(t\) to \(\pm t\) in \(B,D\) by multiplier or
projection. In \(C\) a second component occurs precisely for \(v>0\),
represented by simultaneous reflections acting by graph on \(V_-\),
inner on \(V_+\), trivially elsewhere. Thus restriction splits
exactly at \(v>0\) with nondegenerate negative label, including the torus.

Moving marks changes unmarked data, forcing zero. Only signs
can change within marked labels, detected by permutation or plane
family. Upper returns preserve marks and restore the ordered pair
by Witt extension and basis change, correcting determinant by
residual reflection (symmetry at two). Maximal planes of fixed
family already require proper isometry. Lang applies to the connected
pair stabilizer in \(\mathbf C^\circ\).
Conversely the spectrum on \(X\) records all marks up to twist
and inversion. Restore their labels, including vanished factors,
inverting the sign permutation or reading the family. Untouched signs
undergo identical determinant corrections above and below.
This also works for coefficient returns since coprime powers
commute with inversion and root Frobenius. Thus \ref{u4156:packet} applies.
\end{proof}

We turn to symplectic groups in odd characteristic.

\begin{proposition}
\label{u4292:positive}\label{u4288:weil}\label{rev:c-residual}
\label{u434:assembly}\label{u4336:main}
For \(N=\Sp_{2n}(q),\ n\ge2,\ q\) odd, every
\(\chi\in\mathcal E(N,s)\) satisfies \(\ESS\) over its full stabilizer.
\end{proposition}
\begin{proof}
\hypertarget{gm-regular-line}{}For distinct inverse orbits use \ref{rev:bc-split} with weights \(1,-1\),
zero elsewhere. A multiple lifts to general spin commuting with centralizer
and twist conjugators by multiplier (commutators square to one) and connectedness.
By \ref{u461:main} retain cuspidal scalar symbols in dimensions \(2u+1,2v\)
and staircases of size \(M_i\) on \(\GU_{M_i}(q^{h_i})\).
Then \(u=j(j+1)\), restriction splits exactly at \(v>0\) by nondegeneracy.
Use field generator \(F=F_{q_0}\) of order \(r\).

Retain \(a_i=1\) copy per nonscalar orbit, two at \(v=0\) for even \(M_i\).
As in \ref{u4279:selfrec} this gives a torus \(T_*\) with \(F\)-fixed label
of order \(L\), the nonscalar exponent. Each \(q_0\)-cycle of length \(2H\)
gives \(g=(r,2H)\mid H\) negative blocks by inversion.
Put \(w=u+v+\sum h_i(M_i-a_i)\).
If \(w=0\), then \(v=u=0,\ M_i=1\), so \(\chi=\pm R_T^N(\theta)\)
in \ref{u4279:selfrec}. By \ref{rev:sp-torus} and \ref{rev:regular-fibre-shintani}
the nonzero \(\theta\)-space has nonnegative field traces, giving a fixed vector.
The diagonal involution commutes there by multiplier square classes.
Choose an eigenline, twisting below by sign if needed.

\hypertarget{gm-oscillator}{}For \(w>0\) take the remaining planes over \(\F_{q_0}\).
On first-plane transvections \(Z=z(\F_q)\) some
\(\eta_a(z(t))=\zeta_p^{\operatorname{Tr}_{q/p}(at)},\ a\ne0\),
occurs by generation, hence its square class by scaling, all \(a\ne0\)
at \(v=0\) by similitudes.

For the Heisenberg radical with center \(Z\), Stone--von Neumann gives
\(\chi_{\eta_a}=\mathcal W_a\otimes T_a\) on the perpendicular symplectic group.
The oscillator factors on orthogonal sums, giving both signs at plane inversion
by reflection on functions and regular minus quadratic on negative cycles
\cite[\S\S1.3, 1.5 and~2.3--2.4]{u4288:GH}.

Fix a weight in \(T_a\) for \(T_*\langle d\rangle\), \(d\) a second-plane rotation
(\(1\) if absent). Per retained copy of a \(2H\)-cycle raise labels
of order \(l\) to a common odd unit power modulo \(l\).
Each block excludes at most one power giving quadratic quotient by the fixed weight.
Since \(g\le H<2H=\operatorname{ord}_l(q_0)\le\varphi(l)\),
an invariant weight of order \(L\) occurs with either sign at plane inversion.
Use the \hyperref[rev:bc-average]{coset sum} from the \(\eta_a\)-stabilizer.
\begin{itemize}
\item[(i)] For \(v>0\) use \(N\rtimes\langle F\rangle\).
Take \(a\) of nonzero relative trace, also full period for \(r>2\).
Trace excludes \(q/q_0-1\) nonzero labels, proper subfields then
\(\le\sum_{1\le j\le r/2}q_0^j\le q/6\).

Put \(b=4\) if \(q\equiv1\bmod4\), \(b=(q_0+1)_2\) otherwise.
For \(w>1\) take \(d\) of order \(b\) in a \(q_0\pm1\) torus,
taking an odd power for value \(\zeta_b\) by the \hyperlink{gm-oscillator}{oscillator argument}.

Include \(\eta_a\) and central sign on \(M=Z(N)T_*\langle d\rangle z(\F_{q_0})\),
giving invariant weight of field \(K'=E_{p\operatorname{lcm}(L,o(d))}\supseteq\Q(\chi)\)
by \cite[Thm.~C]{SchaefferFryTaylor2023} and Gauss sums.

At \(w=1\), \(u=0,\ v=M_i=1\) give a regular parent. Up to diagonal conjugacy
fix the absolute-trace Whittaker line pointwise over \(h=F\),
giving \(K'\)-valued \(X\) by uniqueness and weight invariance.
Extend below trivially. Else \(K'=E_{bpm}\) in \ref{rev:bc-extension}
since \((q^{h_i}+1)_2\mid b\). Use {\rm (ii)} there and \ref{rev:bc-phase}
with \(r_0=r_2,\ l=pm,\ h=g_1F\) for \(g_1\) of norm \(d^{r_oj}\)
in the plane torus by Lang. Apply the \hyperlink{gm-oscillator}{oscillator argument} on \(H=M\langle h\rangle\)
at full period. Else \(r=2,\ X(h)^2=Y(h)^2I\) on the stable space,
giving occurrence up to sign with unchanged returns.

\item[(ii)] \hypertarget{gm-symplectic-extension}{}At \(v=0,\ w\ge2\) even, take \(J=\GSp_{2n}(q),D,\theta,\Gamma,R_0,K\)
of \ref{u4279:selfrec} with all copies and multiplier \(\nu\).
Extend \(R_0\) to \(\Gamma\) with return \(\sigma(\varepsilon)/\varepsilon\)
at \(F\) over \(K,\ \varepsilon^r=\omega=\pm1\), the adjoint \(C_u\)
cuspidal eigenvalue. The rational adjoint cusp has even exponent
\cite[Prop.~6.3, Step~1]{rev:Zhang}. Inflate \ref{exc:local-global-extension}
over \(\Q\) with \(\alpha^f=\omega,\ \varepsilon=\alpha^{f/r}\),
all trivial at \(u=0\).

Independent scalings on inverse pairs give the Levi
\(\Sp_{2u}(q)\times\prod_i\GU_{M_i}(q^{h_i})\) dual to \(C(s)\).
The cusp times the staircases with central twist dual to \(s\)
induces \(\pm\chi\) by \cite[Thm.~2.1(3),(4),(7)]{SFTV2025}.
Extend staircases rationally by \ref{u4238:atype}, the fixed order-\(|s|\)
twist trivially. For \(s\ne1\) apply \ref{exc:virtual-determinant}
to \cite[Lem.~4.19(b)]{rev:Zhang} since \(F\) of order \(r\) on \(J\)
fixes series and label, giving rational virtual induction on the fibre
product with coefficient one at \(\chi\) times the conjugate inducing character.
The \hyperref[exc:prescribed-cyclic-extension]{restriction bijection} now gives \(X\).

Take \(a\) generating \(\F_q^\times\) and \(d=-I\) on the
second plane with value \(-1\) by the \hyperlink{gm-oscillator}{oscillator argument}.
In \(J\times_{\F_q^\times}D\) take \((g,t)\) of multiplier
\(\nu\) with \(g\) toral on retained copies,
\(\operatorname{diag}(b,\nu/b)\) on remaining planes
for common \(b\) with \(\nu/b^2\) of two-power order,
allowing an extra sign \(\delta\) on the second.
This group \(B_0\) contains \(C_\Gamma(N)\) and covers
all multipliers by norms. Adjoin \(h=\operatorname{diag}(c,c^{-1})F\)
corrected only on plane two with \(N_{q/q_0}(c)=\omega\).
Then \(H=B_0\langle h\rangle\) supplements \(N\) with
\(M=H\cap N=B_0\cap N<N\) since \(h^r\) has just sign \(\omega\).

Complete \(g\) to \(\hat g\in D\) using \(g_i^{2j+1}/\nu^j\)
on each retained copy for its chosen power \(2j+1\),
filling omitted equal pairs by one retained copy and its
multiplier-dual, scalar slots by \(1,\nu\).
Then \(Y(g,t)=\delta\,\theta(\hat g t^{-1}),\
Y(h)=\varepsilon\) define a linear character by
\(F\)-equivariance and the power relation. Omitted pairs
cancel on \(M\), leaving field \(K\) by order \(L\) on \(T_*\).
Scalar \(g\) is unchanged except on scalar slots carrying trivial
labels, so scalars and returns match.

In \(B_0\), \(a\mapsto a\nu/b^2\) leaves stabilizer
\(T_*\langle d\rangle C_\Gamma(N)\) with \(Y\) occurring by the \hyperlink{gm-oscillator}{oscillator argument}.
A stabilizing field part of order \(j>1\) requires \((q-1)/(q^{1/j}-1)\)
a two-power by primitivity of \(a\). Geometric sums exclude odd primes
in \(j\), and \(\sqrt q+1\) a two-power forces \(j=2,\ r/2\) odd
since odd squares are \(1\bmod8\).
On the first stabilizer's \(Y\)-space the extra operator divided by its
\(Y\)-value squares to one. Choose an eigenline, negating \(Y(h)\)
if needed since \(r/2\) is odd. Apply the \hyperlink{gm-oscillator}{oscillator argument}.\qedhere
\end{itemize}
\end{proof}

\begin{lemma}
\label{rev:sp-torus}
Let \(T\) be a negative-cycle maximal torus, \(\chi=\pm R_T^N(\lambda)\)
irreducible. Then \(\lambda\) occurs on restriction in the following cases.
\begin{itemize}
\item[(i)] \(N=\Sp_{2n}(q),\,n\ge2\), excluding \((n,q)=(2,4)\)
and \(q=2,\ n<8\). For \(n=2,\ q\ge5\) allow arbitrary cycles.
\item[(ii)] \(N=\GSpin_{2n+1}(q),\,q\) odd, \(n\ge3\),
\((n,q)\ne(3,3)\). At \((4,3)\) assume at most two negative
cycles of length one.
\end{itemize}
\end{lemma}
\begin{proof}
For \(t\in T\setminus Z(N)\) the centralizer \(\mathbf H\)
is connected since the derived group is simply connected.
By \cite[Thm.~7.1, Cor.~7.2, Prop.~7.4]{DeligneLusztig1976}
and geometric Weyl orbits
\(E_t=|\chi(t)|/\chi(1)\le |t^N\cap T||H|_{p'}/|N|_{p'}
\le |W_N||H|_{p'}/(|W_H||N|_{p'})\).
It suffices that \(E=\sum_t E_t/|Z(N)|<1\).
At \((2,3)\) two negative lines lack distinct labels up to inversion.
On \(C_{10}\) eight nonscalars are regular, giving \(E\le8^2\cdot10/(2\cdot640)\).

In {\rm (ii)} cancel \(q-1\) via \(\SO_{2n+1}\), covering the connected centralizer
by Lang as lift commutators lie in the spin kernel.
For \(t_0=|T|\le(q+1)^n,\ c=(q^2-1)/(q^2-2),\ k=1+1/q\),
summing \(q^{-2j}\) gives \(|N|_{p'}>q^{n(n+1)}/c\).

In \(|H|_{p'}/(q^n|W_H|)\) scalar rank \(j\) costs
\(B(j)=q^{j^2}/(2^jj!)\), with extra \(2kq^{-j}\) at \(-1\)
in {\rm (ii)} by even orthogonal orders.
Per inverse pair of multiplicity \(j\) use \(kq^{\binom j2}/j!\le kB(j-1)\)
by \hyperref[u414:torus]{the product bound} on linear or unitary factors
over extensions and \(2^{j-1}\le j q^{\binom{j-1}2}\).
Increasing ratios give \(B(1)B(n-1)\) for two scalar factors,
\(k B(n-1)\) in {\rm (ii)} by \(2k/q\). Full negative rank in {\rm (ii)}
costs \(2kcq^{-n}\) in \(E\). With nonscalar pairs keep one \(k\)
and merge the rest into \(B(n-1)\) since \(B(1)\ge k\) at \(q\ge3\).
At two use \(B(j+1)/B(j)\ge2\) for \(j\ge1,\ k^{n-1}\le B(n-1)\).

Put \(M=cnq^{2-2n}\).
Thus \(E\le Mt_0/2\) in {\rm (i)} at odd \(q\),
\(E\le2k(Mt_0/q+cq^{-n})\) otherwise,
omitting \(cq^{-n}\) in {\rm (i)}.
At odd \(q\ge5,\ n=2\) use \(M(1+kt_0/q)\)
since at most two noncentral involutions occur.
All bounds decrease for \(n,q\ge3\).
Check \((2,5),(2,8),(3,4),(3,5),(5,3)\)
and \((3,3),(4,3)\) with \(t_0\le40,160\)
respectively by the singleton limits
(at most one in {\rm (i)} by regularity).
At two the same limit gives \(t_0\le3\cdot5^{(n-1)/2}\),
hence \(E\le27n5^{(n-1)/2}/4^n<1\) from eight.
\end{proof}

At even \(q=q_0^r\) take nonscalar \(q_0\)-orbits
of lengths \(2H_i\), multiplicities \(d_i\), exponent \(m\),
each \(q\)-orbit inversion-stable. Write \(\beta_*\)
for the \(F_0=F_{q_0}\)-fixed product of unitary unipotents
with corresponding determinant twists.

\begin{lemma}
\label{u493:odd}\label{u490:reserve}
{\rm (i)} \(\beta_*\) extends across \(F_0\) over its field \(E_m\), its unipotent part rationally.
{\rm (ii)} First Hermitian lines carry an invariant torus label of order \(m\).
For staircases with some \(d_i>1\) two hyperbolic planes remain over \(\F_{q_0}\).
\end{lemma}
\begin{proof}
Inversion gives \(c=(2H_i,r)\mid H_i\).
\phantomsection\label{rev:tensor-cycle}
Cycle the \(c\) factors with \(F_0^c\) at the last, of odd order dividing \(r/c\).
Apply \ref{u439:real}{\rm (iv)} for rational traces, multiplying along cycles.
Extend determinant twists trivially. Changing one moves its series, giving \(E_m\).
Use trace norms from \(\F_{q_0^{2H_i}}\) or their polar forms,
lifting first circle labels by torus norm as in \ref{u429:integral}.
Unused rank \(\sum H_i(d_i-1)\ge2\) suffices in {\rm (ii)} since equality
leaves two negative planes of split sum (\(H_i=1,\ d_i=3\)).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:symplectic-local}]
For odd \(q\), \(T=\Sp_{2n}(q)\) by \cite[Table~24.3]{MalleTesterman}.
Apply \ref{rev:c-residual}, using \ref{ext:lem:overgroup} on a cyclic
extension for the last assertion. For \(2.\Sp_6(2)\) use \ref{rev:six-primes}
since \(\Out(T)=1,\ |T|=2^{10}3^4\cdot5\cdot7\).

Now \(T=\Sp_{2n}(q),\ q=2^f\). Use the trivial pair for \(1_T\),
\ref{cla:even-c2-unipotent} for rank-two unipotents.
In adjoint \(B_n\) \cite[proofs of Props.~6.23--6.24]{rev:Zhang}
take \(A=\Aut(T)_\theta=T\rtimes J,\ J=\langle F_0\rangle\)
of order \(r\) modulo \(T\), \(F_0=F_{q_0},\ q_0=q^{1/r}\)
or \(F_0=\tau^{2f/r}\) at \(n=2\).
For symplectic \(s\) set \(m=o(s),\ K_0=E_m\).
Then \(\theta=\pm R_L^T(\beta)\) for \(F_0\)-stable data dual to
the connected centralizer and label. At \(n\ge3\) remove distinct inverse
orbits by \ref{rev:bc-split} with weights \(1,-1\), zero elsewhere.

For toral \(L\), \(o(\beta)=m\) and \(\Q(\theta)\subseteq K_0\).
Normalize \(X\) on the unique absolute-trace Whittaker line
\cite[Thm.~10.7]{DeligneLusztig1976}. Its weight is rational,
even \(\tau\)-fixed in rank two by trace of squares,
so \(X\) is \(K_0\)-valued. At \(q=2,\ n\le7\) or
\((n,q)=(2,4)\) apply \ref{rev:cyclic-coset} since
\(r=1,\ m\le3^7\) or \(r\mid4,\ m\le25\) odd, respectively.
Else \ref{rev:sp-torus}, \ref{u429:integral} give a field-fixed
line above \(\beta\) as in the \hyperlink{gm-regular-line}{regular case} of \ref{rev:c-residual}.
Take it \(J\)-stable by index at most two, extending by a sign.

Otherwise \(F_0\) is ordinary since odd powers of \(\tau\) exchange root lengths.
For \(n\ge3\) write \(L=\Sp_{2a}(q)\times\prod_i\GU_{d_i}(q^{h_i})\)
for multiplicity \(2a\) at \(1\), lengths \(2h_i\) and multiplicities \(d_i\) elsewhere.
Then \(\beta=\theta_0\otimes\beta_*\) with unipotent \(\theta_0\).
By \ref{u493:odd} extend \(\beta_*\) over \(K_0\), retaining torus \(C\)
with invariant label \(\lambda\) of order \(m\) and unused rank \(\ge\max(1,a)\)
over \(\F_{q_0}\). At \(n=2\) exchange lengths if needed for
\(L=\Sp_2(q)\times C,\ |C|=q\pm1\) on perpendicular planes
by the \(2\)-group isogeny kernel. Take \(a=1,\ \beta_*=\lambda\).
Thus \(\Q(\theta)\subseteq K_0\) by rationality and induction.
At \(q=2,\ m\mid3\) use \ref{rev:six-primes}.

Over \(K=K_0\) for \(a\le1\), \(K_0(i)\) otherwise, extend
\(\theta_0\) with return \(\sigma(\xi)/\xi\) at \(F_0,\ \xi^r=\pm1\).
Use \(\xi=1\) at \(q=2\) or \(a\le1\) by the projective line,
else the \(f/r\)-th power of \(1,\zeta_{2f}\) at \(a\ge3\)
by \cite[Prop.~6.23, Step~3]{rev:Zhang}, the \(2f/r\)-th power
of \(1,a_v,a_c\) at \(a=2\) by \ref{cla:even-c2-unipotent}.
Transfer from \(\beta\) by \ref{exc:virtual-determinant}
as in the \hyperlink{gm-symplectic-extension}{extension argument} of \ref{rev:c-residual} using \cite[Lem.~4.19(b), Props.~6.23--6.24]{rev:Zhang}.

For an unused pair \(e,f_1\) over \(\F_{q_0}\) with
perpendicular \((W,B_0)\), write the radical at \(e\) as
\(v(x,d):f_1\mapsto f_1+x+de,\ w\mapsto w+B_0(w,x)e\)
for \(x,w\in W,\ d\in\F_q\).
Parameters add with extra \(B_0(x,x')\) in the last coordinate.
By simplicity some weight detects \(v(0,\F_q)\), thus has form
\(\psi(v(x,d))=(-1)^{\operatorname{Tr}_{q/2}(c(d+Q(x)))}\)
for \(c\ne0\) and quadratic refinement \(Q\), since squared
linear forms give all twists by trace duality.
Scaling \(e\) varies \(c\) by squares, so take a normal basis
generator over \(\F_2\) of trace one.
Under \(\Sp(W)\) all refinements of one type occur.
On the torus space \(E\) modify trace norms \(Q_E\) (coordinate product on a split plane)
by \(B_0(w_E,-)^2\), taking all components nonzero, both coordinates on split planes.
Then \(C_{w_E}=1\) and the Arf change is \(\operatorname{Tr}_{q/2}Q_E(w_E)\)
by symplectic expansion. Both traces occur by norm and trace surjectivity on a block
over \(q^h>2\), available for \(E\ne0\) since \(m\nmid3\) at two.
For \(a\ge2\) reserve another unused hyperbolic pair \(e',f'\) over \(\F_{q_0}\),
with \(Q(e')=0\). At \(E=0\) fit the type on a further pair since \(n\ge3\).

For \(a\le1\) extend \(\lambda\) trivially to \(H=C\rtimes J\).
Otherwise take \(s':f'\mapsto f'+e'\) fixing \(e'^\perp\) pointwise.
Set \(u=v(f',0)s',\ z=u^2=v(e',1),\ h=v(te',t)F_0,\ H=C\langle u,h\rangle\).
Choose \(\operatorname{Tr}_{q/q_0}(t)=d\in\{0,1\},\ (-1)^d=\xi^r\).
The product law gives \([h,u]=1,\ h^r=z^d\).
Thus \(H\cap T=C\times\langle u\rangle\) and \(Y|_C=\lambda,\ Y(u)=i,\ Y(h)=\xi\)
define a linear character.

In both cases \(c,w_E\) exclude field and torus components
from the stabilizer of \(\psi\). When present \(u\)
changes its value at \(v(f',0)\) since
\(Q(f'+e')-Q(f')=1\), while \(\psi(z)=-1\).
Hence the weight line induces from \(1\) or \(\langle z\rangle\),
giving occurrence. Now \(TH=A,\ C_A(T)=1\) and the proper
abelian intersection gives field \(K\) with matching returns.
\end{proof}

\subsection{Odd orthogonal groups}\label{sec:oddorthogonal}\label{subsec:oddorthogonal:universal-covers}\label{subsec:oddorthogonal:ordinary}
\begin{theorem}
\label{thm:odd-orthogonal-local}
For odd \(q,\ n\ge3\), the simple group \(S\) of type \(B_n(q)\)
satisfies \(\OSSS\).
\end{theorem}

We first describe the action of a line stabilizer on its unipotent radical.

\begin{lemma}
\label{rev:b-line}
Let \(N\) be a central quotient of \(\Spin(V)\) in dimension
\(d\ge6\) over \(\F_q,\ q=p^f\), with \(d\) even at two.
For a hyperbolic pair \(e,f\) put \(V_1=\langle e,f\rangle^\perp\simeq e^\perp/\langle e\rangle\).
\begin{itemize}
\item[(i)] The central map identifies radicals. The radical \(U\)
at \(\langle e\rangle\) is abelian with weights \(V_1\) by polarization
and absolute trace. Each nonprincipal \(\chi\in\Irr(N)\) contains
all nonzero weights of some norm \(c\).

\item[(ii)] For a semisimilarity \(g\) of multiplier \(\mu\) with \(g(e)=ae\),
parameters transform by \((a/\mu)\bar g\), weights by \(a^{-1}\bar g\) on \(V_1\).
\item[(iii)] At odd \(q,\ d\ge7\) fix the pair and a nonsingular axis in \(V_1\)
over \(\F_{q_0}\). Require full axis period, any primitive value at a specified
\(1\ne u\) on this axis over \(\F_{q_0}\), and nonzero entries on all other torus lines.
\item[(iv)] For \(H\) normalizing \(U\), any extension to \(NH\) contains
\(Y\in\Lin(H)\) if a weight stabilizer acts by \(Y\) on its space.
\end{itemize}
\end{lemma}
\begin{proof}
With \((e,f)=1\), \(u_x\) for \(x\in V_1\) fixes \(e\),
sending \(f,v\) to \(f+x-Q(x)e,\ v-(v,x)e\) for \(v\in V_1\).
Thus \(gu_xg^{-1}=u_{(a/\mu)\bar g(x)}\), giving {\rm (ii)} by trace invariance.
Since \(U\) normally generates \(N\), apply Witt extension at a nonzero weight.
For odd \(q\) its perpendicular contains a nondegenerate plane since \(d-4\ge2\).
Norm or split product represents both square classes, so reflections
correct determinant and spinor norm. At two \(d-3>(d-2)/2\)
gives a nonsingular vector for Dickson correction.
Thus the isometry lifts to \(\Spin(V_1)\).

Normalize the axis coordinate \(t\) for value \(\zeta_p^{\operatorname{Tr}_{q/p}(t)}\)
at \(u\), scaling a normal basis generator to prescribe nonzero trace.
After any extra fixed line rotation rank is \(\ge2\).
Per rank-\(a\) block split product or norm gives \(\operatorname{Tr}_{q^a/q}(x)\)
for any \(x\ne0\). Fibres have size \(q^{a-1}\) and two nonzero scalars
have arbitrary sum. Use the \hyperref[rev:bc-average]{coset sum} in {\rm (iv)}.
\end{proof}

We use this action to combine rotations with a field automorphism.

\begin{lemma}
\label{u4111:phase}\label{u4111:criterion}
Take \(N=\Spin(V)\) of either parity, \(q=q_0^r\) odd,
\(A=N\rtimes\langle F_0\rangle,\ o(F_0)=kr,\ k=1,2,\ b=(q_0^2-1)_2\).
The following suffice for \(\ESS\) for nonprincipal \(\chi\in\Irr(N)\) over \(A\).
\begin{itemize}
\item[(i)] Let \(q_0\)-Frobenius \(\Phi_0\) induce \(F_0\) with \(F_0^r=1\)
or, at \(k=2\) in even dimension, a reflection. In the latter case work
perpendicular to its negative line \(L\).
\item[(ii)] Take disjoint negative blocks over \(\F_{q_0}\) with joint rotation
of odd order \(m\) prime to \(p\). Require complementary dimension
\(\ge7\), or \(\ge9\) at \(m=1\) with no blocks.
\item[(iii)] An extension \(X\) of \(\chi\) satisfies
\ref{exc:cyclic-norm-matching} with parameters \((kr,(kr)_2,b,pm)\),
its twists killing \(F_0^r\) at \(k=2\).
\item[(iv)] In odd dimension at \(k=1\) lower both minima by two
for \(E_{(b/2)pm}\)-valued \(X\). At \(m=1\) also allow {\rm (iii)}
with plane order \(4\mid a\mid b/2\), replacing \(b\) by \(a\)
for trivial spin kernel action, \(2a\) otherwise.
\end{itemize}
\end{lemma}
\begin{proof}
Reserve in the complement a hyperbolic pair \(e,f\)
and a perpendicular axis of norm chosen last.
In {\rm (ii)--(iii)} use a primitive \(b\)-th root \(\xi\) on \(E=\F_{q_0^2}\)
and its contragredient on \(E^\vee\).
Correct the nonsquare spinor class \(\xi^{q_0+1}\) by a Sylow \(2\)-generator
on a negative block of rank \(H\) (reserve a negative plane at \(m=1\)).
The spin preimage of a rotation torus is connected by cocharacter parity,
giving index two by Lang. Since \((q_0^H+1)_2\mid b/2\), correction
adds even exponents to \(1,q_0\) modulo \(b\).
Even sum gives a rational spin lift \(d\) of order \(b\).

In {\rm (iv)} replace \(E\oplus E^\vee\) by a plane of rotation order \(a\)
since \(b/2=\max((q_0-1)_2,(q_0+1)_2)\), taking \(a=b/2\)
in the first alternative. Correct as above at \(m>1\).
At \(m=1\) correct if needed by \(-I\) on a plane of nonsquare Gram determinant.
Then odd exponent sum makes \(d^a\) generate the spin kernel.
The vector order is \(a\) throughout {\rm (iv)}.

At \(\langle e\rangle\) take \(u\) of nonzero axis parameter over \(\F_{q_0}\).
On \(M=Z(N)T_o\langle d,u\rangle\), \(T_o\) the odd lift of the given rotations,
extend the central character to \(\lambda\) by primitive values of orders
\(m,p\) on \(T_o,u\), and \(\zeta_b\) on \(d\).
In {\rm (iv)} replace \(b\) by \(B=a,2a\) according as \(d^a\) acts trivially or not.
This works by fixed \(e\), coprimality and vector order on the chosen space.
Thus \(F_0\) fixes \(\lambda\) and \(\Q(\lambda)=E_{bpm}\).
In the first alternative of {\rm (iv)}, \(X\) is already valued there.

For \(j\) of \ref{exc:cyclic-norm-matching}{\rm (i)},
\(k\mid j\) by {\rm (iii)} since \(\zeta_{(kr)_2}^{jr}=1\) at \(k=2\).
In the connected spin torus on the chosen space and correction block
use Lang to take \(g\) fixed by \(\Phi_0^r\) of \(\Phi_0\)-norm \(d^{r_{2'}j/k}\).
Reflection fixes this torus pointwise, so \(g\in N\).
Thus \(h=gF_0\) fixes \(\lambda\), \(h^r=d^{r_{2'}j/k}F_0^r,\ h^{kr}=d^{r_{2'}j}\).
Part~{\rm (ii)} there gives matching \(Y\) on \(H=\langle M,h\rangle,\ H\cap N=M<N\).

By \ref{rev:b-line} take a weight giving \(\zeta_p\) on \(u\)
with axis period \(r\) excluding field powers, nonzero \(L\)-entry
excluding reflection if present and rotation entries detecting \(d,T_o\)
modulo center. This leaves \(Z(N)\langle u\rangle\) acting by \(Y\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:odd-orthogonal-local}]
\hypertarget{gm-scalar-ranks}{}Use \ref{fin:b3-three}{\rm (ii)} for \(6.\Omega_7(3)\).
Otherwise \(T=N=\Spin_{2n+1}(q),\ q=p^f\).
It suffices to give \(\ESS\) over the full stabilizer,
restricting the trivial intertwiner line to each nilpotent outer subgroup.
Use Borel conjugacy for \(1_N\) and \ref{u461:main}{\rm (iii)}
when scalar spaces occur, all of dimension two.

Take \(\rho\) above \(\chi=\theta\) on \(\operatorname{GSpin}_{2n+1}(q)\),
with dual multiplier \(c\). For distinct \(O,O^*=cO^{-1}\), excluding \(O^*=-O\)
at split restriction, use weights \(1,-1\), zero elsewhere, repeating on
\(-O,-O^*\) in the split case. Indeed only negation can stabilize by multiplier comparison,
and then restriction splits by Clifford. Thus the noncentral split cocharacter
centralizes the dual centralizer and is fixed by twist transporters.
Use \ref{rev:bc-split}.

\begin{itemize}
\item[(i)] If \(\rho|_N=\chi\), all remaining orbits have \(O=O^*\).
Use \ref{u4279:selfrec} with \(\widetilde T,\lambda,X_0,F_0\)
for \(D,\theta,X,F\), writing \(D=C_\Gamma(N)\).
Without scalar or repeated roots \(\rho=\pm R_{\widetilde T}^J(\mu)\).
At \((4,3)\) at most two pairs \(x,c/x\) satisfy \(x^{q+1}=c\).
Thus \ref{rev:sp-torus}{\rm (ii)}, \ref{rev:regular-fibre-shintani}
give a field-fixed line above \(\mu\) as in the \hyperlink{gm-regular-line}{regular case} of \ref{rev:c-residual},
enhancing \ref{u4115:descent}{\rm (ii)}.

Otherwise retain nonempty \(P,I\)-stable coordinates with perpendicular \(W\)
of dimension \(2w+1\). The preimage \(D_0\le\widetilde T\)
of their rotations covers \(C\) by Lang, the algebraic multiplier kernel
there being connected by cocharacter parity.
Extending even-sum cocharacters by zeros restricts \(\widehat s/\sqrt c\)
to retained entries modulo sign.
Set \(\beta(a,t)=\lambda(at^{-1})\) on \(B_0=D_0\times_C\widetilde T\),
matching \(R_0\) on \(D\).

For odd \(r\) or no scalar roots retain one copy per nonscalar root and
one pair per scalar root. Then \(w\ge1\) and scalar powers are unchanged,
so \ref{u4115:descent}{\rm (ii)} on \(H=B_0\rtimes\langle F_0\rangle\)
retains normal field \(K\).
Otherwise \(2\mid r\), \(c\) is square and some scalar space has dimension
at least four. Retain one copy per nonscalar root or, if none, one scalar pair.
In the latter case \(P\) fixes the pair since negation preserving labels gives a self-twist.
Thus \(w\ge2\). Normalized nonscalar orders divide \(q^h+1\) of two-part two,
so \(K=E_m=\Q(\beta|_{N\cap D_0})\) for \(m=o(s)_{2'}\).

In this last construction use \ref{u4111:phase}{\rm (iv)} with \(a=(q_0^2-1)_2/2\),
replacing \(N,\chi,Z(N)T_o,\lambda|_{Z(N)T_o},Z(N)\) there
by \(X_0,R_0,B_0,\beta,D\).
Indeed \ref{rev:bc-extension}{\rm (ii)} with \(b=a\) and the
\hyperref[exc:prescribed-cyclic-extension]{restriction bijection}
extend \(R_0\) with the required fields.
Correct the plane rotation on one retained block, negative by \(P^{rh}=I\)
or a split scalar plane. Its Sylow \(2\)-order divides \(a\),
so \(d^a\) lies in the spin kernel, killed since \(c\) is square.
Thus \(d\) has order \(a\) modulo \(B_0\), giving the same joint norm
and matching returns with \(h=(g,1)F_0\), normal field \(E_{apm}\).

In both constructions apply \ref{rev:b-line}{\rm (iii),(iv)} in \(W\).
The axis excludes field powers and nonzero entries detect rotations,
leaving \(D,D\langle u\rangle\) respectively. Thus occurrence holds.
Multiplier surjectivity gives \(NH=\Gamma\) with \(N\cap H<N\) abelian.

\item[(ii)] If the restriction splits, take a field generator \(F_0=F_{q_0},\ q=q_0^r\)
by \ref{u4121:pure}. Put \(\gamma^2=c,\ y=\widehat s/\gamma,\ F_q(y)=ey,\ e=\gamma^{q-1}=\pm1\).
Negation preserves labels and \(O^{-1}=\pm O\) on \(ex^q\)-orbits.
Thus \(x^{q^j+1}=\pm1\) for some \(j\ge0\), giving \(o(y)\mid bm\)
for \(b=(q_0^2-1)_2,\ m=o(y_{2'})\). Indeed \(2(q^j+1)_2=4\)
unless \(j,r\) are odd with \(q\equiv3\bmod4\), when it equals \(b\).

For \(L=E_{(b/2)m},\ \sigma\in\Gamma_L\) of exponent \(l\),
\(x^l=\pm x\) with sign constant on opposites, inverses and orbits.
Thus labels agree and \(\gamma^{l-1}\in\F_q^\times\).
Lang on the connected centralizer upstairs gives rational conjugacy.
Hence \(\rho^\sigma\) is a twist \cite[Thms.~4.1(3), 5.1 and Lem.~4.1]{SrinivasanVinroot2020},
so \([L\Q(\chi):L]\le2\). Use \ref{rev:bc-extension}{\rm (i)} at \(b/2\)
for \(\Q(\chi)\subseteq E_{bpm}\), {\rm (ii)} for \(X\) in \ref{u4111:phase}{\rm (iii)}.

As \(F_0\) twists \(\rho\), nonidentity roots of \(y_{2'}\) form \(q_0\)-orbits
of lengths \(2H_i\) with inversion at the half-turn, giving negative rotations
of joint order \(m\). With multiplicities \(M_i\) even by negation and \(2a_0\)
at identity, remaining rank \(w\) satisfies
\(2(n-w)=2\sum H_i\le\sum H_iM_i=n-a_0\).
Thus \ref{u4111:phase}{\rm (ii)--(iii)} suffice except at \(n=3\)
or \(n=4,\ w=2,\ a_0=0\).

At four all \(M_i=2\), so roots are simple.
At three scalar dimensions agree, hence vanish by the \hyperlink{gm-scalar-ranks}{initial rank reduction}.
A nonquartic \(x\) contributes \(x,-x,x^{-1},-x^{-1}\)
with equal multiplicities, leaving a simple quartic pair.
For these regular parents select a constituent by the unique absolute-trace
Whittaker line \cite[Thms.~6.8 and~10.7(ii), Prop.~7.4]{DeligneLusztig1976}.
Both \(F_0,\Gamma_{L(\zeta_p)}\) preserve weight and pair.
Normalize there for an \(E_{(b/2)pm}\)-valued extension.
Use \ref{u4111:phase}{\rm (iv)} and diagonal transport.

There remain \(i,-i\) each of multiplicity three, \(i^2=-1\).
For either \(e\), \cite[Lems.~6.12(ii) and~6.13]{rev:Zhang}
give central sign \(e\) at \(z\ne1\), stabilizer induced by
\(N\rtimes\langle\varphi\rangle,\ \varphi=F_p\), and extension \(X\)
over \(E_{8f_2p}\) with field \(\Q(\chi)\subseteq E_{8p}\)
over \(\langle\varphi^{f_2}\rangle\).

Use \ref{u4111:phase}{\rm (iv)} without blocks, with plane and root orders \(a,B\)
satisfying \(2a\mid p^2-1,\ \zeta_B^a=e\).
At \(e=-1\) use \((4,8)\). At \(e=1,\ q\equiv1\bmod4\)
use \((4,4)\) since \cite[Prop.~6.20, Step~1]{rev:Zhang} allows
\(\Q(X)=\Q(\chi)\subseteq\Q(\sqrt q)\subseteq E_p\) by Gauss sums.
Otherwise \(f\) is odd, so \(\Q(X)=\Q(\chi)\).
Take \((8,8)\) for \(p\equiv7\bmod8\).
At \(p\equiv3\bmod8\), \cite[proof of Prop.~6.21, pp.~129--130]{rev:Zhang}
gives \(\Q(\chi)\subseteq E_{4p}\) or \(E_8\).
Use \((4,4)\) in the former case.

In the latter case use the isometry on p.~130 there, multiplying
\(E=\F_{p^2}\) by \(\xi_8\) of order eight, \(E^\vee\) by inverse transpose,
a hyperbolic plane by \(-I\), the axis by \(I\).
Spinor classes \(\xi_8^{p+1}=-1\) and \(-1\) cancel.
The even exponent sum \(1+p+4\) gives prime-field spin lift \(g\)
of order eight, hence \(\langle g\rangle\cap\langle z\rangle=1\).
On \(H=\langle z,g,\varphi\rangle\) set \(Y(z)=Y(\varphi)=1,\ Y(g)=\zeta_8\).
In \ref{rev:b-line} at a singular line of the hyperbolic plane,
\(g\) negates the axis and acts by \(-\xi_8\) on \(E\).
An axis coordinate of trace one and full period excludes negative returns
and field powers. A nonzero \(E\)-component leaves stabilizer \(\langle z\rangle\),
fitting the norm on \(E^\vee\). Thus \(Y\) embeds with normal field \(E_8\)
and trivial returns.\qedhere
\end{itemize}
\end{proof}

\section{Even orthogonal groups}\label{sec:evenorthogonal}\label{subsec:evenorthogonal:universal-covers}
\begin{theorem}
\label{thm:even-orthogonal-local}\label{thm:even-orthogonal-odd-local}\label{thm:even-orthogonal-even-local}
For \(n\ge4,\ \varepsilon=\pm1\),
\(S=\mathrm P\Omega_{2n}^\varepsilon(q)\) satisfies \(\OSSS\).
It has \(\ESS\) over \(\Aut(T)_\theta\) outside split rank four,
and there for each required \(B\) with diagram image of order \(\le2\).
\end{theorem}

\subsection{Levi subgroups and quasi-isolated series}\label{sec:evenorthogonalodd}\label{subsec:evenorthogonalodd:ordinary}
\begin{proposition}
\label{cla:odd-d-unipotent}\label{red:even-d-unipotent}\label{u4307:main}
\label{u4106:weight}
For \(N=\Spin_{2n}^\varepsilon(q),\ q=p^f\) (so \(N=S\) at two),
each unipotent \(\chi\) admits
\begin{itemize}
\item[(i)] A matched pair over \(\Aut(N)_\chi\) with lower field \(\Q(i)\),
on a cyclic intersection of order four at two.
\item[(ii)] For odd \(p\), an enhanced pair over the natural stabilizer.
In split type at \(\chi\ne1\) the upper extension in {\rm (i)} contains
the regular module on \(\langle T,u,h\rangle\) below.
\end{itemize}
\end{proposition}
\begin{proof}
Use \cite[Props.~7.2 and 8.5 and proofs]{rev:Zhang} on rational descent \(\rho\) to \(S\).
For Frobenius eigenvalue \((-1)^d,\ d\in\{0,1\}\) (zero exponent in minus type)
write \(D=\operatorname{InnDiag}(S)=ST,\ h=x\varphi\)
with \(\varphi\) prime-field powering. Adjoin the split graph stabilizer
to \(\langle T,u,h\rangle\) for the supplement. Here \(u\in S\) of order four
centralizes \(T,h\), and \(h^f=u^{2d}\varphi^f\) with \(\varphi^f\)
trivial or minus graph. Take \(Y(u)=i,\ Y(h)=\zeta_{2f}^d\),
trivial on other generators.

The extension \(X\) is rational on \(D\) with split graph stabilizer.
Returns over \(\Q(i)\) agree at \(\varphi,h\) with value
\(\sigma(\zeta_{2f}^d)/\zeta_{2f}^d\).

At two \(T=1,\ u=x_a(1)x_b(1),\ x=x_{a+b}(t),\
\operatorname{Tr}_{q/2}(t)=d\), with \(a,b=\alpha_1,\alpha_2\)
or \(\alpha_2,-e_1-e_2\) in split rank four.
At odd \(p\) take \(u=\left(\begin{smallmatrix}0&1\\-1&0\end{smallmatrix}\right)\)
on \(L=\langle e_1,e_2\rangle\), inverse transpose on \(L^\vee\),
\(x\) in its rank-one centralizer of field norm \(u^{2d}\).
At rank four take the central root, \(L=\langle e_2,e_3\rangle\).

For {\rm (ii)} assume \(\rho\ne1\), else use trivial characters.
Mark \(e_3\), or \(f_1\) at rank four.
In coordinates \(a_j,\mu/a_j\) of \(T\), \(a_1=a_2=a_3=1\)
above rank four. At four the conditions \(\alpha_2=\alpha_1\alpha_3\alpha_4=1\)
give \(a_2=a_3=a,\ a_1=\mu/a\).
Thus normalized \(T\) fixes the marked vector and \(L\), acting by the
resulting multiplier on \(L^\vee\). In minus type retain Sylow two
of \(T\) covering \(D/S\), taking \(h^2\) at odd \(f\).
In split type omit the natural graph. Index two costs only a sign.

In \ref{rev:b-line} choose \(0\ne v\in L\) fixed by no \(u^jh^k\)
for \(0\le j<4,\ 0\le k<f\) except \(j=k=0\).
Indeed \(u^2=-I\) and for \(k>0\) there are at most
\(p^{2(k,f)}-1\le q-1\) nonzero fixed vectors by semilinearity
on independent fixed vectors. Now \(4(f-1)(q-1)<q^2-1\).
Take \(e_j\) on remaining split planes and on a minus last plane
\(y\in\F_{q^2}^\times\) with \(y/\bar y\) generating \(\mu_{q+1}\).
Fit the norm by a nonzero functional on \(L\), forcing multiplier one at returns.
This leaves only minus graph modulo \(T\), excluded by even powers
of \(h\) for odd \(f\), by \((q+1)_2=2<q+1\) for even \(f\).
The remaining entries kill \(T\). Thus translates give the regular module.
Lift by \ref{elem:universal-pullback}.
\end{proof}
\label{cla:odd-d-cuspidal-section}
Take \(q=p^f\) odd, \(N=\mathbf N^F=\Spin_{2n}^{\varepsilon}(q),\ n\ge4\),
\(F=F_q,\gamma F_q\) for \(\varepsilon=1,-1\) respectively,
\(\gamma\) the graph involution fixing the vector node.
Write \(\mathbf G^*=\mathbf N^*=\mathrm{PSO}_{2n}\) with dual \(F^*\).

Use type \(D\) symbols \(\binom XY\) of defect \(0,2\bmod4\) respectively
\cite[\S\S4.4, 4.6]{GeckMalle}, unordered up to common shift.
Reflections exchange the two signs at \(X=Y\)
(\(1\otimes\mathrm{St},\mathrm{St}\otimes1\) in split rank two),
fixing others. For exchanged scalar spaces use one symbol over \(\F_{q^2}\)
\cite[Lem.~7.17]{rev:Zhang}.
\begin{lemma}
\label{cla:d-regular-lattice}
Spin weights, optionally with \(\omega_1\), give a regular embedding
\(\mathbf N\le\widetilde{\mathbf G}\) admitting \(\gamma,F\).
For rational Levi \(\widetilde{\mathbf L}\) set \(L=N\cap\widetilde L\).
\begin{itemize}
\item[(i)] Both centers upstairs are connected, \(A=\widetilde G/N=\widetilde L/L\)
and parameters \(s\) lift rationally to \(\widetilde s\), respecting dual Levis.
\item[(ii)] Parents of \(\chi\mid\rho|_N\) are the \(\Irr(A)\)-twists of \(\rho\).
At fixed \(\widetilde s\), \(C(s)/C(s)^\circ\) transports their labels.
Dual Levi conjugators returning the parameter give identical twists in both groups.
\end{itemize}
\end{lemma}
\begin{proof}
Form the central product with \(\mathbf Z=\mathbb G_m^a,\ a=2,3\),
identifying \(Z(\mathbf N)\) by these weights since \(\omega_{n-1},\omega_n\)
generate modulo roots and \(\gamma\) swaps just these.
At \(a=3\) scale the vector isogeny by \(z_3\) for \(u\) onto \(\GSO(V)\).
Scalar image implies centrality, so \(\ker u=\{z\in\mathbf Z:z_3=1\}\).
Apply Lang here, to \(\widetilde{\mathbf L}\cap\mathbf N\) and the dual torus kernel.
Levi simple roots span a primitive lattice upstairs by primitivity of the root lattice.
The preimage of \(C(s)^\circ\) is \(C(\widetilde s)\), connected by regular embedding,
by common tori and root groups since \(\alpha(\widetilde s)=\alpha(s)\).
Use Clifford and Jordan decomposition \cite[Thm.~4.1(3) and Lem.~4.1]{SrinivasanVinroot2020}
with the same lifts in \ref{u4156:packet}.
\end{proof}
\begin{lemma}
\label{rev:d-hc}\label{rev:hc-uniform-family}
For rational parabolic Levi \(L\) in \(G\) with connected center take semisimple
\(s\in L^*\). Compare Harish--Chandra induction \(\Lambda\) of unipotent \(\mu\)
from \(C_{L^*}(s)\) to \(C_{G^*}(s)\) with Jordan image \(\Lambda'\)
after inducing its correspondent.
\begin{itemize}
\item[(i)] Uniform projections agree. For uniform \(\mu\),
\(\Lambda=\Lambda'\) even at disconnected center if both centralizers are connected.
\item[(ii)] With one rational factor of type \(B_2,D_n,{}^2D_n\) and others of type \(A\),
family totals agree at fixed type-\(A\) labels. Single-label support agrees,
as do pairs in families larger than four.
\item[(iii)] In {\rm (ii)} equality holds for line induction from a nondegenerate orthogonal symbol.
\end{itemize}
\end{lemma}
\begin{proof}
Equal split ranks across Levi inclusions cancel signs \cite[Rem.~B.12]{rev:Zhang}.
Use Jordan decomposition on tori and transitivity for uniform inputs,
including \cite[Thm.~2.1(1)]{SFTV2025} at disconnected center.
Both adjoints preserve uniformity by torus Mackey \cite[\S1.3]{rev:TaylorMackey},
giving {\rm (i)} as in \cite[proof of Thm.~4.7.2]{GeckMalle}.

In {\rm (ii)} fix uniform type-\(A\) labels as in
\cite[proof of Lem.~7.20 and Rem.~B.9]{rev:Zhang}.
On the remaining factor the special uniform row is constant nonzero
on its family and zero elsewhere, giving equal totals.
Uniform columns are distinct with equal entry moduli, including
\((1,\pm1,\pm1)/2\) with independent signs in \(B_2\)
\cite[4.4.22--23, Ex.~4.4.27(a)]{GeckMalle}.
A column multiple forces just that column by triangle equality.
For pairs use \cite[Prop.~4.4.26]{GeckMalle} on this factor.

In {\rm (iii)} hooks have coefficient one, degenerate signs singleton families.
Two additions in one family move a common \(x\) to \(x+1\)
absent in both rows, adding two singles and quadrupling family size
\cite[Prop.~4.4.20, Thm.~4.6.9(a)]{GeckMalle},
\cite[proof of Prop.~7.22, Step~3]{rev:Zhang}.
Thus the lower label is uniform or the upper family exceeds four. Use {\rm (i)} or {\rm (ii)}.
\end{proof}

Exchanged scalar spaces in \(\widetilde L\le\widetilde G\) give one rational orthogonal factor over \(\F_{q^2}\).
Else Frobenius fixes each type-\(D\) Weyl component. Use Fong--Srinivasan with Shoji's formula for equality \cite[proof of Lem.~7.19(ii)]{rev:Zhang}.

\begin{proposition}
\label{u4318:qi}\label{u472:qi}\label{u4318:one}
For nonidentity rational quasi-isolated \(s\in\mathbf G^*\)
each \(\chi\in\mathcal E(N,s)\) has \(\ESS\) over \(\Aut(N)_\chi\)
with \([\chi|_R,\beta]=1\). At rank four \(R\) is parabolic
with \(\Q(\beta)=\Q(\chi)\) and stable pair class.
\end{proposition}
\begin{proof}
Multiplicity one suffices by \ref{u4140:average}{\rm (i)} since the line \(W\)
has character over \(\Q(\beta)\). Following \cite[Lems.~7.16, 7.42, p.~267]{rev:Zhang}
write the \(1,-1,i,-i\) multiplicities as
\(I(a,b)=(2a,2b,0,0),\ Q(a,c)=(2a,2a,c,c),\
U(n)=(0,0,n,n)\), the last requiring even \(n\) and split type.
At rank four apply \ref{rev:mult} to self-normalizing parabolics
for \(I(1,3),U(4),Q(1,2),I(2,2)\) by (7.41)
\cite[Lem.~7.42, Props.~7.45--7.47]{rev:Zhang}.
Above four \cite[Props.~7.22, 7.24, 7.25]{rev:Zhang} gives multiplicity one
for noncuspidal orthogonal labels (including degenerate rank two) and nonstaircases.

\begin{itemize}
\item[(i)] \hypertarget{gm-U-case}{}In \(U(n)\) with staircase \(\delta_m\) start with linear type at \(q\equiv1\bmod4\).
The rational line-parabolic label in \cite[Prop.~7.41, Step~2]{rev:Zhang}
has multiplicity two shared equally by diagonal conjugacy. Transport to the other class by graph.
By \cite[Prop.~7.41, Steps~3--6]{rev:Zhang} \(e_\eta V_\chi\) is simple on \(R=N_N(U,\eta)\)
and contains all copies of its character \(\beta\), proving multiplicity one.
At six the graded source always works. Both degree products for \((5,5,1,1)\)
on pp.~237--239 have constant term \(\pm1\).
Thus \(n_\rho=1\), component order two and (7.35) give multiplicity two
shared equally at each pair, one line per constituent from one orbit.
This gives \ref{rev:mult}{\rm (ii)} also in the first case by rationality on p.~236.
\item[(ii)] \hypertarget{gm-I-case}{}For the other two types use the \(I,Q\) isotypic space, a line over \(E_p\)
for \(I(r^2,t^2),\ r<t\) \cite[Prop.~7.29, pp.~203--204]{rev:Zhang}.
Write \(I(a,a)=Q(a,0),\ c=\binom{m+1}2\).
For \(Q(s_0^2,c),\ s_0\ge2\), use \cite[Prop.~7.30(a)]{rev:Zhang}
at exchanged factors or \(m\le2s_0\), else \cite[Prop.~7.39, pp.~224--225]{rev:Zhang}.
At \(s_0=1,\ m\ge2\) use \cite[Prop.~7.40, pp.~234--235]{rev:Zhang}
for either vector-kernel scalar.\qedhere
\end{itemize}
\end{proof}

\begin{lemma}
\label{u454:main}\label{u455:linear}\label{rev:d4toral-estimate}
Let \(q=p^f,\ n=\sum h_i\ge4\), \(n\ge11\) at \(q=2\).
Take \(L=\Omega(V)\) or \(\Spn(V)\) on
\(V=\perp_i\F_{q^{2h_i}}\) with forms \(\operatorname{Tr}_{q^{h_i}/q}(zz^{q^{h_i}})\).
Put \(m_1=\#\{i:h_i=1\}\le1+\lfloor q/2\rfloor,\ B=\prod_i(1+q^{-h_i})\).
Define \(A\) modulo scalars.
\begin{itemize}
\item[(i)] Take block multiplications of common norm in \(\F_q^\times,\ a=1\).
At two allow one plane fixed after normalization.
\item[(ii)] For odd \(p\) pair equal blocks leaving \(e=0,1\) planes,
with \(m_1=0\) at \(n=4,\ q<9\).
Repeat entries on pairs in {\rm (i)} and adjoin a commuting group of order \(q\)
with nonidentity elements \(1+X,\ X^2=0,\ \operatorname{rk}X=n-e\).
Put \(a=2^{1-e}\).
\item[(iii)] Let semilinear isometry \(F\) normalize \(A\) with field order \(r\)
dividing \(f/(2,f)\) at two. Require \(F^r=1\) or, at \(n\ge5,\ q>2,\ 2\mid pr\),
a reflection on an unpaired plane (the omitted plane at two).
\end{itemize}
Then \(\sum_{1\ne x\in A\rtimes\langle F\rangle}|C_L(x)|^{1/2}
<|\Spn(V)|_{p'}/(a q^n B)\).
\end{lemma}

\begin{proof}
Put \(b=o(F^r),\ R=br\) for odd \(p\), \(R=r\) otherwise.
Norm fibres give \(abr|A|\le Rq^nB\) with one circle per pair and factor \(q\) in {\rm (ii)}.
Field order \(l>1\) costs \(|C_L(x)|^{1/2}\le q^{n(2n-1)/(2l)}\)
by \ref{rev:field-fixed-subgroup}{\rm (iv)} and orthogonal orders.
At two reflection of direction \(v\) costs \(\le q^{(n-1)(2n-1)/2}\)
by embedding its centralizer in \(\Sp(v^\perp/\langle v\rangle)\).
The kernel fixes \(v^\perp\) by norm and reflection lies outside \(L\).
With \(1\ne g\in A\) use \(g\) alone by odd order.

In {\rm (ii)} unipotents centralize independent rotations of any extra plane,
hence fix it and commute with reflection.
For nontrivial unipotent part stabilize its singular image of dimension \(j=n-e\)
with alternating form. Parabolic order with spin kernel gives
\(|C_L(x)|\le2q^{2ej+\binom j2}|\Sp_j(q)||\SO_{2e}(q)|\le2(1+1/q)^e q^{n^2}\).

Use \(\SO\)-centralizers for linear semisimple \(x\).
An unreflected circle realizes both spinor classes at odd \(p\)
by connected torus preimage of rational index two by Lang.
For multiplier \(s\), \(z^{q^{h_i}}=s/z\) or \(z^2=s\) on reflection,
so primaries are nondegenerate. In nonrational dimension \(2m\)
trace duality over \(\F_q(z)\) with adjoint \(z\mapsto s/z\)
gives \(\mathrm O_m(q^2)\) for \(z^2=s\), else \(\GU_{m/d}(q^d)\) at degree \(2d\).

For \(n\ge5\) primary sums of dimension \(3\le i\le2n-3\)
cost \(\le2q^{n^2-7n/2+9/2}\) by equal determinants and orthogonal orders.
Else a primary has codimension \(\le2\), costing \(\le2q^{n^2/2}\)
with complement if nonrational by \hyperref[u414:torus]{the unitary bound}.
Rational codimension \(i=1,2\) costs \(\le2q^{n^2-n/2-i(2n-i)/2}\),
requiring reflection or one exceptional plane, both in {\rm (i)} by paired dimensions
divisible by four. Rescaling leaves \(\le q+1,m_1(q+1)\) choices respectively,
\(2m_1q\) at two for \(i=2\).

Multiply by \(aB/q^{n(n-1)}\). The target
\((1-\epsilon q^{-n})\prod_{i=1}^{n-1}(1-q^{-2i})\)
exceeds \(6/7\) for \(q\ge3\), \(.65\) otherwise by geometric summation.
With \(H=0\) for \(b=1\), else \(1\) at two and \(2(q+1)\) at odd \(p\),
the sum is at most
\[
 B(Hq^{(1-n)/2}+2(q+1)^2q^{2-3n/2})
 +2RB^2q^{\max(2n-n^2/2,(9-3n)/2)} .
\]
Use \(B\le(1+1/q)^n\), improved at \(q\le3\) to
\((1+1/q)^2(1+q^{-2})^{(n-2)/2}\).
Terms decrease with rank. At initial rank for \(q=2,3,4,5\text{--}7,\ge8\)
bounds are \(<.024,.715,.848,.248,.726\) respectively,
using \(R=1\) below eight, then \(R\le2\log_2 q\le3q/4\) and decreasing powers.

At four semisimple cost off scalar six-spaces and \(\GU_4(q)\)
is \(\le\sqrt2 q^6\). Indeed per primary of dimension \(2m\)
order exponents are \(m(2m-1),m(m-1),m^2/d\) in rational,
quadratic orthogonal and unitary type, \(m\) even in the second by even \(h_i\).
Partitions of four give at most ten absorbing \((4/3)^4\),
or twelve for two rational four-spaces or \(\mathrm O_4(q^2)\),
with special orders below leading powers and at most two components in determinant one.

In {\rm (i)} scalar six-spaces cost \(\le m_1\sqrt2 q^9\),
using per plane \(q^8((q-1)\sqrt{4/3}+\sqrt{8/3})\)
separating \(-1\) at odd \(p\), \(q^9\sqrt{4/3}\) at two.
The unitary exception costs \(\le c q^9\sqrt{4/3}\),
\(c=2^{k-1}\) for all \(k\) half-lengths odd, zero otherwise.
Indeed quadratic norm fibres off \(z^2=s\) give \(q\mp1\)
choices for square and nonsquare \(s\), \(q\) at two, with orientations
modulo reversal and scalars.
Thus the normalized bound is \(\sqrt2[B^2(q^{-2}+w)+(m_1+c)B/q^3]\),
\(w=0\) below eight, \(1/8\) thereafter by \((r-1)/q\le1/8\)
(using \(2q^{14/3-8}\) at eight).
Bound \((q^4 B,m_1+c)\) by \((112,3)\) or \((160,2)\) at three,
\((425,3)\) at four, then \(((q+1)^4,12)\), giving \(<.83\).

In {\rm (ii)} at \(q\ge9\) take \(\sqrt2 q^8\) per linear term,
giving \(\le2\sqrt2(1+1/q)^6(1+w)/q<2/3\).
Else both \(h_i=2\). Bound the \(q^3\) terms with nontrivial semisimple part by \(\sqrt2 q^6\),
the other \(q-1\) by \(\sqrt2 q^8\), giving \(<4(1+q^{-2})^2(2q-1)/q^4<3/8\).
\end{proof}

Take \(G=\SO(V),\ N=\Omega(V),\ \dim V=2n\ge8\)
over odd \(\F_q\), with spinor sign \(\delta\).
For dual \(s\) take scalar space \(V_c\), remaining \(q\)-orbits
\(O_i=O_i^{-1}\) of lengths \(2h_i\), multiplicities \(a_i\).
On \(L=C\times\prod_i\GU_{a_i}(q^{h_i}),\ C=\SO(V_c)\), take scalar label \(\alpha\)
and \(u=\boxtimes_i((\eta_i\circ\det)\rho_{\pi_i})\),
\(\mathcal U=\{(O_i,\pi_i)\}\), with \(\rho_{\pi_i}\) unipotent
and \(\eta_i\) dual to \(O_i\) on norm-one \(D_i\) of quadratic character \(\varepsilon_i\).
Centralizer containment in \(L^*\) gives the series bijection
\(\gamma=I_V(\alpha,\mathcal U)=\pm R_L^G(\alpha\boxtimes u)\)
\cite[Thm.~16.4]{SchaefferFryTaylor2023}.

\begin{lemma}
\label{rev:d-insertion}\label{rev:unitary-transport}
\begin{itemize}
\item[(i)] \(I_V\) respects similitudes, fields and coefficient maps fixing partitions,
with \(\gamma\delta=I_V(\alpha\delta|_C,-\mathcal U)\).
\item[(ii)] Suppose \(q=q_0^r,\ \iota=0,1,\ 2\mid r\iota\) and
\(\sigma(x)=(-1)^\iota x^{q_0}\) preserves \(\mathcal U\).
Each orbit cycle has length \(c\mid r\) with \(r/c\) odd.
On unitary blocks some \(q_0\)-semilinear isometry \(F\) satisfies
\(F^r=1,\ \eta_j\circ F=\eta_i\varepsilon_i^\iota\) for \(O_i=\sigma(O_j)\).
\item[(iii)] On \(u\) an operator of \(r\)-th power one implements \(F\)
with twist \(\delta^\iota\) and word traces in the field of the \(\eta_i\).
\end{itemize}
\end{lemma}
\begin{proof}
Use \cite[Thm.~16.4, (16.6) and proof of Thm.~C]{SchaefferFryTaylor2023}
and norm surjectivity for similitudes. Type-\(A\) unipotents are rational,
field- and graph-invariant.

Nontrivial on \(D_i\) by \ref{u454:main}, \(\delta\) kills \(\SU\)
by unipotent generation, hence is quadratic on determinants,
negating roots \cite[Prop.~4.3]{SFTV2025}.
For \(\sigma^c(x)=x^{q^v}\), \(v(r/c)\equiv1\bmod2h_i\)
by \(\sigma^r(x)=x^q\). Follow \(q_0\)-powers from \(i\) to \(j\)
by the unique \(q\)-rotation matching labels up to \(\varepsilon_i^\iota\).
Trace norms agree and \(F^r=1\) by a fixed full-length label.
Use \ref{u439:real}{\rm (iv)} on unipotents at odd-order \(F^c\)
and \hyperref[rev:tensor-cycle]{cycle factors}. Determinants give field and twist.
\end{proof}

\subsection{Scalar eigenvalues and cuspidal characters}\label{rev:odd-D-cuspidal}
Use Lemma~\ref{rev:d-insertion} with nonscalar roots present,
\(q=p^f\).

\begin{lemma}
\label{u4306:kummer}
Let rational field-stable \(\rho\) on \(\OO(V_0)\) in even dimension
over odd \(q=Q^r\) restrict irreducibly to \(\SO(V_0)\) with multiplicity one
in an odd-part GGGR. For \(Q\)-semilinear isometry \(D_0\) take \(\xi=1\)
or at even \(r\) a \(D_0\)-fixed sign with \(\rho\xi=\rho\).
Then some \(A\) has rational word traces with \(\rho,\ A^r=\pm\rho(D_0^r)\)
and \(A\rho(x)A^{-1}=\xi(x)\rho(D_0xD_0^{-1})\).
\end{lemma}
\begin{proof}
Use the \hyperref[u4316:part1]{odd chains and trace construction}
with arbitrary multiplicity spaces and degree \(-2\) shift.
Rational Dynkin cocharacters for one element are conjugate under
its connected centralizer \cite[proof of Lem.~6.4]{SchaefferFryTaylor2023}.
Diagonalizing multiplicity forms, take \(P(x)=\Delta^{(Q-1)/2}x^Q\)
per chain of coefficient \(\Delta\). This semilinear isometry fixes
grading, shift and trace character with \(P^r=\Delta^{(q-1)/2}\).

Normalize the \(\xi\)-twisted implementer \(U\) of \(P\) to fix the GGGR line
pointwise since \(\xi\) kills the radical. Then \(U^r=\pm\rho(P^r)\)
by Schur and the line. Scaling weight \(2i\) by \(a^i,\ a\in\F_p^\times\)
commutes with \(P\) in \(\ker\xi\), being a torus square at even \(r\).
This transports normalization to all coefficient conjugates.
Take \(A=\rho(g)U,\ g=D_0P^{-1}\).
Successive \(P\)-conjugates of \(g\) multiply to \(D_0^rP^{-r}\)
with sign \(\xi(g)^{\binom r2}\) on commuting operators.
\end{proof}

In \ref{rev:d-insertion} take \(O=\OO(V),\ J=\GSO(V)\), dimensions
\(2e^2,2t^2\) at \(+1,-1\), signs \((-1)^e,(-1)^t,\ e\ge1,\ t\ge0\).
Use cuspidal \(\alpha=\gamma_c\), allowing at \(e=t=1\) also split planes
over \(1,\epsilon_0\) for quadratic \(\epsilon_0\).
At \(t=0\) require cuspidal \(\gamma\) with unitary staircases, else \(n\ge5\).
Fix the vector node at rank four.

Let \(q_0=p^{f/r}\) generate the field stabilizer of labelled spectrum
\(\mathcal E\) modulo sign, \(\iota=\mathbf1_{\mathcal E^{q_0}\ne\mathcal E}\).
Extend \(F\) of \ref{rev:unitary-transport} by \(q_0\)-powers on hyperbolic
coordinates and any norm plane in \(V_c\).
Let \(w_c\) conjugate that plane or swap a split pair otherwise.
Then \(Fw_c=w_cF,\ F^r=\kappa=w_c^{e+t}\).
At \(\iota=1\), \(e=t,\ 2\mid r\), so \(V_c,V\) split by even cycles.
Set \(m=\operatorname{lcm}(2,|x|:x\in O_i),\ k=E_m\).

\begin{lemma}
\label{u4308:upper}\label{u4306:upper}\label{u4306:levi}
\label{rev:two-scalar-field}\label{rev:two-scalar-parents}
For \(\theta\mid\gamma|_N\) we have \(\gamma^F=\gamma\delta^\iota,\ \gamma^{O}=\gamma\).
\begin{itemize}
\item[(i)] At \(t=0\), \(\theta=\gamma|_N\) has field \(\Q(\gamma)\)
and is fixed by linear similitudes. At \(t>0\) nonsquare proper similitudes
exchange two parents with disjoint restrictions, split precisely for \(\mathcal E=-\mathcal E\).
\item[(ii)] For some sign \(\xi=(-1)^j\) on \(O\) extending \(\delta^\iota\)
(trivial at \(\iota=0\)), \(\gamma\) extends with values in \(k\) to
\(\mathcal Y=(O\times\langle k_*\rangle)\rtimes\langle f_*\rangle\),
\(|k_*|=2^\iota,\ |f_*|=2r,\ k_*\) central, \(f_*xf_*^{-1}=F(x)k_*^{j(x)}\) on \(O\).
\item[(iii)] Central \(k_*,z=f_*^r\kappa^{-1}\) act as \((-1)^\iota,\epsilon=\pm1\),
with \(\epsilon=1\) at odd \(r\) or \(e=t=1\). In the latter case \(\xi(w_c)=1\).
\end{itemize}
\end{lemma}
\begin{proof}
At \(t=0\) the connected centralizer has orthogonal
and unitary factors with unique unipotent cusps \cite[\S\S2--3]{u4304:wang}.
Thus \(J,w_c\) fix \(\gamma\) by \cite[\S\S3--4]{SFTV2025}.
Negation changes scalar sign, so \(\gamma\delta\ne\gamma\)
and coefficient returns of \(\theta\) fix \(\gamma\).
On \(V_c\) take the rational field-stable orthogonal extension \(\rho\),
trivial at \(e=1\). At \(t>0\) scalar cusps also have such extensions
with nonsquare multipliers exchanging parents
\cite[\S\S10, 16 and Thms.~10.6, 10.8]{SchaefferFryTaylor2023}.

\phantomsection\label{u457:part1}
At \(e=t=1\) use hyperbolic pairs \(e_i,f_i\) in \(V_c\), \(w_c\) exchanging
\(e_2,f_2\), and Whittaker weight \(\omega\) from absolute trace of the coordinate
sum on the radical \(\langle e_2,f_2\rangle\) at \(e_1\).
For anisotropic planes the cited proofs give an \(\omega\)-line by partition \((3,1)\)
since similitudes \((x,v/x,y,v/y)\) realize arbitrary scalings \(x/y,xy/v\).
For split planes the longest element \(w\) exchanging both pairs generates
the Borel label stabilizer. Just one of two summands has the line since
only the open cell contributes, once, shorter cells retaining a simple root group.
Scaling both \(e_i\) by nonsquare \(\mu\) multiplies \(w\) by \((\mu,\mu)\),
negating the intertwiner and exchanging summands.
Thus \(w_c\) and fields preserve both rational projectors
\cite[Thm.~A(i)]{SchaefferFryTaylor2023}. Choose the parent with the line.

Exchange and reflection invariance persist by \ref{rev:d-insertion}.
At \(t>0\) in both dimensions restrictions to \(\Omega\) are disjoint
by \cite[Thm.~3.6]{SFTV2025} on the common similitude parent
since root groups generate \(\Omega\) of index \(2(q-1)\) in \(\GSO\).
Thus at \(e=t\), \(\delta|_C\) permutes scalar parents but kills \(\Omega(V_c)\),
hence fixes each. Use \ref{rev:d-insertion} and Clifford for {\rm (i)} and the \(F\)-action.

At \(\iota=1\) choose spinor sign \(\xi\) up to determinant so \(\rho\xi_c=\rho\),
\(\xi_c=\xi|_{\OO(V_c)}\), since both twists extend \(\gamma_c\).
Then \(\xi(-I)=1\) by split type over square \(q\).
As \(F\) preserves \(\xi,\kappa\) and \(2\mid r\iota\), \(z\) is a central involution.

Implement \(F\) on \(\rho\) with twist \(\xi_c\), rational word traces and
\(r\)-th power \(\epsilon\rho(\kappa)\), adjusting sign at odd \(r\).
At \(e=t=1\) normalize on the \hyperref[u457:part1]{Whittaker line},
giving \(\epsilon=\xi(w_c)=1\) by comparison.
Prime-field scalings on \(e_1,f_1\) realize all coefficient conjugates
and commute with \(F\) in \(\ker\xi\) since \(\iota=1\) forces square \(q\).
Else at \(e+t>1\) use \ref{u4306:kummer}.
The wave front has two copies of odd lengths through \(2|e-t|-1\),
one thereafter through \(2(e+t)-1\)
\cite[proof of Thm.~10.6]{SchaefferFryTaylor2023},
\cite[\S\S6.1.4--6.1.5]{u4307:cmo}, \cite{u4307:wall}.
At \(t>0\) use individual GGGR coefficient one
\cite[Prop.~10.4 and proof of Thm.~10.6]{SchaefferFryTaylor2023}.
At \(t=0\) the sum for unipotent similitude parent \(\varphi\)
over rational wave front classes \(v\) is \(|A_{\mathbf J}(v)|/n_\varphi=1\),
also at \(e=2\), by \cite[(11.15) and Prop.~15.4]{TaylorGGGR},
\cite[Prop.~10.4]{SchaefferFryTaylor2023}.

Tensor with \ref{rev:unitary-transport}{\rm (iii)} for \(f_*\), taking
\(\rho(w_c)\otimes I,(-1)^\iota I\) at \(w_c,k_*\) on the Levi.
Apply \ref{rev:rotation} with \(F^r=\kappa\Phi,\ w=\kappa\),
diagonal \(w_c\) preserving the reciprocal flag off \(V_c\),
trivial \(z,k_*\) on \(Y\) and shift for \(f_*\).

At \(\iota=1\) correct the shift by the product of central signs on \(Y\)
in \(\widetilde x^{-1}\Psi(\widetilde x)\in\{\pm1\}^r\widetilde{\mathbf U}^r\Psi(\widetilde{\mathbf U}^r)\)
in spin. Radicals lift uniquely, agreeing on their connected intersection.
Right radical translation preserves signs, changing lifts adds a cyclic coboundary.
Thus the product is locally constant by étale lifting, preserved by shift
and \(w_c\) commuting with \(\Psi\) upstairs.
Left \(g\in G\) and right \(l\in L\) multiply it by \(\delta(g)\delta(l)\)
since following a lift along \(\widehat g\) leaves \(\widetilde g^{-1}\Phi(\widetilde g)\),
similarly for \(l\). Even \(r\) preserves the power relation.
The right sign cancels the Levi twist, the left supplies \(k_*^{j(g)}\).
Maps exchanging parts have zero trace, others signed integral alternating traces.
Thus the virtual extension of \(\pm\gamma\) takes values in \(k\).
Apply \ref{rev:unit-det} on \(G\times\langle k_*\rangle\), retaining \(z\)
since the constituent there is invariant and \(k\)-valued by
\cite[Thm.~C(i)]{SchaefferFryTaylor2023}.
\end{proof}
\begin{proposition}
\label{u4305:main}\label{u4306:main}\label{u4308:main}
\label{u457:main}
Each \(\theta\mid\gamma|_N\) and its spin inflation have \(\ESS\) over their natural stabilizers.
\end{proposition}
\begin{proof}
By \cite[Thm.~2.1.4]{u453:kl} returns are semisimilar, fixing \(\gamma\)
up to \(\delta\), hence with field part in \(\langle q_0\rangle\).
By \ref{u4308:upper} they require square multiplier for \(t>0\).
Lift and restrict by \ref{elem:universal-pullback} since the vector kernel is preserved.

For \(t=0\) retain the plane \(P\) of \(w_c\)
and one or two Hermitian lines over \(E_i=\F_{q^{2h_i}}\) for odd, even \(a_i\) respectively.
Remaining pairs give \(X_+\oplus X_-\) with dual bases \(u_j,v_j\)
of length \(l=e^2-1+\sum_i2h_i\lfloor(a_i-1)/2\rfloor\),
zero for toral series, else at least two.
Choose pairs equivariantly and descend bases since odd return order in
\ref{rev:unitary-transport} leaves nontrivial involution on fixed fields.

Put \(C=Z(J)\widehat C\), with \(\widehat C\) acting by multiplications on retained lines,
proper similitudes on \(P\) with common multiplier \(c\), and \(1,c\) on \(X_+,X_-\).
Thus \(J=NC\) by norms and both spinor classes on \(P\).

On the common-multiplier Levi for \(V_c\) and unitary factors put
\(\nu=\prod_i\widetilde\eta_i\circ\det_{E_i}\) with arbitrary extensions to \(E_i^\times\).
Its central parameter lifts \(s\) by labels \(1,\eta_i\), with centralizer
in the dual Levi by projection.
The unique cusp \(\varphi\) above it restricts to \(\gamma\) by cyclic \(J/G\),
invariance and common parabolic radicals, with central character \(\nu|_{Z(J)}\)
\cite[\S\S3, 4 and 6]{SFTV2025}, \cite[Chs.~11--13]{DigneMichel2020}.
On \(X=J\times_{J/N}C,\ H_0=C\times_{J/N}C\) put
\(R_0(g,y)=\varphi(g)/\nu(y),\ S_0(g,y)=\nu(gy^{-1})\),
agreeing centrally by scalar first entry on \(C_X(N)\).
On \(M_0=C\cap N\) spinor correction on \(P\) frees all \(D_i\)-determinants,
giving field \(k\). Under \(\Gamma_k,F\) the multiplier twists of \(\nu,\varphi\)
coincide by uniqueness, fixing both characters.

Take \(B_*=\langle f_*\rangle\) in \(\mathcal Y\), adjoining \(w_c\) at even \(e\),
when \(z=f_*^r\). Restrict \ref{u4308:upper} to \(N\rtimes B_*\).
The \hyperref[exc:prescribed-cyclic-extension]{restriction bijection} thus extends \(R_0\)
over \(Y=X\rtimes B_*\) with values in \(k\), giving \(R\).
Take \(h=f_*\) except at even \(r,\ l>0\), when \(l\ge3\) by even cycles.
Then premultiply by \(\operatorname{diag}(b,b^{-1})\) on planes two and three
with \(N_{q/q_0}(b)=-1\). This centralizes \(C\) with square spinor class,
so \(h^r=m_0f_*^r\) with \(m_0\in N\) negating these planes.
Put \(H=\langle H_0,h\rangle\), adjoining \(w_c,z\) at even \(e\).
Then \(NH=Y,\ D=C_Y(N)\) is \(C_X(N)\) enlarged by \(z\) only for even \(e\)
since \(w_c\) is improper.
Extend \(S_0\) by one at \(h\) and any adjoined \(w_c\), by \(\epsilon\) at adjoined \(z\).
Indeed \(H\cap N=M_0\) except at even \(e,r\) when \(h^rz=m_0\)
gives an independent commuting involution by comparison on \(u_1,u_2,u_3\).
Thus relations, scalars and returns match over \(k\).

By \ref{u4179:twist}{\rm (i)} use \(H'=\langle H_0,D,h^j\rangle\),
\(j=1,2\) at even, odd \(r\), as \([H:H']\le2,\ H\cap N\le H'\).
At \(l=0,\ e=1\), \(H'/D\) acts by \(C/Z(J)\) and \(F^j\).
Apply \ref{u454:main}{\rm (i)} including \(P\). Indeed \(2m_1\le q+1\) by distinct inverse pairs
and reflection requires even \(r\), hence \(n\ge5\) by \(r_2\mid n-1\).
The toral degree \(|\operatorname{Spin}(V)|_{p'}/(q^nB)\) dominates by \ref{u455:column}.

Otherwise use \ref{rev:b-line} at \(u_1\). Modulo scalars \(H_0\) acts through \(\widehat C\).
At \(u_2\) exclude \(h^j\)-powers by a generator of \(\F_q^\times\)
for odd \(r\), for even \(r\) by a generator of the largest invariant factor
of \(x\mapsto bx^{q_0}\) (order \(2r\) by field part and \(r\)-th power \(-I\)).
Use nonzero components on retained lines
and a nonzero \(v_2\)-entry leaving nonzero norm for \(P\).
This forces multiplier one and trivial remaining entries, so only \(D\) stabilizes the weight.
Its translates give occurrence.

Let \(t>0\), so \(Y=\mathcal Y_\theta\) induces the stabilizer.
Put \(b=\max(3,1+v_2(m)),\ K=k(\zeta_p,\zeta_{2^b})\).
By \ref{u4308:upper}, \([k\Q(\theta):k]\le2\).
Spin inflation uses the adjoint image of \(s\) by \cite[Prop.~4.6]{SFTV2025}.
Apply \ref{u439:number}{\rm (i)} with \(\max(4,m_2)\) and \(m_{2'}\)
to get \(\Q(\theta)\subseteq K\).
The multiplicity-one summand in \ref{u4308:upper} gives a \(K\)-valued extension \(R\) to \(Y\).

Use (A) if \(e=t=1,\ \mathcal E\ne-\mathcal E\), else (B).
Retain one line per \(O_i\). In (B) at \(e=t=1\)
retain only one per distinct pair \(O_i,-O_i\), or a quartic line if none.
Indeed \(-x\in O_i\) forces \(-x=x^{-1}\) by half-turn.
Else \(x^2\) has degree \(2h_i\), giving odd return order on pairs
by \ref{rev:unitary-transport}, hence equivariant choices preserving \(m_{2'}\).
In (B) unused rank is \(\ge4\) by \(e^2+t^2\ge5\)
or retained rank \(\le(n-2)/2\).
Reserve hyperbolic \(u_1,v_1\) and plane \(l_\pm\) of form \(x^2+\Delta y^2\),
\(w_j\) negating \(l_-\) on copy \(j\).
Use \(\eta_i\) for \(\eta\) on \(T=T_2\times\prod_{\rm retained}D_i\).

\begin{itemize}
\item[(A)] Here \(Y=\mathcal Y,\ R\) is \(k\)-valued.
Put \(h=f_*,\ u_1=e_1,\ v_1=f_1,\ l_\pm=e_2\pm f_2\).
Thus \(\xi(w_1)=\epsilon=1\) by \ref{u4308:upper}.
Use \(T_2=1\) unless \(4\mid m\), forcing
\(q\equiv3\bmod4\) and \(\iota=0\).
Then \(T_2\) negates \(u_1,v_1\) only, with spinor
class \(-1\) and trivial label.
\item[(B)] Use faithful label on \(T_2\). Reserve \(E\oplus E^\vee,\ \dim E=2\).
For \(\iota=0\) choose \(\Delta\) leaving split complement.
Else use two copies with \(\xi(w_j)=1\), their sum split as are \(V\)
and the retained part by even cycles.
Let \(T_2\) of order \(2^b\) multiply \(E=\F_{q_0^2}\otimes_{\F_{q_0}}\F_q\),
acting dually on \(E^\vee\). Indeed \(m_2\le(q+1)_2\) gives
\(2^b\mid q_0^2-1\) even at even \(r\), when \(q\equiv1\bmod8\).
\end{itemize}
Take \(F'=F\) on retained lines, \(q_0\)-powers
on hyperbolic coordinates and
\((x,y)\mapsto(x^{q_0},\Delta^{(q_0-1)/2}y^{q_0})\)
on planes of form \(x^2+\Delta y^2\).
It commutes with \(T_2,w_j\), with \(\kappa'=(F')^r\in\{1,\prod w_j\}\).
Put \(g=F'F^{-1},\ \nu=\binom r2 j(g)\bmod2\).
Let \(t_0\) scale \(E\) by \(c_0\) of norm \(\epsilon(-1)^\nu\)
to \(\F_{q_0}\), dually on \(E^\vee\).
Then \(\xi\) kills \(t_0,T_2\) by square determinants for \(\iota=1\) since \(r\) is then even.
Conjugating \(g\) by \(f_*^i\) contributes \(k_*^{ij(g)}\), so
\(h=t_0gf_*,\ h^r=m_0\kappa' k_*^\nu z\)
where \(m_0\in T_2\) scales \(E\) by \(\epsilon(-1)^\nu=\eta(m_0)\).

In \ref{rev:b-line} at \(u_1\) take \(U'=1\) in (A),
\(U'=u(\F_q l_+)\) in (B), with \(\lambda=\lambda_{l_+}|_{U'}\).
On \(\widehat H=\langle U',T,Z_*,w_j,h\rangle\),
\(Z_*=\langle-I,k_*,z\rangle\),
take \(S\) equal to \(\lambda\eta\) on \(U'T\),
upper scalars on \(Z_*\) and one on \(w_j,h\).
Before \(h\) the factors form a direct product by the axes.
The field part gives relative order \(r\) and the formulas
give \(S(h^r)=1\). Indeed \(h\) preserves \(\lambda\) by trace,
\(\xi(w_j)=\xi(-I)=1\) and \(\varepsilon_i^\iota\)
cancels the central twist on \(D_i\).

Since \(D_i\) supplies both spinor classes, \(N\widehat H=\mathcal Y\).
Hence \(H=Y\cap\widehat H\) supplements \(N\),
contains \(C_Y(N)=Z_*\), and \(M=H\cap N\) fixes \(\langle u_1\rangle\).
On \(M\) odd orders survive. In (A) we obtain \(k\), correcting
spinor class on \(T_2\) if \(4\mid m\).
In (B) \(\lambda\) supplies \(p\) and correcting a generator
of \(T_2\) on \(D_i\) retains \(2^b\) since \(m_2<2^b\),
giving \(K\). Thus returns match.

Use entries \(1,v\) on \(l_+,l_-\) with \(\Delta v^2\)
a generator or its square, of full period by \((q-1)/2>\sqrt q-1\).
Take nonzero components on retained lines, \(E\) and any second negative axis.
Fit the norm on \(E^\vee\) in (B), in (A) by two lines using norm surjectivity
and addition, one of \(h_i>1\) by trace, or a spare at \(a_i=n-2\).
The \(l_+\)-entry excludes negating \(u_1,v_1\) modulo \(Z_*\).
Then \(\Delta v^2\) excludes field action, nonzero entries exclude
reflections and nonidentity multipliers. Thus \(U'Z_*\) stabilizes, acting by \(S\).
Use the \hyperref[rev:bc-average]{coset sum}
and \ref{elem:universal-pullback} by characteristic vector kernel.
\end{proof}

\subsection{Projective parameters and their lifts}\label{rev:odd-D-projective}

Use \(T=\mathbf T^F=\Spin^\epsilon_{2n}(q),\ n\ge4,\ q=p^f\) odd,
\(\mathcal A(T)\) the natural actions fixing the vector node at rank four.
For \(\pi:\mathbf T\to\SO_{2n}\) lift dual semisimple \(s\in\PSO_{2n}^{F^*}\)
to \(t,\ F^*(t)=et,\ e=\pm1\).
In \(\Sigma=\Spec(t)\) call distinct inverse orbits under \(\phi(x)=ex^q\) positive.

\begin{lemma}
\label{u4311:sign}\label{u4312:exact}\label{u4315:split}
\label{u4312:main}\label{u489:levi}
\begin{itemize}
\item[(i)] The involution in \(\ker\pi\) acts by \(eI\) throughout \(\mathcal E(T,s)\).
\item[(ii)] At \(\Sigma=-\Sigma\) orthogonal transporters \(t\mapsto-t\)
have either determinant with scalar roots, only \((-1)^n\) otherwise.
\item[(iii)] At \(1,-1\notin\Sigma=-\Sigma\) restriction in \ref{cla:d-regular-lattice}
is irreducible unless \(2\mid n\) and all \(\pi_{-O}=\pi_O\), when it splits in two.
\item[(iv)] Each \(\chi\in\mathcal E(T,s)\) has \(\ESS\) over \(\mathcal A(T)_\chi\)
for a sole split scalar plane or a positive pair with
\(\Sigma\ne-\Sigma\) or \(-O\ne O^{-1}\).
Include even \(q,\ e=1,\ t=s\) as in \ref{red:even-d-centralizer}.
\end{itemize}
\end{lemma}
\begin{proof}
At \(e=1\) rational lifts on tori give dual characters through \(\pi\)
\cite[Prop.~10.1.2(i)]{DigneMichel2020}. Conversely descent to
\(\Omega_{2n}^\epsilon(q)\) gives an \(\SO_{2n}^\epsilon(q)\)-parent
with rational lift \cite[Prop.~4.6]{SFTV2025}.
Exchange dual bases, correcting determinant on scalar spaces.
Else \(C_{\mathrm O}(t)\) is connected, distinct inverse pairs exchange twice
and only \(i,-i\) give determinant \((-1)^{\dim V_i}=(-1)^n\).
At even \(n\) Lang on the transporter gives the sole extra series twist
by \ref{cla:d-regular-lattice}. Use type \(A\) uniformity and reciprocity.

In {\rm (iv)} use \ref{u4273:assembly}{\rm (iii)} with nonscalar weights
\(a(\phi x)=a(x)=-a(x^{-1})\), also \(a(-x)=a(x)\) at symmetry.
These detect the pair up to isogeny as lifts return \(\pm t\).
Include the sole scalar plane torus when split. Lifts then centralize \(t\)
and act properly there by trivial determinant or Dickson invariant
on dual blocks (\ref{red:even-d-centralizer}).
Returns preserve this torus in \(Z(C)^\circ\).
On the field kernel only the plane may reverse, changing \(2(n-1)\)
roots up to sign at largest plane weight.
\end{proof}

\begin{proposition}
\label{u4315:main}
For \(1,-1\notin\Sigma\ne-\Sigma\), each \(\chi\in\mathcal E(T,s)\)
has \(\ESS\) over \(\mathcal A(T)_\chi\).
Include \(\Spin_6^-(q)\cong\SU_4(q),\ q\ge3\), over the full stabilizer
at \(\{x,x^{-1}\},\ x^2\ne\pm1\), one orbit labelled \((2,1)\).
\end{proposition}
\begin{proof}
\hypertarget{gm-cycle-descent}{}For field order \(r,\ q=q_0^r\), retain staircases on
\(\GU_{m_i}(q^{h_i})\) at cycle length \(2h_i\)
by \ref{u4312:main}{\rm (iv)}, \ref{rev:domino-all}{\rm (i)}.
Proper factors without negation give connected \(C(s)\) and inner-diagonal field kernel.
Returns use \(\kappa(x)=ax^{q_0}\) with unique sign \(a,\ a^r=e\).
Inversion acts by half-turn on each \(2H\)-cycle preserving \(\kappa^r\)-orbits, so
\(g=(2H,r)\mid H,\ r_2\mid H,\ rh\equiv H\bmod2H,\ h=H/g\).
On negative blocks \((\kappa^j(x))_{j=0}^{H-1}\), \(\F_{q_0^{2H}}\)
extends to \(g\) copies of \(\F_{q^{2h}}\) with \(q^h\)-involution.
Orient by reflection over \(\F_{q_0}\). Lang gives
\(F_0^*(t)=at,\ F=F_0^r\), \(F_0\) fixing \(\chi\)
and dual spin label \((D,\lambda)\).

Use \ref{u4115:descent} with \(J/T\) for multiplier in \ref{cla:d-regular-lattice}
(three coordinates, also at \(D_3\)).
Extend \(\lambda\) to \(\mu\) on \(\widehat D=(\mathbf D\mathbf Z)^F\).
Connectedness and type \(A\) uniformity give irreducible restriction of parent
\(\gamma\) and identical \(F_0,\Gamma_k\)-twists on \(\mu,\gamma\),
\(k=\Q(\lambda)\) \cite[Thms.~1.1 and~2.1(3),(6)]{SFTV2025}.
At even \(n\) use \(-1\in W\). At odd \(n=\sum Hm\), \(r\) is odd
and the pinned graph commutes with \(F_0\), sending \(\chi\) to \(\bar\chi\)
by inversion as in \ref{rev:uniform-inversion}{\rm (iii)}. Use \ref{u439:real}{\rm (iv)}.
Obtain \(k\)-valued \(R\) on \(\Gamma=(J\times_{J/T}\widehat D)\rtimes\langle F_0\rangle\).

\hypertarget{gm-torus-character}{}For distinct roots take \(C=\widehat D,\ A=\mathrm{id}\).
Else in \(u(\widehat D)\) reduce norm-\(v\) triples on three copies
of one \(2H_*\)-cycle (\(m_i\ge3\)) by
\((x,y,z)\mapsto(t_0,t_0,\bar t_0),\ t_0=xyz/v\),
defining \(C\le\widehat D\).
Product is unchanged, so the ratio lifts in geometric \(\SL_3\)'s
where diagonal differences pair trivially with equal dual entries.
Thus \(TC=J,\ \lambda(C\cap T)=\lambda(D)\).

\phantomsection\label{u4315:part4}
Complementary singular graphs \(w=\eta\bar z,\ N(\eta)=-1\),
on the last two copies give \(C\)-stable \(B,B^\vee\) over \(\F_{q_0}\).
On \(B\) replace \(t_0\) by \(I_{H_*}\oplus vI_{H_*}\) of unchanged determinant
\(v^{H_*}\), dually with multiplier on \(B^\vee\).
The ratio cocycle in \(\SL(B)\) lifts uniquely through spin, respecting fields and conjugation,
giving \(F_0\)-equivariant \(A:C\to J\) unchanged modulo \(T\).
Central \(A(c)\) gives \(u(A(c))=1\) by the fixed line, hence \(A(c)=c\) by the retained copy.

On \(H\le\Gamma\) of triples \((zA(c),d,F_0^j)\),
\(z\in\mathbf Z^F,\ c\in C\), put \(S(zA(c),d,F_0^j)=\lambda(zcd^{-1})\).
Then \(TH=\Gamma,\ M=H\cap T=\mathbf Z^FA(C)\cap T\) abelian proper.
By the \hyperlink{gm-torus-character}{construction of the torus character} \(S\) is well-defined linear, \(\Q(S|_M)=k\)
as \(A(C\cap T)\le M\). Central agreement matches \(C_\Gamma(T)\)-scalars
with trivial returns. For triples use \ref{rev:b-line} at a fixed line of \(B\).
Take nonzero retained entries and a generator of \(\F_q^\times\) in fixed
position on another hyperbolic pair, fitting the norm opposite.
This excludes fields and detects retained entries, leaving \(C_\Gamma(T)\).
Else \(M=D,\ \chi(1)=|T|_{p'}/|D|\) by torality
\cite[Thm.~6.8 and Prop.~7.4]{DeligneLusztig1976}.
By Lang on \(\mathbf Z,\ker u\) apply \ref{u454:main}{\rm (i)} to \(H/C_\Gamma(T)\),
each \(h_i=1\) using two roots of \(x^{q+1}=e\).
Use \ref{u455:column}.
\end{proof}

In \ref{u4311:sign} take \(\tau=e,\ t^2=-I,\ q\equiv-\tau\bmod4\).
Thus \(\phi\) exchanges roots, giving \(\GU_n(q)\) and sign \((-1)^n\).
For staircase \(\delta=(j,\ldots,1)\) of size \(n\)
the parent \(\gamma\) in \ref{cla:d-regular-lattice} has \(b=(2,n)\)
constituents on \(T\), each once.

\begin{proposition}
\label{u4316:main}
For \(n\ge5\) each constituent \(\theta\) has full \(\ESS\).
Only anisotropic planes contribute to \(\psi\) below, with one rational multiplicity-one orbit of rotation weights under even inversions.
At even \(n\) full reflection of trivial spinor norm acts oppositely on corresponding lines.
\end{proposition}
\begin{proof}
\phantomsection\label{u4316:part1}
\hypertarget{gm-rotation-bound}{}For \(a=\lceil j/2\rceil\equiv n\bmod2,\ d_i=2j+3-4i\),
\(D\)-collapse of \(2\delta^\top\) pairs \(2k,2k-2\)
including zero, giving wavefront \((d_i,d_i)_{i=1}^a\)
\cite[Thm.~14.10]{TaylorGGGR}, \cite[Ch.~7]{u4316:cm}.
Lowest coefficients \(\pm1\) of \(p'\)-index and hooks
give \(n_\gamma=1\) \cite[\S15.3]{TaylorGGGR}.

For distinct odd lengths take \(V=\perp E_i\otimes\F_q[X]/(X^{d_i})\)
with nondegenerate \(E_i\), chain form \([X^{d_i-1}]u(-X)v(X)\),
weight \(d_i-1-2h\) on \(X^h\), skew \(e=X\).
Even positive weight sum lifts the grading, spin identifies
\(U=U(\lambda,1)=U(\lambda,2)\).
For \(\psi(u)=\zeta_p^{\operatorname{Tr}_{q/p}\operatorname{tr}((u-I)_2e)}\),
trace duality and Cayley scaled to identity linear term give
\(\Gamma_e=\Ind_U^J\psi\) by \cite[\S5]{TaylorGGGR}.

Here \(E_i\) are planes. Modulo radical the orthogonal centralizer is
\(\prod O(E_i)\) with product determinant \cite[Lem.~7.28, Prop.~7.41, Step~3]{rev:Zhang}.
Odd \(d_i\) give connected spin preimages of rotations by cocharacter parity.
Thus \(-I\) lies in rotations and the component group in \(J\)
is \(C_2^{a-1}\) with trivial \(F\)-action.
Norms give common multipliers, reflections correct determinant and rotations spinor norm,
preserving \(e,\lambda\). Thus graded \(J\)-orbits are \(T\)-orbits
with equal constituent contributions, giving
\phantomsection\label{u4316:sum}%
\(\sum_v[\theta|_{U_v},\psi_v]=2^{a-1}/b\)
over representatives by \cite[(7.20)]{rev:Zhang}.

In \(M=\operatorname{Stab}_T(U,\psi)\) rational rotations \(A\)
have even exponent sum on commuting lifts \(x_i\) of rotation generators
of orders \(N_i=q\pm1\), since \(x_i^{N_i}=-1,\ F(x_i)=-x_i\).
Weights extend to the lifts with values \(v_i\) up to common
sign, \(v_i^{N_i}=\tau\) by \ref{u4311:sign}.
Corrected reflections realize even inversions.
At \(\tau=-1\) each \(v_i\ne v_i^{-1}\), so only full inversion with
all \(v_i^2=-1\) can stabilize nontrivially.
Even \(a\) forces this by \hyperref[u4316:sum]{the sum}.
At odd \(a\) one even orbit exhausts it.
Full reflection preserves \(\theta\) since conjugation on coordinates
negates \(t\) with determinant \((-1)^n\) and unchanged label.
Thus an odd inversion stabilizes, again forcing \(v_i^2=-1\).
Hence \(N_i\equiv2\bmod4\), giving anisotropic planes.

At \(\tau=1\) take anisotropic planes (total sign \((-1)^a\)),
quartic \(\nu\) on \(\mu_{q+1}\) and rotation image \(\ker\prod_i\nu^2\).
For even \(n\) use \cite[Prop.~7.41, Steps~3, 5, pp.~238--242]{rev:Zhang}
for one simple orbit with \(v_i^2=-1\).
Adapt this at odd \(n\) over \(Q=q^l,\ l\equiv1\bmod M_0\)
including \(4p\), Weyl, component and diagram exponents in \(M_0\).
Central \(-I\in W(B_n)\setminus W(D_n)\) acts by scalar on the
extension to \(S_n(-I)\) \cite[p.~166]{rev:Zhang},
fixing all \((\prod S_{d_i},S_n)\)-double cosets.
For distinct inverse pairs off \(\pm1\), Green averaging and Pieri
\cite[pp.~240--241]{rev:Zhang} give up to sign the sum on \(A_l\)
of \(\prod_i\nu_l^{r_i-s_i}\), \(\{r_i,s_i\}=\{j-2i+2,j-2i+1\}\),
with prescribed parity of \(\sum s_i\).
Only full reversal identifies weights by the annihilator, changing parity.
Thus \(D'=2^{a-1}\) distinct weights exhaust \hyperref[u4316:sum]{the sum}.
Indeed the error has Fourier support \(\le2D'\) by the \hyperlink{gm-rotation-bound}{rotation count} and support density
\(\le4a^2/(Q+1)\) by exclusions before restriction.
Uncertainty gives equality for \(Q+1>8D'a^2\), positive by multiplicities.
Traces at rational lifts are quotients of power sums along this progression
\cite[(7.30), Prop.~7.34(a), Lem.~7.31(ii)]{rev:Zhang}
by type \(A\) dual centralizer, preserved grading and one Artin--Schreier sheaf.
Since \((Q+1)/(q+1)\equiv1\bmod4\), weights restrict unchanged,
giving equality at \(l=1\) and transitivity by even inversions.

Even exponent sum gives rational weights. At even \(a\)
corrected full reflection \(h\in M\) fixes their lines.
Conjugation by \(x_1\) preserves grading, \(\psi\) and rotations
but sends \(h\) to \(x_1^2h\), reversing scalars and exchanging constituents.
By transitivity the \(\psi\)-space is simple of character \(\alpha\).
As \(s^2=1\), powers preserve the constituent set by rational staircase and central twists
\cite[Thms.~1.1 and~2.1(3)]{SFTV2025}.
Thus \(\Q(\theta)\subseteq\Q(\alpha)\) by line scalars.
Apply \ref{rev:mult}{\rm (ii)} since \(M\le N_T(U)<T\) and the contributing class is unique.
\end{proof}

In \ref{u4311:sign} put \((\mathbf G,\Phi,\tau)=(\mathbf T,F,e)\).
Take \(1,-1\notin\Sigma=-\Sigma\) with self-reciprocal orbits.
Length \(2h\) gives \(x^{q^h+1}=\tau^h\).
Only \(O_0=\{\iota,-\iota\},\ \iota^2=-1\)
can be self-negative since negation must be the half-turn.
Use staircases \(\delta_i=(j_i,\ldots,1)\) of sizes \(m_i\),
equal on distinct pairs \(O_i,-O_i\) of length \(2h_i,\ 1\le i\le s_1,\ s_1>0\).
Set \(j_0=m_0=0\) for absent \(O_0\).
Then \(n=m_0+2\sum_{i>0}h_im_i,\ \epsilon=(-1)^{m_0}\)
by negative cycles. Regular means all \(m_i\le1\).

\begin{proposition}
\label{u4317:main}\label{u4319:regular}
At \(n\ge5\) all constituents over \(s,(\delta_i)\) have full \(\ESS\).
Allow a sole positive even-length pair \(O,-O=O^{-1}\) with staircase.
At rank four require regular parameters, natural actions and \(\tau=1\) unless positive.
\end{proposition}
\begin{proof}
\hypertarget{gm-two-halves}{}Put \(u=t^2,\ V_0=\ker(u+I),\ Y=V_0^\perp\).
Since \(1\) is absent, \(C_{\SO(V)}(u)\) gives a Levi \(\mathbf L^*\)
containing \(C(s)\) as lifts return \(t\) up to sign.
For a positive pair set \(\epsilon=+,\ m_0=j_0=0,\ O_1=O,\ 2h_1=|O|\).
Here \(-x^{-1}\) is the half-turn since \(x^2=-1\) gives a singleton or \(O=O^{-1}\).
Squaring embeds each \(O_i,\ i>0\), matching \(\phi\) to \(q\)-power
and half-turn to inversion. Over \(x_i^2,\ x_i\in O_i\), exchange
\(x_i,-x_i\) properly on the Hermitian \(2m_i\)-space over \(\F_{q^{2h_i}}\)
by swapping orthonormal bases or singular halves.
In \ref{cla:d-regular-lattice} signed induction at \(\hat s\)
matches parents \(\hat\beta,\hat\theta\) on \(\widehat L,J\)
and constituents \(\beta,\theta\) on \(L,T\) by \cite[Thm.~13.25(ii)]{u454:dm}
and restriction, numbering \(b_0=(2,m_0)\) by \ref{u4315:split}{\rm (iii)}.

For field order \(r,\ q=q_0^r\) descend \(Y\) by the \hyperlink{gm-cycle-descent}{cycle descent} in \ref{u4315:main}
on squares with positive sign, split by even multiplicities.
Orient by reflection and Lang on \(C_{\SO(V)}(u)\).
On \(V_0\) take \(a_0=\lceil j_0/2\rceil\) anisotropic planes \(E_j=\F_{q^2}\)
as in \ref{u4316:main}. Else use descended orthogonal chains
of lengths \(2j_i,\ldots,4,2\), wavefront \(2\delta_i^\top\)
\cite[Thm.~14.10]{TaylorGGGR} since labels agree.
At length \(2l\) use alternating antidiagonal from \(0\ne a=-\bar a\),
weights \(2l-1,\ldots,1-2l\) by twos, forming \(U_L,\psi\) as there.

At \(m_0\le3\) (absent, toral or \(A_3\) at \((3,3)\))
\(\psi\) occurs once in \(\hat\beta\) \cite[Cor.~15.7]{TaylorGGGR}.
Else join centers with the product regular embedding along the derived center.
Lang gives tensor factors modulo common scalars with unchanged adjoint labels
\cite[Prop.~2.6.16]{GeckMalle}, \cite[Thm.~2.1(6)]{SFTV2025}.
Unitary factors give one line each, spin rotation weight \(\xi\)
gives \(b_0\) with opposite scalars at corrected full reflection
\(h_*\in\Spin(V_0)\) for even \(a_0\) by \ref{u4316:main}.

Use descended \(S\) on \(Y\), \(q_0\)-powering on \(E_j\) in norm-rescaled prime-field coordinates.
Thus \(S^r=w\Phi\) with \(w\) conjugating planes, trivial on \(Y\).
Trace and odd powering preserve \(\psi,\xi\).
By the \hyperlink{gm-two-halves}{initial decomposition} and Lang either sign on \(V_0\) works on \(Y\), so \(S\) permutes constituents.
Take tuples \(C\) of chain scalars \(b(c)\) of common norm \(v\in\F_q^\times\),
modulo scalars only for regular parameters.
Entries are independent except at length four, using \(v/y_i\) for \(y_i\) at length two.
Thus \(C\) centralizes rotations and fixes \(\psi\).
With \(O_0,\ |S|=2r\) and \(C\) covers proper diagonals by norms
and \hyperref[u4316:part1]{spinor correction} on one odd chain.
Improper returns require odd \(m_0\), then supplied by \(S^r\).
Each \(\beta\) gives one line \(\ell\) at \(\psi,\xi\).
Else \(|S|=r\) and \(\psi\) selects one constituent and line preserved by tuples,
nonsquare multiplier realizing its order-two diagonal stabilizer.
Thus \(E=(C\rtimes\langle S\rangle)_\beta\) fixes \(\ell\)
and \(\Int(T)b(E)=\Aut(T)_\theta\) by equivariance, fixing the vector node at rank four.

On two-chains take upper entries \(b_i\) of \(b_*\alpha\) in
\((\prod_H\F_{q_0^H})\otimes_{\F_{q_0}}\F_q=\prod_{i>0}\F_{q^{h_i}}\),
\(b_*\in\F_q\), one \(H\) per descended cycle.
Trace surjectivity and \(q_0>2\) give a unit \(\alpha\) of total trace one.
In the resulting \(U_c\), \(\operatorname{rk}(u-1)=2k=2\sum h_i\)
for \(u\ne1\). By base change \(S\) raises \(b_*\) to \(q_0\)
and \(\psi_c=\psi|_{U_c}\) has exponent \(\operatorname{Tr}_{q/p}(2b_*)\).
For regular parameters put \(d=0,\ a'=b\).
Else change \(b\) on \(B\oplus B^\vee,\ d=\dim B\).
Use the top plane of the longest odd chain at \(m_0\ge3\),
else the top two positions of four-chains on one descended cycle (\(d=4H\)).
Use on \(B\) the matrix \(I_{d/2}\oplus vI_{d/2}\) and \(q_0\)-powering times \(\delta\)
on the last coordinate, \(N_{q/q_0}(\delta)=(-1)^{[m_0>0]}\).
At \(d=2\) take the old linear determinant since \(S^r\) conjugates the plane.
At \(d=4H\) take a descended basis with \(\delta^{-1}\) also on the penultimate coordinate.
With multiplier-dual this preserves determinants, orders and transport,
giving \(a'\) and the \hyperref[u4315:part4]{lifted cocycle} \(u:E\to T\)
of \(a'b^{-1}\), trivial at \(d=0\).

In \(\Omega=T\rtimes_b E,\ D=C_\Omega(T)\) extend \(\beta\) to \(L\rtimes_b E\)
by \(V_\beta\) normalized on \(\ell\).
For \(d_*=(t_1^{-1},e)\in D\) the tuple with possible \(w\)
acts properly on \(Y\), hence on \(V_0\).
Thus \(t_1\in L,\ V_\beta(d_*)=\omega(d_*)I\).
Now \(h_e=(u(e),e)\) acts by \(a'(e)\) preserving \(\psi_c\),
faithfully modulo scalars by construction at \(d=0\),
by the \hyperlink{gm-radical-action}{radical calculation} below otherwise, with \(p'\)-field kernel.
Thus \(H=(D\times U_c)\rtimes h(E)\) supplements \(T\),
meeting it properly in \(L\) or a line stabilizer.
Extend \(\omega\psi_c\) trivially over \(h(E)\) to \(\lambda\).

Then \(K=\Q(\lambda|_{H\cap T})\) contains \(\zeta_p\) and
\(\omega(d_*)=\lambda(d_*h_e^{-1})=V_\beta(t_1^{-1})|_\ell\),
including the scalar at \(h_*\) by combining \(S^r\) with correcting rotation.
Thus \(\lambda\) and the data selecting \(\ell\) are \(K\)-valued.
For \(\sigma\in\Gamma_K\) of odd exponent \(z\),
\(\hat\beta^\sigma=\hat\beta\nu\) with \(\nu\) dual to \(\hat s^{z-1}\),
central in the dual Levi since \(\hat s^2\) is, by type \(A\) rationality
and \cite[Thms.~1.1 and~2.1(3)]{SFTV2025}.
It kills \(U_L\) by coprimality and \(\Spin(V_0)^\Phi\) at \(m_0>3\)
by perfection, so lines correspond.

Varying \(y_i\in\mu_{q^{h_i}+1}\) alone gives determinant \(y_i^{\pm2}\) since
\(2-4=-2\), lifting to \(t_1\in L\) by even cocharacter sum.
Thus \(\nu(t_1)=1\) by its line scalar.
Both signs above \(x_i^2\) give determinant parameter \(x_i^{z-1}\)
by repeated dual coordinates, central lifts agreeing on \(L\).
Hence \(x_i^{2(z-1)}=1\).
Restore \(\iota\) by common sign if present and exchange mismatches by the \hyperlink{gm-two-halves}{same decomposition}.
Lang returns the parent modulo quotient twists.
Thus \(\ell\) selects \(\beta\) again and \(\tr V_\beta\) is \(K\)-valued.

Use \ref{rev:rotation} with \(r\) factors since \(w\) fixes the flag off \(V_0\).
Use tuple conjugation transported by \(S^j\) in position \(j\) and shift for \(S\),
with relations by \(P^r=\operatorname{diag}(w)\). Restrict to \(E\).
Since \(e\) from \(d_*\) acts by \(\Int(\widehat t_1)\) even for \(S^r\),
this extends \(\theta\) over \(K\) in values with scalars \(\omega\),
hence trivial common returns.

\hypertarget{gm-radical-action}{}At \(d>0\) use \ref{rev:b-line} at the fixed first vector of \(B\).
Exclude \(S\) on the last dual by the largest invariant factor of
\(x\mapsto\delta^{-1}x^{q_0}\) (order \(|S|\) by norm).
Nonzero entries on odd middle planes and first positions at lengths \(\ge6\)
kill their scalars. At two take \(v_-\ne0\), forcing \(y_i=1,\ b_i=0\)
by \(y_i(v_++b_i v_-,v_-)\). Fit the norm opposite the last dual.
Thus stabilizer \(D\) gives faithfulness and occurrence.

At \(d=0,\ n=2k+m_0\), use \(S^2\) instead of \(S\) only at \(m_0=1,\ r\) odd,
retaining \(D(H\cap T)\) since \(w\) is improper.
Diagonalize Hermitian planes modulo \(D\) for \ref{u454:main}{\rm (ii)}.
Each \(h_i=1\) uses four roots of \(x^{q+1}=\tau\),
the extra plane two, singular halves having \(h_i\ge2\).
At \(n=4,\ q<9\) two pairs need eight roots beyond
\(\pm1\) since \(\tau=1\). Here \(a=b_0=2^{1-m_0}\) and
\(a\theta(1)\ge|T|_{p'}/(q^nB)\)
since singular halves replace \((q^h+1)^2\) by \(q^{2h}-1\).
Apply \ref{u454:main} up to sign by \ref{u4179:twist}.
\end{proof}

\subsection{Mixed series and rank four}\label{rev:odd-D-mixed}

\begin{proposition}
\label{u4321:mixedall}
In \ref{u4311:sign}, for \(n\ge5,\ F^*(t)=-t\)
and scalar and nonscalar roots, \(\chi\in\mathcal E(T,s)\)
has \(\ESS\) over \(\Aut(T)_\chi\).
\end{proposition}
\begin{proof}
After \ref{u4322:individuals} and \ref{u461:main}
use staircases on self-reciprocal orbits of lengths
\(2h_i\) and a label on \(V_+\) over \(\F_{q^2}\),
\(2a=\dim V_\pm\), toral for \(a=1\) or cuspidal for \(a=d^2>1\).
Write \(\mathbf G=\mathbf T,\ \ker\pi=\langle z_0\rangle\),
\(D=J/TZ(J),\ X=\chi^D\), with \(|D|=|Z(T)|\).

\hypertarget{gm-mixed-twists}{}For field order \(r,\ q=q_0^r\) we have \(\Sigma^{q_0}=\pm\Sigma\),
necessarily minus with odd \(r\) outside symmetry \(\Sigma=-\Sigma\)
since \(\Sigma^q=-\Sigma\).
\phantomsection\label{u4320:part3}
Put \(m=|s|=|t|\) by \(V_+\ne0,\ m_o=m_{2'}\).
Then \(m_2\mid2(q+1)_2\) by \(x^{q^{h_i}+1}=(-1)^{h_i}\).

\phantomsection\label{u461:part6}
Take \(\rho\in\Irr(J\mid\chi)\) at \(\widetilde s\) in \ref{cla:d-regular-lattice}.
Equal scalar determinants give two components, doubled under symmetry
by \ref{u4312:exact} since \(-I\in C_{\SO}(t)^\circ\).
Commutators at a simply connected lift embed \(A_s=\pi_0C(s)\)
equivariantly in the dual center. Components fix the unique labels.
Thus \(|X|=[\rho|_T,\rho|_T]=|A_s^{F^*}|\),
namely \(|Z(T)|\) under symmetry, two otherwise
\cite[Lems.~3.10, 3.12]{u461:am}, \cite[2.6.14--2.6.22]{GeckMalle}.
By \hyperref[rev:common-returns]{Jordan equivariance}
\(\Gamma_{E_m}\) preserves \(X\), twisting \(\rho\)
by the dual of \(\widetilde s^\sigma/\widetilde s\).

Take \(\chi\) fixed by the pinned stabilizer \(A\) of \(X\)
\cite[Thm.~A]{u4320:spath}. A graph return requires symmetry,
else equal determinants on the \(F^*\)-exchanged \(V_\pm\)
exclude improper rational centralizers of \(t\) modulo sign.
Also \(|Z(T)|=2\) then, since graph \(\gamma\) exchanges central
characters over \(\omega(z_0)=-1\) at order four by \ref{u4311:sign}.
For \(F=\gamma^{e_0}F_q\) choose \(\Phi_0=\gamma^jF_{q_0}\)
inducing a generator \(F_0\) of \(A\), with \(\Phi_0^r=F\)
unless \(\gamma\in A\). Then take \(\Phi_0^r=\gamma F\)
since split type forces \(q^n\equiv3\bmod4\) and odd \(r\).
Thus \(|A|=r,2r\) respectively, with \(q_0\)-powering on the swap-fixed hyperplane.

\phantomsection\label{u4320:part6}
Use \(\Omega=T\rtimes A\) under symmetry.
Otherwise \(D_\chi\) annihilates \(\langle z_0^*\rangle\)
by \cite[Thms.~3.10 and B]{u4320:spath}, hence is generated
by the class of \(z_0\) since both kernels represent \(e_1\)
with integral pairing. At \(|Z(T)|=2\) this class vanishes
since \(F\) exchanges the other central elements.
Take \(N=\{x\in\mathbf G:F(x)x^{-1}\in\langle z_0\rangle\}\),
\(\Omega=N\rtimes\langle F_1\rangle\) with \(F_1=\Phi_0^{r+1}|_N\)
of order \(r\) by \(F^2|_N=1\).
Lang gives the stabilizer, \(\Omega/T\) cyclic and \(C_\Omega(T)=Z(\mathbf G)\).

\begin{itemize}
\item[(i)] In the symmetric case put \(d=(q_0^2-1)_2,\ K=E_{dpm_o}\).
Take all extensions \(\mathcal X\) from \(X\) to \(N=T\rtimes(A\cap\langle\gamma\rangle)\).
Complex conjugation \(c\) times \(\gamma^n\) preserves \(X\) by
\ref{u461:oddextension}, \cite[Rem.~2.7 and Fact~2.9]{AroteMishraDuality2024}
since Prasad differs by a diagonal. For \(N=T\) this inverts
the regular translations \(D\) by exponent two at even \(n\), graph inversion otherwise.

For \(N>T\) both constituents are graph-fixed.
Put \(b=n\bmod2\), take \(z\in Z(\mathbf G)\) moved by \(F\)
acting there as \(\gamma\). Thus \(z\) generates coinvariants,
\(z^2=z_0^b,\ z\gamma(z)=z_0^{1-b}\).
Solve \(F(x)=zx\), so \(l=zx\gamma(x)^{-1},\ h=z^{-b}x^2\in T\).

Set \((\mathcal D Y)|_T=Y\circ\Int(x)\),
\((\mathcal D Y)(\gamma)=i^{1-b}Y(l\gamma)\).
By \(l\gamma(l)=z_0^{1-b},\ xlx^{-1}l=h\gamma(h)^{-1}\),
this swaps fibers with \(\mathcal D^2=\varepsilon^{1-b}\)
modulo \(Y(h)\)-conjugacy for sign twist \(\varepsilon\).
Thus \(\mathcal D,\varepsilon\) act regularly, commuting,
inverted by \(c\) as \(c\mathcal Dc=\varepsilon^{1-b}\mathcal D\).

Coefficient actions fixing \(i\) and preserving \(X\) commute
with translations, hence are translations of square one by commutation
with inversion. By the \hyperref[u4320:part3]{half-turn} \(m_2\mid d\).
Thus \(1+(d/2)\mathbb Z_2\) preserves \(X\), only negating roots
of two-part \(d\), exchanged properly with equal labels by the \hyperlink{gm-two-halves}{decomposition} in \ref{u4319:regular}.
Squaring fixes \(\mathcal X\) under \(1+d\mathbb Z_2\).
Odd inertia over \(K\) fixes \(X\) pointwise by odd order
at primes dividing \(pm_o\), by \ref{rev:bc-extension}{\rm (i)} elsewhere.

Since \(A_{2'}=\langle\gamma^{e_0}F_{q^{1/r_{2'}}}\rangle\),
\ref{u439:extension}{\rm (ii)} extends \(\chi\) over \(A\) with values in \(E_{d|A|_2pm_o}\),
in \(K\) on \(TA_{2'},N\) by inertia.
Apply \ref{u4111:phase} with \(k=|A|/r,\ b=d\).
Nontrivial odd parts give negative \(q_0\)-cycles by inversion,
realizing \(m_o\) in rank \(\le(n-2a)/2\) by pairing \(x,-x\).
Complete by discriminant in \(\ge n+2a-1\ge7\) dimensions,
\(2n-1\ge9\) at \(m_o=1\).

\item[(ii)] In the nonsymmetric case choose in \(C(\widetilde s)\)
diagonal hooks on unitary staircases and the final scalar
plane torus preceded for \(a=d^2>1\) by negative cycles
\(2d-1,2d-3,\ldots,3\) over \(\F_{q^2}\).
These give multiplicity \(\pm1\): the longest rim hook
leaves the inner staircase \cite[Ch.~I, \S7]{MacdonaldSymmetric},
\cite[\S4.4]{u4313:dvv}, while the unique longest cohook
of \(\binom{0,1,\ldots,2d-1}{\varnothing}\)
moves \(2d-1\) to zero below. Cancel common zero and shift
for \(d-1\) \cite[Thm.~3.2(b)]{LM2016}.

Enlarge the final plane and its \(F^*\)-image
to an orthogonal four-space, giving dual Levi with primal
groups \(\widehat L,L\).
Now \(\widetilde s\) is regular there, giving signed torus
induction \(\tau\) with \([\rho,R_{\widehat L}^J\tau]=\pm1\)
by transitivity and Jordan decomposition.
Reflection times its \(F^*\)-image realizes the
\hyperref[u461:part6]{second component}.
Thus twists coincide by \ref{cla:d-regular-lattice}
and no other twist contributes.
Diagonal exchange forces rows \((u,v),(v,u)\) between
constituent pairs, \(u+v=\pm1\) by restriction.
Hence \(\Gamma_{E_m}\) permutes both pairs alike
\cite[proof of Thm.~16.4]{SchaefferFryTaylor2023}.
A Gelfand--Graev character singles out one constituent below
\cite[(11.15) and Prop.~15.4]{TaylorGGGR}.
Coefficient changes use weights \(1,0,0,-1\)
in \(\SO_4\) at prime-field scalars as in \ref{u4306:kummer}.
Thus the spin cocycle lies in \(\langle z_0\rangle\),
giving a \hyperref[u4320:part6]{stabilizing diagonal}.
Hence both pairs are pointwise fixed.

For \(\kappa(x)=-x^{q_0}\) retain one Hermitian line per
nonscalar \(2H\)-cycle by the \hyperlink{gm-cycle-descent}{cycle descent} in \ref{u4315:main}.
Lift rotation generators to \(y_H\) with
\(\Phi_0(y_H)=z_0y_H,\ y_H^{q_0^H+1}=z_0^H\)
by connected spin preimage and squaring a lift of \(-I\) plane by plane.
Thus \(F(y_H)=z_0y_H\) by odd \(r\), and \(v=(y_H)_2\)
satisfies \(v^m=1\) since \(x_H^{q_0^H+1}=(-1)^H\) and \(2\mid m\).

Use the full torus \(\mathbf D\) dual to all Hermitian lines
and a scalar-space torus. Take \(F(b)=z_0b\) in \(Z(\mathbf J)\)
by Lang and \(\lambda\) dual to \(\widetilde s\) on \((\mathbf D Z(\mathbf J))^F\).
On the unique \(\chi\)-summand of \(\rho\) represent \(v\) by
\(P_\rho(vb)\lambda(vb)^{-1}\eta,\ \eta^2=\lambda(v^2),\ \eta\in\mu_m\).
The square is \(P_\rho(v^2)\) by agreement at \(b^2\).
The \hyperlink{gm-mixed-twists}{initial twists} cancel, extending over \(N=T\langle v\rangle\)
with values in \(E_m\). Prescribe this and \ref{u461:oddextension}
over \(A\) by twisting since the indices are coprime.

Reserve a split plane \(P\) and a plane \(P'\) completing the sign
in dimension \(2n-\sum2H\ge4\).
Take \(B=\langle z_0,y_H,u\rangle\), including \(u\)
lifting \(-I\) on \(P\) only at \(4\mid m\).
Set \(\alpha(z_0)=-1,\ \alpha(y_H)=x_H,\ \alpha(u)=i\)
when present by disjoint supports, power relations and \(u^2=z_0\).
Extend by the upper scalars on \(Z(\mathbf G)\) since \(P'\)
excludes scalar \(-I\) in the image of \(B\).
On \(B\cap T\) the odd image has order \(m_o\) by index two.
For \(4\mid m\) some \(H\) is odd, \(m_2=2(q_0+1)_2\).
Use \(u\in T\) at \(m_2=4\) by square \(-1\),
else \(uy_H\in T\) by nonsquare spinor norms, realizing \(m_2\).

Since \(\Phi_0^2\) fixes \(B\), extend trivially at \(F_1\)
on \(H=Z(\mathbf G)B\langle F_1\rangle\).
Thus \(TH=\Omega,\ H\cap T\) abelian with field \(E_m\).
In \ref{rev:b-line} at a singular line of \(P\)
use a generator of \(\F_q^\times\), with base orthogonal
coordinates zero or one on \(P'\), leaving nonzero norm
for the last negative block. Choose nonzero entries
by trace and norm since \(r\) is odd.
A return fixes the generator up to sign, excluding sign
and field by odd \(r\), then rotations by field embedding.
Hence stabilizer \(Z(\mathbf G)\) gives occurrence.\qedhere
\end{itemize}
\end{proof}

\begin{proposition}
\label{u4322:main}\label{u4322:individuals}\label{u4279:D}
In \ref{u4311:sign} each \(\chi\in\mathcal E(T,s)\) with a positive pair
has \(\ESS\) over \(\mathcal A(T)_\chi\).
\end{proposition}
\begin{proof}
By \ref{u4312:main}{\rm (iv)} retain \(\Sigma=-\Sigma,\ -O=O^{-1}\)
on all positive pairs. On \(O\) the involution \(x\mapsto-x^{-1}\)
is a shift, so odd length implies \(x^2=-1,\ |O|=1\).

\begin{itemize}
\item[(i)] If one pair fills \(V\), retain
staircases by \ref{rev:domino-all}{\rm (i)}. Use \ref{u4319:regular}
at even length. Otherwise \(T\) is split. For even \(n\)
use \ref{u4318:qi} since exchanging halves properly inverts
the connected centralizer's central torus.
At odd \(n\) restrict \cite[Prop.~7.7, pp.~156--158]{rev:Zhang}.
Zero staircase content makes \(e(\lambda)+h\) even,
so \(\mu=(n)\) gives linear lower character.
Replace \(H\) by \(\langle Z(\widetilde M),\varphi,j\rangle\)
and pull back. This supplements \(T\) since \(M\) covers \(\mathrm{PGL}_n(q)\),
retaining scalars and rational restriction.
Omit \(j\) for occurrence up to sign by \ref{u4179:twist}{\rm (i)}.
In \ref{rev:b-line} at \(e_1\) use \(\alpha e_2+f_3+ce_3\)
with \(\F_p(\alpha)=\F_q\) and required norm \(c\).
Returns fix \(\alpha\), then equate the half-scalars, leaving common scalars.

\item[(ii)] Otherwise repeat the block argument of \ref{u4279:U}{\rm (ii)}
with \(G=T,\ J\) the three-coordinate group of \ref{cla:d-regular-lattice},
\(\rho\in\Irr(J\mid\chi)\) over \(\hat s\).
Use the same chambers on positive pairs \(W_i=X_i\oplus Y_i\),
\(k_i=\dim X_i\), with distinguished complement \(W\).
A cross root moves the decomposition. In its stabilizer \(K\)
take \(K_0\) over proper block similitudes of common multiplier.
Lang on \(\ker u\) gives all even sign changes and equal-block permutations.
Flag jumps force \(K\cap P_c=K_0\cap P_c\) since preserving halves gives
determinant \(\mu^{k_i}\) at multiplier \(\mu\).
For common Levi \(\hat L\), \(J=G\hat L\) by connected intersection.
Single-block coroots give \(\mathbf K_0^*\le\mathbf J^*\).
As \(C(\hat s)\) preserves oriented halves, the same \(\tau\)
induces irreducibly on \(J,K_0\) \cite[Thm.~13.25(ii)]{u454:dm}.
Stabilizing the latter series would centralize \(\hat s\) after dual correction
since permutations and hyperbolic swaps (reflection on \(W\))
act alike on roots and coroots. Thus inertia preserves halves and lies in \(K_0\).

Walls \(x_i=0,\ x_i=\pm x_j\) cost \(k_i\dim W,\ k_i k_j\)
by \ref{u488:part2}, even by uniqueness of the quartic pair.
Thus \ref{u465:relative} embeds \(\eta=\Ind_{K\cap P_c}^K\tau\) by identity.
Descend as in \ref{u4279:U} by common twists and multiplicity-free restriction
\cite[Thm.~3.6 and \S4]{SFTV2025}. Actions, coefficients and twists power
roots up to sign and frame, preserving pairs and partitions by type \(A\) uniformity.
Thus matches align by signed exchanges correcting determinant on \(W\).
Alignments differ in the Levi by properness on \(W\), rationally by Lang
there and on \(\ker u\), recovering identical labels including degenerate signs.
Use \ref{u4322:descent}{\rm (ii)--(iv)}.\qedhere
\end{itemize}
\end{proof}

\begin{proposition}
\label{u460:same}\label{u462:labels}\label{u4103:all}
\label{u469:main}
In \ref{u4311:sign} all characters in \(\Irr(T)\) or \(\Irr(\Omega_{2n}^\epsilon(q))\)
have natural \(\ESS\) (assume \(e=1\) in split rank four).
\end{proposition}
\begin{proof}
\hypertarget{gm-two-planes}{}Let \(N=T,\ n=4\), both scalar spaces planes and the other roots
distinct in self-reciprocal orbits. Simultaneous reflection
inverts both plane tori. Thus \(Z(C(s))^\circ\) acts trivially on
their sum \(V_c\), by reciprocal scalars on \(V_{\rm ns}=V_c^\perp\),
identifying only \(x,-x\) under symmetry since reflection corrects determinant.
Symmetry exchanges two orbits of length two by the half-turn before \ref{u4319:regular}.

The torus centralizer thus has type \(D_2\) with negative tori of ranks \(2\)
or \(1,1\), replaced under symmetry by a unitary plane.
For dual Levi \(R=\mathbf R^F\) use the match \((\Omega,H_0,X,S_0)\)
of \cite[Prop.~7.3 and Lem.~4.20, Step~4]{rev:Zhang},
\(R=N\cap H_0,\ \rho=S_0|_R\) giving \(\chi\) by signed induction.
Then \(H_0\) preserves both spaces, its field kernel centralizing the connected
Levi center by inner and graph corrections fixing dual directions.

On \(L_0=(\mathbf R_{\rm der})^F\) the roots \(e_1\pm e_2\)
and any extra \(x/(-x)\) give \(-1\), hence adjoint involutions
on \(\SL_2(Q)\) factors, \(Q=q,q^2\) \cite[Prop.~4.6]{SFTV2025}.
Regular \(\GL_2(Q)\)-parents at \(x,-x\) split by quadratic self-twist.
Nonzero unipotent weights occur once \cite[Thm.~10.7]{DeligneLusztig1976}.
Nonsquare diagonals exchange halves, so each gets one square class,
hence is \(E_p\)-valued since odd powering scales roots.

For \(a\mid\rho|_{L_0}\) take such a weight product \(\Psi\) on \(U_0\).
Square classes give \((H_0)_a\)-stable pair class and \(I_R(a)=ZL_0\),
\(Z=C_R(L_0)=Z(R)\) by opposite roots.
Borel multipliers give stabilizer \(Z(L_0)U_0\) by trace duality.
Thus \ref{rev:mult}{\rm (ii)}, \ref{u4183:clifford}{\rm (ii)} match \(X\) to the
\(\Psi\)-line on \(H_1=(H_0)_{U_0,\Psi}\) with \(N\cap H_1=ZU_0\)
since \(\Psi\) selects \(a\). Put \(D=C_\Omega(N)\).

Write \(U_0=U_cU_b\) on \(V_c,V_{\rm ns}\), \(U_b=1\) outside symmetry.
In \ref{rev:b-line} at \(e_0,f_0\) of \(V_c\), \(U_c\) is its line radical
with weight \(v_c\) on \(W_c=\langle e_0,f_0\rangle^\perp\cap V_c\),
\(c_0=Q(v_c)\ne0\) by anisotropy or two nonzero coefficients.
Then \(H_1\) fixes \(\langle e_0\rangle\), so \(H_1=U_cH_2\)
with \(H_2\) fixing the opposite line. Normalizing at \(e_0\)
fixes \(v_c\) with multiplier \(c_0/\sigma(c_0)\) at field part \(\sigma\).
Keep \(H_2\) and \(U'_c\) on \(\F_q v_c\), retaining scalars and returns
by \(D\le H_2\) and surjectivity of \(\operatorname{Tr}_{q/p}(2c_0t)\).

Take \(l\in W_c\cap v_c^\perp\) with \(Q(l)/c_0\) generating the field
as in \ref{u457:main}. Fit the required norm on \(w=v_c+l+v\)
using nonzero torus entries in \(v\in V_{\rm ns}\) by trace and norm
or two nonzero summands, on a unitary plane \(v=(a,b),\ b\ne0\) by trace.
A return fixes \(Q(l)/c_0\), thus \(V_c\) pointwise without field action.
The \hyperlink{gm-two-planes}{two-plane construction} leaves torus multiplications fixing nonzero entries, or unitary Borel
diagonal \((z,\bar z^{-1})\) with \(z\bar z=1\) by \(\Psi|_{U_b}\).
Thus \(z(a+sb,b)=(a,b)\) forces \(z=1,\ s=0\).
Scalar action centralizes perfect \(N\), so stabilizer \(DU'_c\)
acts as prescribed by \(B(w,v_c)=2c_0\). Use \ref{rev:b-line}{\rm (iv)} on \(U'_c\).

Now \(N=\Omega_{2n}^\epsilon(q)\) gives \(e=1\) by \ref{elem:universal-pullback}.
Use \ref{u4322:individuals}, \ref{u4307:main}, \ref{u4318:qi}
for positive pairs, unipotents and two signs alone respectively
(type \(I(a,b)\) by simultaneous reflection). Retain unitary staircases
and scalar cusps or planes by \ref{rev:domino-all}.

Without scalar roots use \ref{u4315:main} unless \(\Sigma=-\Sigma\),
when multiplicities determine opposite labels.
Apply \ref{u4316:main} for the sole quartic orbit
(\(n\) triangular), \ref{u4319:regular} otherwise.
Rank four then requires distinct pairs and plus type
since only one orbit can be negation-fixed,
excluding multiplicities three and one.
In mixed cases both signs at rank four force two planes
and distinct remaining roots, as in the \hyperlink{gm-two-planes}{two-plane case}.
Thus \ref{u4321:mixedall} finishes \(e=-1\)
since Frobenius exchanges signs.

For mixed \(e=1\) take \(G=\SO(V),\
\gamma=I_V(\alpha,\mathcal U)\) over \(\theta\).
Use \ref{rev:d-insertion} from a \(\GSO(V)\)-parent by \ref{cla:d-regular-lattice}.
The dual Levi contains the centralizer upstairs, so signed induction preserves
labels and commutes with restriction by trivial kernel
\cite[Thm.~2.1(4),(6),(7), Props.~4.1, 4.6]{SFTV2025}.
Apart from split planes the scalar factors have dimensions
\(2d^2\) and signs \((-1)^d\) \cite[\S\S2--3]{u4304:wang}.
Without split planes the parent and insertion label are cuspidal.
Indeed no split cocharacter comes from unitary centers
or anisotropic planes modulo scalars.
Thus parabolic restriction would cut the centralizer properly,
excluded by \ref{rev:d-hc} and staircase cuspidality
\cite[\S4.4]{u4313:dvv} since \(F^*\) preserves signs.
Restriction preserves radicals.

Use \ref{u4305:main} with no split plane or two, two giving a split scalar centralizer
upstairs and hence Borel label \(1,\epsilon\) for quadratic \(\epsilon\).
For a sole sign on a split plane use \ref{u4312:main}{\rm (iv)}.
With exactly one split plane among two signs,
the connected centralizer upstairs preserves its singular
lines. Thus the parent is induced from a line parabolic
\cite[Thm.~3.3.22]{GeckMalle}, giving
\(\Ind_P^G\beta\) on restriction by multiplier surjectivity.
Here \(\beta\) is irreducible by connected residual centralizer
\cite[Lem.~4.8]{SFTV2025}, with line label \(1\)
or \(\epsilon\) and unique residual cusp in its series.
The spinor twist changes the split sign and the line label.
Hence \(\gamma\delta\) is absent and
\(\theta=\gamma|_N,\ \eta=\beta|_{P\cap N}\)
are irreducible with \([\theta|_{P\cap N},\eta]=1\)
by multiplicity-free restriction and \(G=NP\).
Return the line by \(N\), correcting determinant by
reflection and spinor norm by scaling.
Returning \(\theta\) returns \(\gamma\) by split sign,
thus \(\eta\) by residual uniqueness and determinant
correction on the opposite space.
Conversely \(\eta^\sigma=\eta\) forces
\(\beta^\sigma=\beta\) by line label.
Extend the dual conjugator by identity on the plane,
giving \(\gamma^\sigma=\gamma\)
by \cite[Thm.~C(i)]{SchaefferFryTaylor2023}.
Apply \ref{rev:mult} to the self-normalizing parabolic.
\end{proof}

\subsection{Even characteristic and triality}\label{sec:evenorthogonaleven}\label{subsec:evenorthogonaleven:ordinary}
For \(q=2^f,\ n\ge4\) identify \(D_n^\pm(q)=\Omega_{2n}^\pm(q)\)
by central isogenies bijective on points (kernel of scheme order dividing four)
\cite[Prop.~9.15 and Table~9.2]{MalleTesterman}, \cite[Prop.~1.4.13]{GeckMalle}.
Use both data for triality.

\begin{lemma}
\label{red:even-d-centralizer}
By {\rm \citeby[Lemma~8.1]{rev:Zhang}}, for semisimple \(s\ne1\) with geometric eigenspaces \(V_a\), the connected centralizer
\(C(s)=\SO(V_1)\times\prod_{\{a,a^{-1}\},\,a\ne1}\GL(V_a)\)
is a proper Levi. Natural graph stability requires \(V_1\ne0\)
since inverse transpose on paired spaces gives Dickson invariant
\(\operatorname{rank}(g-I)\equiv0\bmod2\)
\cite[Thm.~11.43]{TaylorClassical}.
\end{lemma}

\begin{proposition}
\label{rev:even-d-natural}
For \(N=\Omega_{2n}^\epsilon(q),\ (n,q)\ne(4,2)\),
\(\chi\in\mathcal E(N,s)\) has \(\ESS\) over its natural
graph and field stabilizer \(B\).
\end{proposition}
\begin{proof}
Use \(B\) alone for \(1_N\). By \ref{u489:levi}, \ref{u461:main}, \ref{red:even-d-centralizer}
retain \(M=R_0\times\prod_i\GU_{m_i}(q^{h_i})\) dual to \(C(s)\),
\(R_0=\SO(V_1),\ 2a=\dim V_1\).
Then \(\chi=\pm R_M^N(\theta_0\boxtimes\beta_*)\)
by \cite[Thm.~3.3.22]{GeckMalle}, \cite[Thm.~2.1(4),(7)]{SFTV2025},
with staircases as in \ref{u493:odd}.
Here \(V_1\) is absent, anisotropic planar or carries the unique cusp
at \(a=b^2,\ b\ge2\) \cite[p.~264]{rev:Zhang}.

Use \cite[Prop.~8.2, Cases~1--2, pp.~254--258]{rev:Zhang},
also at split rank four with natural generators.
For field order \(r,\ q=q_0^r\) the complement \(B\) fixes both labels,
generated by corrected \(q_0\)-power \(F_0\) and at \(a>0\) commuting symmetry
\(j\) on \(V_1\), \(F_0^r=1\) or \(j\). At \(s=1\) take the standard complement.
For \(M<N\) extensions over \(B\) transfer with common returns by
\cite[Lem.~4.20, Step~4]{rev:Zhang}. Twist both by the Gallagher factor
prescribing the inflated lower extension, killing central kernel by common scalars.
Take the extension and \(T,\lambda\) in \ref{u493:odd}, field \(E_m,\ m=o(s)\),
trivial at \(j\). At \(a\le1\) take trivial scalar data, \(H=T\rtimes B\),
extending \(\lambda\) trivially.

At \(a\ge4\) use \(a-1\) hyperbolic pairs over \(\F_{q_0}\) with \(j\) on the last plane
\cite[pp.~256--257]{rev:Zhang}. Normalize the swap by reciprocal rescaling
using unique square roots, giving \(F_0=\varphi^{f/r}j^e\) on \(R_0\).
Pull back \ref{red:even-d-unipotent}, moving roots to
\(e_1-e_2,e_2-e_3\) by \((e_3,-e_2,-e_1,e_4)\) at split rank four.
Write \(x_{ij}(t)=I+tE_{ij}\) with inverse transpose on duals.
The corrected lift to power \(f/r\), adjusted by \(j\), gives \(h=x_{13}(t)F_0\).
Thus \(\langle u,j,h\rangle,\ u=x_{12}(1)x_{23}(1)\),
covers \(B\) with intersection \(\langle u\rangle\).
Tensor for \(H=T\langle u,j,h\rangle\) with common returns and normal field \(E_m(i)\).

At \(a\ge4\) or repetitions take pairs \(e_i,f_i\) for \(i=1,3\),
also \(2\) with \(u\), by \ref{u490:reserve}.
In \ref{rev:b-line} at \(e_1\) use \(ce_3+bf_3+v\)
with \(c\) normal over \(\F_2\), \(v\) nonzero on torus blocks
and moved by \(j\) when present. Fit the norm by \(b\).
Modulo \(e_1\), \(x_{13}(t)\) disappears, so \(c\) excludes field powers,
\(v\) excludes rotations and symmetry.
Since \(u\) adds \(e_2\) to \(e_3\) and fixes \(f_3\) there,
only \(u^2=x_{13}(1)\) can remain, of parameter \(f_3\)
and prescribed value \((-1)^{\operatorname{Tr}_{q/2}c}=-1\).

Otherwise \(M=C_{q+1}^a\times T,\ \chi(1)=|N|_{2'}/|M|\)
\cite[Prop.~7.4]{DeligneLusztig1976}.
At \(q=2,\ n\le10\) use \ref{rev:cyclic-coset-two}
by \(|B|\le2,\ c(\chi)\mid m\le3^{10}<3\cdot5\cdot7\cdot11\cdot13\cdot17\).
Else use \ref{u454:main}{\rm (i)} on \(T\rtimes B^2\) omitting the scalar plane.
Regularity allows \(q/2\) nonscalar singletons at most.
If \(F_0^{2r/(2,r)}=j\ne1\), then \(a=1,\ 2\mid r\),
so \(2\mid n-1\) by \ref{u490:reserve} and \(n\ge5\).
Apply \ref{u4179:twist} up to sign.
\end{proof}

Let \(N=\Spin_8^+(q),\ q=p^f>2,\ S=N/Z(N),\
D=\operatorname{InnDiag}(S),\ V=D/S,\ b_0=|V|=(2,q-1)^2\).
For \(\chi\in\mathcal E(N,s)\) take nilpotent \(B\le\Out(N)_\chi\)
with graph image generated by pinned triality \(\tau\).
Put \(\varphi=F_p,\ C=C_{\mathbf N^*}(s)\).

\begin{lemma}
\label{u471:center}\label{u464:types}
\begin{itemize}
\item[(i)] Then \(\chi\) descends to \(S\) and up to diagonal conjugacy
\(B\le\langle\varphi,\tau\rangle\). Unipotent \(\chi\) satisfy \(\OSSS\).
\item[(ii)] For \(s\ne1\) with \(C\) in a proper Levi,
\(C^\circ\) has type \(\varnothing,A_1,A_1^3,A_2\).
Disconnected \(C\) has toral identity component of index four.
Otherwise \(\chi\) has a unique \(B\)-stable extension to \(D\) with unchanged field.
\end{itemize}
\end{lemma}
\begin{proof}
At odd \(p\) triality cycles nontrivial central characters and
\cite[Lem.~7.4]{rev:Zhang} gives conjugation. At two \(N=S\).
Lift by \ref{elem:universal-pullback}. For nontrivial unipotents,
field-fixed hence here triality-fixed, restrict \ref{cla:odd-d-unipotent}
to \(S\rtimes\langle\varphi,\tau\rangle\) and \(H=\langle u,h,\tau\rangle\),
\(H\cap S=\langle u\rangle,\ Y(u)=i\).
Then \(\Hom_{\langle u,h\rangle}(Y,X)\ne0\) by {\rm (ii)} there at odd \(p\),
at two by \ref{rev:even-d-natural} with \(T=1\), no symmetry and \(Y(u^2)=-1\).
Use \ref{u4137:select}{\rm (ii)} at index three over \(\Q(i)\), restricting to \(B\).
Trivial \(\chi\) is immediate.

For {\rm (ii)} use \ref{red:even-d-centralizer} at two,
\cite[Props.~7.5--7.6, pp.~149, 151--152]{rev:Zhang} otherwise.
Triality cycles the three Weyl classes each of \(A_1^2,A_3\).
Any \(b\in B\) with nontrivial diagram acts affinely on extensions
with \(1-b\) invertible on \(\Irr(V)\).
Thus \(B,\Gamma_{\Q(\chi)}\) fix its unique fixed point.
\end{proof}

For \(s\ne1\) take \(C\) in a proper Levi by \ref{u472:qi}, \ref{red:even-d-centralizer}.

\begin{lemma}
\label{u4140:field}
Let \(X\) extend an irreducible of \(S\) over field and triality maps,
allowing also \(S={}^3D_4(q)\) at any \(q\) with \(q\)-powering acting by triality.
\begin{itemize}
\item[(i)] For semisimple \(1\ne x\in S\) whose class is fixed by nontrivial
triality times field powering (always in \({}^3D_4\)), \(|X(x)|<q^6\).
\item[(ii)] At ordinary field order \(j>1\), \(|X(x)|<q^{14/j}\).
\item[(iii)] For pure triality image \(|X(x)|<q^7\) if \(p\ne3\)
or \(x=z\tau^{\pm1}\) for semisimple \(z\in S^\tau\).
\end{itemize}
\end{lemma}
\begin{proof}
Use \ref{u455:column}.
In {\rm (i)} types \(\varnothing,A_1,A_1^3,A_2,A_1^4\) exhaust
\cite[Tables~1.0, 2.1--2.2]{DeriziotisMichler1987} in twisted type.
In split type scalar spaces and inverse pairs of dimension \(2i\)
give \(D_i,A_{i-1}\) on lifting to spin, excluding \(A_3,A_1^2\)
by \ref{u464:types}. Connected spin centralizer orders are at most
\((q+1)^4,q^3(q+1)^3,q^9(q+1),q^8(1+q^{-3})(q+1)^2,q^{12}-1\),
all below \(q^{12}\). Central multiples cost at most the kernel size before quotienting.

In {\rm (ii)} use \ref{rev:field-fixed-subgroup}{\rm (iv)} on adjoint groups with
commuting diagrams over \(u=q^{1/j}\). Both orders are \(<u^{28}\)
by \(u^{-4}+u^{-8}<u^{-2}\). In {\rm (iii)} at three coprimality gives
\(C_{G_2(q)}(z)\) of order \(<q^{14}\), at most \((1+1/q)^2q^8\)
off identity by at most six roots.
Else use {\rm (i)} on the semisimple part cubed unless trivial,
when adjoint fixed type is \(G_2\) or \(A_2\)
\cite[\S\S7--8]{ChernousovElduqueKnusTignol2013}.
\end{proof}
\begin{proposition}
\label{u444:pure}\label{u464:a2}\label{u4144:all}
\label{u4141:all}
For \(C^\circ\) toral or of type \(A_2\), \(\chi\) has \(\ESS\) for \(B\),
also in \({}^3D_4(q)\) for all \(q\) with full outer stabilizer \(B\).
\end{proposition}
\begin{proof}
In twisted type set \(D=S,\ \rho=\chi,\ b_0=1\).
In split type use \ref{u464:types} for connected \(C\).
Else lift by regular embedding and cancel central character
\cite[Prop.~7.6, Step~1]{rev:Zhang}.
All four components are rational by central embedding.
The trivial torus label has four extensions giving four constituents under
\(\rho=\Ind_S^D\chi\) \cite[2.6.14--2.6.22]{GeckMalle}, \cite[Lems.~3.10, 3.12]{u461:am}.
The same affine argument on \(V\) singles out \(\chi\).

Let \(t\) label \(\rho\) in the simply connected dual,
\(m=o(t),\ r=[B:B\cap\langle\tau\rangle],\ q=q_0^r\).
Use the \(E_m\)-valued extension \(X\) to \(S\rtimes B\)
of \ref{rev:small-uniform}{\rm (i)} in twisted type.
In split type \(\rho\) is real uniform over \(E_m\) by \ref{rev:uniform-inversion}{\rm (iii)}
and rational type-\(A\) coefficients \cite[Cor.~2.4.19, Rem.~4.2.1 and Thm.~2.6.4]{GeckMalle}.
Use \ref{u439:real}{\rm (iv)} at odd \(r\), else {\rm (i)} since \(B\)
contains the field involution and normalizes the half-field subgroup.
Restrict to the unique stable summand for \(X\).

Take \(Y(y)=\zeta_m,\ Y(B)=1\) on \(\langle y\rangle\times B\)
for \(y\in S^B\) of order \(m\), matching returns.
Without pure triality use \ref{rev:small-uniform}{\rm (ii)} in twisted type.
In split type \(B=\langle\tau^j F_{q_0}\rangle,\ 3\nmid j,\ 3\mid r\).
Lang gives a dual fixed representative by connectedness.
Reverse triality under pinning since \({}^3D_4(q_0)\) loses no center.
Thus \(m\le(q_0+1)^4\).
If \(\tau\in B\), both \(\tau,F_{q_0}\) return the class.
The fixed alcove representative has coordinates \((uv,u,v,1)\),
with folded Weyl group permuting and simultaneously inverting
\(u,v,(uv)^{-1}\) for conjugacies \cite[pp.~152--153]{rev:Zhang}.
Lang gives \(y\in G_2(q_0),\ m\le(q_0+1)^2\).
At \(A_2\) one nonscalar inverse pair contains the triple, giving \(m=3\).

At \(q=2,\ B=1\) use \ref{rev:six-primes} since \(|S|_{2'}=3^4\cdot7^2\cdot13\).
Otherwise \(m\le9\) odd, \(t^2\sim t\) and \(\langle-1,2\rangle=(\Z/m\Z)^\times\)
give rationality by reality and the torus formula. Use \(Y=1_B\) by \ref{rev:small-uniform}{\rm (i)}.

For \(q\ge3\) bound the sum off identity on \(\langle y\rangle\times B^2\)
by \ref{u4140:field}, allowing a sign by \ref{u4179:twist}{\rm (i)}.
Put \(P=|D|_{p'},\ A=1+1/q\).
Then \(\chi(1)\ge P/(q+1)^4\) times \(1/b_0,q^{-3}\)
for tori, \(A_2\) respectively, \(P>7q^{16}/8\) at \(q\ge4\).

Without pure triality, \(r\le2\) forces twisted type with \(B^2=1\).
By \cite[Tables~1.1, 2.1]{DeriziotisMichler1987} for tori
\(m\le D_0=(q^2+q+1)^2,\ \chi(1)\ge P/D_0>mq^6\).
At \(A_2\), \(m\mid d=q^2\pm q+1\) and
\(\chi(1)\ge(q^8+q^4+1)(q^3\pm1)/d>q^8(q-1)>mq^6\).
For odd \(r\ge3\) the sum divided by \(q^9\) is below
\((3/2)^4q^{-5/3}(1+(r-1)q^{-4/3})<1/3\)
using \(q^{14/3}\) outside \(S\), for even \(r\ge4\) below
\((3/2)^4r/(2q)<2/3\) using \(q^7\).
Here \(q\ge2^r\) gives respective degree bounds \(\chi(1)/q^9>1/3,2/3\).

With pure triality at \(A_2\) omit \(y\) since \(m=3\) gives rational \(X\).
Now \(p\ne3\) and \((3f-1)q^7<q^9/3\).
For tori at three use \(15\cdot3^6+2\cdot3^7+60\cdot3^4<36400\le\chi(1)\).
Else \(3f(q+1)^2q^7/\chi(1)<24b_0fA^6/(7q^3)<1\),
maximizing at \(4,5,9\) for even, odd prime and odd composite \(q\).
Thus \(Y\) occurs up to sign.
\end{proof}
\begin{lemma}
\label{u464:a1}\label{rev:small-rank-one}
Types \(A_1,A_1^3\) give \(\ESS\) for \(B\) in split \(D_4\),
for full stabilizers in all \({}^3D_4(q)\), as does \(A_1\) in \(G_2(q),\ q\ge5\).
\end{lemma}
\begin{proof}
Use \ref{u4156:packet} with connected \(C\) by \ref{u464:types} or Steinberg.
In split type take the three weights of \ref{cla:d-regular-lattice}
permuted by triality at odd \(q\), adjoint identification at two,
else identity embedding. Restrictions are multiplicity-free by
\cite[Thm.~3.6 and following paragraph]{SFTV2025}.
Odd exceptional powers at three in \(G_2\) change root length.
Sum positive coroots for a rational Borel--torus pair of \(C\).
Its centralizer is the torus with flag coefficient one for each product
of \(1,\mathrm{St}\), including cycled factors by \ref{rev:d-hc}{\rm (i)}.
Correct upper returns in \(C\) to restore pair and direction.

Lower coefficient returns preserve labels by distinct degrees on one factor.
At \(A_1^3\) take outer nodes perpendicular to \(b=e_1+e_2\).
The Weyl normalizer preserves \(\{\pm b\}\), fixing each factor
since \(-1\) is central and the stabilizer of \(b\)
is generated by outer reflections.
Frobenius thus fixes all three or cycles them in twisted type.
Coprime powers returning \(s\) preserve labels by rational uniform coefficients
\cite[Cor.~2.4.19 and Thm.~2.6.4]{GeckMalle}.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:even-orthogonal-local}}
\begin{proof}
For \(n=4,\ q=2\) we use \ref{u471:covers}. For natural actions we apply \ref{rev:even-d-natural} and
\ref{u4103:all} for even and odd \(q\), respectively.

In split rank four the image of the nilpotent group in the diagram automorphism group has order at most three.
If it has order three, we apply \ref{u471:center}, then \ref{u472:qi} at odd \(p\)
for remaining quasi-isolated labels, or \ref{u444:pure}, \ref{u464:a1}
by \ref{u464:types}.
Otherwise we conjugate the action into the group of natural automorphisms. For odd \(q\) we send
a fixed \(1\ne z\in Z(T)\cap\ker\theta\) to \(z_v\).
Indeed, this invariant kernel has order two or four, and only diagram automorphisms permute its elements.
\end{proof}

\section{Exceptional groups}\label{sec:exceptional}
\begin{theorem}
\label{u4174:whole}\label{u4206:main}\label{u4247:main}
\label{u4247:reduction}\label{u4170:all}\label{u4169:allunipotent}
\label{u4179:assembly}
Let \(S\) be a nonabelian finite simple group of type
\({}^2B_2,{}^2G_2,{}^3D_4,G_2,F_4,{}^2F_4,E_6,{}^2E_6,E_7\) or \(E_8\),
including the Tits group. Then \(S\) satisfies \(\OSSS\).
For \(E_6^\pm(q),E_7(q),E_8(q)\) we have \(\ESS\).
\end{theorem}

\subsection{Suzuki, small Ree and triality groups}\label{sec:suzuki}\label{subsec:suzuki:universal-covers}
\begin{proposition}
\label{thm:suzuki-local}\label{thm:smallree-local}
For \(a\ge1\) both \(N=\operatorname{Sz}(2^{2a+1})\)
and \({}^2G_2(3^{2a+1})\) satisfy \(\ESS\). The Ree multiplier is trivial.
\end{proposition}

\begin{proof}
Use \cite[\S\S15--17]{Suzuki1962},
\cite[Thms.~3.2--3.3]{Tapp} and
\cite[\S\S~I, II, IV]{WardRee},
\cite[Lem.~1.3]{LandrockMichlerRee}, respectively.
For \(q=p^{2a+1},\ m=p^a,\ \theta\in\Irr(N)\) put \(A=\Aut(N)_\theta\),
so \(A/N\le C_{2a+1}\). Only \(q=8\) needs a cover.
In \(2^2.N\) outer \(C_3\) cycles nontrivial central characters.
Use \ref{rev:six-primes} by order \(2^8\cdot5\cdot7\cdot13\),
else \ref{lem:central-source-inflation}.

\begin{itemize}
\item[(i)] For \(P\in\operatorname{Syl}_p(N)\) apply \ref{rev:mult}
on the self-normalizing Borel \(B=N_N(P)\) of stable class.
At two \(\Ind_B^N1=1+\mathrm{St}\) and \(W_1,W_2\)
restrict irreducibly in degree \(m(q-1)\), field \(\Q(i)\) by \(\pm mi\) at order four.

At three \(\xi_1,\ldots,\xi_4\) contain respectively
\(1_B,\Lambda_q,\Lambda_1,\epsilon\) once, all rational.
Indeed \(\Lambda_q,\Lambda_1\) are unique of degrees \(q(q-1),q-1\)
and for the sign of \(B/P\),
\([\xi_4|_B,\epsilon]=(q^2-q+1)/(q^2(q-1))+q^{-2}+(q-2)/(q-1)=1\).
Modulo \(\mathbb Z\Lambda_q\), restrictions of \(\xi_6,\xi_5,\xi_9\) equal
\(\Lambda_{m/2},\Lambda_{m/2}^-,\Lambda_m\) respectively,
with conjugates for \(\xi_8,\xi_7,\xi_{10}\).
Each nonreal term is unique of its degree therein with parent field
\(\Q(\sqrt{-3})\). Thus \(N_A(B)\) fixes each chosen term.

\item[(ii)] Take tori \(D\) of orders \(q-1,h_\pm=q+1\pm pm\), also \(q+1\) at three.
Set \(U=N_N(D),\ H=N_A(D)\). Then \(A=NH\)
by uniqueness up to conjugacy at two, and at three since
\(D=C_N(O_\ell(D))\) for any odd prime \(\ell\mid |D|\) with \(O_\ell(D)\) Sylow.
The toral label \(\lambda\) has full orbit containing \(\lambda^{-1}\),
length two at \(q-1\), else \(2p\), so \(\beta=\Ind_D^U\lambda\) is real irreducible.

The tables give rational values off conjugates of \(D\) and
\(\theta|_D=s\beta|_D+F,\ s=1\) at \(q-1\), \(-1\) otherwise.
Rational \(F\) is supported at one except at \(p=3,\ |D|=q\pm1\).
There for \(Z=O_2(D)\) the rows give
\(F=q(q+1)\Reg_D+2\Ind_Z^D(\lambda|_Z)\) at \(q-1\),
\(F=(q^2-3q+5)\Reg_D+c(q+1)\mathbf1_{Z\setminus\{1\}}\)
at \(q+1\), where \(c=\sum_{1\ne z\in Z}\lambda(z)=3,-1\)
and the orbit sums to \(2c\) on involutions.
Thus \(H\) fixes \(F,\beta\) and \(\Q(\beta)=\Q(\theta)\).

Match \(\theta,\beta^\sigma\) for any \(\sigma\in\Gamma_\Q\)
by real extensions with trivial returns (\ref{u439:real}{\rm (iv)}, \(C_A(N)=1\)).
Odd multiplicity suffices by conjugate pairing of nontrivial weights of
odd \(A/N\) on the multiplicity space.
By reciprocity \([\theta|_U,\beta]=[F,\lambda]+s\).
At three \([F,\lambda]=q(q+1)+2,\ q^2-3q+5+c^2\)
or \(((q^2-1)h_\mp+6)/h_\pm\), all even.
At two odd \(\theta(1)\) and even orbit length give odd multiplicity
\([F,\lambda]\) for a distinct \(\beta^\sigma\), or use the trivial field-complement
label by odd degree if \(\beta\) is rational.\qedhere
\end{itemize}
\end{proof}
We next consider the triality groups.

For pinned triality \(\tau\) take \(F=\tau F_q,\ q=p^f\).
Both forms of \(D_4\) give \(N={}^3D_4(q)\) by trivial fixed center
\cite[Lem.~4.3.5]{DigneMichel2020}.
Then \(\Aut(N)=N\rtimes E,\ E=\langle\varphi=F_p|_N\rangle\)
of order \(3f\), \(\varphi^f=\tau^{-1}|_N\)
\cite[Thm.~24.17, Tables~24.2--24.3]{MalleTesterman},
\cite[Thm.~2.5.12]{GorensteinLyonsSolomon1998}.

\begin{proposition}
\label{thm:triality-local}\label{u4142:cusps}\label{u4142:other}
\label{exc:triality-unipotent}
The simple \(N\) is universally covered by itself and has
\(\OSSS\). For isolated \(s\), \(E\) fixes each \(\chi\in\mathcal E(N,s)\).
\begin{itemize}
\item[(i)] The eight unipotents are rational and admit matched pairs over \(N\rtimes E\)
with \(H\cap N=C_4\) and faithful \(Y|_{C_4}\).
\item[(ii)] The principal unipotent and nonidentity isolated series satisfy \(\ESS\).
\end{itemize}
\end{proposition}
\begin{proof}
Outside isolated series \ref{u4140:field} leaves tori and \(A_2\) for
\ref{u4141:all}, \(A_1,A_1^3\) for \ref{rev:small-rank-one}.
By \cite[Props.~9.16--9.17 and proofs, pp.~286--287]{rev:Zhang}
nonidentity isolated series require odd \(q\), all four rational labels
occurring once over the \(\varphi\)-fixed quadratic Borel label dual to the involution.
For principal unipotents linear dihedral Hecke labels occur once on full flags,
either generator fixing a line in each doublet (parameters \(q,q^3\)),
giving multiplicity one on maximal parabolic flags.
Apply \ref{rev:mult} on these stable self-normalizing parabolics.

The same reference gives {\rm (i)}'s pairs with
\(H=\langle u,h\rangle,\ u^4=1,\ Y(u)=i,\ h\in C_{N\rtimes E}(u)\cap N\varphi\).
At \({}^3D_4[-1]\) take \(h^{3f}=u^2,\ Y(h)=\zeta_{6f}\),
else \(h=\varphi,\ Y(h)=1\).

For cusps put \(P\in\operatorname{Syl}_2(E)\).
By \ref{u4137:select}{\rm (ii)} over \(\Q(i)\) it suffices that
\(W=\Hom_{\langle u\rangle}(Y,X)\) has \(W^{P^4}\ne0\).
At most \(\log_2|N|<28\log_2q\) conjugates of \(u^2\)
generate \(N\) by successive doubling.
Their negative spaces span by irreducibility.
Rationality splits each equally between \(i,-i\),
so \(\dim W>\chi(1)/(56\log_2q)\).
This suffices unless \(8\mid f\).
The degrees \(q^3(q^3-1)^2/2,\ q^3(q-1)^2(q^4-q^2+1)/2\)
\cite[\S13.9, p.~478]{CarterFinite} exceed \(q^9/4\)
for \(q\ge256\).
Thus \(\dim W>(|P|-1)q^7\) since \(|P|\le\log_2q\le q/32\).
Apply \ref{u4140:average} with \ref{u4140:field}{\rm (ii)}
since ordinary field projection is injective on \(P\).
\end{proof}

\subsection{\texorpdfstring{Types \(G_2,F_4\) and the large Ree groups}{Types G2, F4 and the large Ree groups}}
\begin{lemma}
\label{rev:small-uniform}\label{rev:f4-a}\label{u4236:upper}
\label{u4190:fullupper}\label{rev:f4-field}\label{u4260:bounds}
Take \(N={}^3D_4(q),G_2(q),F_4(q),E_{7,\mathrm{ad}}(q),E_8(q)\),
\(q=p^f,\ q\ge5\) in \(G_2,\ q>2\) in \(F_4\).
For \(\chi\in\mathcal E(N,s),\ m=o(s)>1\) let \(B\) be its field stabilizer
of order \(k\), allowing \(\gamma,\ \gamma^2=F_p\) in \(G_2,F_4\) at \(p=3,2\) respectively.
\begin{itemize}
\item[(i)] If \(C=C_{\mathbf G^*}(s)\) has only type-\(A\) simple factors
(automatic in the first two families), \(\chi\) is real, uniform and extends to \(N\rtimes B\)
with field \(\Q(\chi)\subseteq E_m\) and a nonzero \(B\)-fixed vector.
\item[(ii)] Outside odd \(E_7\) and triality at \(3\mid k\), some \(t\in N^B\)
has order \(m\), with \(m\le(q^{1/k}+1)^{\dim Z(C)}\) if \(s\in Z(C)^\circ\).
\item[(iii)] In \(G_2,F_4\) extensions have \(|X|<q^{7/e},q^{26/e}\)
respectively at outer order \(e>1\), even for \(s=1\).
\end{itemize}
\end{lemma}
\begin{proof}
The adjoint realization gives connected dual centralizers.
Use \cite[Tables~1.0 and~2.1]{DeriziotisMichler1987},
\cite[proof of Prop.~9.6]{rev:Zhang} for the first two types.
In {\rm (i)} even permuted or unitary factors have rational uniform labels.
Thus use the Jordan torus formula
\cite[Cor.~2.4.19, Rem.~4.2.1, Thm.~2.6.4 and Cor.~4.4.24]{GeckMalle},
\cite[Thm.~5.1]{SrinivasanVinroot2020}
and \ref{rev:uniform-inversion}{\rm (iii)} since \(-1\in W\).

For odd \(k\) extend linear labels trivially, others by \ref{u439:real}{\rm (iv)}.
A simple root group over \(\F_q\) (outer triple over \(\F_{q^3}\)
in triality) acts nontrivially in the latter since \(N'\) is simple with cyclic quotient.
Adjoint scaling gives all nonzero weights. Sum translates at a normal
basis generator of full period in the trace pairing.
At even \(k\) apply \ref{rev:uniform-root} with \(\delta=F_{q^{1/k}}\) or \(\gamma^{2f/k}\),
using \(\sigma=\tau^2F_{\sqrt q}\) in triality as \(\sigma^2=F\)
and \(B\) normalizes \(\mathbf G^\sigma\).

In {\rm (ii)} use the same \(\delta\) for all \(k\), taking \(\delta=\tau^bF_{q^{1/k}}\),
\(bk\equiv1\bmod3\) in triality. Then \(\delta^k=F\) and in triality
\(\delta|_N=\varphi^{(f/k)(1-bk)}\) generates \(B\) since \(((1-bk)/3,k)=1\).
Dual stability \cite[Prop.~7.2]{Taylor2018} and Lang give a fixed representative by connectedness.
Pinning identifies the maps by diagram reversal for transposed exceptional exponents
or central isogeny in triality and \(E_7\), injective on fixed points.
This gives \(t\) and the torus determinant bound.

In {\rm (iii)} use \ref{u455:column} and \ref{rev:field-fixed-subgroup}{\rm (iv)}
with split orders at \(q^{1/e}\) or Ree orders at \(x=q^{2/e}\),
\(x^3(x^3+1)(x-1)<x^7,\ x^{12}(x^6+1)(x^4-1)(x^3+1)(x-1)<x^{26}\).
\end{proof}

\begin{proposition}
\label{u4276:all}
For \(q=p^f\ge3,\ G_2(q)\) satisfies \(\ESS\).
\end{proposition}
\begin{proof}
Use \ref{rev:three-covers} at \(q=3,4\). Else \(N=G_2(q)\) is universal,
\(\Aut(N)=N\rtimes E\) for the field group in \ref{rev:small-uniform}
\cite[Thms.~2.5.12 and~6.3.1]{GorensteinLyonsSolomon1998}.
Put \(A=E_\chi,\ k=|A|\), restricting afterwards.
For isolated \(s\ne1\), \(A_1^2,A_2\) have \(m=2,3\)
\cite[proof of Prop.~9.6]{rev:Zhang}. Take \(H=A,\ Y=1\)
by rationality in \ref{rev:small-uniform}, and use \ref{rev:small-rank-one} for \(A_1\).

For regular \(s\) apply \ref{rev:small-uniform} on \(\langle t\rangle\times A\)
with faithful first label and trivial second.
Centralizers of nontrivial powers have orders at most
\((q+1)^2,\ q(q^2-1)(q+1),\ q^2(q^2-1)^2,\ q^3(q^3\pm1)(q^2-1)\)
for tori, \(A_1,A_1^2,A_2\) respectively.
Only two powers can have order three, so \ref{u4140:average} gives error
\(< (m-1)q^3+2q^4+m(k-1)q^{7/2}<q^6/2<(q^2-1)(q^6-1)/(q+1)^2\le\chi(1)\).
Indeed \(m\le(q^{1/k}+1)^2\). At \(k>1,\ q\ge8,\ m<2q,\ k-1\le\sqrt q\)
by \(f-1\le2^{f/2},\ 2f-1\le3^{f/2}\) at \(f=2,3,4\) then induction.

Use \ref{u4142:other} at equal parameters for linear principal labels
and, if \(p\ne3\), both doublets.
Cusps have \(\xi\in\{1,-1,\zeta_3,\zeta_3^2\},\ \Q(\chi)\subseteq\Q(\xi)\)
and at \(q\ge8\) degree \(\ge q(q-1)^2(q^2-q+1)/6>q^5/12\)
\cite[\S13.9]{CarterFinite}, \cite[Table~1 and Prop.~5.6]{Geck2003}.

At \(p=3\) use \cite[proofs of Props.~9.3--9.5, pp.~271--273]{rev:Zhang}.
Over \(E_3\) the return at \(\gamma\) is \(\sigma(a)/a\),
\(a^{2f}=\xi^{f+1}\) for cusps, \(a=1\) at \(\xi=1\).
For doublets with intertwiner square \(c=q\) or \(3q\),
take \(a=1\) if \(c\) is square, \(i\) otherwise since \(\sqrt{-3}\in E_3\).
For simple \(\alpha,\beta\), \(\alpha\) short, \(\gamma\)
exchanges orthogonal \(r=\alpha+\beta,\ s=3\alpha+\beta\).
Thus \(z=x_r(1)\gamma(x_r(1))\) and toral \(v\) negating both simple entries
give \(L_0=C_6\le\mathbf G^\gamma\).
Use \ref{exc:lang-abelian-subgroup} at faithful \(\lambda_0,\ \lambda_0(n)=a^{2f},\ Y(h)=a\).

Undo Lang so \(h^2\) acts by \(F_3\) on \(F_q(x)={}^nx\).
In long-root \(\SL_3\), \(X_\beta X_{3\alpha+2\beta}\) is the natural plane
for \(\SL_2\) of \(s\), with \(z\) a transvection, \(v\) negation
since \(X_r\) centralizes both groups by root strings.
The twist by \(n\) acts through \(\SL_2\), so Lang restores a rational plane.
All nonzero weights occur by simplicity and transitivity.
Modulo the fixed line of \(z\), \(h^2:x\mapsto bx^3\)
has no scalar power before \(f\), even on a generator of its largest invariant factor.
Any lift has free \(\langle L_0,h^2\rangle\)-orbit as \(L_0\) acts freely off the line.
Summing translates for \(Y\) gives occurrence up to sign by \ref{u4179:twist}{\rm (i)}.

For cusps at \(p\ne3\), set \(m=o(\xi),\ a^f=\xi\).
Use \ref{exc:local-global-extension} over \(E_m\)
(even exponent by \cite[4.2.21]{GeckMalle}), enlarged to \(E_{12}\) at \(p=2,\ 8\mid f\).
Otherwise take \(c\in\SL_2(p)\) of order \(m\) in long-root \(\SL_3\)
by \ref{rev:one-centre}, using \(p\pm1\) or a root element at \(m=p\).
Use \ref{u4257:source} with \(\beta(c)=\xi\), norm \(c\).
On the natural weight plane \(h\) has order \(mf\)
by semilinearity and faithfulness on \(h^f\).
A generator of the largest invariant factor over \(\F_p\)
has this period, giving the regular module.

At \(p=2,\ 8\mid f\) take the matched pair on \(C_{12}=\langle z,u\rangle\)
from \cite[proof of Prop.~9.2, pp.~270--271]{rev:Zhang} in \(\mathrm{SU}_3(2)\).
Central \(z\) of order three has \(A_2\) centralizer below \(q^8\).
With nontrivial \(C_4\)-component a power gives the long-root involution \(u^2\),
centralizer order \(q^6(q^2-1)\) by Bruhat for the highest-root parabolic
and torus transitivity on nonzero parameters.
By \ref{u455:column}, \ref{rev:small-uniform}{\rm (iii)} the error after Lang conjugation
is below \(11q^4+12(f-1)q^{7/2}\le17q^4<q^5/12\) since \(f\le\sqrt q/2\).
\end{proof}

\begin{proposition}
\label{thm:f4-local}\label{u4262:geometry}\label{u4262:atype}
\label{u4264:all}
Every \(F_4(q)\) satisfies \(\ESS\).
\end{proposition}
\begin{proof}
Use \ref{rev:three-covers} at \(q=2\).
For unipotents at odd \(q=p^f\), \ref{u4326:families} leaves cusps
with \(m=o(\omega)\le4,\ \Q(\chi)\subseteq E_m\)
\cite[Table~4.11]{GeckMalle}, \cite[Table~1 and Prop.~5.6]{Geck2003}.
Repeat the long-root \(\SL_3\) lift in \ref{u4276:all} at \(a^f=\omega\)
with even exponent by \cite[4.2.21]{GeckMalle} and a root element at \(p=m=3\).

At \(q=2^f>2\) put \(N=F_4(q),\ E=\langle\gamma\rangle,\ |E|=2f\).
For seven cusps, \(B_2:r,\phi_{16,5}\) use matches over \(N\rtimes E\)
\cite[proofs of Props.~9.8, 9.9, 9.11, pp.~275--280]{rev:Zhang},
faithful on conjugates of \(C_m\le\mathbf G^\gamma={}^2F_4(2)\),
\(m=12\) for nonreal cusps, else \(8\), with trivial outer label
for \(\phi_{16,5}\) as \(X\) takes values in \(\Q(\sqrt2)\subset E_8\).
By \cite[\S13.9]{CarterFinite},
\(\chi(1)\ge cq^{20}(3/4)^4(13/16)^2(15/16)>mq^{15}\)
since \(c\ge1/24,1/4\) respectively at \(m=8,12\),
losses only from normalized \(\Phi_1^4\Phi_6^2\Phi_{12}\).

Nonidentity powers have centralizers below \(q^{30}\).
At order three use \cite[Table~9.2]{rev:Zhang} or proper Levi dimension \(\le22\).
Else a power is conjugate to a \(\gamma\)-fixed involution.
Root classes interchange, so centralizers are connected of dimension \(\le30\)
with quotient \(B_2,A_1^2\) of order \(<q^{10},q^6\) even with permutation
\cite[Prop.~1.7, Table~2]{u4167:LLS}.

By \ref{u4140:average}, \ref{rev:small-uniform}{\rm (iii)} the error is below
\((m-1)q^{15}+mq^{13}+2fmq^{26/3}<mq^{15}\)
by cyclicity, \(2f\le q,\ 12(q^{-2}+q^{-16/3})<1\).

Use \ref{rev:mult} on the stable self-normalizing middle parabolic \(P_I\)
of type \(B_2\). Its unique rational Levi cusp is \(\gamma\)-fixed
and occurs once for each rational linear relative Hecke label.
For \(\phi_{4,1},\phi_{4,13}\) take the reflection module and its sign twist,
diagram-stable with traces \(2,-2\) respectively at both reflection lengths.
Only the latter degree-four label has both traces \(-2\) \cite[Table~1]{rev:GeckHetz}.
The middle plane affords the unique \(W_I\)-doublet, unchanged by sign,
its complement two trivial or sign copies.
Thus the corresponding principal label occurs once on \(P_I\) by positive deformation
and \hyperref[src:af14]{Harish--Chandra correspondence}, both fields rational
\cite[Prop.~5.5]{Geck2003}.

For remaining principal labels apply \ref{u4204:criterion} to the stable Borel \(B\)
with \(\Omega_0=N\rtimes E_\chi,\ \lambda=Y=1\).
The Hecke block on \(\Q[N/B]\) splits over \(\Q\)
\cite[proof of Prop.~9.8]{rev:Zhang}.
For moved labels \(E_\chi=\langle\gamma^2\rangle\) acts trivially.
Else use parity on \(E\) and diagram involution \(J\) on the simple module.
Rows \(1,\ldots,8\) of \cite[\texttt{2F4}, \texttt{CharInfo}
and \texttt{HeckeCharTable}]{rev:CHEVIEF4} give
\(\operatorname{Tr}(J)=1,1,2,1,-1,0,-2,2\), with
\(\operatorname{Tr}(JT_{s_1}T_{s_2})=q\) in row six.
Thus \(J\) is rational as Galois transport gives \(\pm J\)
by simplicity and \(J^2=1\), sign fixed by nonzero rational trace.

For \(s\ne1\) in \(N=F_4(q)\) use \ref{rev:small-uniform}.
Isolated \(B_4,C_3A_1,A_2^2,A_3A_1\) have orders \(m=2,2,3,4\)
prime to \(p\) \cite[Table~9.2]{rev:Zhang}.
At \(m=3,4\) take trivial outer label by \ref{rev:f4-a}{\rm (i)}
as \(E_m\cap\mathbb R=\Q\).
At \(m=2\) use \ref{hc:fixed-pair}{\rm (i)} on the \(F_p\)-fixed quadratic split torus label
or rational \(B_2\) cusp twisted by the dual central involution.
Both series thus have rational constituents with relative types
\(B_4,C_3A_1\) or \(B_2,A_1^2\)
\cite[Lem.~4.8 and proof of Prop.~9.13, Case~1, pp.~281--282]{rev:Zhang}.

Otherwise \(L=C_{\mathbf G^*}(Z(C)^\circ)<\mathbf G^*\).
At \(C<L\) equal ranks force an isolated nontrivial projection outside type \(A\).
Thus \(q\) is odd, \(L\) of type \(B_2,B_3,C_3\) gives
\(A_1^2,\ A_3\) or \(A_1^3,\ B_2A_1\) respectively
\cite[Prop.~2.3(b), Table~II]{Bonnafe2005}. Use \ref{rev:f4-e8-parabolic}{\rm (ii)}.

Now \(C=L\) has connected center of dimension \(z\), so \(m\le(q+1)^z\).
The unipotent label \(\rho\) is rational and opposition-fixed.
Thus \(\chi\) is real over \(E_m\) by inversion in \(W\)
\cite[Cor.~4.4.24]{GeckMalle}, \cite[Thm.~5.1]{SrinivasanVinroot2020}.
By \ref{u4273:assembly}, \ref{rev:one-centre} take \(z\ge2\).
Unless \(C\) has type \(B_2\) with \(q>3\),
use \ref{rev:small-uniform}{\rm (i)} for type \(A\) or \(k=1\) at \(q=3\).
Take \(H=\langle t\rangle\times B\) with faithful label on \(\langle t\rangle\),
trivial on \(B\), giving a match with \(M=H\cap N\) cyclic.

For \(B_2,\ q>3\) conjugate the match of
\cite[proof of Prop.~9.1, pp.~268--269]{rev:Zhang} onto \(N\rtimes B,P\rtimes B\).
The dual Levi label on \(P=\mathbf P^F\) restricts irreducibly to the unipotent
on \(R=(\mathbf P')^F=\Sp_4(q)\) by central twisting and \cite[Prop.~2.3.15(b)]{GeckMalle}.
Compose by \ref{red:compositum}{\rm (ii)} with the linear match in
\cite[proofs of Props.~6.3, 6.25, pp.~100--101, 136]{rev:Zhang}.
By Lang \(P\) induces the adjoint group, \(M=H\cap N\) lying over
\(C_4\times C_{q-(-1)^{(q-1)/2}}\) at odd \(q\), \(C_4\) at two.
The rank-two toral kernel \(Z(\mathbf P)^F\) gives \(|M|\le4(q+1)^3\)
with at most fifteen involutions at odd \(q\), three nonidentity unipotents at two.

For \(1\ne x\in M\) use \(\sqrt{|C_N(x)|}<q^{18}\) on those involutions
or unipotents, \(<2q^{11}\) otherwise.
Indeed involutions at odd \(q\) have centralizers \(B_4,C_3A_1\).
At two pass to an involution power, with connected centralizer of dimension \(\le36\)
and quotient \(B_3,C_3,B_2\) or \(A_1^2\) \cite[Prop.~1.7, Table~2]{u4167:LLS}.
Other semisimple centralizers have dimension \(\le22\) by the list and proper Levi bound,
giving the estimate by \((1+q^{-1})^2<2\).

By \ref{u4140:average}, \ref{rev:small-uniform}{\rm (iii)} and \(k\le q\),
the error divided by \(q^{18}\) is below
\(w+|M|(2q^{-7}+q^{-4})\) with \(w=1\) for cyclic \(M\), else \(3,15\)
at even, odd \(q\). For \(z=2\) this is below
\(q^2/(1+q^{-1})^2\) by substitution at \(q=3,4,5\) and monotonicity.
This lower bound for \(\chi(1)/q^{18}\) follows by Jordan decomposition since
\((1-q^{-6})(1-q^{-8})(1-q^{-12})>1-q^{-4}\)
and the derived \(p'\)-order is at most \((q^2-1)(q^4-1)\).
For \(z\ge3\) at most one positive root gives \(\chi(1)/q^{18}\ge q^5(1-q^{-1})^4\)
by the order formula, exceeding \(1+4q^4(2q^{-7}+q^{-4})\). Thus \(Y\) occurs.
\end{proof}

\begin{proposition}
\label{u4278:all}\label{prop:tits-local}
For \(S={}^2F_4(Q),\ Q=2^r,\ r\ge3\) odd, or \(S={}^2F_4(2)'\),
\(T=S\) and every \(\chi\) has \(\OSSS\) over its stabilizer.
The Tits group, nonidentity nonisolated series and both unipotents
with field \(E_3\) at \(Q\ge8\) have \(\ESS\).
\end{proposition}

\begin{proof}
\hypertarget{gm-suzuki-weight}{}For \(Q\ge8\), \cite[Props.~9.21--9.22, Thm.~9.23, pp.~294--299]{rev:Zhang}
gives universal \(N=S=\mathbf G^{\gamma^r},\ \gamma^2=F_2\),
\(\Aut(N)=N\rtimes E,\ E=\langle\gamma|_N\rangle\) of order \(r\).
Use the match there on \(N\rtimes E_\chi,H\) with linear \(Y,\ M=N\cap H\).
Unipotents and the three rational isolated cubic labels have \(E_\chi=E\).
For rational \(\chi\) take rational \(X,\ H=E,\ Y=1\).
At \(\Q(i)\) take \(X\) over that field, \(u\in\mathbf G^\gamma\) of order four.
As \(u^2\) acts nontrivially extend an occurring faithful weight trivially across \(E\).
Use \ref{u4137:select}{\rm (ii)} at \(J=1\) for odd \(r\).

For remaining unipotents keep cyclic \(H\) of order \(3r\)
with \(Y|_M\) faithful as in \cite[Prop.~9.21, Step~2]{rev:Zhang}.
Table~9.6 labels \(19,20\) are \(15,16\) in \cite[Table~A.1]{rev:Hims},
of degree \(Q^2(Q^4-1)^2/3>Q^{10}/4\).

For nonisolated \(s\) use \cite[Prop.~9.22, Case~2]{rev:Zhang}.
Tori give odd \(|M|<4Q^2,\ \chi(1)>3Q^{12}/16\) by \(|N|_{2'}>3Q^{14}/4\).
Else the Levi splits at two as \(R\times D\),
\(R=A_1(Q),{}^2B_2(Q),\ t=|D|<2Q\) odd.
Degree multipliers \(|N|_{2'}/((Q^2-1)t)\) and
\((Q^6+1)(Q^2-1)(Q^3+1)/t\) exceed \(Q^{10}/3\).
Compose on \(R\) by \ref{red:compositum}, retaining \(X\), the \(D\)-label and twists.
Extend \(1_R,\mathrm{St}_R\) rationally over field maps with trivial source, \(M=D\).
For Suzuki cusps \(\rho\) use \(u\in{}^2B_2(2)\) as in the \hyperlink{gm-suzuki-weight}{fourth-root construction},
extending over \(\Q(i)\) by \cite[Lem.~3.2]{rev:Zhang}.
Thus \(|M|=4t<8Q,\ \chi(1)>Q^{23/2}/6\)
by \(\rho(1)=(Q-1)\sqrt{Q/2}\) \cite[\S\S15--17]{Suzuki1962}.

In all outstanding cases
\(\chi(1)>2|M|Q^{15/2}\) by the bounds above at \(Q\ge8\).
For \(1\ne x\in N\) semisimple the centralizer has order below \(4Q^8\)
by the Levi orders and isolated order \(Q^3(Q^2-1)(Q^3+1)\)
\cite[Table~9.7 and proof of Prop.~9.22]{rev:Zhang}.
Otherwise an involution power has centralizer order
\(Q^{12}(Q^2+1)(Q-1)\) or \(Q^{10}(Q^2-1)\), below \(Q^{15}\)
\cite[Prop.~2.34]{rev:Baarnhielm}.
For outer order \(d>1\) use \ref{rev:field-fixed-subgroup}{\rm (iv)}
and the Ree order in \ref{rev:f4-field}{\rm (iii)}.
Thus the error in \ref{u4140:average} is below
\(|M|(Q^{15/2}+rQ^{13/3})\) since \(d\ge3\), proving occurrence.

For universal \(S={}^2F_4(2)'\) with \(\Aut(S)={}^2F_4(2)\)
\cite[p.~74]{ConwayEtAl1985}, \cite{GriessLyons1975},
use \ref{rev:six-primes} if \(\Aut(S)_\chi=S\) by \(\pi(S)=\{2,3,5,13\}\),
else \ref{lem:sporadic-finite-source-data}{\rm (ii)}.
\end{proof}
\subsection{Centralizers and parabolic subgroups}\label{merged:9}

\begin{lemma}
\label{u4174:roots}\label{u4215:types}\label{u4219:cancel}
In adjoint \(E_n\) let semisimple \(s\) have connected centralizer \(C\)
in a proper Levi. Put \(L=C_{\mathbf G^*}(Z(C)^\circ)\).
\begin{itemize}
\item[(i)] At six without \(A_1\), \(C=L\) has type \(D_5,D_4,A_j\ (2\le j\le5),A_2^2\) or is toral.
\item[(ii)] At seven \(C<L\) without \(A_1\) gives
\((A_3^2T_1,D_6T_1),(A_2^3T_1,E_6T_1)\),
only the latter at two even allowing \(A_1\).
\item[(iii)] At eight branching in \(C<L\) requires odd \(p\),
type \(D_6A_1,D_4A_1^2,D_4A_1^3,D_5A_1^2\) or \(D_4A_3\)
and a Frobenius-fixed vector node on rational \(D_4\).
\item[(iv)] For \(C=L\) take matched \(X,Y\) on \(\Omega=NB,B\)
with \(N\cap B=M=\mathbf M^F\) dual to \(C\), \(Y|_M=\epsilon\rho\)
a central twist of a unipotent label. For a rational extension \(U\)
of \(\rho\) to \(B\) killing \(D=C_\Omega(N)\), replace \(Y\) by its linear factor.
If \(B\) acts compatibly on rational Borel--torus pairs, \(D\) trivially, restrict this factor to a pair stabilizer.
\end{itemize}
\end{lemma}
\begin{proof}
Minimality by reversed central inclusion gives \(Z(L)^\circ=Z(C)^\circ\).
Thus nonidentity adjoint projections have centralizers of full semisimple rank,
excluding type \(A\) \cite[Prop.~2.3(b), Thm.~5.1, Tables~II, 3]{Bonnafe2005}.
Connected types are \(D_aD_b\) in \(D_{a+b}\), \(a,b\ge2\),
\(A_5A_1,A_2^3\) in \(E_6\), and among branching types only \(D_6A_1\) in \(E_7\).
Orders are two except three at \(A_2^3\).
Through rank five \(D_2=A_1^2\) is forced, giving {\rm (i)} by node deletion,
two factors requiring arms \(1,3\) and \(5,6\).
At rank six avoiding \(A_1\) forces \(a=b=3\) or \(A_2^3\).
For {\rm (iii)} besides \(D_6A_1\) use \(4+2,5+2,4+3\), allowing an extra \(A_1\)
at rank six. Signed permutations preserve unequal blocks, hence the vector node.

In {\rm (iv)} with extension \(U\), disjoint twists and Schur give \(Y=EU\)
for linear \(E\) extending \(\epsilon\), retaining scalars and returns.
For pair stabilizer \(H\), Lang gives \(B=MH,\ N\cap H=\mathbf T^F\),
\(M=R\mathbf T^F,\ R=(\mathbf M')^F\) by connected \(\mathbf T\cap\mathbf M'\).
Thus \(\epsilon(\mathbf T^F)=\epsilon(M)\) generates \(\Q(Y|_M)\) by disjoint series.
\end{proof}

Take simply connected \(N=E_6^\epsilon(q)_{\rm sc},\
E_7(q)_{\rm sc}\) (\(q>2\) in \(E_7\)),
also \(F_4(q),E_8(q)\) for odd \(q\).
For \(\chi\in\mathcal E(N,s)\) set \(\mathbf C=C_{\mathbf G^*}(s)\).
Use identity embeddings in the last two cases.
Else adjoin a torus line along \(Z(\mathbf G)=\mu_3,\mu_2\)
respectively, split except in twisted type.
Extend fields by powering and graph by inversion.
Take \(\rho\) above \(\chi\) on \(\widetilde G=\widetilde{\mathbf G}^F\)
with parameter \(\widetilde s\) lifting \(s\) and unipotent
label \(\lambda\) via central isogenies
\cite[Prop.~2.3.15(b)]{GeckMalle}.

Use \ref{u4156:packet} with the full stabilizer. The quotient
is cyclic by Lang. For the induction comparison use
\ref{rev:d-hc} on uniform input, a single retained label at
fixed type-\(A\) tuple, or nondegenerate orthogonal line induction.
\begin{proposition}
\label{u4156:extremal}\label{u4156:domino}\label{u4156:involution}
\label{u4156:a1four}
\label{rev:f4-e8-parabolic}
The following cases have full-stabilizer \(\ESS\) by multiplicity one with equal field.
\begin{itemize}
\item[(i)] In \(E_6^\epsilon,E_7\) a rational factor carries \(1,\St\)
or a nonstaircase in \(A\), covering \(A_1,A_3,\ldots,A_7\)
except \((3,2,1)\) in \(A_5\).
\item[(ii)] In \(F_4,E_8\) with \(A_1\) or \(A_3\) allow type \(A\)
plus at most one \(B_2,D_4,D_5,D_6\) without triality.
\end{itemize}
\end{proposition}
\begin{proof}
In a rational Borel--torus pair of \(\mathbf C^\circ\)
mark all cycles of the chosen type and label.
Retain other labels and sum the following contributions to \(\nu\).
For \(1,\St\), exhausting \(A_1\), sum positive coroots,
leaving the trivial maximally split torus label with multiplicity one
by trivial and sign Hecke modules. Else take \((1,0,\ldots,0,-1)\)
and \hyperref[rev:domino-core]{remove a domino} with trivial outer labels.
Staircases have triangular size.

In {\rm (ii)} use connectedness and family comparison.
In {\rm (i)} an exceptional factor stands alone since \(\det(E_6A_1)=6\)
is not twice a square. Marking it or an orthogonal factor leaves uniform labels.
At most one \(D_n\) remains, \(4\le n\le6\).
A retained \(D_4\) spans no other roots by rank-four counts, hence is Levi
on the unique such subdiagram. Place it first in \(E_8\).
In \(E_7,\ x_7=-x_8\) leaves perpendicular lines
\(e_5\pm e_6,e_7-e_8\), all lost under \(x_6=x_7\) for \(E_6\).
Their stabilizer modulo their reflections is \(W(D_4)\) when fixing each line,
by the pointwise stabilizer theorem. Triality would cycle them,
but marked factors use a nonempty proper subset by absence of \(D_4A_1^3\)
in \cite[Table~3]{Bonnafe2005}.

Coefficients multiply, vanishing on any change of unmarked labels,
including a marked label moved outside the selection.
Otherwise restore the pair in \(\mathbf C^{\circ F}\) by Lang,
equally in \(C(\widetilde s)\) since coprime powers and central multiples preserve it.
Rationality and diagram stability on marked factors restore \(\nu,\mu\).
Conversely a lower return fixes \(\nu\), whose nonzero projections locate
the common label to restore. Apply \ref{u4156:packet}.
\end{proof}

\begin{proposition}
\label{rev:hookD}\label{u4166:main}\label{u4166:assembly}
\label{u4162:whole}\label{u4162:packet}\label{u4162:arms}
\label{u4162:triples}\label{u4162:twisted}
In \(E_6^\epsilon,E_7\) suppose the sole simple factor of \(\mathbf C^\circ\)
is \(D_n,\ 4\le n\le6\), with noncuspidal label.
Then \(\ESS\) holds if diagram actions fix the vector node.
In \(E_6^\epsilon\) only the split exterior square requires this proviso.
\end{proposition}
\begin{proof}
With fixed vector node apply \ref{u461:main}{\rm (ii)} along \(2e_1,e_1+e_2\),
graph-fixed with unchanged action below after based correction.
At two use Asai \cite[Thm.~4.6.9(a)]{GeckMalle} on lines and the same positive
Hecke parameters on planes. Residual \(D_4\) has orthogonal action on the
perpendicular quotient. Thus nondegeneracy or permutation of uniform lower signs
gives both returns in \ref{u4156:packet} by rationality
\cite[Cor.~4.4.24]{GeckMalle}.
This covers \(D_5T_1\) in \(E_6^\epsilon\) since five is odd and nonsquare,
an order-three component fixing diagram and central line, hence centralizing
a maximal torus after based correction.
For \({}^2D_4\) the twisting transposition generates its diagram centralizer
and defect-two symbols here are noncuspidal.

In \(D_4\) the highest coroot \(\nu=2\alpha_2^\vee+\sum_{j\in J}\alpha_j^\vee\)
leaves arms \(J=\{1,3,4\}\), giving \(A_1(q^3)\) in triality.
Both folded generators are fixed, with linear Hecke labels restricting linearly
and doublets giving each sign once by \ref{u4142:cusps}.

In split type take reflection \(V\) and doublet \(R\) via \(S_4/V_4\simeq S_3\).
On \(W_J=C_2^3\) with coordinate signs \(\varepsilon_j\),
\(V=1+\sum\varepsilon_j,\ R=1+\prod\varepsilon_j\) as arms coincide modulo \(V_4\).
Thus \(1,V,R,V\otimes R\) select the trivial label once,
sign twists of \(1,V\) the product once. All are diagram-fixed.
On even sign changes \(V\otimes R\) has four transitive weights with stabilizer
\(S_3\) irreducible on \(R\), proving simplicity.
In \(\bigwedge^2V\) complementary pairs share a weight whose stabilizer
exchanges their lines and distinguishes them by a transposition.

Identify two arms by forgetting signs relative to the third, inflating
the standard \(S_4\)-module and sign twist.
Deleting the third along \(2e_1\) after renumbering gives \(W(D_3)\simeq S_4\)
with image \(S_3\), so \((2,2)\) occurs once in both restrictions.
Other deletions retain image \(S_4\), giving zero.
Reflection traces distinguish the two diagram triples.
Squares \(2+32+4+64+36+6\cdot9=192\) exhaust principal labels.
Use \ref{u4156:packet} by uniformity below and equivariance
since the direction distinguishes arms within each triple.
\end{proof}

\subsection{\texorpdfstring{The two forms of \(E_6\)}{The two forms of E6}}\label{sec:e6}\label{subsec:e6:universal-covers}

Put \(q=p^f,\ T=E_{6,\mathrm{sc}}^\epsilon(q)\).
At \(q=2\) use \ref{rev:twisted-cover} in twisted type.
For split \(q=2\), odd conductor with at most five prime
divisors gives \(\ESS\) by \ref{rev:six-primes} and
\ref{rev:cyclic-coset-two}{\rm (ii)} since \(Z(T)=1,\ \Out(T)=C_2\)
and invariant characters extend.
For matched \(X,Y\) on \(\Omega=NH,H\) put \(D=C_\Omega(N),\
M=N\cap H,\ K=\Q(Y|_M),\ d=Y(1),\ \chi=X|_N\).
Write \(P\le H/D\) for the inner--diagonal part and
\(\delta=1\) if a graph coset occurs at \(q\ge4\), zero otherwise.
\begin{lemma}
\label{u4179:bounds}\label{u4191:occurrence}\label{u4248:source}
\label{rev:e6-large}\label{u4165:counts}\label{u4183:occurrence}
For \(N=E_{n,\mathrm{sc}}^\epsilon(q),\ q\ge3\), each case gives
\([X|_H,Y]>0\), allowing in rank six \(N/Z(N)\) instead
and a \(K\)-valued twist trivial above \(P\).
Count only nonidentity unipotents.
\begin{itemize}
\item[(i)] \(n=6,\ d=1,\ |P|\le4q^3(q+1)\).
Allow seven unipotents at two, \(p-1\) in \(A_1,2A_1\) at odd \(p\).
Require \(i\in K\) at \(q=4,\ \delta=1\), and
\(\chi(1)>q^{32}/8\), strengthened to \(q^{32}/4\) from seven.
\item[(ii)] \(N=T,\ d=1,\ \chi(1)>33|M|q^{23+3\delta}/16\).
Each unipotent in \(P\) powers into \(2A_1\).
Allow only a sign at \(q=3\).
\item[(iii)] \(n=7,\ p\nmid |M|,\ \chi(1)>4f|M|q^{79/2}/d\).
Alternatively take odd \(q,\ |M|\le21d q^{j+9},\
\chi(1)>q^{57+j}/96\), allowing \(q^j\) root elements and
\(q^{j+8}\) other unipotents in \(M\).
\item[(iv)] \(n=8,\ d=1,\ \chi(1)>u q^b+5|M|q^{68}\).
The \(u\) unipotents in \(M\) power into \(2A_1\) at \(b=78\),
\(A_1\) or \(2A_1\) at \(b=95\).
\end{itemize}
\end{lemma}
\begin{proof}
Use common scalars and \ref{u455:column} on centralizing powers to bound
\(\Delta=|[H':D][X|_{H'},Y|_{H'}]/d-\chi(1)|\) off \(D\).
By Lang, dimension \(m\), rank \(r\) and \(a\) components give order
\(\le aq^mv^r,\ v=1+q^{-1}\), by factors \(1-\xi_jq^{-d_j},\ |\xi_j|=1,\ d_j\ge1\).
For nontrivial semisimple part in \(P\), Steinberg gives connected centralizer
upstairs and at most \(9-n\) cosets commuting modulo center.
Full-rank determinants are \(9-n\) times squares, excluding \(D_6,A_6,D_5A_1\)
at six and \(D_7,E_6A_1\) at seven.
Thus orders are at most \(4q^{46},16q^{79},16q^{136}\).
At six use \(3q^{46}v\) for \(D_5T_1\) by \((1-q^{-2})(1+q^{-5})<1\),
else \(3q^{38}v^6\) by at most \(32\) roots. At seven use \(72\) roots, \(2v^7<16\).
At eight \(E_7,E_6\) leave at most two, six roots and \(A,D\) give at most fourteen per rank.
With field part use \ref{rev:field-fixed-subgroup}{\rm (iv)} over at most \(\sqrt q\),
giving \(|X|\le2q^{39/2},q^{133/4},q^{62}\) respectively.

\begin{itemize}
\item[(i)--(ii)] On graph cosets centralize the two-part,
injecting into the adjoint by central inversion.
At two use \(F_4(q)\) or order below \(q^{36}\)
\cite[Thm.~1.4, Table~9]{u4179:LLSouter},
at odd \(p\) use \(F_4,C_4\) on involutions
\cite[Prop.~1.4(i)]{u4167:LLS}, else the semisimple bound.
Thus \(|X|<2q^{26}\).
For \(A_1,2A_1,3A_1\), all involution types at two,
connected adjoint centralizers have dimensions \(56,46,38\)
and quotients \(A_5,B_3T_1,A_1A_2\)
\cite[Prop.~1.7, Table~2]{u4167:LLS}.
Allow three lifts with factors \((1+q^{-3})(1+q^{-5}),v,v^3\).

Use \(H'=H\) except at three or in {\rm (i)} at \(q\le5,\ \delta=1\),
when \(H'/D=P\). Apply \ref{u4179:twist} by exponent dividing two,
or four with \(i\in K\).
For graph indicator \(\delta'\) in \(H'\) and \(a\) terms needing \(2q^{28}\),
the \(\le2(f-1)\le q\) field cosets give
\(\Delta\le2aq^{28}+2|P|q^{23}(1+\delta'q^3+q^{-5/2})\).
In {\rm (i)} \(\Delta/q^{32}<1/8\) at \(3,4,5\) by \(a\le2,7,4\),
then \(<1/4\) by \(a\le q\).
In {\rm (ii)} \(a=0,\ |P|\le|M|\) by diagonal index \(\le|Z(T)|\).
Use \(2(q^{-3\delta}+\delta+q^{-5/2-3\delta})\le33/16\)
from four, no field term at three.

\item[(iii)--(iv)] Take \(H'=H\), so \([H:D]\le f|M|\)
by diagonal index. Unipotents in \(P\) lift uniquely to
unipotents in \(M\). Use \(|Y|\le d\) there and
\(\sum_H|Y|\le|H|\) elsewhere.
At seven this gives \(4f|M|q^{79/2}/d\) plus at odd \(p\)
at most \(6(1+q^{-1})q^{99/2+j}\) for unipotents when present.
Indeed use listed dimensions \(\le99,81\), at most two adjoint
components \cite[Prop.~1.7, Table~2]{u4167:LLS} and \(4v^7<36\).
Others have dimension \(\le41\) with at most \(12\) simply connected
components even at three by \texttt{UnipotentClasses} in
\cite{rev:CHEVIEF4}. Thus in the second case
\(\Delta\le36q^{99/2+j}<\chi(1)\) by \(3f\le q,\ 3^{15/2}>36\cdot96\).
At eight use centralizers \(q^{57}|E_7(q)_{\rm sc}|\),
\(q^{78}|B_6(q)_{\rm sc}|\) without diagram twists.
Then \(\Delta\le uq^b+|M|(4q^{68}+fq^{62})\).\qedhere
\end{itemize}
\end{proof}
\begin{proposition}
\label{rev:e6-d4}\label{u4149:degree}\label{u4158:whole}
\label{u4179:split}\label{u4179:twisted}\label{u4179:pair}
\label{u4179:smallsource}
For \(D_4\) in \(T\) consider cusps and the split
exterior square of the reflection module.
\begin{itemize}
\item[(i)] At \(q\ge3\) these \(D_4T_2\) labels,
the \(A_2^3\) middle triple and connected \(A_5T_1\)
staircase meet the degree bound of \ref{rev:e6-large}{\rm (i)}.
\item[(ii)] For the indicated \(D_4T_2\) labels and all \(A_2^3\)
labels in quasi-isolated series, \(\ESS\) holds over the
full stabilizer.
\item[(iii)] Cuspidal unipotents have \(\ESS\), with matched
pairs over \(K=E_{12}\) at \(q\ge3\).
\end{itemize}
\end{proposition}
\begin{proof}
We first estimate the degrees and then construct the required pairs.
\begin{itemize}
\item[(i)] Put \(x=q^{-1},\ c=7/8<\prod_{d=2,5,6,8,9,12}(1-x^d)\).
In normalized \(p'\)-orders allow \(1+x\) per central dimension,
one per \(A\)-factor by pairing \(1-x^{2i},1\pm x^{2i+1}\)
over extensions, and
\((1-x^2)(1-x^6)(1+x^4+x^8)<1\) for \(D_4\).
Only connected centralizers occur at three.
The \(D_4\) degrees are at least the split cusp
\(\tfrac12 q^3(q-1)^3(q^3-1)\) by \ref{u4142:cusps},
\(q^4-q^2+1>(q-1)(q^3-1)\) and
\(\tfrac12q^3(q^2+1)^2(q^2+q+1)\) for symbol
\((0,3),(1,2)\). Thus by Jordan decomposition
\(\chi(1)/q^{33}>c(1-x)^3(1-x^3)/(2a(1+x)^2)\),
\(a=3\) for possible components at \(p\ne3\), one otherwise.
This exceeds \(3/80\) from four, \(1/16\) at three.
Middle degrees \(Q(Q\pm1),\ Q=q^h\), give
\(\chi(1)/q^{33}>c(1-x)^3/3\).
Staircase degrees \(q^4(q\pm1)^2(q^2+1)(q^3\pm1)>q^{11}/3\)
give \(\chi(1)/q^{32}>c(1-x)^2(1-x^3)/(1+x)>1/4\).

\item[(ii)--(iii)] Use \ref{u4156:extremal} for \(A_2^3\)
outside the middle triple. At \(q=2\) apply the preceding reductions since
split values lie in \(E_3\) \cite[p.~307 and Prop.~10.10,
Step~4]{rev:Zhang}. In \cite[Lem.~10.2]{rev:Zhang} take
\(A=C_l\le\mathbf B^{\varphi}\) fixed by the graph \(\gamma\),
\(\varphi=F_p\), with commuting diagonal \(3\)-group
\(\Delta=J\) of order \(\le q+1\).
In {\rm (ii)} take \(l=24\) at \(p=2\), \(24p\) otherwise.
In {\rm (iii)} take \(l=12\), by restriction for odd \(p\).
Odd-characteristic unipotents here lie on the short \(B_3\) root
\(e_3\), giving \(2A_1\) via \(e_3\pm e_4\).
For \(l=12\) at two multiply \(J_4\) in \(\SL_4(2)\)
by a generator of \(\mathbf T_+^{\varphi'}\) of order three
before transport on p.~306. Indeed roots avoiding coordinate
four give graph-fixed \(D_3\) since signs disappear and
\(\varphi'=\gamma F_2\) on \(D_4\).
Then \(J_4^2\) gives \((2,2)\), again \(2A_1\) by
transitivity in the perpendicular \(A_5\).

In {\rm (ii)} \(p\ne3\) by component order or \cite[Table~3]{Bonnafe2005}, so \(q\ge4\).
For trivial center action apply \cite[Prop.~10.10,
Steps~4--7]{rev:Zhang} on \(S=T/Z(T)\).
The triple avoids \(012,021\), both split labels are diagram-fixed
and both triality cusps triality-fixed. For faithful center
apply \cite[Prop.~10.9, Steps~3--6]{rev:Zhang}.
Thus \(P\) comes from \(A\times\Delta\) up to conjugacy,
or is trivial for faithful center and odd \(f\) by central source and diagonal orbit length three.
Hence \(|P|\le l(q+1)\le4q^4(1+x)\), with \(i\in\Q(Y|_M)\)
at four by faithful \(C_{24}\) and at most seven or
\(p-1\) nonidentity unipotents respectively.
Apply \ref{rev:e6-large}{\rm (i)}, inflating and transporting diagonally.
For the retained labels on \(T\) the linear source has \(|M|\le3l(q+1)\),
still at most \(p-1\) nonidentity unipotents for odd \(p\)
by unique lifting.

In {\rm (iii)} apply \cite[Prop.~10.3, Steps~3--4]{rev:Zhang}
with \(A=C_{12}\). Indeed \(k\) in
\ref{hc:twisted-cuspidal-extension} is even
\cite[\S3.3.1]{u4179:Rouquier}, with twisted multiplicity
one by \cite[Rem.~4.15]{rev:Zhang}.
Thus the extension is defined over \(E_{12}\), with return
\(\sigma(\alpha)/\alpha\) at \(\varphi\),
\(\alpha^{jf}=\omega\in\mu_3,\ j=1,2\) in split, twisted type
respectively, with trivial return on the split graph.
For faithful \(\lambda\) on \(A\) choose \(c\in A\) with
\(\lambda(c)^j=\omega\) as in \cite[Prop.~10.3, Step~4]{rev:Zhang}. This gives
\(H=\langle H_0,h,\gamma\rangle,\ H_0=L\times\Delta\)
inside the adjoint extension, \(h\in S\varphi,\ Y(h)=\alpha\),
\(L\) conjugate to \(A\) carrying \(\lambda\) to \(Y|_L\),
\(H\cap S=L\times\Delta^3\).
At \(q=3\) obtain \(\ESS\) separately by \ref{rev:cyclic-coset-two}{\rm (ii)}
since \(Z(T)=1,\ \Out(T)=C_2,\ \Q(\chi)\subseteq E_3\).

From four \cite[\S13.9]{CarterFinite}, \cite{u4240:Craven} give
\(\chi(1)/q^{29}>(1-x)^5(1-x^2)(1-x^3)/6\)
by expanding \(q^7\Phi_1^6\Phi_2^4\Phi_4^2\Phi_5\Phi_8/3\),
\(q^7\Phi_1^4\Phi_2^6\Phi_4^2\Phi_8\Phi_{10}/3\),
\(q^7\Phi_1^4\Phi_8\Phi_{10}\Phi_{12}\Phi_{18}/6\).
Take \(H_0\langle h\rangle\) in split type,
\(H_0\langle h^{(2f)_2}\rangle\) in twisted type unless \(4\mid f\), when we retain \(H\).
Lift by \ref{elem:universal-pullback}, giving \(|M|=|H_0|\le12(q+1)\) by diagonal index.
Unipotent images power into \(2A_1\).
The bound exceeds \(33\cdot12(1+x)q^{3\delta-6}/16\)
at \(4,16\) for \(\delta=0,1\) respectively, hence thereafter.
Use \ref{rev:e6-large}{\rm (ii)}, \ref{u4179:twist} on the quotient of order dividing four.\qedhere
\end{itemize}
\end{proof}

\phantomsection\label{u4146:e6}\label{u4146:central}\label{u4146:abstract}
Write \(N=T,\ S=T/Z(T),\ \Out(T)=D_0\rtimes E\)
with diagonal \(D_0\) and \(E=\langle\varphi=F_p,\gamma\rangle\).
On \(Z(T),D_0\) of common order \(\le3\),
\(\varphi,\gamma\) act by \(p,-1\).
Thus nontrivial central character forces stabilizer inside
\(D_0\times C_E(D_0)\). A nilpotent subgroup outside this
product contains a \(2\)-element \(b\) inverting \(D_0\).
Conjugate \(b\) into \(E\) by squaring in \(D_0\).
Its Sylow subgroup embeds in \(E\), so the nilpotent
subgroup lies in \(C_{\Out(T)}(b)=E\).

\begin{proposition}
\label{u4180:twisted}\label{u4180:D4}\label{u4180:rational}
\label{u4180:principal}
\label{u4164:main}
Noncuspidal unipotents of \(T\) satisfy \(\ESS\).
\end{proposition}
\begin{proof}
Outside \ref{rev:twisted-cover} restrict rational irreducibles from adjoint \(G\)
to irreducibles on \(S\) \cite[proof of Prop.~10.3]{rev:Zhang}
and lift by \ref{elem:universal-pullback}.
In \ref{u4204:criterion} stabilize standard \((P,\lambda)\) in \(S\rtimes\Aut(S)_\chi\),
meeting \(S\) in \(P\) by self-normalization.
Only graph permutations affect generators \cite[Lem.~4.7]{rev:Zhang}.
In twisted type take \(J=1\) since \(\varphi^f=\gamma\) fixes \(W(E_6)^\gamma\)
pointwise and the unique \({}^2A_5\) cusp gives relative rank one.
The split \(D_4\) cusp gives \(\mathcal H(A_2,Q),\ Q=q^4\) via two \(D_5\)'s
\cite[p.~464]{CarterFinite}, \cite[\(D_5\), \(D_4\)-cuspidal series]{u4240:DM}.
Take \(J=1\) on lines, \(q^{-6}T_{w_0}\) on the doublet by braid conjugation
and \hyperref[u465:display-hecke-square]{\(T_{w_0}^2=Q^3\)} by zero content.

In split principal series extend rationally over \(\varphi\)
fixing the Borel space pointwise by \ref{hc:fixed-pair}{\rm (i)}.
Uniqueness gives graph stability since \(\gamma\) preserves
\(B\), acting by \(T_{w_0}\)-conjugation.
Extend across \(\gamma\) by cyclicity.
Both restrictions determine quotient twists, hence rationality
except possibly for \(\phi_{64,4},\phi_{64,13}\) at odd \(f\),
with values in \(\Q(\sqrt q)\) \cite[Thm.~3]{DudasMalle2024}.
Since \(G=SB\), take a graph eigenline on the Borel space
in rational cases or without graph.

Otherwise \(3\mid q-1\) implies \(3\mid p-1\),
so \hyperref[u4146:e6]{the outer action} leaves
\(S\rtimes E\), with \(X\) valued in \(K=E_{4p}\)
by Gauss sums. On the \(\varphi\)-fixed space the prime-field
simple subgroup acts faithfully, else its Weyl representatives
and \(B\) fix a common vector, contradicting Bruhat.
At two take a faithful weight of the graph-fixed octic
element in \ref{u4147:octic}. Else take \(v\) of order four
in the highest-root \(\SL_2(p)\) of \ref{rev:e6-fixed-torus}.
Then \(v^2=-I\) in the perpendicular \(\SL_6(p)\)
by odd coefficients at \(1,4,6\), surviving the odd quotient.
On its negative space \(x_{\alpha_4}(1)\) acts nontrivially
by normal generation, giving a faithful weight of a graph-fixed \(C_{4p}\).
Extend trivially over \(\varphi\), by sign on \(\gamma\)
via \ref{u4179:twist}, with field \(K\) and trivial returns.
\end{proof}

For connected \(C=C_{\mathbf G^*}(s)\) of type
\(A_2^rT_{6-2r}\ (0\le r\le2),A_5T_1,D_4T_2\)
match \(X,Y\) on \(\Omega=NB,B\)
\cite[Prop.~10.6, (10.5)--(10.6)]{rev:Zhang}.
Set \(D=C_\Omega(N),\ M=B\cap N=\mathbf M^F,\ R=(\mathbf M')^F\),
\(G_0=(\mathbf M'_{\rm ad})^F,\ j:B\to\Aut(R)\) by conjugation.
For \(Y|_M=\varepsilon\rho,\ \varepsilon\in\Lin(M/R)\), \(\rho\) rational unipotent
irreducible on \(R\), disjoint twists give \(\Q(\chi)\subseteq\Q(\varepsilon\rho)=\Q(\varepsilon)\).
\begin{lemma}
\label{rev:e6-fixed-torus}
The Levi \(\mathbf M\) is dual to \(C\). The graph map
\(\gamma\) fixes both highest-root groups pointwise,
and their rank-one group centralizes the perpendicular
\(A_5\) on \(1,3,4,5,6\).
\end{lemma}
\begin{proof}
Use minimality in Case~1 of \cite[proof of Prop.~10.6]{rev:Zhang}.
Case~2 centralizes \(((Z(C)^\circ)^\gamma)^\circ\).
In the affine diagram \(\gamma\) exchanges \((3,1),(5,6)\), fixing \(4,2,0\).
Only a single \(A_2\) can require \(\alpha_0=-\vartheta=-(1,2,2,3,2,1)\).
Successive reflections \(4,2,(3,5),(1,6),4,(3,5),(1,6),4,(3,5)\)
send \((\alpha_0,\alpha_2)\) to \((-\alpha_2-\alpha_4,\alpha_4)\).
Paired nodes commute, so \(F_p,\gamma\)-fixed lifts transport graph fixation from \(2,4\).
Now \(\vartheta\) is perpendicular to the chain.
The sum of omitted finite coweights scaled integrally exhibits \(C\).
Neither exception of (ii) occurs.
\end{proof}

At \(q=2\) argue as before \ref{u4179:bounds} by \(c(\chi)\mid[M:R]\),
odd and \(\le3^6\). Take \(q\ge3\).
Stable central quotients through \(\ker\chi\) inherit pairs by shared scalars and restriction.
Put \(M_0=N\cap H\) for supplements \(D\le H\le B\).
As \(B\) acts on rational Borel--torus pairs,
\(D\) trivially \cite[proof of Prop.~10.6]{rev:Zhang},
rational extension via \(j\) gives a maximally split torus by \ref{u4219:cancel}{\rm (iv)}.

\begin{proposition}
\label{u4165:main}\label{u4150:whole}\label{u4150:occurrence}
\label{u4173:unitary}\label{u4173:assembly}\label{u4152:whole}
\label{u4152:all}
For \(C\) of type \(A_2^r T_{6-2r},\ 0\le r\le2\), all \(\chi\) have \(\ESS\).
\end{proposition}
\begin{proof}
By \ref{u4156:extremal} keep middle labels.
Take \(H=B\) at \(r=0\), else extend \(\rho\) rationally via \(j\).
At \(r=1\) a field generator of order \(d\) induces modulo inners
a pinned \(d\)-th root of \(F\), the kernel acting through \(G_0\)
\cite[(10.7)]{rev:Zhang}. Indeed the extra \(\gamma\) in Case~2
fixes the groups on \(2,4\) or \(0,2\) by \ref{rev:e6-fixed-torus}
and commutes with transport. Apply \ref{rev:uniform-root}{\rm (ii)}.

At \(r=2\) the completion \(A_2^3\) has lattice index three by determinants.
The extra line in \(\F_3^3\) has full support by norm \(2/3\) modulo two per nonzero entry.
Thus diagram reversal is simultaneous up to exchange in \(A_5\).
For rational adjoint factors \(L\) labelled by \(\nu\), left and inverse
right actions on \(\Q[L]e_\nu\) give \(\nu\otimes\bar\nu\).
Common automorphisms permute the group basis and inversion exchanges actions,
preserving \(e_\nu\). For exchanged factors Frobenius has trivial diagram square,
so use \cite[Lem.~4.5]{rev:Zhang} as \(\sqrt{q^2}=q\).

Use \(c,x\) of \ref{rev:e6-d4}. Maximally split tori of orders
\((q-1)^2,q^2-1\) or \((q^2-1)^2\) per exchanged pair give
\(|M_0|\le(q^2-1)^r(q+1)^{6-2r}\) by \ref{u4219:cancel}{\rm (iv)}.
Middle degrees contribute \(\ge q^{2r}(1-x)^r\), so
\(\chi(1)/|M_0|>cq^{30-r}/(1+x)^{12-3r}\),
above \(33q^{23}/16\) at three, \(33q^{26}/16\) from four
by monotonicity after division at \(r=0,2\). Use \ref{u4165:counts}{\rm (ii)}.
\end{proof}

\begin{lemma}
\label{u4147:octic}\label{u4148:carrier}\label{u4148:norm}
In \(R=\SL_6^\epsilon(q)\), the pinned graph \(\gamma\) and \(F_p\)
fix \(A=C_{4p}\) pointwise. At odd \(p\) a centralizing torus in \(\GL_6^\epsilon(q)\)
has \(\{2,3\}\)-part \(\Delta\) of order \(\le q^2-1\) covering diagonals.
Take \(\Delta=1\) at two. In unitary type some \(h=xF_p\) centralizes \(A\),
normalizes \(\Delta\) and satisfies
\(h^f=t\gamma,\ h^{2f}=t^2\) for \(t\in A\) of order four.
\end{lemma}
\begin{proof}
In pinned \(\Sp_6\) at odd \(p\) take
\(t=\left(\begin{smallmatrix}0&-1\\1&0\end{smallmatrix}\right)\),
\(v=1+E_{12}\) on separate symplectic planes, \(A=\langle t,v\rangle\).
On the third use split diagonals or unitary hyperbolic
\(\operatorname{diag}(a,a^{-q}),\ a\in\F_{q^2}^\times\).
These \(F_p,\gamma\)-stable tori of orders \((q-1)^2,q^2-1\)
cover \(\F_q^\times,\mu_{q+1}\) by determinant, yielding \(\Delta\)
since diagonal index divides six.
On the first plane \(\mathbf U=C_{\SL_2}(t)\) centralizes \(A\Delta\).

At two put \(A=\langle u\rangle,\ u=1+J,\ Je_j=e_{j-1},\ e_0=0,\ t=u^2\).
Then \(|u|=8\). Multiplication verifies the nonsingular invariant alternating form
with upper support \(16,25,34,35,36\).
Take \(\mathbf U=C_{\operatorname{Sp}_6}(u)^\circ\), commutative by cyclicity.
As \(J^*=J+\cdots+J^5\), the curve \(g=1+aJ^2+(a+a^2)J^3\)
has \(g^*g=1\bmod J^6\), joining \(1\) to \(t\).

In unitary type \ref{u4257:source}{\rm (iii)} on \(\mathbf U\) gives \(x\in\mathbf U^{F_q}\)
of norm \(t\) under \(F_p\), so \(h^f=t\gamma,\ h^{2f}=t^2\).
\end{proof}

\begin{proposition}
\label{u4147:whole}\label{u4147:allfields}\label{u4149:whole}
\label{u4148:conditional}\label{u4147:alignment}\label{u4147:fg}
\label{u4147:splitdiag}\label{u4147:unitdiag}\label{u4149:upper}
\label{u4154:main}\label{u4151:whole}\label{u4155:whole}
\label{u4154:all}
For \(C\) of type \(A_5T_1,D_4T_2\), all \(\chi\) have \(\ESS\).
\end{proposition}
\begin{proof}
By \ref{u4156:extremal}, \ref{u4162:whole}
keep \((3,2,1)\) for \(A_5\), the split exterior square and cusps for \(D_4\),
none in \({}^2D_4\) \cite[Ex.~4.4.30(b)]{GeckMalle}.
By Lang \([M:R]\) is prime to \(p\), at most \(q+1,(q+1)^2\) respectively.
For \(A_5\) the relative Weyl group acts faithfully on \(\vartheta^\vee\)'s line,
hence is generated by the perpendicular reflection in \ref{rev:e6-fixed-torus}.
Thus Frobenius and stabilizer corrections can centralize \(A_5\),
giving \(R=\SL_6^\epsilon(q)\).

At two in \(A_5\), \(\mu_2\) vanishes on points, so \(M=R\times Z^\circ(\mathbf M)^F\),
giving only inner, field and graph actions absent ambient diagonals.
If \(|D_0|=3\), then \((-1)^f=\epsilon,\ C_E(D_0)=\langle F_2\gamma\rangle\)
with \((F_2\gamma)^f=F\).
Extend rationally over \(D_0\times C_E(D_0)\) by \ref{rev:uniform-root}{\rm (ii)}.
By \ref{u4219:cancel}{\rm (iv)} odd \(|M_0|\) is bounded by
\((q-1)^5(q+1)\) or \((q^2-1)^3\), below \(q^6\).
Use \ref{u4149:degree}, \ref{u4165:counts}{\rm (ii)}
as \(\delta=0,\ q^{26}/8>33q^{23}/16\).
Only \(E\) remains by \hyperref[u4146:e6]{the outer action}.

In both types match an adjoint unipotent extension \(X_0\) with \(Y_0\in\Lin(J)\)
over \(E_l\), \(J\cap G_0=A\times\Delta,\ A=C_l\le\Inn(R)\),
\(Y_0\) faithful on \(A\), trivial on \(\Delta\).
For \(D_4,\ l=4\) use \ref{cla:odd-d-unipotent}, \ref{exc:triality-unipotent}{\rm (i)}
on \(\Aut(R)_{\rho|_R}\) with canonical restriction to \(G_0\).
In split odd type toral \(\Delta\) of order \((q-1)_2^2\) covers \(C_2^2\),
else \(\Delta=1\) since triality fixes no nonidentity central element.

For \(A_5,\ l=4p\) we have \(i,\sqrt p\in E_l\) by Gauss sums.
The split staircase extends over \(E_l\) by \cite[Lems.~4.4--4.5]{rev:Zhang},
longest exponent \(15\) by zero content.
The unitary cusp has eigenvalue \(-1\), multiplicity \(\pm1\) in some \(R_w\)
\cite[proof of Prop.~2.5]{DudasMalle2024}.
Use \ref{hc:twisted-cuspidal-extension} on the full adjoint Levi
at \(\delta=2,\ \alpha=\zeta_{4f}\), with return \(\sigma(\alpha)/\alpha\)
at \(F_p\), trivial on \(G_0,\gamma\) as \(\alpha^f=i\).
By the three planes or odd center at two, \(A\times\Delta\)
of \ref{u4147:octic} embeds in \(G_0\).
Adjoin commuting \(\gamma\) and split \(F_p\) or unitary \(h\)
fixing \(A\) and normalizing \(\Delta\).
Take \(Y_0(t)=i,\ Y_0(\gamma)=1\), trivial on split \(F_p\),
\(Y_0(h)=\alpha\) in unitary type.
Indeed \(h^f=t\gamma,\ h^{2f}=t^2\) suffice by field and diagram orders
modulo \(G_0\), giving the asserted intersection and returns.

Take \(G=G_0\), or \(G=\Inn(R)=j(M)\) for \(A_5\) at two.
Intersect \(J\) with \(Gj(B)\), so \(J\Inn(R)=Gj(B),\ J\cap G=A\times\Delta\).
Thus \(H=j^{-1}(J)\) gives \(B=RH,\ M=RM_0\).
By Schur \(Y=E(X_0\circ j),\ E\in\Lin(B/R)\) extending \(\varepsilon\).
On \(H\) use \(E(Y_0\circ j)\). Since \(Y_0(A)=\mu_l\) on \(j(R\cap H)\),
the field on \(M_0\) is \(\Q(\varepsilon,\zeta_l)\),
with matching returns and scalars on \(D\le\ker j\).

Lang gives \([G_0:\Inn(R)]=|H^1(F,Z(\mathbf M'))|=|Z(R)|\)
by equal kernel and cokernel orders, so \(|G_0|=|R|\).
Then \([M:M_0]=[G:A\times\Delta]\) gives \(|M_0|=l[M:R]|\Delta|\),
except in \(A_5\) at two where \(|P|=|M_0|/|Z(R)|=8[M:R]\)
as \(|Z(R)|=(6,q-\epsilon)=|Z(N)|\).
Thus \(|P|\le4p(q+1)(q^2-1),4(q^2-1)^2\) respectively, both \(\le4q^4(1+q^{-1})\).
Unipotents lift uniquely through \(p'\)-centers into \(M_0\cap R\),
projecting into \(A\) since \(p\nmid[M:R]|\Delta|\).
At two at most seven are nontrivial, else only powers of \(v\) in \(A_5\).
As \(i\in K\) use \ref{rev:e6-large}{\rm (i)}, \ref{rev:e6-d4}
and \hyperref[u4146:e6]{diagonal transport}.
\end{proof}

\begin{lemma}
\label{u4163:support}\label{lit:e7-odd-subgroup}\label{u4171:result}
Let \(\mathbf C=C_{\mathbf G^*}(s)\) in adjoint \(E_6,E_7\).
\begin{itemize}
\item[(i)] For disconnected \(\mathbf C\) in a proper standard Levi,
the Levi includes \(1,3,5,6\) or \(2,5,7\) respectively.
At six without \(A_1\), \(\mathbf C^\circ\) is toral with minimal Levi
\(A_2^2T_2\) for \(\mathbf C\).
\item[(ii)] In \(E_7\) at odd \(q\), \(\eta=\omega_7^\vee\) identifies
\(\F_q^\times\) with \(T_\delta\) meeting the simple group in \(T_\delta^2\).
\item[(iii)] In \(E_6^\epsilon(q)\), \(\ESS\) holds in {\rm (i)} or whenever \(\mathbf C^\circ\) is toral.
\end{itemize}
\end{lemma}
\begin{proof}
In {\rm (i)} commutation with a simply connected lift \(t\) maps \(\mathbf C\)
onto the center \(\langle z\rangle\) of order \(3,2\) by connectedness of \(C(t)\).
Thus \(gtg^{-1}=zt\) places \(z\) in the lifted Levi's derived group.
Read support modulo \(3,2\) from
\(3\omega_1^\vee=(4,3,5,6,4,2),\ 2\eta=(2,3,4,6,5,4,3)\).
For {\rm (ii)}, \(\eta(a)\) lifts to \((2\eta)(\pm\sqrt a)\), rational exactly on squares.

In the minimal Levi \(C_{\mathbf G^*}(Z(\mathbf C)^\circ)\)
write \(huh^{-1}=z_i u\) per factor for \(g,t,z\) modulo central tori.
Any \(h\)-fixed subtorus of \(Z(C(u))\) centralizes \(\mathbf C^\circ\)
and the component generator, hence lies in the connected Levi center.
On chains determinant-one scalings constant on eigenvalue orbits therefore force
transitivity by \(z_i\). At six add at most one of \(2,4\), giving \(A_2^2,A_2^2A_1,A_5\).
The \(A_1\) stays whole, triples on \(A_2,A_5\) leave tori or \(A_1^3\).
\par For {\rm (iii)} use \ref{u4156:extremal} for nontoral cases,
\ref{u4165:main} for connected tori and \ref{rev:twisted-cover} on the exceptional cover.
Else \(p\ne3\) and \(s\) is not quasi-isolated \cite[Thm.~5.1 and Table~3]{Bonnafe2005}.
At split two Frobenius fixes \(t\) modulo center, hence inverts the component group,
so \(\mathbf C^F=(\mathbf C^\circ)^F\).
Signed torus induction gives conductor dividing the odd label order by integral Green functions
\cite[Thms.~4.2, 6.8]{DeligneLusztig1976}.
Use \(3^6<3\cdot5\cdot7\cdot11\cdot13\) as before \ref{u4179:bounds}.

At \(q\ge4\) take \(X,Y\) from \cite[proof of Prop.~10.6, (10.5)--(10.6)]{rev:Zhang}
on the minimal \(A_2^2T_2\) Levi. Both exceptions have connected centralizer.
In Case~2 the graph preserves affine orbits \(\{0,1,6\},\{2,3,5\},\{4\}\),
fixing \(Z(\mathbf C)^\circ\) by constant cocharacters there.
Thus \(R=(\mathbf M')^F=[M,M]\lhd B\) by perfectness,
\([M:R]\le(q+1)^2\) prime to \(p\) by Lang.
Each \(R_i=\SL_3^{\delta_i}(Q_i),\ \prod Q_i=q^2\),
has support \(X_i=\kappa_i\mu_3\) by regular embedding \cite[Prop.~2.6.16]{GeckMalle}.
Thus \(M_\theta=RZ(M)\) by \(C_M(R)=Z(M)\) from root groups
and \((3,Q_i-\delta_i)\) twists exhausting diagonals by \ref{rev:regular-det}.

Select \(\theta\) on tensor Whittaker lines by diagonal conjugacy.
Pinned field, graph and permutation returns modulo twists preserve their character
by \hyperlink{gm-unitary-descent}{descent} in \ref{u42:main}, exhausting the stabilizer modulo inners.
Extend fixing the line, matching on \(Z(R)\) by trivially extended central values.
Powers \(a\) fixing these give determinant cubes \(\kappa_i^{3(a-1)}\)
as \(\prod X_i=\kappa_i^3\) labels scalars.
Thus \(X_i^a\) differs by a twist, and simultaneous \(\operatorname{diag}(b,1,b^{-1})\),
\(b\in\F_p^\times\), restores lines commuting with representatives
as in \ref{rev:regular-det}, giving trivial returns.
By \ref{u4183:clifford}{\rm (ii)} the \(p'\)-intersection has order \(\le9(q+1)^2\).
By \ref{rev:e6-d4}, \((q+1)^6<4q^6\) gives \(\chi(1)>q^{36}/16\)
even dividing by three. Use \ref{u4165:counts}{\rm (ii)} and descent.
\end{proof}

\subsection{\texorpdfstring{Field automorphisms in types \(E_7\) and \(E_8\)}{Field automorphisms in types E7 and E8}}\label{sec:e7}\label{subsec:e7:universal-covers}\label{subsec:e7:ordinary}
\label{subsec:e7:1}
Let \(q=p^f,\ N=E_{7,\rm sc}(q),\ S=N/Z(N),\
D=E_{7,\rm ad}(q)\), \(\varphi=F_p\).
Then \(N\) universally covers \(S\) and
\(\Aut(S)=D\rtimes\langle\varphi\rangle\) with
\(\Out(S)\cong C_{(2,q-1)}\times C_f\)
\cite[24.13, 24.17, 24.19, 24.21, 24.24]{MalleTesterman},
\cite[Prop.~2.5.9 and Thm.~2.5.12]{GorensteinLyonsSolomon1998}.
At two identify \(N=S=D\) by central isogeny, respecting
series and fields. Otherwise put \(Z(N)=\langle z\rangle\)
and \(\eta=\omega_7^\vee\).

\begin{lemma}
\label{rev:e7-row}\label{rev:e8-rectangle}
Let \(N=E_{n,\mathrm{sc}}(q)\lhd\Omega,\ q=r^k,\ D=C_\Omega(N),\
\Omega=ND\langle c,y\rangle\), with \(c\) acting by \(F_r\).
Let \(X\) extend \(1_N\ne\chi\in\Irr(N)\), with scalar \(\lambda\) on \(D\).
\begin{itemize}
\item[(i)] For \(n=7\) take \(y=b=d=1\), or \(qk\) odd,
\(y\) inducing \(\eta(u)\) of \ref{lit:e7-odd-subgroup}{\rm (ii)},
\(d=o(u)=(r-1)_2,\ b=(2\eta)(u)\).
Set \(\ell=(r^2-1)p\) at odd \(p\), \(4(r^2-1)\) at two.
\item[(ii)] For \(n=8\) take \(y=b=d=1,\ \ell=ep\) at odd \(p\),
\(8e\) at two, \(e\mid r^2-1\) or \(e\mid(r+1)(r^2+1)\).
\item[(iii)] In {\rm (i)} allow simple \(N,\ \Omega=E_{7,\mathrm{ad}}(q)\rtimes\langle c=F_r\rangle\),
\(\langle y\rangle=T_\delta,\ d=q-1\) at odd \(q\), \(y=d=1\) otherwise.
Here allow \(\ell=8\) at two.
\item[(iv)] Assume \(\Q(\chi)\subseteq E_\ell,\ a^k/\lambda(c^k)\in\mu_\ell,\
\nu^2=\lambda(y^2b^{-1})\) (use \(\nu=1\) in {\rm (iii)}).
If twists of \(X\) over \(E_\ell\) give \(\sigma(a)/a,\ \sigma(\nu)/\nu\)
at \(c,y\), it admits an enhanced pair.
\end{itemize}
\end{lemma}
\begin{proof}
In \(\SL_7,\SL_9\) modulo central kernel on \(1,3,\ldots,7\)
or deleting node two in extended \(E_8\), take \(t=U\oplus Z\)
of order \(\ell\) over \(\F_r\) with blocks \((i,j)=(3,4),(5,4)\),
or \((5,2)\) at \(\ell=8,\ n=7\).
Take \(U=J_i\) upper Jordan at two, \(I_{i-2}\oplus J_2\) otherwise,
\(Z\) of order \(\ell_{p'}\) by determinant-corrected quadratic multiplication
or quartic norm one, fixing the last coordinate at seven.
For \(a^k/\lambda(c^k)=\zeta_\ell^s\), norm \(t^s\)
in unitriangular block polynomials times that torus gives
\(h\in Nc\) centralizing \(t\), \(h^k=t^sc^k\) by \ref{u4257:source}{\rm (iii)}.

Take \(H=\langle D,y,t,h\rangle\). On the opposite radical's dual
\(\operatorname{Mat}_{i,j}(\F_q)\) every weight of some positive rank occurs
by simplicity modulo center and elementary operations since \(i\ne j\).
On the last row omit the last coordinate at odd \(q,\ n=7\).
The abelian image of \(\langle t,h\rangle\) there has cyclic Sylow \(p\)-group
by semilinearity with \(p'\)-kernel.
Sum vectors of maximal \(p\)-period, one per \(p'\)-isotypic component
over \(\F_r\). This has trivial stabilizer since each component has common simple kernel.
Restore the omitted entry as one to detect \(y\), acting only there.
Complete to the required rank. A column ending nontrivially detects every power of \(U\).
This free \(H/D\)-orbit of size \(d\ell k\) gives \(\Ind_D^H\lambda\) by translation.

Prescribe \(Y|_D=\lambda,\ Y(t)=\zeta_\ell,\ Y(h)=a\).
In {\rm (iii)} set \(Y(y)=1\) since \(h\) normalizes \(T_\delta\) when present.
Else at \(d>1\) take \(Y(b)\in\mu_d\) with \(Y(b)^{d/2}=\lambda(z)\)
by \(b^{d/2}=z\), and \(Y(y)=\nu\sqrt{Y(b)}\) since \(2d\mid\ell\).
The scalar of \([y,c]\in D\) has square and \(k\)-th power
one since \(c\) fixes \(b\). Thus relations and returns agree.
At \(d>1\) odd powers of \(y\) are outer by \ref{lit:e7-odd-subgroup}{\rm (ii)}.
Hence \(NH=\Omega,\ N\cap H=Z(N)\langle b,t\rangle\),
or \(\langle t,y^2\rangle\) in {\rm (iii)}, giving field \(E_\ell\).
\end{proof}
\begin{corollary}
\label{rev:e8-prime}\label{u4234:allunipotent}\label{u4235:all}
For \(E_7(q),E_8(q)\) on universal covers, \(\ESS\) holds under all
diagonal and field actions for unipotents and, at \(q=2\), all characters.
\end{corollary}
\begin{proof}
At \(q=2\), \(\Out(N)=1\). In adjoint form the dual centralizer is connected
\cite[Prop.~1.4.13]{GeckMalle}. Pull its labels from adjoint factors
over cycle fields \cite[Thm.~14.16(a)]{MalleTesterman}, \cite[Prop.~2.3.15(b)]{GeckMalle}.
Classical and triality labels are rational, the rest \(E_{120}\)-valued
since \(\mu_j\subset E_{120}\) for \(j\le6\), \(\sqrt{\pm2}\in E_{120}\)
\cite[Cor.~4.4.24, Tables~4.12--4.14]{GeckMalle},
\cite[Table~1 and Prop.~5.6]{Geck2003}.
By \cite[Thm.~5.1]{SrinivasanVinroot2020}, \(c(\chi)\mid120|s|\).
The torus bound \(|s|\le3^8<7\cdot11\cdot13\cdot17\) gives \ref{rev:six-primes}.

For \(q=p^f>2\), \ref{u4326:families} leaves adjoint cusps and irrational
principal labels, field-fixed and irreducible on restriction
\cite[Prop.~2.3.15(b), Thm.~4.5.11]{GeckMalle}.
By the same tables, for \(t=o(\omega)\) the latter have \(t=1\), field \(\Q(\sqrt q)\),
cusps \(t=4\), field \(\Q(\sqrt{-q})\) at seven, \(t\le6\), field \(E_t\) at eight.
Take \(a^f=\omega\) in \ref{exc:local-global-extension} over
\(E_h\ni\sqrt p,\ h=\operatorname{lcm}(4p,t)\).
Use \ref{rev:e7-row}{\rm (iii),(ii)} at \(r=p,\ h\mid\ell\) and \ref{elem:universal-pullback}.
At eight \(e=h_{p'}\mid p^2-1\) unless \(t=5,\ p\equiv\pm2\bmod5\),
when \(e\mid(p+1)(p^2+1)\).
\end{proof}

\begin{proposition}
\label{u4194:quasi}\label{u4225:geometric}
In \(E_{7,\rm sc}(q)\) Levi centralizers give \(\ESS\),
as do quasi-isolated series at odd \(p\) and type-\(A\) products at two.
\end{proposition}
\begin{proof}
By \ref{u4234:allunipotent}, \ref{u4156:extremal} take \(q>2,\ s\ne1\),
omitting \(1,\St\) on rational factors and type-\(A\) nonstaircases.
At odd \(p\) this removes quasi-isolated
\(A_1D_6,D_4A_1^2T_1,A_3^2A_1,A_7\)
\cite[Thm.~5.1 and Table~3]{Bonnafe2005}.
In \(A_5A_2\) all \(33\) descend to \(S\) with rational \(\varphi\)-stable
extensions to \(D\) at order three \cite[proof of Prop.~11.23]{rev:Zhang}.
Extend rationally by \ref{rev:small-uniform}, use \ref{rev:e7-row}{\rm (iii)}
at \(r=p,\ a=1\), then \ref{elem:universal-pullback}.

In \(A_2^3T_1,\ p\ge5\), the component involution fixes the middle triple
even under exchange. Its diagonal pair has rational field-stable sum
\cite[Table~11.3, proof of Prop.~11.20, Steps~2--3]{rev:Zhang},
as in \(E_6T_1\) except for eight constituents from two nonreal labels.
Set \(f_0=f_2\) times \(f_3\) for the eight, \(f_2\) otherwise,
\(l=Bp,\ B=8\) at \(p=3\), \(24\) otherwise.
At these orders six and two, \cite[proofs of Lem.~11.14 and Prop.~11.21,
Steps~2--4, with Prop.~11.18]{rev:Zhang}
gives stabilizer \(\Inn(N)\langle\varphi\rangle\) and extension to
\(N\rtimes\langle\varphi\rangle\) over \(E_{lf_0}\),
\(E_l\)-valued on \(N\langle\varphi^{f_0}\rangle\)
(for the eight use the basic sets at primes \(\ge5\) distinct from \(p\)).
By \ref{exc:cyclic-norm-matching} at \((f,f_0,l,1)\) the return over \(E_l\)
is \(\sigma(a)/a,\ a=\zeta_{lf_0}^j\) by agreement on the generator.
As \(B\mid p^2-1,\ a^f\in\mu_l\), use \ref{rev:e7-row} at
\(r=p,\ c=\varphi,\ y=\nu=1\) and restrict.

For Levi \(C=C_{\mathbf G^*}(s)=\mathbf M^*\) assume anisotropic center
by \ref{u4273:assembly}. Arms \(1,2,3\) allow only \(A_1\) beside branching.
In \(D_5,D_6\) the vector node is fixed, nonsquare rank excludes cusps
\cite[\S\S4.4, 4.6]{GeckMalle} and \ref{rev:hookD} handles even split degenerate signs.
At two the product kernel vanishes on points.
Use \cite[proofs of Props.~4.17, 11.4]{rev:Zhang}
at odd \(p\) and two respectively (\(F_\chi\), p.~355).
Thus \(\epsilon(R)=1\) by simple connectedness and \(B\) maps into
\((\mathbf M Z(\widetilde{\mathbf G}))^F\rtimes\langle\delta\rangle\)
acting on rational Borel--torus pairs, \(D\) trivially.
Here \(\delta=\Int(x)F_r\) generates the field image, \(r^k=q,\ \delta^k=F\).
Project \(mz\delta^i\mapsto(\bar m,\delta^i)\in G_0\rtimes C_k\),
\(G_0=(\mathbf M'_{\rm ad})^F\), killing \(D\) since \(mz\) determines \(\bar m\).
Then \(\delta\) fixes both labels of \(\beta=\epsilon\rho\) by disjoint series.

For rational \(U\) use \(1\) on tori, \ref{u4238:atype}
for up to three \(A_2\)'s or staircase \(A_5\).
In all \(D_4\) forms labels are rational \cite[Cor.~4.4.24]{GeckMalle},
\ref{exc:triality-unipotent}{\rm (i)}. On central cocharacters anisotropy gives
\(\det((\delta/r)^k)=\det(F/q)=-1\) in dimension three.
Use \ref{u439:real}{\rm (iv)} at odd \(k\).

Thus \ref{u4219:cancel}{\rm (iv)} gives \(|H\cap N|\le(q+1)^7\) prime to \(p\).
Non-Levi type-\(A\) products at two reduce to \(A_5A_2,A_2^3T_1\)
\cite[Prop.~11.5]{rev:Zhang}, \ref{u4215:types}{\rm (ii)}.
Use the same bound by \ref{rev:small-uniform} with faithful label
on \(\langle t\rangle\), trivial on the field stabilizer.
In \ref{u4191:occurrence}{\rm (iii)}, \(4f(q+1)^7q^{79/2}<10q^{95/2}\)
by \(f\le q/3\) at odd \(q\), \(q/2\) otherwise.
The Jordan index exceeds \(q^{63-c}/9,\ c=|\Phi^+(C)|\),
since \(3^{-2}+\sum_{j\ge6}3^{-j}<1/8,\ (7/8)(3/4)^7>1/9\).
For unipotent label \(\rho\), \(q^{12-c}\rho(1)\ge2\) by \(c\le9\),
nonlinearity in \(D_4\) or the \(A_5\) bound \(q^{11}/3\) in \ref{rev:e6-d4}
with \(c\le18\). Thus \(\chi(1)>2q^{51}/9>10q^{95/2}\).

For \(E_6\), \phantomsection\label{rev:e7-twisted-levi}%
\(w_0(E_7)w_0(E_6)\) inverts the central line and induces the graph,
giving \(R={}^2E_{6,\mathrm{sc}}(q),\ M/R\simeq C_{q+1}\) by Lang.
As in \ref{rev:one-centre}, opposition gives \(m=o(\epsilon)=o(s)>2\)
and \(r\equiv\pm1\bmod m\), hence odd \(k,\ m\mid r+1\).
In \ref{rev:e7-row} take \(12,2m\mid\ell\).
Lift \(\delta\) to \(c\in B\). On \(G_0\) compatible pinning gives
\(\delta=\gamma F_r=F_p^{f+f/k}\) since \(\delta^k=F\).

For noncusps extend \(\rho\) rationally by \ref{u4180:twisted},
\ref{u439:real}{\rm (iv)}, taking \(\alpha=1\). For cusps restrict \ref{u4179:pair}
with \(\alpha=\alpha_0^{f+f/k},\ \alpha_0^{2f}=\omega,\ \alpha^k=\omega^{(k+1)/2}\).
Thus \(\Q(\beta)\subseteq E_\ell\). As in \ref{u4219:cancel}{\rm (iv)} write \(Y=EU\)
with \(U\) returning \(\sigma(\alpha)/\alpha\) at \(c\), trivially on inner-diagonals.
Take \(a=E(c)\alpha\) as \(E|_D=\lambda,\ c^k\in D\).

At two put \(y=\nu=1\). Otherwise connectedness gives
inner-diagonal invariance \cite[Prop.~2.6.16]{GeckMalle}.
For \(y_0\in B\cap Ny,\ d_0=y^2b^{-1}\in D\),
\(E(y_0)^2=\lambda(d_0)\epsilon(y_0^2d_0^{-1})\)
since \(y_0^2d_0^{-1}\in M\).
Divide \(E(y_0)\) by a square root of the last factor
in \(\mu_{2m}\) for \(\nu\) with return \(a_\sigma(y_0)=a_\sigma(y)\).
Apply \ref{rev:e7-row} and restrict.
\end{proof}

\begin{proposition}
\label{u4200:main}\label{u4203:main}\label{u4205:main}
\label{u4196:support}
At odd \(q\) in \(N=E_{7,\mathrm{sc}}(q)\), disconnected \(\mathbf C=C_{\mathbf G^*}(s)\)
in a proper Levi gives full-stabilizer \(\ESS\).
\end{proposition}
\begin{proof}
For \(\chi\in\mathcal E(N,s)\) take the match \(X,Y\)
of \cite[Prop.~4.17, Step~1]{rev:Zhang} on \(\Omega=NB,B\)
over \(\Aut(N)_\chi\), \(D=C_\Omega(N),\ Y|_M=\beta\),
\(M=N\cap B=\mathbf M^F\) dual to the minimal Levi
\(\mathbf L^*=C_{\mathbf G^*}(Z(\mathbf C)^\circ)\).
For \(c=|\Phi^+(\mathbf C^\circ)|\) and parent label \(\lambda\)
in \ref{u4156:packet}, Jordan decomposition gives
\(\chi(1)>q^{63-c}\lambda(1)/20\) since
\((1-\sum_{i\ge2}q^{-i})/(2(1+q^{-1})^7)>1/20\).
By \ref{u4156:extremal} omit \(A_1,A_3\) and nonstaircases.
In \ref{u4163:support}{\rm (i)} add a proper subset of \(1,3,4,6\) to \(2,5,7\).
On chains even coordinates give scalar \(u\), alternating parities
give \(z_i=-I\) on \(A_{2m-1}\) with one pair \(\pm\lambda_0\),
leaving \(A_{m-1}^2\).
Thus unbranched choices \(\varnothing,\{1,3\},\{4,6\}\)
give \(A_1^3,A_2A_1^3,A_5\) respectively.

For \(D_4A_1,D_5A_1\) odd ends \(2,5\) give the spin kernel
(vector node \(3\) at rank four) and \(-I\) externally.
In \(\SO_{2n}\) the centralizer is disconnected since its identity component centralizes \(u\).
Thus both signs occur. Other inverse pairs give forbidden \(h\)-fixed central tori
lifting since commutators into the kernel are finite.
Excluding \(D_2=A_1^2\) leaves \(D_1D_{n-1}\).
For \(D_6\) one odd fork end gives image \(-I\).
Each sign has multiplicity \(2a\). Exchanged central tori have a fixed line by \(h^2\in C(u)\),
excluding \(a=1\) and inverse pairs except \(i,-i\).
Their multiplicity \(6-2a\) leaves \(A_5,A_1^5,A_3^2\) for \(a=0,2,3\).

In \(A_1^3,A_2A_1^3\) apply \ref{u4183:occurrence}{\rm (iii)} at \(j=5\).
Only a middle \(A_2\) of degree \(q(q\pm1)\) can survive in \(\mathbf C^\circ\).
Thus \(\chi(1)>q^{62}/54\) and \(p'\)-cancellation gives
\(|M|/\beta(1)\le2\max\{q^3(q+1)^7,q^{11}(q+1)^5/(q(q-1))\}<21q^{14}\).
Of \(\le q^{12}\) unipotents, roots lie on single factors
\cite[pp.~345--346, Table~2]{u4167:LLS},
at most \(3q^2+(q^3\mp1)(q\pm1)<q^5\) by flags or isotropic lines in \(A_2\).

By root generation \(R=(\mathbf M')^F=O^{p'}(M)\lhd B\) has remaining types
\(\mathrm A=A_5,\ \mathrm D=D_5A_1,\ \mathrm U=D_6\) over \(A_2^2,D_4,A_5\).
By Lang \([M:R]\le(q+1)^2\), \(M/R\) cyclic outside \(\mathrm A\),
\(M/(RZ(M))\) cyclic there too by \(H^1(F,\mathbf M'\cap Z^\circ(\mathbf M))\).
For \(\theta\in\Irr(R)\) below \(\beta\) use \cite[Prop.~2.6.16]{GeckMalle}.
In \(\mathrm U\), \(U(6)\) forces split \(R\) by \cite[Lem.~7.16(iii)]{rev:Zhang}.
In \(\mathrm D\) take \(10=8+2\) and trace-zero lift on \(A_1\).
Returns preserve factors by type, the eight-space and vector node by semisimilarity.
Reflect on a hyperbolic line or plane pair and on the external plane,
preserving opposite flags. Use \ref{rev:hookD} on noncusps including degenerate signs.
At \(c=6,12,15\), \ref{rev:e6-d4} gives
\(\lambda(1)\ge4q^4/9,q^9/8,q^{11}/3\) respectively even with exchange,
so \(\chi(1)>q^{59}/96\).

Match \(\theta\) to a linear character on \(P<R\)
using graded lines for \((4,2),(5,3,1,1),(5,5,1,1)\),
initially on \(D_5\) alone in \(\mathrm D\).
In \(\mathrm A\), for sign \(\epsilon\), support \(\kappa\mu_2\) with two \((2,1)\)
labels gives two rational classes distinguishing individuals
even for exchanged blocks by \ref{cla:uniform-staircases}{\rm (i)}
at \(k=a=2\) and \cite[Prop.~5.9, Steps~1--3]{rev:Zhang}.
Weights \(3,1,1,-1,-1,-3\) give \(U_1=U_2\).
Trace duality recovers the lowering map, leaving chain scalars
\(C=\{(x,y)\in\mu_{q-\epsilon}^2:x^4y^2=1\}\)
of order \(2(q-\epsilon)\).
In \(\mathrm D,\mathrm U\) use the \hyperlink{gm-I-case}{\(I\)} and \hyperlink{gm-U-case}{\(U\)} cases of \ref{u4318:qi}
for \(I(1,4),U(6)\). Graded stabilizers \(C\) cover subgroups of
\(S(O_1\times O_1\times O_2),S(O_2\times O_2)\),
giving \(|C|\le8(q+1),8(q+1)^2\), respectively.
Use \ref{cla:isotypic-restriction} by pair stability.
For lowering map \(J\) invert \(J^a:V_a\to V_{-a}\) by \(L\), zero elsewhere,
\(a=1\) in \(\mathrm A\), \(2\) otherwise.
Then \(D'=L,JL+LJ\) respectively reverses middle arrows, is skew-adjoint
where required and has \(D'^3=0\).
This respects graded stabilizers, field maps and negative transpose.
Thus \(1+tD'+t^2D'^2/2,\ t\in\F_q\), gives a stable additive subgroup
lifted uniquely in Spin. Since \(\tr(JD')=2,4,4\),
absolute trace gives \(\mu_p\), so keeping this subgroup and \(C\)
preserves field, scalars and returns.

In \(\mathrm D\) tensor with the \hyperlink{gm-two-planes}{two-plane argument} of \ref{u462:labels} on the external involution.
Square classes give a multiplicity-one line even at three, stabilizer order
\(2q\) including center, preserved by rational Levi conjugacy in the abelian radical.
Thus \(|P|\le q|C|\) times \(2q\) in \(\mathrm D\) alone, \(p\nmid|C|\).
By \ref{u4183:clifford}{\rm (ii)} the inner order is \(|P|[M_\theta:R]\le q^6(q+1)^2\),
all unipotents in the normal Sylow \(p\)-subgroup of \(P\) of order \(\le q^2\).
Use \ref{u4183:occurrence}{\rm (iii)} at \(j=2\) and restrict.
\end{proof}

It remains to treat the nonunipotent characters of \(E_8(q)\).

\begin{proposition}
\label{u4255:prime}\label{u4241:assembly}\label{u4236:e8}
\label{u4190:e8}\label{u4241:quintic}\label{u4245:main}
\label{u4246:main}
\label{u4244:geometric}\label{u4238:main}\label{u4252:main}
\label{u4240:E6}
In \(N=E_8(q)\), each \(\chi\in\mathcal E(N,s)\) with \(s\ne1\)
has \(\ESS\) over its full stabilizer.
\end{proposition}
\begin{proof}
By \ref{rev:e8-prime}, \ref{rev:small-uniform} take \(q=p^f>2,\ \varphi=F_p\),
field stabilizer \(A=\langle\delta=F_r\rangle,\ |A|=k,\ r^k=q\),
\(s\) over \(\F_r\) with dual \(t\in E_8(r)\) of order \(m=o(s)\).
For \(C=C_{\mathbf G^*}(s),\ c=|\Phi^+(C)|\), normalized orders give
\(\chi(1)\ge q^{120-c}(1-q^{-1})^8>q^{120-c}/26\).
For type \(A\) use \ref{u4236:upper} with faithful label on
\(\langle t\rangle\), trivial on \(A\), by \ref{u4191:occurrence}{\rm (iv)}
as \(c\le36,\ 5m q^{68}\le5(q+1)^8q^{68}<q^{84}/26\).
For branching strictly inside a minimal proper Levi, \ref{u4174:roots}{\rm (iii)}
gives \(A_1\) or \(A_3\) without triality, hence \ref{rev:f4-e8-parabolic}.

For Levi \(C=\mathbf L^*\), node deletion leaves one branching factor
\(D_j,E_6,E_7\). Then \(t\in Z(\mathbf L)^\delta,\ m\le(r+1)^z\)
for \(z=\dim Z(C)\) by connectedness.
On \(L=\mathbf L^{F_q}\) the corresponding \(\theta=\epsilon_s\rho\)
has \(\delta\)-stable linear and unipotent factors.
Pass to adjoint factors \cite[Prop.~2.3.15(b)]{GeckMalle},
extending type \(A\) rationally by \ref{u4238:atype}.

On the branching factor Lang gives pinned \(\delta=\tau F_r\).
Put \(e=o(\tau^k),\ l=4,12,\operatorname{lcm}(12,4p)\) respectively,
\(K=E_{\operatorname{lcm}(m,l)}\).
Over \(K\) take returns \(\sigma(\alpha)/\alpha\) at \(F_p\),
trivial on separate diagram maps, \(\alpha^{ef}=\omega\in\mu_l\).
Use \ref{cla:odd-d-unipotent}, \ref{exc:triality-unipotent}{\rm (i)} for \(D_j\),
\cite[Prop.~11.3, Step~1 and (11.5)]{rev:Zhang} for \(E_7\)
as \(i,\sqrt p,\zeta_3\in K\), \ref{u4179:pair}, \ref{u4180:twisted}
for \(E_6\) cusps and noncusps.
At \(e=2\) odd \(k\) gives rational extension of \(E_6\) noncusps
by \ref{u439:real}{\rm (iv)}. A diagram part forces even \(k\mid f\)
in split principal series, again giving rationality.
In split \(D_4\) series take \(\omega=-1\) by \ref{u4204:criterion}{\rm (i)}
with the same \(J\) and \ref{cla:odd-d-unipotent} on the adjoint Levi quotient.

Put \(v=0\) at \(e=1\), else \(kv\equiv1\bmod e=o(\tau)\)
so \(\tau=F_p^{-fv}\) on fixed points.
Extend \(\epsilon_s\) trivially. Thus at \(\delta\) take \(a=\alpha^{f/k-fv},\
a^k=\omega^{(1-kv)/e}\). Jordan equivariance gives \(\Q(\chi)\subseteq K\).
Transfer \(\sigma(a)/a\) by \ref{exc:virtual-determinant} since the rational
virtual character on \((N\times L)\rtimes A\) of
\cite[Lem.~4.19(b), proof of Prop.~11.4]{rev:Zhang}
contains \(\chi\otimes\bar\theta\) once up to sign on \(N\times L\) for \(C=\mathbf L^*\).

At \(z=1\) use \ref{rev:e8-rectangle}{\rm (ii)} with \(e=r^2-1\)
since \(m\mid r\pm1,\ m,l\mid\ell\).
Else \(2\le z\le4\). Use \ref{u4257:source} on
\(\langle t\rangle\times B\) with \(B\le\mathbf L^\delta\)
cyclic of order \(l\), faithful factors giving field \(K\)
and a norm mapping to \(a^k\).
For \(E_6\) take \ref{u4179:smallsource}, avoiding the center by graph inversion.
In \(D_j\) at odd \(p\) take order four on the central root at \(j=4\),
first root otherwise, with noncentral square.
At two use the diagram-fixed pair of \ref{cla:odd-d-unipotent} for \(j=4\),
square a root element, otherwise \(J_4\) on the first three nodes,
square of type \((2,2)\). These are \(\tau,F_p\)-fixed with trivial \(D_j\) center at two.
In \ref{u4191:occurrence}{\rm (iv)} take \(b=78\), or \(95\) at \(D_4\),
with \(c\le36,15\) respectively. As \(u\le2q,\ lm\le\max(4(q+1)^4,12(q+1)^2)<13q^4\),
the error is below \(2q^{b+1}+65q^{72}<3q^{b+1}<q^{120-c}/26\).

For isolated \(s\), the type-\(A\) case above and extended node deletion
\cite[Thm.~4.6, Prop.~4.9 and Table~1]{Bonnafe2005} leave
\(D_8,E_7A_1,D_5A_3,E_6A_2\) at orders \(2,2,4,3\).
Use \ref{rev:f4-e8-parabolic} for \(D_5A_3\).
The involutions and the order-three case at \(p\equiv1\bmod3\)
have split prime-field representatives by connectedness.
Toral and \(D_4,E_6,E_7\) supports give field-fixed cuspidal pairs
on proper Levis with \(\Q(\chi)\subseteq\Q(\lambda)\)
outside \(E_7A_1\) by \cite[Lem.~12.4 and Prop.~12.5, Steps~1--2]{rev:Zhang}.
Apply \ref{hc:fixed-pair}{\rm (i)}, or \ref{rev:mult} on the field-fixed \(E_7\)
parabolic label inducing distinct degrees \(d,qd\) in the exception.

For \(E_6A_2,\ p\equiv-1\bmod3\), even \(f\), the split parameter
with torus, \(D_4\) cusp or either \(E_6\) cusp gives \(75,9,3,3\) labels,
\(\Q(\chi)\subseteq\Q(\varepsilon_s\rho)\)
\cite[Prop.~12.6, Case~2 and Table~12.3]{rev:Zhang}.
A prime-field lift \(n\) of \(w_0w_{0,I}\) and \(\varphi\) each
invert \(\varepsilon_s\) and fix \(\rho\).
Thus \(h=n\varphi,\ H=\langle L,h\rangle\) give \(H\cap N=L\)
as \(n^2\) is toral. Extensions \(Y,X\) of \(\varepsilon_s\rho,\chi\)
match by \cite[Prop.~4.16(ii), Step~2, (4.4), (4.6)]{rev:Zhang}.
In the induced module \(h^2\) acts by \(v(g)\mapsto Y(h^2)v(h^{-2}gh^2)\).
Evaluation at one intertwines over \(\langle L,h^2\rangle\),
nontrivially by translation, giving \(Y\) up to sign.

At odd \(f\), \(q\ge5\). In \({}^2E_6{}^2A_2\) use \ref{rev:mult}
for the four noncusps with nonreal labels via the field-stable \(E_7\)
parabolic pair inducing distinct degrees \cite[proof of Prop.~12.9]{rev:Zhang}.
Real labels are rational and opposition-fixed
\cite[Cor.~4.4.24]{GeckMalle}, \cite[Table~1]{Geck2003},
\cite[Prop.~12.8, Step~3]{rev:Zhang}.
Then \(\Q(\chi)\subseteq\mathbb R\cap E_3=\Q\), so take \(H=A,\ Y=1\)
by \ref{u439:real}{\rm (iv)}. For either nonreal cusp take the linear match of
\cite[proof of Thm.~12.16, pp.~420--421]{rev:Zhang} over the full field group.
There \(H\cap N\) is cyclic in \(E_8(p)\) of order three or \(3m_0\)
prime to \(p\), the latter including the conductor in (12.5) there.
In both applications of \ref{u4191:occurrence}{\rm (iv)} we have \(c=39\)
and \(5|H\cap N|q^{68}\le5(p+1)^8q^{68}<q^{81}/26<\chi(1)\).
\end{proof}

\subsection{Proof of Theorem~\ref{u4174:whole}}
\begin{proof}
For \({}^2B_2(q)\) and \({}^2G_2(q)\) we apply \ref{thm:suzuki-local},
and for \({}^3D_4(q)\) we use \ref{thm:triality-local}.
The groups \(G_2(q)\) and \(F_4(q)\) are covered by \ref{u4276:all} and \ref{thm:f4-local},
respectively. For \({}^2F_4(q)\), including the Tits group, we use \ref{u4278:all}.
It remains to prove \(\ESS\) in type \(E\).

For \(E_6^\epsilon(q)\) apply \ref{rev:twisted-cover} on the exceptional cover
and \ref{u4179:split}{\rm (iii)}, \ref{u4180:principal} at \(s=1\).
For quasi-isolated \(s\ne1\), \cite[Table~3]{Bonnafe2005}
leaves \(A_5A_1,A_1^4T_2\) for \ref{u4156:extremal},
\(A_2^3,D_4T_2\) for \ref{u4158:whole}{\rm (ii)}, \ref{u4162:whole}.
In a proper Levi use \ref{u4171:result}{\rm (iii)} for disconnected centralizers
and \ref{u4156:extremal} for \(A_1,A_3,A_4\). In \ref{u4174:roots}{\rm (i)} use
\ref{rev:hookD} for \(D_5\), \ref{u4147:whole} for
\(D_4,A_5\) and \ref{u4165:main} for \(A_2^r,\ 0\le r\le2\).
Transport by \hyperref[u4146:e6]{the outer action}.

For \(E_7(q)\),
\ref{u4225:geometric} covers Levis, odd-characteristic quasi-isolated series
and \(p=2\) \cite[Prop.~11.5]{rev:Zhang}, \ref{u4215:types}{\rm (ii)}.
Removing disconnected centralizers, split directions and \(A_1,A_3,1,\St\)
by \ref{u4200:main}, \ref{u4273:assembly}, \ref{u4156:extremal}
leaves anisotropic \(A_2^3T_1\) with middle labels.

In \cite[Prop.~4.17, Step~1]{rev:Zhang} the
\hyperref[rev:e7-twisted-levi]{normalizer} gives
\(R=[M,M]={}^2E_{6,\mathrm{sc}}(q)\lhd B,\ [M:R]=q+1\).
Regular embedding \cite[Prop.~2.6.16]{GeckMalle} gives isolated adjoint
image \(A_2^3\) of order three on \(R\), so \(p\ge5\) \cite[Table~3]{Bonnafe2005}.
By \ref{u4183:clifford}{\rm (ii)}, \ref{u4158:whole} the linear source has inner order
\(\le72p(q+1)^2\), at most \(p-1\) nonidentity unipotents since \(p\nmid[M:R]\).
Use \ref{u4183:occurrence}{\rm (iii)} at \(j=2\) as \ref{rev:e6-d4}
and Jordan decomposition give \(\chi(1)\ge q^{60}(1-q^{-1})^{10}/2>q^{59}/96\).
\par For \(E_8(q)\) apply \ref{u4235:all} for unipotents
and \ref{u4241:assembly} otherwise.
\end{proof}

\section{The remaining cases and the main theorem}\label{sec:completion}
We now treat the alternating and sporadic groups and the exceptional covers
used in the preceding sections.
For each row we take the least common multiple of the values of \texttt{Conductor} in \cite{CTblLib}, using the stored fusions
\cite[Lem.~2.1]{rev:Zhang}. Factor out central character kernels by \ref{red:q2-lift}.

\begin{lemma}
\label{lem:sporadic-finite-source-data}
For \(X.2\) acting by an outer involution, invariant \(\theta\in\Irr(X)\)
faithful on \(Z(X)\) have \(\ESS\) for
\begin{itemize}
\item[(i)] \(\mathrm M_{12},\mathrm M_{22},\mathrm J_2,\mathrm{HS},
\mathrm{Suz},\mathrm{Fi}_{22}\) and their double covers,
\(\mathrm J_3,\mathrm{McL},\mathrm{He},\mathrm{ON},\mathrm{Fi}_{24}',\mathrm{HN}\),
\item[(ii)] \(G_2(3),G_2(4),F_4(2),{}^2E_6(2),\PSU_6(2),
\Omega_7(3)\), double covers of the last five,
\(\Omega_8^-(2),{}^2F_4(2)'\).
\end{itemize}
\end{lemma}
\begin{proof}
Restrict \(\psi\in\Irr(X.2)\) retaining norm one and degree only at identity.
Cyclicity gives all \(\theta\) (\(367\) in {\rm (i)}).
Then \(n=c(\theta)\) has at most two prime divisors.
Apply \ref{rev:cyclic-coset-two} since even \(n\) gives \(c(\psi)=2n\)
except at \(c(\psi)=n\) below.

For \(\mathrm{ON},2.\mathrm M_{12},{}^2F_4(2)'\) take rows
\(21,16,(4,10)\) of \(X\) and conjugates, \(n=8,8,4\).
On \(L\in\operatorname{Syl}_2(X)\) sum
\(\sum_j\theta_{f(j)}\bar\beta_j/|C_L(g_j)|\)
using \texttt{N2} and fusion \(f\).
Among \(\beta\) of conductor eight (first two groups) or degree two (last),
only rows \(14,16,(16,16)\) give odd results \(655,1,(1,1)\).
The common fields are \(\Q(\sqrt2),\Q(\sqrt{-2}),E_4\).
Use \ref{u41:descent}{\rm (iii)}.

For \(F_4(2).2\) rows \(19\)--\(22\), \(n=4\), take
\(y\in2E\) centralizing \(g\) of order four in \({}^2F_4(2)\)
\cite[pp.~74--75, 170]{ConwayEtAl1985}.
For \(2.\Omega_7(3).2\) rows \(117\)--\(120\), \(n=40\),
column \(87\) of \(X\) has singleton fusion fibre.
Thus \(g\) there centralizes an outer \(2\)-element \(y\)
of order dividing eight by the outer columns.
Faithfulness gives a common line primitive at \(g\)
(at forty \(g^{20}\) is the central involution and \(g^8\) acts nontrivially).
On \(\langle y,g\rangle\) this gives normal field \(E_n\) and trivial returns with \(\psi\).
\end{proof}

\begin{theorem}
\label{thm:alternating-local}\label{thm:sporadic-local}
\label{rev:three-covers}\label{fin:b3-three}\label{u471:covers}
\label{rev:twisted-cover}
The following satisfy \(\ESS\).
\begin{itemize}
\item[(i)] Sporadic and alternating simple groups, also \(2.A_7\).
\item[(ii)] \(G_2(3),G_2(4),F_4(2),\Omega_7(3),\Omega_8^-(2)\),
including full stabilizers and \(\Spin_7(3)\).
\item[(iii)] \(\Omega_8^+(2),\PSU_6(2),{}^2E_6(2)\).
\end{itemize}
\end{theorem}
\begin{proof}
We distinguish the three families in the statement.
\begin{itemize}
\item[(i)] For sporadics use \ref{rev:six-primes} at \(B=1\)
(at most three primes among factors of each of \(2351\) conductors).
Else \(|B|=2\) \cite{ConwayEtAl1985} and inverse central columns fuse
for \(|Z(T)|>2\), giving \ref{lem:sporadic-finite-source-data}{\rm (i)}.

For \(T=2.A_n,\ n=5\) or \(n\ge7\), \(2.S_n\) induces \(\Aut(T)\)
with kernel \(Z(T)\). Rows have at most quadratic fields, rational when invariant,
by restriction from \(S_n\) and \cite[Thms.~7.4--7.5 and Cor.~7.7]{BKNT} for spin.
Use \ref{rev:inertia} by cyclic extendibility.
For \(6.A_6,6.A_7\) this also covers \(B=1\) by group orders.
At seven central columns \(3,5\) fuse, reducing to \(2.A_7\).

On \(6.A_6\) swapping fused pairs for \(.2_1,.2_2\) and composing gives
\(7,9,9\) invariant rows with central image orders dividing \(2,2,3\) respectively.
For \(|B|=2\) scan \(X.2_i\) as above for \(X=A_6,2.A_6,3.A_6\) as applicable.
Only degree ten in \(2.A_6.2_2\) gives even conductor \(n\),
with \(c(\psi)=16=2n\). Use \ref{rev:cyclic-coset-two}.
For \(|B|=4\) rows \(1,6,7\) descend to rational rows on \(A_6\).
Sylow two has column counts \(1,5,2\) at \(1,2,5\),
giving squared norms \(1,11,15\) for \ref{u41:descent}{\rm (iii)}.

\item[(ii)] Here \(|\Out(S)|=2\) and multipliers have orders \(3,2,2,6,1\)
with inversion on the \(3\)-part
\cite[Cor.~B.8]{Navarro2018}, \cite[pp.~60--61, 97--99, 170--173]{ConwayEtAl1985},
\cite[proof of Prop.~6.28]{rev:Zhang}.
Use \ref{rev:six-primes} by group orders at \(B=1\), else \ref{lem:sporadic-finite-source-data}{\rm (ii)}.

\item[(iii)] Here \(\Out(S)=S_3\) acts naturally on \(Z(T)_2=C_2^2\)
and by sign on \(Z(T)_{2'}=1,C_3,C_3\)
\cite[Thm.~6.3.1 and Table~6.3.1]{GorensteinLyonsSolomon1998}.
For \(\PSU_6(2)\) outer orders two and three fuse
\((3,5),(9,10)\) and \((2,9,10)\) respectively on central columns
\cite[cf. proof of Prop.~5.13]{rev:Zhang}.
Thus \(|B|\le3\), and at three the central \(2\)-part dies.

For plus type use the rational extension to \(T\rtimes B\)
\cite[Prop.~8.6]{rev:Zhang} from the simple quotient or double cover
with reflection in \(W(E_8)\).
Take a sign line on \(Z(T)\rtimes B\) for \(|B|\le2\), the trivial pair there for \(\theta=1\).
Otherwise adjoin modulo \(Z(T)\) an element of order three in the central
\(\SL_2(2)\) fixed by triality. A common line nontrivial there exists by faithfulness,
giving \(E_3\) already on normal intersection and trivial returns.

For the last two groups descend to \(X=S,2.S,3.S,6.S\) up to conjugacy.
Scanning these tables gives \(n=c(\theta)\mid3\cdot5\cdot7\cdot11\cdot17\cdot19\)
\cite[\S3.2.1]{CTblLib}. Use \ref{rev:six-primes} at \(B=1\),
\ref{lem:sporadic-finite-source-data}{\rm (ii)} at two since \(\theta\) kills \(Z(T)_3\).
At three take \(y\) of order three in column \(43,105\) of \(S.3\), respectively.
On \(3.S\) use the unique lifted action and \ref{rev:cyclic-coset-two}{\rm (i)}
since \(n_3=3\) is central.

On \(S\), keeping \(\psi\in\Irr(S.3)\) with restriction of norm one
and \(\Q(\psi)=\Q(\theta)\) retains all \(37,84\) distinct invariant rows.
At \(n=3\) take \(z\) of order three in \(C_S(y)\) of size \(466560/3,49641984/3\).
Use a common line nontrivial on \(z\) as above.
Otherwise for \(n=1,11\) or \(1,11,17,19,35\)
take outer columns \(j=43,109\) or \(105,227,245,249,263\) respectively.
They have order \(3n\), and power maps give
\((3n)^{-1}\sum_{k<3n,\ k\ge0}\psi(j^k)\zeta_n^{-k}\ge1\).
Thus \(\zeta_n\) occurs, primitive on cubing, again giving normal field \(E_n\)
and trivial returns.\qedhere
\end{itemize}
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Let \(G\) be a finite group and let \(\chi\in\Irr(G)\).
By Theorem~\ref{thm:reduction} it suffices to verify \(\OSSS\)
for each nonabelian simple section \(S\) of \(G\).

If \(S\) is alternating or sporadic, we use Theorem~\ref{thm:alternating-local}.
For linear and unitary groups Theorem~\ref{thm:linear-local} gives \(\ESS\).
For symplectic groups the same follows from Theorem~\ref{thm:symplectic-local}.
This also covers \(B_n(q)\) in even characteristic.
For \(B_n(q)\) in odd characteristic we apply Theorem~\ref{thm:odd-orthogonal-local}.
Theorem~\ref{thm:even-orthogonal-local} treats both signs in even dimension.
All exceptional groups, including the Tits group, satisfy \(\OSSS\)
by Theorem~\ref{u4174:whole}.

By the classification of finite simple groups, these cases exhaust the possibilities for \(S\).
Since \(\ESS\) implies \(\OSSS\) by Definition~\ref{ext:def:osss},
Theorem~\ref{thm:reduction} now supplies a cyclic subgroup \(C\le G\)
and a linear constituent of \(\chi|_C\) of order \(c(\chi)\).
\end{proof}


\end{document}